\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,pdftitle={Conserved-charge interventions: causal influence, carrier ambiguity, resources and graph geometry},pdfauthor={Lin Tao}}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\HH}{\mathcal H}

\newcommand{\CC}{\mathcal C}
\newcommand{\EE}{\mathcal E}
\newcommand{\dd}{\mathrm d}
\allowdisplaybreaks[2]
\title{Conserved-Charge Interventions: Causal Influence, Carrier Ambiguity, Communication Resources and Graph Geometry}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{29 December 2026 \quad | \quad QCSR-U, Revision 15}
\begin{document}
\maketitle
\begin{abstract}
What can a calibrated, conserved-charge-preserving intervention identify about physical causal structure? We separate influence, carrier, communication resource and effective geometry. Private source phases produce maximal remote occupation contrast, yet a stationary fixed-charge encoding with neutral quantum messages reproduces every finite adaptive record of actual local number-preserving instruments, with sharply bounded adjacent charge stocks. A complementary isolated-reference assay has exact neutral-only contrast ceiling equal to the sum of adjacent reservoir-block trace norms and capacity $\cos(\pi/(M+2))$ at sharp total charge $M$. If only classical messages are permitted, trusted neutral-pointer tomography gives $\lfloor L/2\rfloor\le E_*(L)\le2L$ for universal simulation of $L$ exchange slots.

In unknown bounded-degree one-excitation hopping graphs with arbitrary complex phases, the exact worst-case global phase-mask depth to restore $T^{2d}$ terminal occupation at graph distance $d$ is $d-1$. The same depth yields positive private contrast with ideal hard trial cost $\Theta(T^{-2d}\log(1/\alpha))$; independent calibrated dark probability $p$ and visibility $a$ give the sharp joint cost $\Theta((p+aT^{2d})(1-p)a^{-2}T^{-4d}\log(1/\alpha))$. Finite signed tagged contrasts decide one-label and two-label common-geodesic membership at exact public depths $d-2$ and $d-3$, respectively, with separately counted private calls. With hopping continuously active and diagonal control strength $v$, the sharp worst-case propagation instead scales as $\Theta(T^{2d}\min\{1,(vT)^{2d-2}\})$ for $d\ge2$: fixed finite strength changes the propagation exponent to $4d-2$.

Finally, in a separate flat continuum-order observation contract, a forbidden 15-event incidence order and a balanced group certificate distinguish $2+1$ from $3+1$ dimensions under globally adversarial final-pair deletion. With iid sampling density bounded below by $\lambda$, tolerable corruption has sharp order $\Theta(\lambda^2)$, and event count has matched order $\Theta(\lambda^{-1}\log(1/\alpha))$ in the stated regime. For an equal-volume conformal pair of opposite curvature, the sharp finite event order is $\Theta(s^{-2}\log(1/\alpha))$ under sufficiently small order-$s$ uncertainties; a smooth common sampling law and globally valid incident deletions give exact and joint aliases. In a separate calibrated massive free-scalar model, energy-capped private Weyl sources and local vacuum quadratures certify chronology outside an order-$a$ null band, with sharp worst-case hard per-pair trial costs $\Theta((Ea^3)^{-1}\log(1/\alpha))$ in $2+1$ and $\Theta((Ea^5m^4)^{-1}\log(1/\alpha))$ in $3+1$, and a sufficient transfer to the balanced group dimension test under an additional upper sampling-density bound. Strictly timelike massless $3+1$ local algebras commute by the known strong Huygens property. For the same opposite-curvature conformal pair, two fixed strictly timelike, conformally rescaled scalar response coefficients have sharp max-norm separation $3s^2/(512\pi)+O(s^3)$ after minimizing over independent bounded nonnegative constant mass-squared nuisances, whereas either reading alone admits an exact alias. The metric-sign-sensitive rescaling is essential trusted calibration: its parameters can themselves disclose the sign, and the result is conditional scalar-response separation, not noncircular unknown-geometry discrimination. Only deterministic response precision is quantified. Under a different contract for the same conformal pair, two fixed strictly timelike source/readout pairs with positive coordinate densities of the unrescaled physical scalar determine the curvature sign without metric-sign-sensitive field rescaling. For independently chosen constant masses squared in a fixed strictly positive compact interval $[m,\mu_0]$ and independently unknown positive gains constant across the two readings within each world, the sharp max-norm separation is $(3/16)a_{\min}A(m)s+O(s^2)$, where $A(\mu)=(\mu K'(\mu)-K(\mu))/2>0$ for the exact flat template response $K$; either single reading separately admits an exact alias. Common external coordinate densities, clocks and addressing are still assumed, not constructed from proper-time or proper-volume calibration. Changing to two fixed front-straddling unrescaled coordinate-density pairs removes the positive lower mass-squared bound for this opposite-curvature pair: for independent unknown masses squared in $[0,\mu_0]$ and positive gains common to both readings within each world, composite max-norm separation is $\Theta(s)$ with a positive aperture fixed before $s\downarrow0$. The direct front dominates the full minimally coupled retarded tail. This changes the access contract; no exact optimum coefficient is claimed. For the same conformal pair, one matched symmetric radar echo with a trusted comoving pair and time-reflection preparation anchor instead permits two proper-clock temporal point-worldline smearings, without an externally supplied coordinate-density schedule. Their unrescaled minimally coupled scalar commutator responses have uniform $\Theta(s)$ composite max-norm separation for the same independent mass and gain priors, with fixed positive temporal aperture. The moving tail boundary modifies the leading translated front slope by $1-\mu L^2/2$; the radar record itself is identical in the two worlds. Under the same matched preparation, trusted local Fermi displacement addressing permits two fixed smooth spacetime smearing pairs with a strictly positive physical spatial radius chosen after the temporal width and before $s\downarrow0$. Their densities are pushforwards of prescribed proper-clock and spatial displacement weights, not common coordinate or induced-volume densities. The entire minimal retarded direct and tail response retains uniform $\Theta(s)$ composite max-norm separation for the same independent mass-squared and positive common-gain priors, including zero mass squared. Only the one matched echo is included; no arbitrary trajectory, metric-blind Fermi addressing or detector model is asserted. Removing the trusted time-reflection anchor for the same comoving pair, with independent unknown coordinate epochs in a fixed bounded interval, three fixed translated finite physical Fermi aperture pairs after the one matched immediate radar echo retain uniform $\Theta(s)$ composite max-norm separation over independent mass-squared and positive common-gain priors. The second difference eliminates epoch dependence from the leading direct-front and moving massive-step terms; the finite apertures are fixed before $s\downarrow0$. The coordinate epoch is not measured, and no further echo, general trajectory reconstruction or optimal number of pairs is claimed. For that same unanchored three-pair physical interface, a stipulated gain inside the receiver Weyl exponent and one fixed positive frequency permit bounded binary readout of the curvature sign. With fresh independent per-window normal regular states, a calibrated variance cap on the gained generator and unrestricted means, the sharp hard trial order is $\Theta(s^{-2}\log(1/\alpha))$ for $0<\alpha\leq1/4$ in the small-$s$ regime. Fair private signs and six predetermined cells suffice; randomized adaptive schedules and pathwise stopping within that menu cannot improve the order. Without the variance prior, fixed finite frequency lists admit exact aliases. The continuum structure is not derived from the graph, and no curved chronology acquisition, general detector, unrestricted frequency or energy-constrained bound, or optimal total chronology-pair budget is asserted. These model-specific bounds do not reconstruct unrestricted spacetime dynamics.
\end{abstract}

\section{The identification problem}
A signal is not a material inventory. A change in a receiver's outcome produced by a fresh private source setting excludes a model with no communicating influence, even when its initial laboratories are correlated. But the observed receiver occupation can be supplied by a local reservoir; the signal need not carry the measured conserved charge. Conversely a vanishing occupation does not establish lack of physical connectivity: coherent sums over distinct paths may cancel exactly. A useful reconstruction question must therefore specify the physical cut, the charge generator, accessible operations, calibration and communication resources before asking which targets are identifiable.

For an admissible intervention strategy $\pi$, write $\mathsf L_{\mathcal M}^{\pi}$ for its full outcome law in a realization $\mathcal M$. A target is identifiable on a declared model class only if equality of all admitted laws implies equality of that target. We use this language to organize the paper, not to assert a general reconstruction theory. In particular we distinguish equality of full finite adaptive records from equality of a single scalar assay; a resource lower bound from an absolute no-communication statement; and the distance of a stipulated hopping matrix from the causal topology of an unrestricted mechanism.

The closest established techniques are no-signalling and localizable quantum operations \cite{beckman}, number-sector encodings and superselection-constrained resources \cite{bartlett,wiseman,schuch,schuchfull}, and restricted process reconstruction \cite{milz,chiribella,allen,pollock,ried}. They explain why access and resources matter. The question here is how far these ideas can be made exact in a single hierarchy of physical negative controls and calibrated positive witnesses. In particular, the same private influence admits a complete charge-transport alias, a calibrated reference-dependent exclusion threshold, and a communication-resource obstruction. A distinct Hamiltonian class then permits an exact geometry-depth theorem, whose private setting version is not merely a publicly controlled occupation experiment. We give the proofs in full rather than appeal to generic process tomography, asymmetry monotones or known localization examples as substitutes.

Throughout, $\hbar=1$, charge units are one, and every neutral carrier has the identically zero charge operator on its whole Hilbert space. Merely vanishing mean charge is insufficient. Physical conservation means an operator intertwiner on the full local charged hardware, not just a covariance condition on a reduced channel. We count every branch in unconditional probabilities. Different results use different initial resources and interfaces, explicitly summarized in Table~\ref{tab:hierarchy}. There is no requirement that all contracts hold simultaneously. The private source setting also has a calibrated noisy-reporting extension. The internal-label theorems use separate private phase commands and signed duration-tag processing; for a common-path relation, two labels must be tested jointly, not merely separately.

\begin{table}[htbp]
\centering\footnotesize
\caption{Operational hierarchy: targets, access and limits. Each row has its own comparator/prior.}
\label{tab:hierarchy}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Access / resource & What the law identifies or bounds & What it does not identify\\
\midrule
Private phase, visible-number-preserving adaptive records & Private influence; maximal dimer contrast; exact neutral alias with adjacent stocks & Net charge crossing without aggregate inventory, carrier identity or absolute latency\\
\addlinespace[1pt]
Isolated $C$, frozen $B$, late charged interference & Excludes neutral-only resource when $w>F_1(\sigma)$, or $w>\cos(\pi/(M+2))$ & Full-record equality below threshold; charge crossing without exhaustive physical calibration\\
\addlinespace[1pt]
Classical messages only, trusted neutral-pointer tomography & Initial full-cut logarithmic negativity is at least $\lfloor L/2\rfloor$; $2L$ suffices & Exact optimal cost, device-independent entanglement, arbitrary quantum communication cost\\
\addlinespace[1pt]
Calibrated one-particle graph, global phase masks & Exact worst-case depth $d-1$ for occupation exponent $2d$ & Private influence from public controls alone, full graph, hidden topology\\
\addlinespace[1pt]
Same graph, private midpoint source bit & Same global depth for signed contrast; ideal and calibrated binary hard trial budget & Charge crossing in unrestricted models, unknown calibration or arbitrary correlated targets, spacetime\\
\addlinespace[1pt]
Separate flat continuum-order sample, density floor & Distinguishes dimensions $2+1$ and $3+1$ under order-$\lambda^2$ global pair corruption & Physical acquisition in that observation contract, unrestricted metric, optimal numerical threshold\\
\addlinespace[1pt]
Calibrated flat free scalar, energy-capped Weyl source, local quadrature & Sharp robust pair cost; sufficient balanced-group dimension input under upper and lower density bounds & Uncalibrated or general detectors, curved chronology acquisition, optimal total pair cost, unrestricted geometry\\
\addlinespace[1pt]
Trusted metric-dependent rescaled scalar; two interior signed responses & Conditional separation of the fixed opposite-curvature pair at sharp order $s^2$ with independent constant mass nuisance & Calibration-independent or noncircular unknown-geometry discrimination, general metric, trial cost\\
\addlinespace[1pt]
Common external coordinate densities, unrescaled scalar; two interior signed responses & Fixed-pair sign with positive mass-squared prior and per-world positive common gain; sharp order $s$ distance & Metric-blind construction of coordinate controls, proper-time readout alone, arbitrary metrics or trial cost\\
\addlinespace[1pt]
Common external coordinate densities, unrescaled scalar; two fixed front-straddling signed responses & Fixed-pair sign with mass squared in $[0,\mu_0]$ and per-world positive common gain; order-$s$ distance & Strict-interior zero-mass extension, metric-blind controls, proper-time calibration, arbitrary metrics or trial cost\\
\addlinespace[1pt]
Trusted comoving pair and time-reflection anchor; one matched
radar echo, two proper-clock temporal point-worldline responses &
Fixed-pair sign with mass squared in $[0,\mu_0]$ and per-world
positive common gain; order-$s$ max-norm separation &
Arbitrary trajectories or metrics, finite spatial aperture in this
pointline contract, repeated-echo inference, hardware or trial cost\\
\addlinespace[1pt]
One matched radar echo, comoving clocks with reflection anchor; trusted Fermi displacement addressing; two fixed spacetime pairs &
Order-$s$ fixed-pair curvature-sign gap, independent mass and gain, fixed positive spatial radius &
Metric-blind Fermi addressing, proper-volume weighting, arbitrary metrics, repeated echoes, trial cost\\
\addlinespace[1pt]
One matched radar echo, comoving clocks, bounded unknown epoch,
trusted Fermi addressing; three fixed translated spacetime pairs
&
Fixed-pair curvature sign; uniform order-$s$ max-norm gap with
independent epoch, mass and common gain; fixed positive spatial radius
&
Arbitrary epochs or trajectories, metric-blind addressing,
proper-volume weighting, optimal pair count or trial cost
\\
\addlinespace[1pt]
Same three Fermi pairs; gained fixed-frequency Weyl
binary effects; fresh states, variance cap
&
Fixed-pair sign; sharp hard cost
$\Theta(s^{-2}\log(1/\alpha))$ in fixed menu;
fixed-list alias without variance prior
&
General detectors, energy/Hadamard constraints,
arbitrary frequencies, metric-blind addressing or
optimal pair count
\\
\bottomrule
\end{tabularx}
\end{table}

\section{Private influence and the exact neutral alias}\label{sec:alias}
\subsection{Physical interface and private witness}
The visible charge qubits $V_A,V_B$ have $N_i=\ket1\bra1$. Prepare $\ket{10}$ and allow exchange slots labelled by $t\ge0$ with
\[
 H=J(\sigma_A^+\sigma_B^-+\sigma_A^-\sigma_B^+),\qquad U(t)=e^{-itH},\qquad J\in\mathbb R\setminus\{0\}.
\]
All actual local interventions preserve the visible number strictly. They may use arbitrary neutral pointers, retained neutral quantum memory, classical outcomes and adaptive feedback. The physical dilation commutes with $N_i$ tensored with neutral identity; its outcome Kraus operators between possibly different neutral input and output spaces have the form
\begin{equation}
 K_{a\mu}=\ket0\bra0\otimes K_{a\mu}^{(0)}+\ket1\bra1\otimes K_{a\mu}^{(1)}.\label{eq:kraus}
\end{equation}
Taking neutral ancilla matrix elements of the dilation proves this block form; conversely it never changes visible number. Generic $U(1)$ covariance permits charge-changing channels and is not enough. No added charged reference, charged pointer, injected particle or nonlocal visible measurement is allowed. Slots are scheduled quantum-network operations separated by local interventions, not fixed wall-clock deadlines on hidden gates.

Put $j=|J|$, $s=\operatorname{sgn}J$ and $t_0=\pi/(4j)$. In the ordered one-excitation basis $a=\ket{10},b=\ket{01}$, the matrix is $\cos(jt)I-is\sin(jt)X$; other charge sectors are fixed. Apply $U(t_0)$, the fresh private phase $e^{i\pi xN_A}$ with $x\in\{0,1\}$, then $U(t_0)$ again. The final $b$ amplitude is $-is(1+(-1)^x)/2$, hence
\begin{equation}
 \Pr(N_B=1\mid x=0)=1,\qquad \Pr(N_B=1\mid x=1)=0.\label{eq:dimer}
\end{equation}
The source setting is independent of the prechoice state, is not communicated by a separate leak, and does not change timing or receiver readout. No source outcome is selected. A reverse witness is obtained by kicking $B$ and reading $A$.

\begin{lemma}[Correlated one-trial no-communication null]\label{lem:null}
If the fresh source setting is jointly independent of the complete prepared state and public settings, and thereafter the receiver's local operation receives no influence from that setting, a product of trace-preserving local dynamics and the fixed receiver readout gives identical receiver marginals for the two settings, even with arbitrary initial spatial correlations.
\end{lemma}
\begin{proof}
For each fixed public setting/seed let $\rho$ be the joint state including all baths, memories and classical variables. The source's unconditioned setting-dependent map $\EE_x$ is trace preserving, including local feedback with all outcomes summed. Pull the receiver effect $F$ back through its fixed local dynamics. Then
\[
 \Tr[(I\otimes F)(\EE_x\otimes\id)(\rho)]
 =\Tr[(\EE_x^*(I)\otimes F)\rho]
 =\Tr[(I\otimes F)\rho].
\]
Other local factors similarly pull identities back to identities. Enlarging local systems covers local bath memory, initially entangled states and common classical randomness. Averaging the same joint public law preserves the equality. Conditioning on source outcomes or permitting communication of the setting invalidates this argument.
\end{proof}
Equation~\eqref{eq:dimer} therefore excludes the no-communication null, not the neutral-communication null. Within the true dimer, $\dot N_B=i[H,N_B]=iJ(\sigma_A^+\sigma_B^--\sigma_A^-\sigma_B^+)$, which is net inflow when no other charged degrees are active. The experiment does not by itself establish that premise.

\subsection{One fixed simulator for the entire allowed record}
The comparator has finite stationary charged reservoirs $R_i$, sharp fixed local totals $Q_i=N_i+R_i$, and arbitrary finite neutral quantum communication in exchange slots. No charged crossing or other charged boundary is allowed. Its resource is independent of private controls. It must apply the actual physical experimental instruments, not replacements dependent on hidden knowledge of commands.

\begin{theorem}[Exact adaptive alias]\label{thm:alias}
A single fixed comparator, with one two-level charged reservoir at each laboratory and initial stocks $(r_A,r_B)=(0,1)$, reproduces all finite adaptive records of the interface above, including any retained neutral-pointer outcome law. It requires no initial shared entanglement and no disclosure of a private command. Per nonzero exchange slot one neutral qubit is sent and returned.
\end{theorem}
\begin{proof}
Define a local isometry $W_i\ket n=\ket{n,1-n}_{V_iR_i}=\ket{n_L}$ for $n=0,1$, with $Q_iW_i=W_i$, and $W=W_A\otimes W_B$. The reference initial condition maps to $\ket{1,0}_{V_AR_A}\ket{0,1}_{V_BR_B}$, a product with the specified visible state. The identical reservoir preparation can be appended as inert spectators to the reference, so both worlds have initial total charge two. In the comparator each local total is one.

Extend $W$ by the identity on all experimental neutral memories. For the very same physical operator \eqref{eq:kraus}, with identity on the reservoir, direct application on $\ket n\ket p$ gives
\begin{equation}
 K_{a\mu}^{\rm phys}(W_i\otimes I_{\rm in})
 =(W_i\otimes I_{\rm out})K_{a\mu}.
\end{equation}
The statement holds for rectangular operators, complex coefficients, and entanglement with remote or retained memory by linearity. Summing Kraus indices gives the subnormalized outcome equality
\begin{equation}
 \mathcal I_a^{\rm sim}(W\rho W^\dagger)=W\mathcal I_a^{\rm ref}(\rho)W^\dagger.\label{eq:instr}
\end{equation}
This is not equality of the reduced charged-visible density matrices. Relative visible charge coherence is stored in the composite code; number-preserving physical phase gates still act on it exactly.

Use a distinct neutral qubit $M_i$ initialized in $\ket0$. Inside $Q_i=1$, let $S_i$ swap code label and neutral buffer,
\[
 S_i\ket{n_L}\ket m=\ket{m_L}\ket n.
\]
Extend by identity on the other charge sectors. This is a full unitary commuting with $Q_i$ (a blockwise Hermitian logarithm gives a conserving generator). In physical $(V,R,M)$ bits it exchanges $\ket{011}$ and $\ket{100}$ and fixes all other basis states. For $E=S_A\otimes S_B$,
\[
 E(W\ket\psi\otimes\ket{00}_M)=\ket{0_L0_L}\otimes\ket\psi_M
\]
for every vector, including an untouched reference. Transmit $M_A$ to $B$, implement the numeric matrix $U(t)$ on the two neutral buffers there, return $M_A$, and apply $E^\dagger$. Thus
\begin{equation}
 E^\dagger(I\otimes U_M(t))E(W\ket\psi\otimes\ket{00}_M)
 =WU(t)\ket\psi\otimes\ket{00}_M.\label{eq:slot}
\end{equation}
Each lab's full charge is conserved at every operation; the carriers have zero charge operator, not a transported charged dual rail. The neutral buffers are coherently reset and not measured. The information about the source phase is conveyed by their state. At $t=0$ use identity.

For a full experimental history $h$ (including private settings/seed choices), let $\rho_h$ be the subnormalized reference state, retaining all quantum memories. At each slot boundary the simulator invariant is
\begin{equation}
 \tau_h=W\rho_hW^\dagger\otimes\ket{00}\bra{00}_M.\label{eq:invariant}
\end{equation}
The base case is the fixed product initialization. Equations~\eqref{eq:instr} and \eqref{eq:slot} prove the induction separately for each outcome and each scheduled parameter, on arbitrary memory. Feedback choices and stochastic seeds multiply the identical branch weights by the same conditional probabilities. Leaves that stop early need no special treatment. For general measurable outcome sets apply the instrument identities to their CP measures and integrate the same kernels. Taking traces at the leaves yields equality of the complete law, not just selected marginal tests. The same finite reservoir and algorithm work at all finite depths. The phase experiment is reproduced coherently: after the first slot its encoded state is $(\ket{1_L0_L}-is\ket{0_L1_L})/\sqrt2$; dephasing these alternatives instead would remove the unit contrast. No extra private command is read by the simulator.
\end{proof}

\subsection{Sharp stocks, terminal calibration and latency}
\begin{theorem}[Adjacent aggregate stocks]\label{thm:stocks}
For sharp initial hidden integer stocks $r_i^0$ and $n_A^0=1,n_B^0=0$, the exact alias requires available aggregate reservoir charge pairs
\[
 A:\ \{r_A^0,r_A^0+1\},\qquad B:\ \{r_B^0-1,r_B^0\}.
\]
Under arbitrary coherent conserving control and availability of chosen initial kets at these stocks, these pairs suffice. Thus one charge unit of range per laboratory is sharp; for nonnegative reservoirs one preloaded hidden unit is necessary and sufficient in total when stocks may be chosen.
\end{theorem}
\begin{proof}
At $t_*=\pi/(2j)$ the reference produces $(n_A,n_B)=(0,1)$ with probability one. Since $Q_A=1+r_A^0$ and $Q_B=r_B^0$ are invariant in any matching comparator, final hidden stocks must be $r_A^0+1,r_B^0-1$ with probability one. Absence of even one level makes the deterministic visible event impossible. This is a support statement independent of any neutral dimension; even a mixture of conserved sharp sectors would have to satisfy it sectorwise to give a deterministic output. For sufficiency replace the code by $W_i\ket n=\ket n\ket{q_i-n}$ using chosen unit vectors at the required levels and the same local swaps on the selected sector subspaces, completing by identity. This proves the existence statement, not controllability of every Hamiltonian with that spectrum or arbitrary prescribed mixed microstates. For contiguous capacities $0,\ldots,C_i$ the criterion is $C_A-r_A^0\ge1$ and $r_B^0\ge1$ with legal initial stocks. Disconnected spectra require the exact adjacent values; signed charges need not have a positive initial stock.
\end{proof}

A bound on all available hidden degrees, not just a monitored device, can forbid the necessary stock changes. Equivalently use a calibrated terminal meter after the full-swap visible outcome (or a certified equivalent joint readout). Hold initial stocks fixed and known, with inert reference spectators. Suppose the meter's response $k_i(\dd y\mid r)$ is the same for every physical state supported on aggregate charge $r$, independently of degeneracy, memory and realization. In the reference the reservoir output is $r_i^0$; in any matching simulator it is $r'_i=r_A^0+1$ or $r_B^0-1$. The extended terminal laws have distance
\[
 \TV=\sup_Y|k_i(Y\mid r_i^0)-k_i(Y\mid r'_i)|.
\]
Hence this assay separates exactly iff these measures differ; a noiseless aggregate measurement gives TV one. If the measures coincide and the stock conditions hold the constructed simulator still matches this terminal experiment. More generally for a record ending with visible occupation $n$ at lab $i$ the joint law at history $h,n$ is $\Pr(h,n)k_i(\dd y\mid r)$ with $r=r_i^0$ or $q_i-n$. Equal kernels at every reachable $n$ suffice for this terminal extension. Calibration of marginal responses does not characterize an intervening measurement's CP backaction, nor a combined joint meter; uniform charge-sector calibration and readout ordering are essential.

The accounting identity $\Delta Q_B=\Delta N_B+\Delta R_B$ gives net cut inflow only if the partition includes every charged degree and no other charged boundary. A known spectator $\Delta R_B=0$, or a bound $|\Delta R_B|\le\epsilon<1$ at a sharp $\Delta N_B=1$, gives positive net inflow (one unit for integer charges). A global inventory alone does not separate the padded worlds. A separately certified total initial charge one with nonnegative hidden stores excludes the explicit two-unit realization, which is additional access. None of this identifies unsigned traffic or individual trajectories.

The exact alias is slot-based, not a guarantee of physically fitting two messages into any prescribed tiny $t$. A formal continuous encoded generator $H_L=J(L_A^+L_B^-+L_A^-L_B^+)$, $L_i^+=\ket{1_L}\bra{0_L}$ extended by zero, obeys $[H_L,Q_i]=0$ and $H_LW=WH$, hence $e^{-itH_L}W=WU(t)$ by powers. This does not construct a spatially local finite-speed mediator. In a separately strengthened null forbidding every neutral influence before an elapsed latency $\ell>0$, even with initially shared resources, use $U(t_0)$, the private source phase, then $U(\delta)$. Direct multiplication yields
\[
 p_x(\delta)=\tfrac12[1+(-1)^x\sin(2j\delta)].
\]
For $0<\delta<\min(\ell,\pi/(2j))$ the contrast is positive while Lemma~\ref{lem:null} gives zero under that delayed null. The premise bounds all alternative influence routes, not merely the duration of our send--return circuit. The ideal reference itself is not a relativistic propagation law.

\subsection{Identification consequence}
Pad the reference and simulator with identical initial inventories. In the public full-swap test their net charge inflows into the defined $B$ cut are respectively 1 and 0, although Theorem~\ref{thm:alias} gives $\mathsf L_{\rm ref}^{\pi}=\mathsf L_{\rm sim}^{\pi}$ for every allowed finite adaptive $\pi$. This is one fixed adverse pair, not one simulator per menu. Testing these two laws gives errors summing to one; the minimax expected absolute error for estimating the binary flow value is at least $1/2$ by the triangle inequality under their common law. Both worlds exhibit private operational influence. The target failure is carrier identification, not causal influence. The distinction motivates an additional charged access test.
\section{A charged reference: exact limits of the neutral carrier}\label{sec:reference}
\subsection{Changed access and resource contract}
The preceding input was a definite visible occupation, so it could be embedded in a fixed local charge sector with a product reservoir. We now prepare the actual source $A$ and isolated charged reference $C$ in $(\ket{10}+\ket{01})_{AC}/\sqrt2$, and $B$ in $\ket0$. All three are two-level charge modes. Throughout the tested interval $C$ is inaccessible to the dynamics, measurements and messages; it is not part of either active lab. After freezing and isolating $B$ from every hidden degree, we permit a separately calibrated $B,C$ recombination. Its phase is not supplied to the tested comparator before freeze.

The full fixed finite reservoir $\sigma$ is independent of the pure input and settings, with nonnegative integer charges and sharp total $M$. Write
\[
 \begin{gathered}
 \HH_n=\HH_{R_A}(n)\otimes\HH_{R_B}(M-n),\quad 0\le n\le M,\\
 P_n=\text{projection onto }\HH_n,\quad \sigma=\Big(\sum_nP_n\Big)\sigma\Big(\sum_nP_n\Big).
\end{gathered}
\]
Dimensions may be unequal or zero. All accessible correlated degrees, including neutral labels or accessible purifications, belong to the full resource and its sector degeneracies. Independent neutral ancillas and shared neutral entanglement are free here, not in Section~\ref{sec:classical}. Each local dilation intertwines the full lab charge $Q_A=N_A+R_A,Q_B=N_B+R_B$ as an operator; local totals need not be sharp initially. Messages are truly neutral, charged stores never leave their lab, and all outcomes are retained in the ensemble. Arbitrary finite local sectorwise unitaries, neutral quantum communication and classical feedforward are permitted. No uncounted charge reference or hidden input correlation is allowed. Charge-zero ancillas cannot increase charged capacity. The resource may be consumed.

The terminal physical observable on $BC$ is
\begin{equation}
 X_\phi=e^{-i\phi}\ket{10}\bra{01}+e^{i\phi}\ket{01}\bra{10},\qquad
 z=\bra{10}\rho_{BC}\ket{01},\quad
 w=\max_\phi\Tr(X_\phi\rho_{BC})=2|z|.\label{eq:w}
\end{equation}
It commutes with $N_B+N_C$, has spectrum $\{+1,-1,0,0\}$, and norm one. Within the one-charge sector use a relative phase and balanced mixing followed by number readout; count zero in the other sectors. In particular $w$ is neither a postselected visibility nor a peak-to-peak contrast. The expectation is $2\operatorname{Re}(e^{i\phi}z)$, fixing the phase orientation.

In true charge-preserving transport let $\ket{10}_{AB}\mapsto g\ket{10}+f\ket{01}$, $|g|^2+|f|^2=1$, and the vacuum acquire phase $u_0$. The final $ABC$ state is $(g\ket{100}+f\ket{010}+u_0\ket{001})/\sqrt2$. Tracing $A$ gives
\[
 \rho_{BC}=\tfrac{|g|^2}{2}\ket{00}\bra{00}+
 \tfrac12(f\ket{10}+u_0\ket{01})(f^*\bra{10}+u_0^*\bra{01}).
\]
Thus $z=fu_0^*/2$, $w_{\rm true}=|f|$, while the $B$ occupation is $|f|^2/2$. The exchange of Section~\ref{sec:alias} has $f=-i\sin(Jt),u_0=1$. Appending inert independent spectators changes neither formula.

\begin{theorem}[Attained fixed-resource contrast]\label{thm:mode}
Under the separate contract above, for every fixed finite $\sigma$ the exact maximum over all legal finite neutral-only protocols is
\begin{equation}
 w_{\max}(\sigma)=F_1(\sigma):=\sum_{n=0}^{M-1}\norm{P_{n+1}\sigma P_n}_1.\label{eq:F}
\end{equation}
It includes mixed resources, unequal degeneracies and absent sectors. One coherent neutral message suffices for attainment; no postselection or purification access is required.
\end{theorem}
\begin{proof}[Converse]
Let $\Lambda$ be the unconditional channel from $A$ and the full resource to frozen visible $B$, with independent neutral inputs and $B$ vacuum inserted and unused degrees traced locally at the end. Each physical dilation commutes with its lab rotation, and neutral messages and outcome pointers intertwine the rotation on both ends. Along each history the subnormalized CP maps compose equivariantly under independent rotations of the two labs. Summing all leaf maps, including failed or stopped branches, is trace preserving and preserves equivariance; integrating classical outcomes and independent randomness also does so. Tracing the other degrees leaves
\begin{equation}
 \Lambda(e^{i\theta R_B}Y e^{-i\theta R_B})
 =e^{i\theta N_B}\Lambda(Y)e^{-i\theta N_B}.\label{eq:cov}
\end{equation}
An independent input rotation generated by $N_A+R_A$ leaves the reduced output invariant. This is a necessary consequence of operator conservation, not the assertion that every covariant map has a physical conserving realization. Correlated labels cannot be omitted and then reinserted as independent ancillas.

Since $C$ is inert, its $0,1$ off-diagonal input is $Y=\frac12\ket1\bra0_A\otimes\sigma$ and $z=\bra1\Lambda(Y)\ket0$. The output matrix element selects the B-rotation character $+1$. Indeed Fourier projection by $(2\pi)^{-1}\int_0^{2\pi}e^{-i\theta}e^{i\theta R_B}Y e^{-i\theta R_B}\dd\theta$ commutes with the channel by \eqref{eq:cov}. The selected operator is
\[
 Y_+=\tfrac12\ket1\bra0\otimes S,\qquad
 S=\sum_{n=0}^{M-1}S_n,\quad S_n=P_n\sigma P_{n+1}.
\]
Its B-charge difference is $(M-n)-(M-n-1)=1$ and A total-charge difference is $(1+n)-(n+1)=0$. Other modes cannot contribute. For arbitrary, not necessarily Hermitian, $Y_+$, trace norm contracts under CPTP maps: the adjoint is a compression of $D\otimes I$ by a Stinespring isometry, hence contracts operator norm, and trace-norm duality applies. Therefore
\[
 2|z|\le 2\norm{\Lambda(Y_+)}_1\le2\norm{Y_+}_1=\norm{S}_1.
\]
The ranges of distinct $S_n$ are orthogonal, as are their domains. Thus $S^\dagger S$ is the direct sum of $S_n^\dagger S_n$ on $\HH_{n+1}$ and zero on $\HH_0$; the positive square root gives $\norm{S}_1=\sum_n\norm{S_n}_1=F_1(\sigma)$. Independent neutral states contribute trace norm one. Conditional corrections before freeze are already covered by the unconditional channel, and a normalized rare success branch cannot replace it.
\end{proof}

\begin{proof}[Physical simultaneous attainment]
In each present A-total sector $q$ choose a unit ket $\alpha_q$ in the actual $A,R_A$ space
\[
 (\ket0\otimes\HH_{R_A}(q))\oplus(\ket1\otimes\HH_{R_A}(q-1)).
\]
Introduce a finite neutral register $L$ in a blank state and extract the multiplicity and original source label coherently:
\begin{equation}
 \ket a_A\ket{q-a,i}_{R_A}\ket{\mathrm{blank}}_L
 \longmapsto \ket{\alpha_q}_{AR_A}\ket{q,a,i}_L.\label{eq:extract}
\end{equation}
The labels on the right are orthonormal. In each sector the domain and image bases are orthonormal sets of equal size in the same physical sector tensored with sufficiently large $L$. Complete each to bases and map them unitarily, taking the direct sum over $q$ and arbitrary extensions on unused sectors. This gives a genuine commuting unitary on the entire hardware. No measurement of $a$ or $q$, nor leftover independent copy of $a,i$ at A, occurs. At a contributing pair $q=n+1$ one may choose $\alpha_q=\ket1\otimes\ket{n,i_0}$; a one-sided sector simply uses an available ket. Send only $L$ to B.

After extraction the initialized subspace at B, for each $q,a$, is
\[
 D_{q,a}=\operatorname{span}\{\ket0_B\ket{M-q+a,j}_{R_B}\ket{q,a,i}_L\}
 \cong\HH_{q-a}.
\]
For $q=n+1$ a paired input $D_{q,1}$ has physical B charge $k_1=M-q+1$, while $D_{q,0}$ has $k_0=M-q$. These are different sectors, not a fictitious common charged state. If both spaces are present choose $\beta_q\in\HH_{R_B}(k_0)$ of norm one; this sector exists because $D_{q,0}$ does. Let $S_n:D_{q,0}\to D_{q,1}$ have singular value expansion
\[
 S_n=\sum_{j=1}^{r_n}s_j\ket{u_j}\bra{v_j},\qquad s_j>0.
\]
Take two isometries $J_{q,1}:D_{q,1}\to E_q$, $J_{q,0}:D_{q,0}\to E_q$ into a common finite neutral space by sending $u_j,v_j$ to the same orthonormal $e_j$. Complete the unused basis vectors of each isometry independently in extra orthogonal directions. Dimension $\dim D_{q,1}+\dim D_{q,0}$ suffices even for a zero or rectangular block. Then
\begin{equation}
 \Tr_{E_q}(J_{q,1}S_n J_{q,0}^\dagger)=\sum_js_j=\norm{S_n}_1.\label{eq:polar}
\end{equation}
This alignment uses joint degeneracy labels available at B after the message, not a local factorization of the polar decomposition.

Use a neutral workspace so the full neutral output has orthogonal tags $q$ and space $E_q$ for each. Prescribe the B decoder on the two initialized subspaces:
\begin{align}
 D_{q,1}:\ \xi&\longmapsto\ket1_B\ket{\beta_q}_{R_B}\ket q J_{q,1}\xi,\nonumber\\
 D_{q,0}:\ \eta&\longmapsto\ket0_B\ket{\beta_q}_{R_B}\ket q J_{q,0}\eta.\label{eq:decoder}
\end{align}
Totals are respectively $1+k_0=k_1$ and $k_0$, while the residual charged ket is identical. If only one branch is present (including $q=0,M+1$), leave B empty, put its reservoir in a fixed normalized ket at its own input charge, and isometrically embed that branch's full labels in the tagged neutral output. If both spaces exist but $S_n=0$, use \eqref{eq:decoder} anyway; it contributes zero. At $q=M+1$ B has no stock and stays empty, not a discarded failure. No extra charged storage is required; in particular A need not empty its source into a nonexistent reservoir level $M+1$. Full ladder hardware with visible levels $0,1$ and reservoir levels $0,\ldots,M$ suffices.

At a fixed physical B charge $k$ the possible initialized subspaces have $(q,a)=(M-k,0)$ or $(M-k+1,1)$. Distinct $q$ tags ensure their orthogonality in the image, and within each subspace the map is isometric. The two sides for the same $q$ lie in distinct full B total sectors. Hence within each $k$ the prescribed columns are orthonormal in the actual
\[
 \big[(\ket0\otimes\HH_{R_B}(k))\oplus(\ket1\otimes\HH_{R_B}(k-1))\big]\otimes\HH_{\rm neutral}.
\]
Extend domain and image to complete bases of this same finite space. The resulting direct-sum unitary commutes with $Q_B$ everywhere, including unoccupied sectors. Crucially no measurement of the aggregate charge is made: a coherent direct sum is allowed. Relative coefficients within the invariant sectors are fixed by the decoder from $\sigma$, require no external charged phase reference and do not depend on a hidden ensemble realization. This is an existence proof under arbitrary conserving unitaries, not a gate-complexity claim.

Compute the actual output. In the $C=0,C=1$ cross block, tracing A leaves only pairs $(a,n)=(1,n)$ and $(0,n+1)$ with common $q=n+1$, since different $\alpha_q$ have orthogonal charges. For these surviving pairs \eqref{eq:decoder} gives the desired visible B indices $1,0$ and the same residual charged ket and tag. Consequently
\[
 z=\tfrac12\sum_n\Tr_{E_{n+1}}(J_{n+1,1}S_nJ_{n+1,0}^\dagger)
   =\tfrac12\sum_n\norm{S_n}_1.
\]
The two uses of a sector $\HH_n$ belong to different physical copies: $a=0,q=n$ and $a=1,q=n+1$. Neighboring singular bases need not agree, since they are never imposed on the same copy. All terms attain their norms simultaneously, with positive real overlaps. All input vectors retain norm, including every unpaired boundary branch, so the reduced state has trace one. B is frozen before C is accessed; Eq.~\eqref{eq:w} proves attainment without charged transport between A and B.
\end{proof}

\subsection{Capacity and false witnesses}
\begin{theorem}[Full ladder capacity]\label{thm:capacity}
If all reservoir sectors $0,\ldots,M$ are present, the maximum of \eqref{eq:F} over resource states is
\begin{equation}
 \max_\sigma F_1(\sigma)=\cos\frac{\pi}{M+2}.\label{eq:cos}
\end{equation}
\end{theorem}
\begin{proof}
Put $p_n=\Tr(P_n\sigma)$, $x_n=\sqrt{p_n}$. From the factorization $P_n\sigma P_{n+1}=(P_n\sqrt\sigma)(\sqrt\sigma P_{n+1})$, Schatten H\"older yields $\norm{P_n\sigma P_{n+1}}_1\le\sqrt{p_np_{n+1}}$. Thus $F_1\le\sum_n x_nx_{n+1}$, the Rayleigh quotient of the $(M+1)$-vertex tridiagonal matrix with nearest-neighbor entries $1/2$ and zero diagonal. Its recurrence $(x_{n-1}+x_{n+1})/2=\lambda x_n$ with fictitious endpoints $x_{-1}=x_{M+1}=0$ gives eigenvalues $\cos(j\pi/(M+2))$, $j=1,\ldots,M+1$. The top eigenvector has positive normalized components $x_n=\sqrt{2/(M+2)}\sin((n+1)\pi/(M+2))$. A pure state $\sum_n x_n\ket{n,M-n}$ choosing unit product sector kets has rank-one adjacent blocks with norms $x_nx_{n+1}$. It saturates both bounds and Theorem~\ref{thm:mode} realizes the assay. This includes $M=0$ with an empty sum.
\end{proof}
With missing sectors the same quotient restricts to disjoint consecutive runs; if the longest run has $\ell$ vertices the optimum is $\cos(\pi/(\ell+1))$. A sharp total $m\le M$ gives no greater value than the full $M$ ladder, and classical mixtures of such totals cannot beat the cap by convexity. We do not claim the same theorem for arbitrary coherent mixtures of distinct total charges. The finite deficit is $1-\cos(\pi/(M+2))=\pi^2/[2(M+2)^2]+O((M+2)^{-4})$; the uniform pure ladder instead yields $M/(M+1)$.

Local phase-invariance, equivalent on fixed total support to absence of all off-diagonal charge blocks, gives $F_1=0$. Even a higher-mode-only reference with large local number variance gives zero if adjacent coherence is absent. Global phase-invariance holds for all these resources and does not imply zero.

A positive false witness needs only one delocalized reservoir particle: $M=1$ and $\ket\chi=(\ket{0,1}+\ket{1,0})/\sqrt2$. For clarity, the four input amplitude branches of size $1/2$ can be routed as follows, with $q=n+a$:
\begin{center}
\begin{tabular}{ccccc}
\toprule
$(a,n)$&$q$&output $(A,R_A)$&output $(B,R_B)$&$C$\\
\midrule
$(1,0)$&1&$(1,0)$&$(1,0)$&0\\
$(0,1)$&1&$(1,0)$&$(0,0)$&1\\
$(1,1)$&2&$(1,1)$&$(0,0)$&0\\
$(0,0)$&0&$(0,0)$&$(0,1)$&1\\
\bottomrule
\end{tabular}
\end{center}
The two $q=1$ branches share residual labels as in \eqref{eq:decoder}; all four count. The reduced state is $\frac12\ket{\Phi_{BC}}\bra{\Phi_{BC}}+\frac14\ket{00}\bra{00}+\frac14\ket{01}\bra{01}$, where $\ket{\Phi_{BC}}=(\ket{10}+\ket{01})/\sqrt2$. It gives $w=1/2$ without charged crossing. The incoherent mixture of the same reservoir stock alternatives gives zero; classical number correlations alone do not suffice. This is not equality to the full true output state at $|f|=1/2$.

A calibrated measured $w>F_1(\sigma)$ excludes the entire stipulated neutral-only comparator, or use \eqref{eq:cos} when only $M$ and the hardware rules are known. Full true transfer gives $w=1$, outside every finite cap. Conversely all magnitudes from zero to $F_1$ are attainable for this scalar mean: after the saturating protocol, apply a random conserving B phase flip with weights $(1+t)/2,(1-t)/2$ for $t\in[0,1]$ before freeze, rescaling $z$ by $t$; a fixed phase shift aligns its phase. This does not certify equality of populations, other assays or full adaptive records. To infer actual charge crossing from exclusion also requires exhaustiveness of the physical alternatives: no undisclosed stock, nonconservation, injection, access to C, input correlation or erroneous assay. The late recombination is outside the tested interval. A fixed known $\sigma$ suffices for the decoder; no universal hardware independent of the resource matrix is claimed.

The closest antecedents are selected mode norm bounds \cite{marvian}, shared variable-local-charge reference teleportation \cite{schuchfull,marzolino}, bounded reference decoding \cite{bartlettbounded}, and the familiar optimal sine-amplitude phase state \cite{berry}. The endpoint-specific achievement is the exact physical mixed/degenerate decoder with every branch retained. The mode functional and spectral maximum themselves are established mathematics.
\section{Classical communication and a linear shared-entanglement budget}\label{sec:classical}
Return to the definite input, exchange, and physical instrument interface in Section~\ref{sec:alias}. A slot of any specified $t\ge0$ counts once, and two half-exchanges separated by an intervention count twice. Add independent fresh neutral pointers at either lab. After all tested communication, freeze the designated actual physical pointers. Choose final local Pauli settings freshly and independently of the prepared state and previous records, with no cross-lab messages after the freeze. Measurements are trusted calibrated operations on these very pointer systems; joint classical processing may follow. This is not device-independent tomography.

In the comparator, zero charged crossing is required, and \emph{no quantum system} may cross the physical cut, even a neutral one. Classical dephased labels may travel freely; local complete instruments conserve full laboratory charge as an operator. All initially shared resources, charged and neutral, including accessible labels, catalysts and purifications, are counted in a single finite normalized state $\sigma_{AB}$ independent of private controls and the specified pure visible input. There is no new entangled stock during a run. Independent local ancillas and pointers are product across the cut. Define
\[
 E_N(\sigma)=\log_2\norm{\sigma^{\Gamma_B}}_1,
\]
where partial transpose is on \emph{all} B-side degrees. The infimum $E_*(L)$ is over resources and exact simulators with one fixed initial resource for every allowed finite adaptive protocol using at most $L$ exchange slots; the resource can depend on $L$ but not on the chosen protocol or final settings. All histories and actual calibrated outputs must match. This is a scheduled network, without a gate-speed or absolute latency test.

\begin{theorem}[Classical-only alias cost]\label{thm:neg}
For every integer $L\ge0$,
\begin{equation}
 \lfloor L/2\rfloor\le E_*(L)\le2L,
 \qquad E_*(L)=\Theta(L)\quad(L\to\infty).\label{eq:neg}
\end{equation}
\end{theorem}
\begin{proof}[Lower bound: physical extraction in two slots]
Use $a=\ket{10}, b=\ket{01}$, $s=\operatorname{sgn}J$, $t_0=\pi/(4|J|)$ as before. Start a round from either known $a$ or $b$, with fresh neutral qubit pointers $P_A,P_B$ in $\ket{00}$. Apply $U(t_0)$ and then both physically local markings
\[
 C_i=(I-N_i)\otimes I+N_i\otimes X_{P_i},
\]
which commute with the visible number on the entire local space. Write $u=\ket{10}_P,v=\ket{01}_P$. The marked states for the two starting occupations are $(a u-is b v)/\sqrt2$ and $(b v-is a u)/\sqrt2$. No intermediate projective measurement is made. Apply a second $U(t_0)$ only to the visible qubits. The entire resulting states are
\begin{align*}
 \text{start }a:&\quad [a(u-v)-is b(u+v)]/2,\\
 \text{start }b:&\quad [b(v-u)-is a(u+v)]/2 .
\end{align*}
Put $\Psi_\pm=(u\pm v)/\sqrt2$. Measure the two actual local charges using the commuting projectors $\ket n\bra n$ and neutral records. The complete nonzero branch list is
\begin{center}
\begin{tabular}{cccc}
\toprule
Start&Endpoint&Probability&Normalized pointer ket\\
\midrule
$a$&$a$&$1/2$&$\Psi_-$\\
$a$&$b$&$1/2$&$-is\Psi_+$\\
$b$&$a$&$1/2$&$-is\Psi_+$\\
$b$&$b$&$1/2$&$-\Psi_-$\\
\bottomrule
\end{tabular}
\end{center}
The other endpoints $00,11$ are exactly absent. Both signs of $J$ give the same relative minus on the returning branch because $(-is)^2=-1$. Lab A compares its final occupation with the recorded starting occupation, applying $Z_{P_A}$ iff it stayed; B always applies $X_{P_B}$. These are allowed neutral operations with local feedback, no message needed. $Z_A\Psi_-=-\Psi_+$, $X_B\Psi_+=\Phi_+=(\ket{00}+\ket{11})/\sqrt2$. Each branch's unnormalized corrected state is exactly
\[
 \rho_{e|q}=\tfrac12\ket e\bra e_V\otimes\Phi,qquad
 e\in\{a,b\},\quad\Phi=\ket{\Phi_+}\bra{\Phi_+}.
\]
The valid branches both contribute, with the same pure Bell pointer projector; branch-global phases do not matter.

The charge stays wherever the endpoint measurement found it. With $k=\lfloor L/2\rfloor$, repeat with fresh local neutral pointers, leaving all earlier pairs alone. No reset, fresh charge injection or extra exchange is needed. For $r$ rounds, record $h=(e_1,\ldots,e_r)$, $e_0=a$. Induction on the exact two-branch map gives
\[
 \rho_h=2^{-r}\ket{e_r}\bra{e_r}_V\otimes\Phi^{\otimes r}\otimes\ket h\bra h_{\rm rec}.
\]
All $2^k$ histories have weight $2^{-k}$, and the final total state factorizes as $\rho_{V,\rm rec}\otimes\Phi^{\otimes k}$ with $\Tr\rho_{V,\rm rec}=1$. A leftover odd slot is not needed.

At the freeze the comparator has a normalized common actual pointer state $\tau_P$ independent of the fresh final settings. Products of local $X,Y,Z$ measurements, using marginalization for identity factors, determine every tensor Pauli coefficient; these $4^{2k}$ operators form a basis for the actual pointer density matrix. Exact matching implies $\tau_P=\Phi^{\otimes k}$. More precisely the same tomography on subnormalized history laws gives $\tau_{P,h}=2^{-k}\Phi^{\otimes k}$ for valid $h$ and zero otherwise. If hidden records split a branch, all positive summands must have support in the pure target because their nonnegative traces against its orthogonal projector sum to zero. No hidden flag can fake the pure physical state by cancellation. This reasoning needs trusted specified pointer measurements on the common frozen state: arbitrary classical labels, setting-dependent substitutions, or post-freeze messages would not justify it.

The comparator up to freeze, including local preparations and partial traces, is deterministic LOCC on the full physical cut. For complete adaptive histories the Kraus operators factor because only classical labels cross:
\[
 \Lambda(Y)=\sum_\ell(A_\ell\otimes B_\ell)Y(A_\ell\otimes B_\ell)^\dagger,qquad
 \sum_\ell A_\ell^\dagger A_\ell\otimes B_\ell^\dagger B_\ell=I.
\]
Local factors may be rectangular; summation includes all outcomes and stopped histories. Integrals over general outcomes or well-defined limits preserve the norm inequality below. Partial transpose on the appropriate input/output B systems gives $\Lambda^\Gamma=\Gamma_{\rm out}\circ\Lambda\circ\Gamma_{\rm in}$, a CP map with Kraus factors $A_\ell\otimes\overline{B_\ell}$. Transposing the B factor of completeness proves it is trace preserving. For Hermitian $Y=Y_+-Y_-$, positivity and trace preservation yield $\norm{\Lambda^\Gamma(Y)}_1\le \Tr Y_++\Tr Y_-=\norm Y_1$. Thus
\[
 \norm{\tau_P^{\Gamma_B}}_1\le\norm{\sigma^{\Gamma_B}}_1.
\]
Product local ancillas do not change the initial norm. Group the $k$ pointers by lab and let $D_0=2^k$, $\Phi_{D_0}$ the maximally entangled projector. Its partial transpose is $F_{D_0}/D_0$ with $F_{D_0}$ the Hermitian unitary swap, hence trace norm $D_0$. Therefore $E_N(\sigma)\ge k$. This is a deterministic full-resource bound, not a convexity argument for logarithmic negativity or a conditional distillation claim. It applies even to a simulator specialized to this one protocol, and hence to the universal one.
\end{proof}

An optional calibrated state-level robustness implication uses the global fidelity $F=\Tr(\Phi_{D_0}\tau_P)$. Self-adjointness of partial transpose under the trace and norm duality yield
\[
 F=\Tr[(F_{D_0}/D_0)\tau_P^\Gamma]\le\norm{\tau_P^\Gamma}_1/D_0
 \le 2^{E_N(\sigma)}/D_0.
\]
For $F>0$ this implies $E_N\ge\max\{0,k+\log_2 F\}$. The calibrated Pauli witness is $\Phi_{D_0}=\bigotimes_{r=1}^k(I\otimes I+X\otimes X-Y\otimes Y+Z\otimes Z)/4$. Pairwise fidelities cannot replace this global quantity; no finite-shot certification cost is inferred.

\begin{proof}[Upper bound: universal classical-message simulation]
Use the product charged stocks and fixed-sector code $W_i$ from Theorem~\ref{thm:alias}; the very same physical rectangular Kraus intertwiners and local extraction swaps apply. Allocate $2L$ initially shared neutral Bell pairs, two fresh pairs per potential slot. Their full logarithmic negativity is $2L$ by multiplicativity of trace norm on tensor products; charged reservoirs and other independent local factors contribute zero. Each Bell pair's local halves are truly neutral. Replace each of the two quantum buffer transmissions in \eqref{eq:slot} by ordinary teleportation.

For a neutral input $\ket\psi$ including arbitrary external memory, let $\beta_{pq}=(I\otimes X^qZ^p)\ket{\Phi_+}$. In the real Pauli convention the expansion is
\[
 \ket\psi_{MH}\ket{\Phi_+}_{CD}
 =\frac12\sum_{p,q=0}^1\ket{\beta_{pq}}_{MC}(X^q Z^p)_D\ket\psi_{DH}.
\]
The Bell measurement, equivalently CNOT then Hadamard with computational readout, leaves each unnormalized branch $X^qZ^p\ket\psi/2$. Sending two classical bits and applying the inverse Pauli yields the exact corrected CP map $\rho\mapsto\rho/4$ for every outcome, including memory. Summing all four is the identity. Every gate and meter in teleportation is neutral and the full local charge is unchanged.

Extract both logical buffers with $S_i$. Teleport A's buffer to B, apply the numeric $U(t)$ on the two local B neutral registers, then teleport the A output label back using a different Bell pair. Local neutral buffer swaps and the two inverse conserving extractions re-encode both visible systems. For each of the sixteen internal outcome pairs the corrected external vector map on the logical labels is $U(t)/4$, so its subnormalized channel is $1/16$ of the desired channel on arbitrary retained memories. Both charged codes remain at fixed totals; the messenger quantum state is teleported, not physically transported. Consumed measurement hardware and flags are retained locally or traced, without replenishing shared entanglement. Buffers are blank again and unused pairs are unaffected. Summation proves \eqref{eq:slot} as a channel with identical accessible output. A zero slot may consume nothing.

Repeat the subnormalized-history induction of \eqref{eq:invariant}, tracing internal waste and keeping the unused Bell stock. At every finite allowed prefix all external memory, experimental outcome weights, and physical instrument actions match; conditional on an internal teleport outcome the corrected map merely carries its independent weight. Random durations and stopping histories follow by the same kernels and measurable sets. At most $2L$ pairs are ever consumed, fixed before private choices. Tracing the visible and hidden charged states preserves the exact neutral-pointer state, so final trusted tomography matches without any communication after settings. Hence $E_*(L)\le2L$.
\end{proof}

The lower and upper use different witnesses: the former forces physical neutral entanglement through the allowed actual exchange and local controls; the latter simulates the complete allowed process. Ordinary teleportation \cite{bennett}, two-teleport implementations of nonlocal gates \cite{eisert}, interaction capacities \cite{capacity}, and deterministic logarithmic-negativity monotonicity \cite{plenio} are established. The operational restriction is important: the half-exchanged charged state is not itself a certified accessible neutral ebit, and unrestricted local-gate capacity inequalities do not automatically give the exact cost for this interface. The explicit two-slot cycle closes the restricted lower bound. No exact finite-depth optimum or sharp linear constant is claimed. Unlike Section~\ref{sec:reference}, the resource here is entanglement on the full cut, not adjacent coherence; a product charged stock plus neutral Bell pairs suffices for this input and interface.

\section{Identifiable distance in an unknown signed hopping graph}\label{sec:graph}
The preceding sections restrict mechanisms by calibrated resources but do not recover a material topology. We now change the prior: the dynamics are assumed to be the actual one-excitation Hamiltonian in the known physical site basis, not an unrestricted hidden mechanism. The graph is finite, connected, simple and labeled; its unknown edges are exactly the nonzero off-diagonal entries of a Hermitian hopping matrix $H$. The degree cap is $D\ge4$; each edge satisfies $0<j\le|H_{uv}|\le J$, and real on-site potentials satisfy $|H_{uu}|\le W$. Any finite size is permitted. There is one actual particle initially at $A$, and the only terminal readout is calibrated occupation at $B\ne A$. The true graph distance $d=\operatorname{dist}(A,B)\ge1$ is fixed as $T\downarrow0$. Control consists of at most $q$ instantaneous physical site-diagonal unitary phase masks, chosen beforehand (possibly randomized) without knowing the graph edges or phases, interspersed with free intervals of nonnegative lengths totaling $T$. Each mask preserves particle number and support. There is no intermediate measurement or injection.

\begin{theorem}[Exact global mask depth]\label{thm:depth}
The smallest worst-case $q$ for which a graph-independent protocol produces a uniform two-sided order $P_H(T)=\Theta(T^{2d})$ is $q=d-1$. Constants and a small-time threshold depend only on $d,D,j,J,W$, not graph volume or phases. For a fixed known upper distance $m\ge d$, $m-1$ layers suffice uniformly for all such distances and are worst-case necessary over unrestricted finite sizes.
\end{theorem}
\begin{proof}[All-schedule upper bound]
Put $K=W+DJ>0$. Hermiticity and the row sum bound give $\norm H\le K$. For any mask realization, expand every free propagator in its absolutely norm-convergent Taylor series. Every word of total Hamiltonian degree $n<d$ has zero A-to-B entry since each H moves at most one graph edge and each diagonal factor stays. For fixed degree $n$, the sum of word norm bounds is
\[
 \sum_{n_0+\cdots+n_q=n}\prod_r\frac{(K\tau_r)^{n_r}}{n_r!}
 =\frac{(KT)^n}{n!}.
\]
The multinomial identity holds for any subdivision, including zero intervals and T-dependent masks. Thus
\begin{equation}
 |a|\le\sum_{n\ge d}\frac{(KT)^n}{n!}
 \le e^{KT}\frac{(KT)^d}{d!}.\label{eq:upper}
\end{equation}
The second inequality uses $(d+r)!\ge d!r!$. Squaring and averaging proves the uniform probability upper bound, independent even of mask count. The amplitude remainder after degree $d$ is bounded by $e^{KT}(KT)^{d+1}/(d+1)!$.
\end{proof}

\begin{proof}[Sufficiency: actual coherent randomization]
Use $d$ equal intervals of length $s=T/d$. At each interior boundary independently choose a fair sign at every labeled site. For the actual diagonal unitary $Z$,
\[
 \mathbb E[Z\rho Z^\dagger]_{uv}=\delta_{uv}\rho_{uu}.
\]
This exact ensemble channel is dephasing; no position measurement occurs in a trial. Let $F(s)=e^{-iHs}$ and $Q(s)_{uv}=|F(s)_{uv}|^2$, column stochastic by unitarity. Successive averaging yields
\begin{equation}
 P_H(T)=[Q(s)^d]_{BA}
 =\sum_{v_1,\ldots,v_{d-1}}\prod_{r=1}^d|F(s)_{v_r v_{r-1}}|^2,
 \quad v_0=A,\ v_d=B.\label{eq:markov}
\end{equation}
Choose in the proof one actual geodesic $x_0=A,\ldots,x_d=B$. On each edge,
\[
 |F(s)_{uv}+isH_{uv}|\le e^{Ks}(Ks)^2/2.
\]
For $0<s\le s_*:=\min\{1/(2K),j/(eK^2)\}$ we have $|F(s)_{uv}|\ge js/2$. Keeping the nonnegative summand following that path proves $P_H(T)\ge(jT/(2d))^{2d}$. The protocol need not know or pick that path; it only picks masks. For $d=1$ the same bound uses no masks.
\end{proof}
For later use let $m$ be any fixed number of equal intervals, mask count $m-1$, and $s=T/m$. With $\ell_r=\operatorname{dist}(v_{r-1},v_r)$, the expansion
\[
 F(s)_{uv}=(-is)^\ell(H^\ell)_{uv}/\ell!+O(s^{\ell+1}),\qquad \ell=\operatorname{dist}(u,v)
\]
holds even if its coefficient cancels, and includes stays ($\ell=0,H^0=I$). The exact coefficient of $T^{2d}$ is
\begin{equation}
 m^{-2d}\sum_{\sum_r\ell_r=d}\prod_{r=1}^m
 \left|(H^{\ell_r})_{v_r v_{r-1}}/\ell_r!\right|^2.\label{eq:chunks}
\end{equation}
Every tuple has sum of distances at least $d$ and no negative factor. Only radius-$d$ sites are needed at this order. More generally for a volume-independent remainder expand each full schedule as $a=T^dh+r$, $|h|\le K^d/d!$, $|r|\le e^{KT}(KT)^{d+1}/(d+1)!$. For $T\le1$ put $A_d=K^d/d!$, $R_d=e^K K^{d+1}/(d+1)!$. Then
\begin{equation}
 \big||a|^2-T^{2d}|h|^2\big|\le(2A_dR_d+R_d^2)T^{2d+1}.\label{eq:remainder}
\end{equation}
Averaging preserves this bound. For $m\ge d$, use a geodesic followed by stays at B. Since $\norm{F(s)-I}\le Ks$, $|F(s)_{BB}|\ge1/2$ for $s\le s_*$, giving the explicit bound $(jT/(2m))^{2d}4^{-(m-d)}$. Its leading coefficient is at least $m^{-2d}j^{2d}$. Taking minima over $1\le d\le m$ gives uniform thresholds over the bounded range.

\begin{proof}[Necessity: all-time signed cages]
For every $d\ge2$, let layers $0,\ldots,d$ have endpoints A,B and two physical sites $x_k,y_k$ at each interior layer $1\le k\le d-1$. Connect all adjacent-layer vertices and no others. Fix edge magnitude $j$ (any allowed constant works). Set forward hopping blocks in the true site basis, with row destination and column source, to
\begin{equation}
 H_{1,0}=j\begin{pmatrix}1\\1\end{pmatrix},\qquad
 H_{k+1,k}=j\begin{pmatrix}1&-1\\1&-1\end{pmatrix},\qquad
 H_{d,d-1}=j\begin{pmatrix}1&-1\end{pmatrix}.\label{eq:blocks}
\end{equation}
The middle blocks range over $1\le k\le d-2$; reverse blocks are transposes, diagonal potentials zero. This gives exactly $2d$ physical vertices, all nonzero edges of magnitude $j$, a connected simple graph, endpoint degree two, interior degree at most four, and physical distance precisely $d$. In particular $d=2$ uses only the end blocks, and all odd distances are also included.

Define $\ket{\pm_k}=(\ket{x_k}\pm\ket{y_k})/\sqrt2$. Direct matrix multiplication of \eqref{eq:blocks} gives
\begin{equation}
 H=\sqrt2j(\ket{+_1}\bra A+\ket B\bra{-_{d-1}})
   +2j\sum_{k=1}^{d-2}\ket{+_{k+1}}\bra{-_k}+\text{h.c.}\label{eq:cage}
\end{equation}
The $d$ orthogonal two-dimensional cages are
\[
 \CC_0=\operatorname{span}(A,+_1),\quad
 \CC_k=\operatorname{span}(-_k,+_{k+1})\ (1\le k\le d-2),\quad
 \CC_{d-1}=\operatorname{span}(-_{d-1},B).
\]
They exhaust the $2d$-dimensional physical space. The full H, not a projected approximation, is a direct sum of $X$ couplings of magnitude $\sqrt2j$ at the ends and $2j$ in the interior. Every free propagator preserves each cage at every time.

On layer $k$, a physical mask with diagonal entries $z_x,z_y$ has in $(+,-)$ order the matrix
\[
 \frac12\begin{pmatrix}z_x+z_y&z_x-z_y\\z_x-z_y&z_x+z_y\end{pmatrix}.
\]
These two modes belong to adjacent cages $\CC_{k-1},\CC_k$. Endpoint phases act on their own singleton states. Consequently for every global mask and cage projections $\Pi_j$, $\Pi_k Z\Pi_j=0$ for $|k-j|>1$. Acting simultaneously on all layers cannot cross more than one cage boundary. Starting at A, support after $q$ masks is contained in $\bigoplus_{r=0}^{\min(q,d-1)}\CC_r$. For $q<d-1$ the B amplitude is identically zero for every time, every choice of phases and timings, even with full H knowledge and any random mixture. This proves the lower bound in the entire prior; $d=1$ has the trivial lower bound zero. The distance-$m$ cage makes $m-1$ necessary when only an upper bound $m$ is known.
\end{proof}
At threshold on this adversary alone, swap all $+,-$ modes by taking $z_x=1,z_y=-1$ at every interior layer. With $d$ intervals of length $s$, the only route across all cages uses one forward transition per free interval. Its amplitude is $(-i)^d\sin(\sqrt2js)^2\sin(2js)^{d-2}$; the squared leading coefficient in $T$ is $2^{2d-2}j^{2d}/d^{2d}$. Fair sign masks instead average the squared transfer with swap probability $2^{-(d-1)}$, giving $2^{d-1}j^{2d}/d^{2d}$, also the count of $2^{d-1}$ physical geodesics in \eqref{eq:chunks}. A graph with a unique geodesic can need no masks; this is minimax depth, not individual necessity.

For a known fixed upper distance $m$ the protocol identifies the exponent
\[\lim_{T\downarrow0}\frac{\log P_H(T)}{\log T}=2d,\]
hence the true distance in this Hamiltonian class, not its entire topology. There is no finite uniform mask count independent of $d$ and volume without a distance bound. The resource is global layers, not sites, individual actuators, total random bits or hardware time. Pairwise independent signs within each layer suffice: assign distinct binary labels of length $\lceil\log_2 N\rceil$ to $N$ sites, and use signs $(-1)^{\text{seed}\cdot\text{label}}$ for a uniform binary seed independent across layers; cross correlations vanish for distinct labels. Strong calibrated addressability is a premise.

The shortest-path amplitude expansion and interference-induced departures from the usual short-time exponent are known \cite{szigeti}; interference cages and ladder structures are established \cite{vidal,creutz}, as is controlled dephasing of walks \cite{schreiber}. Indirect Hamiltonian identification with known topology and gateway access \cite{burgarth} is a different target and interface. Here the matching sharp control-depth statement follows from actual finite coherent masks and a degree-four physical cage adversary. The targeted literature comparison does not establish priority for this particular quantified minimax result.
\section{From public geometry recovery to private causal influence}\label{sec:private}
The mask protocol identifies a distance exponent from absolute occupation, but public global controls alone are not a witness of private source influence. In the same graph prior add exactly one source-only phase, independently of the public masks, $M_b=I+((-1)^b-1)\ket A\bra A$ for fresh private bit $b$. All public settings, preparations and seeds are jointly independent of $b$; the receiver gets no command leak. Count this additional source kick separately from the $q$ global layers. Let $P_b(T)$ be terminal occupancy conditional on $b$, pooled over public masks without postselection.

\begin{theorem}[Private contrast at sharp depth]\label{thm:private}
For fixed distance $d\ge1$, the exact minimal global mask count for a uniform positive contrast $P_0-P_1=\Theta(T^{2d})$ is $d-1$. Every allowed schedule has $|P_0-P_1|=O(T^{2d})$ uniformly. For fixed $m\ge d$, $m-1$ masks suffice with constants uniform over $1\le d\le m$. All statements concern the actual calibrated Hamiltonian class, with constants independent of volume and phases.
\end{theorem}
\begin{proof}
The private mask is also diagonal, so Eq.~\eqref{eq:upper} holds for either command at every timing and mask realization, and $|P_0-P_1|\le\max(P_0,P_1)$. For the constructive protocol choose $m\ge d$ equal intervals of length $s=T/m$ and independent site-sign masks between them. Insert the private command at the midpoint of the \emph{first} free interval (after its first half), not at its beginning. Write $\sigma_b=(-1)^b$ and $G_b=F(s/2)M_b F(s/2)$. The rank-one expansion is an exact operator identity and gives for every $v$
\begin{equation}
 (G_b)_{vA}=F(s)_{vA}+(\sigma_b-1)F(s/2)_{vA}F(s/2)_{AA}.\label{eq:rank}
\end{equation}
For $\ell=\operatorname{dist}(A,v)\ge1$ the support Taylor expansion of Section~\ref{sec:graph}, and $F(s/2)_{AA}=1+O(s)$, imply
\[
 (G_b)_{vA}=s^\ell(-i)^\ell\frac{(H^\ell)_{vA}}{\ell!}
       [1+(\sigma_b-1)2^{-\ell}]+O(s^{\ell+1}).
\]
This does not divide by a possibly canceled path sum. At $v=A$, $\ell=0$, the leading amplitude is $\sigma_b$ and both probabilities have constant coefficient one. The factor in the difference of leading squared probabilities for the first chunk is
\begin{equation}
 f_\ell=1-(1-2^{1-\ell})^2=2^{1-\ell}(2-2^{1-\ell})\quad(\ell\ge1),
 \qquad f_0=0.\label{eq:factor}
\end{equation}
It is strictly positive for every $\ell\ge1$, with $f_1=1$. The $\pi$ command cancels the first-order departure amplitude, not all higher excursions.

Ensemble dephasing is exact as before, with independent masks at distinct boundaries and no source-conditioned selection. Thus
\begin{equation}
 P_b=\sum_{v_1,\ldots,v_{m-1}}|(G_b)_{v_1A}|^2
       \prod_{r=2}^m|F(s)_{v_r v_{r-1}}|^2,qquad v_0=A,\ v_m=B.\label{eq:privmarkov}
\end{equation}
For $m=1$ this means $|(G_b)_{BA}|^2$, with no mask or intermediate outcome. For any tuple write $\ell_r=\operatorname{dist}(v_{r-1},v_r)$, so $\sum_r\ell_r\ge d$. Each factor has degree at least $2\ell_r$ in probability. Stays have degree-zero coefficient one, except that the first factor's contrast has degree-zero coefficient zero when $\ell_1=0$. For a tuple with sum of distances greater than $d$, there is no contribution at degree $2d$. The exact leading candidate for the difference in powers of $s$ is therefore
\begin{equation}
 C_m(H)=\sum_{\sum_r\ell_r=d}f_{\ell_1}
          \prod_{r=1}^m\left|\frac{(H^{\ell_r})_{v_r v_{r-1}}}{\ell_r!}\right|^2.\label{eq:privatecoef}
\end{equation}
The formula includes multi-edge chunks with interference, stays anywhere, and vanishing coherent path sums. No summand is negative, and a first stay cannot contribute at degree $2d$ through a higher-order correction because the other distances already sum to at least $d$. For $m\ge d$, retain a tuple following any actual geodesic in its first $d$ intervals, then staying at B. Its first move has $f_1=1$ and all moving chunks are edges, so $C_m(H)\ge j^{2d}$. This includes $d=m=1$ separately as the only tuple.

Uniform control of the remainder follows from the full schedule Taylor estimate \eqref{eq:remainder} for either command and averaging, not from a sum of uncontrolled local remainders over an unbounded volume. Thus
\begin{equation}
 P_0-P_1=m^{-2d} C_m(H)T^{2d}+O(T^{2d+1})
 \ge\frac{j^{2d}}{2m^{2d}}T^{2d}\label{eq:contrast}
\end{equation}
for sufficiently small $T$ depending only on the fixed prior bounds, $d,m$. No unknown graph information has been used in the control design. For fixed $m$ uniform thresholds are obtained over the finite set of distances.

For necessity use exactly the graph \eqref{eq:blocks}--\eqref{eq:cage}. The extra source kick multiplies A in $\CC_0$ and is identity on its orthogonal complement, so it has cage bandwidth zero, at any placement or timing. All free intervals have bandwidth zero; each global diagonal mask has bandwidth one. With $q<d-1$, B is dark for \emph{both} commands, at all times and for every mask realization, even if H is known. This gives the exact threshold for private contrast. The $d=1$ case is attained without global masks. A distance-$m$ example again forces $m-1$ layers for a class bounded by $m$.
\end{proof}

In a no-cross-site-communication null, each site's full laboratory and any bath have only trace-preserving local operations. They can begin with arbitrary joint correlations. Public masks are products of local site phases, selected independently of the command, so Lemma~\ref{lem:null} gives $P_0=P_1$ exactly on the pooled record. Separate marginal independence of the command from each variable would not suffice if their joint distribution encoded it. Likewise a neutral communication mechanism, postselection or untrusted readout that receives the private assignment is outside this null. Pooling the two command arms together would discard the witness. Theorem~\ref{thm:private} is a genuine private causal signal in the model and a model-conditioned geometry theorem, not charge-carrier inference against the neutral alternatives of Section~\ref{sec:alias}. The source-only rank-one insertion is the same basic interference mechanism as a single phase kick in a uniform XX chain; here its positive first-chunk coefficient and the exact mask adversary establish the uniform short-time claim for arbitrary signed graphs rather than a ballistic-front result in a specific chain.

\subsection{The independent-trial hard budget}
The short-time alternative has a rare click and a contrast of its own order, not a fixed-variance signal. Freeze fixed known $d$, ideal calibrated binary occupancy, fresh independent preparations and mask seeds on every trial, and $0<\alpha\le1/4$. The statistical null is the iid equal-rate class, with arbitrary common click probability, not merely the physical zero-background special case. This repetition model is stronger than the correlated one-trial spatial null. The protocol uses enough masks; no measurements other than terminal occupancy and experimental design records are offered.

\begin{theorem}[Hard trial count]\label{thm:trials}
At sufficiently small $T$, uniformly over the stipulated distance-$d$ alternative, the minimax hard total trial budget for both error probabilities at most $\alpha$ is
\[
 \Theta\big(T^{-2d}\log(1/\alpha)\big).
\]
The lower bound holds even for intertrial adaptive legal controls with a hard budget; below the sharp mask depth the cage prevents any discrimination.
\end{theorem}
\begin{proof}
Set $u=T^{2d}$; for the positive design $p_0-p_1\ge cu$, $p_b\le Cu$, with fixed uniform $c,C>0$. Take $C'\ge\max(C,c,1)$. In each arm use $n$ independent trials. Private balanced assignments can be randomized, keeping the assignment hidden from the receiver; conditioning on the assignments gives the independent Bernoulli rates. Let $X_b$ be the empirical rate. Reject equality iff
\[
 X_0-X_1\ge cu/2\qquad\text{and}\qquad\max_b X_b\le 2C'u.
\]
For the alternative, if $|X_b-p_b|\le cu/8$ in each arm, both inequalities hold: the difference is at least $3cu/4$, the upper cap follows from $C+c/8\le2C'$. Bernstein's Bernoulli bound
\[
 \Pr(|X-p|\ge t)\le2\exp\left[-\frac{nt^2}{2(p+t/3)}\right]
\]
and a union bound give type-II error $\le4e^{-a n u}$ for some positive $a$ depending on $c,C'$. For iid equality at any $p\le4C'u$, rejection entails one deviation at least $cu/4$, giving type-I error $\le4e^{-a'nu}$ for fixed $a'>0$. If the common $p>4C'u$, the cap implies $X_0<p/2$; the multiplicative lower tail gives $\Pr(X_0\le p/2)\le e^{-np/8}\le e^{-nC'u/2}$. This controls the entire iid equality null, not merely rare-click nulls. Hence $2n=O(u^{-1}\log(1/\alpha))$ (rounding absorbed) suffices.

For the converse even fix a single legal distance-$d$ graph as alternative and permit the test to know H. All schedules and arbitrary timing have conditional click probability at most $Cu$ under a fresh preparation, by Eq.~\eqref{eq:upper}, with $C$ if necessary enlarged uniformly. Choose a legal no-communication null whose receiver always gives zero. Consider a randomized adaptive trial design with hard upper count $N$, including early stopping. Couple all design and decision coins under the null and alternative. Conditional on a full coin realization, follow the null's all-zero history. Along this history each design is the same in both worlds, and on the alternative the next conditional zero has probability at least $1-Cu$. The probability of the entire zero branch is at least $(1-Cu)^N$, even if it stops earlier. Integrate over just the coins on which the null is accepted, which have probability at least $1-\alpha$. Thus the alternative's type-II error is at least $(1-\alpha)(1-Cu)^N$. Requiring it to be at most $\alpha$ gives
\[
 N\ge\frac{\log((1-\alpha)/\alpha)}{-\log(1-Cu)}
 =\Omega(u^{-1}\log(1/\alpha)),
\]
since $Cu\le1/2$ at small $T$ and $-\log(1-Cu)\le2Cu$. This includes arbitrary public seed records as part of design coins; none supplies an extra alternative-dependent observation. If the depth is insufficient, the cage yields exactly zero occupation for either command, so its observations coincide with the all-zero null regardless of trial count.
\end{proof}
This is a hard count of trials, not a mean stopping time, wall-clock duration or detector-noise theorem. The one-trial no-communication argument permits arbitrary spatial correlations, not arbitrary temporal correlation in a repeated sequence.

\subsection{Calibrated binary reporting and the rare-event crossover}\label{sec:detector}
The preceding geometry theorem concerns true occupation. Its experimental interpretability requires a separate information bound when the rare true events must compete with detector background. Keep exactly the graph, distance, control restrictions and private source phase of Theorems~\ref{thm:private}--\ref{thm:trials}, with independent fresh target preparations. The sole reported bit $Y$ is obtained from true occupancy $O$ by a known binary channel
\[
 \Pr(Y=1\mid O=0)=p,\qquad \Pr(Y=1\mid O=1)=p+a,
 \qquad 0\le p<1,\quad 0<a\le1-p.
\]
The channel is common to both hypotheses and independently samples its report conditional on occupation, regardless of history or control. Its parameters are fixed within each experiment but may vary arbitrarily and jointly with $T$. Only exogenous control records, private command labels and terminal reports are available. We use a sequential no-communication null stronger than mere equality of one-trial marginals: conditional on the completed past, the current fresh fair private command is jointly independent of all precommand laboratory states, public seeds and relevant receiver randomness; no receiver operation or public setting is allowed to carry that command. By Lemma~\ref{lem:null}, the current receiver report under this null is conditionally independent of the current command, even if its conditional baseline is arbitrary and history-dependent. This does not require independent null repeats. The alternative remains the fixed physical Hamiltonian with independent fresh repetitions.

\begin{theorem}[Joint-uniform calibrated detector cost]\label{thm:detector}
Fix the graph-class bounds and distance $d\ge1$. For all sufficiently small $T>0$, put $x=T^{2d}$. The exact worst-case global mask budget is still $d-1$, with one separately counted private source kick. Its uniform attainable reported contrast is $\Theta(ax)$. For any budget of at least $d-1$ layers, the minimax deterministic hard number of fresh trials for both errors at most $0<\alpha\le1/4$ is
\begin{equation}\label{eq:detectorcost}
 N_* = \Theta\left(\frac{(p+ax)(1-p)}{a^2x^2}\log\frac1\alpha\right).
\end{equation}
All comparison constants and the small-time threshold depend only on the fixed physical graph bounds and $d$, independent of graph volume, phases, $p,a,\alpha$ and their relative rates of approach to boundary values. The lower bound permits randomized intertrial-adaptive schedules with more masks and even a known target graph. The upper bound uses fresh iid fair private commands, independently resampled constructive masks and iid target preparations; its level control permits arbitrary null baselines satisfying the conditional privacy above.
\end{theorem}
\begin{proof}
By Theorems~\ref{thm:depth} and \ref{thm:private}, the constructive ensemble with $d-1$ layers has pooled true probabilities $P_b$ with $P_0-P_1\ge cx$, and every individual allowed schedule satisfies $0\le P_b\le Cx$. Here and below enlarge $C\ge\max(1,c)$ and decrease the physical time threshold so that $Cx\le1/2$. The bounds are uniform before averaging, because the norm-convergent schedule expansion has no nonzero endpoint entry of degree less than $d$. The reported probability is exactly $r_b=p+aP_b$. Its contrast is therefore between $cax$ and $Cax$ for the constructive design. In the signed cage chain, fewer than $d-1$ layers give identically zero true occupancy for both commands at all times, hence exactly the same $\operatorname{Ber}(p)$ kernel as an all-empty receiver. This also precludes identification with any hard count of such trials, including adaptive schedules.

Write $u=ax$, $w=(p+u)(1-p)$ and $I=u^2/w>0$. For a converse take the physical no-communication comparator with its receiver empty, so its reported distribution is $\operatorname{Ber}(p)$, not necessarily a zero report. Against any fixed target graph and each legal next schedule, the corresponding target report is $\operatorname{Ber}(q)$ with $q=p+y$, $0\le y\le Cu\le(1-p)/2$. The reverse relative entropy is finite, including $p=0$. The inequality $\log z\le z-1$ gives
\[
 D(\operatorname{Ber}(p)\Vert\operatorname{Ber}(q))
 \le \frac{y^2}{q(1-q)}
 \le \frac{2y^2}{(p+y)(1-p)}\le 2C^2 I,
\]
where the common zero atom if $p=y=0$ contributes zero. The last step uses monotonicity of $y^2/(p+y)$ and $C\ge1$. Equivalently direct integration of $y/[(p+y)(1-p-y)]$ gives the same bound including $p=0$. The opposite KL direction can diverge when $p=0$ and is not used.

In an arbitrary randomized adaptive hard-cap experiment, the common conditional control kernels given a common history contribute zero relative entropy. Append a common absorbing dummy outcome after stopping. Because each target preparation is fresh and the per-schedule bound is pointwise, the probability-kernel chain rule gives reverse transcript divergence $D(P\Vert Q)\le 2C^2NI$. Here $P$ is the null law and $Q$ the target law with the same fixed side information, even if that includes the target graph. Support inclusion holds inductively. For a rejection event of $P$-probability at most $\alpha$ and $Q$-probability at least $1-\alpha$, data processing gives
\[
 D(P\Vert Q)\ge(1-2\alpha)\log[(1-\alpha)/\alpha]
 \ge\tfrac14\log(1/\alpha).
\]
Thus $N\ge (8C^2 I)^{-1}\log(1/\alpha)$; the all-empty comparator is in the no-communication class, not required to satisfy the connected target prior.

For achievability let $X_i=+1$ or $-1$ encode command $b=0$ or $1$, drawn freshly and fairly each trial. Use the constructive graph-independent design. Retain the rarer output only in the analyst's score:
\[
 (R_i,S_i)=
 \begin{cases}
 (Y_i,X_iY_i),&p\le1/2,\\
 (1-Y_i,-X_i(1-Y_i)),&p>1/2.
 \end{cases}
\]
Here $R_i$ is binary and $S_i^2=R_i$; all trials, including unretained ones, count toward $N$. Conditional on the completed past $\mathcal F_{i-1}$, the null has
$\Pr(Y_i=y,X_i=\pm1\mid\mathcal F_{i-1})=\tfrac12\Pr(Y_i=y\mid\mathcal F_{i-1})$.
Consequently for a fixed $t>0$,
\[
 Z_i=tS_i-R_i\log\cosh t,\qquad
 M_n=\exp\left(\sum_{i=1}^n Z_i\right)
\]
is a unit-mean nonnegative null martingale: the conditional expectation of its multiplicative increment equals one, as the retained sign is fair whenever retained. This holds regardless of the history-dependent retention probability. Reject if $\sum_iZ_i\ge L=\log(1/\alpha)$; Markov's inequality gives null error at most $\alpha$. The proof uses the filtration before the current command is exposed, not after conditioning on that command. A deterministically balanced command sequence would not in general meet this sequential condition.

Under the iid target, $\mathbb ES_i=(r_0-r_1)/2\ge cu/2$. Also $\mathbb ER_i\le Bw$ for $B=2C$: in the click branch use $p+Cu\le C(p+u)\le 2Cw$, and in the no-click branch use $1-p\le2w$. In both branches $0<u/w\le2$, by $w\ge u/2$ when $p\le1/2$, and by $a\le1-p$ and $p>1/2$ otherwise. Set
\[
 k=\min(1/2,c/(2B)),\quad t=ku/w,\quad \beta=ck/4,\quad V=4Bk^2 .
\]
Then $t\le1$, $\log\cosh t\le t^2/2$, and
\[
 \mathbb E Z_i\ge (ck/2-Bk^2/2)I\ge\beta I,
 \qquad \operatorname{Var}(Z_i)\le4t^2\mathbb ER_i\le VI.
\]
Since $|Z_i|\le2tR_i$, we have $|Z_i-\mathbb E Z_i|\le4$. Under the fixed physical target the scores are iid. If $N\ge2L/(\beta I)$, one-sided Bernstein bounds the failure probability by
\[
 \exp\left[-\frac{N\beta^2 I}{8(V+2\beta/3)}\right].
\]
The choice $N=\lceil I^{-1}L\max\{2/\beta,8(V+2\beta/3)/\beta^2\}\rceil$ thus achieves both errors. The ceiling is absorbed uniformly because $I\le2x\le2$ and $L\ge\log4$. This proves the stated crossover, including boundary paths with vanishing contrast.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Calibrated detector regimes in Theorem~\ref{thm:detector}. Multiply each hard-trial scale by $\log(1/\alpha)$. These are model-internal asymptotics, not measured apparatus parameters.}
\begin{tabularx}{\linewidth}{@{}p{.47\linewidth}X@{}}
\toprule
Detector regime & Hard fresh-trial scale\\
\midrule
$p=0$, any $0<a\le1$ & $1/(aT^{2d})$\\
$p$ bounded away from $1$, $p=O(aT^{2d})$ & $1/(aT^{2d})$\\
$p$ bounded away from $1$, $p\gg aT^{2d}$ & $p/(a^2T^{4d})$\\
Fixed positive $p,a$ & $T^{-4d}$\\
$p\to1$, $0<a\le1-p$ & $(1-p)/(a^2T^{4d})$\\
\bottomrule
\end{tabularx}
\end{table}
In particular a fixed nonzero dark probability doubles the short-time trial exponent from $2d$ to $4d$ without changing the exact control-depth threshold. Near saturation the visibility must vanish at least as fast as $1-p$, so rare no-click retention does not make the experiment cheap. At $a=0$ or $p=1$ the detector is uninformative and the theorem excludes it. The test requires calibration common across worlds, conditional privacy of each current bit and independence of the target repetitions. Unconditional arm equality alone is too weak for its sequential level, and a dependent alternative with the same marginal contrasts need not concentrate. In the special case $p=0,a=1$, the ideal trial theorem is recovered, now with sequential conditional level control. We do not claim unknown detector calibration, drift, bounded lab time or apparatus feasibility.

\section{Identifying an internal member of a shortest path}\label{sec:geodesic}
The endpoint distance is not a complete geometry observable. It does not decide whether any shortest physical path crosses a specified addressable internal site. We now keep the actual one-excitation graph prior of Section~5, with the same bounds $D,j,J,W$ and known fixed $d\ge2$, and move the private local phase from $A$ to a labeled vertex $V\ne A,B$. The sole preparation and readout remain $\ket A$ and calibrated occupation at $B$. Set
\[
 d_A=\operatorname{dist}(A,V),\quad d_B=\operatorname{dist}(V,B),
 \quad g=d_A+d_B.
\]
Then $g=d$ if and only if $V$ is a member of at least one shortest $A$--$B$ path. The equality of distances gives a length-$d$ concatenation; it cannot repeat vertices without contradicting shortestness. No claim about a unique geodesic, observed trajectory, or unrestricted topology follows.

\subsection{A positive pooled raw contrast at finite depth}\label{sec:geodesicraw}
Use $m$ equal free intervals of duration $s=T/m$ and independent fair global site-sign masks at the $m-1$ boundaries. Choose a segment $r$ uniformly and independently of the private fair bit $b$, which selects $M_b=I+((-1)^b-1)\ket V\bra V$ at the midpoint of that segment. The same public timing and mask law is used in both arms. Write $F(t)=e^{-itH}$ and let $P_b(T)$ be the terminal occupation averaged over the public law conditional on $b$. Let $\Delta_V=P_0-P_1$.

\begin{theorem}[Internal geodesic membership from a pooled signed contrast]\label{thm:geodesicraw}
It suffices to choose
\[
 m\ge \max\left\{2d,\left\lceil
       2d^2(2^{d-1}-1)D^{2d}(J/j)^{2d}\right\rceil\right\}.
\]
For a graph-independent sufficiently small $T>0$, the stated protocol has the positive signed separation
\[
 \Delta_V(T)=
 \begin{cases}
    \Theta(T^{2d}),&g=d,\\
    O(T^{2d+1}),&g>d .
 \end{cases}
\]
Both constants and the small-time threshold are independent of graph size, edge phases and labels in the class. Moreover any matched finite control realization with diagonal masks and one such private insertion obeys
\begin{equation}\label{eq:geodesic-off}
 \big|P^{\rm seed}_0-P^{\rm seed}_1\big|
 \le \frac{4e^{2KT}K^{d+g}}{d!\,d_A!\,d_B!}T^{d+g},
 \qquad K=W+DJ .
\end{equation}
Its prefactor is bounded uniformly even as $g$ increases with volume. The displayed sufficient mask count concerns the particular pooled raw contrast and is not an optimality claim.
\end{theorem}

\begin{proof}
For each fixed $r$ the averaged masks act by exact dephasing, as in Section~5. Write $G_b=F(s/2)M_bF(s/2)$ and $Q(U)_{yx}=|U_{yx}|^2$. The conditional occupation is the $BA$ entry of
$Q(F(s))^{m-r}Q(G_b)Q(F(s))^{r-1}$, before averaging $r$. This is the ensemble of actual coherent controls, not an inserted measurement. The exact rank-one entry identity is
\begin{equation}\label{eq:geodesicrankone}
 (G_1)_{yx}=F(s)_{yx}-2F(s/2)_{yV}F(s/2)_{Vx}.
\end{equation}
For $\ell=\operatorname{dist}(x,y)$, strip the common factor $(-is)^\ell$ from the first permitted coefficients $a_\ell$ of $F(s)_{yx}$ and $b_\ell$ of $(G_1)_{yx}$. If a path $p=(z_0=x,\ldots,z_\ell=y)$ has weight $w_p=\prod_{h=1}^{\ell}H_{z_hz_{h-1}}$, the coefficient formulas are
\begin{align}
 a_\ell&=\frac{1}{\ell!}\sum_{p:\, |p|=\ell} w_p,\notag\\
 b_\ell&=\frac{1}{\ell!}\sum_{p:\, |p|=\ell} w_p
     \sum_{h=0}^\ell 2^{-\ell}\binom{\ell}{h}
             (1-2\mathbf1_{z_h=V}).\label{eq:geodesicbinom}
\end{align}
Only shortest paths occur, since words of degree lower than the distance cannot connect their endpoints, and at degree $\ell$ diagonal potential factors would waste a move. These formulas follow by multiplying the two half-interval Taylor series in \eqref{eq:geodesicrankone}, including $\ell=0$ where empty path weight is one. In particular the same-site coefficient at $V$ changes sign but not squared modulus. For an edge, $b_1=(1-\mathbf1_{x=V}-\mathbf1_{y=V})H_{yx}$, so an incident edge contributes $|H_{yx}|^2$ positively to the difference, and every other edge contributes zero. For a multiedge segment, its binomially averaged sign is real in $[-1,1]$, but one cannot compare the two coherent sums' moduli pointwise.

For a boundary tuple $\mathbf x=(x_0=A,\ldots,x_m=B)$ let $\ell_i=\operatorname{dist}(x_{i-1},x_i)$ and $A_i=|a_{\ell_i}|^2$, $B_i=|b_{\ell_i}|^2$ for that segment. The triangle inequality gives $\sum_i\ell_i\ge d$. Every squared segment has no term of degree below $2\ell_i$, so the degree-$2d$ coefficient can only come from $\sum_i\ell_i=d$ and the leading term in every segment. Cancellation of a first permitted coefficient does not change this argument: it merely gives a zero contribution. In particular no higher-order waiting contribution enters the leading coefficient. In powers of $s$, the exact signed coefficient is
\begin{equation}\label{eq:geodesicrawcoef}
 C_m=\sum_{\mathbf x:\,\sum_i\ell_i=d}
     \frac{1}{m}\sum_{r=1}^m (A_r-B_r)\prod_{i\ne r}A_i.
\end{equation}

Suppose $g=d$. Among compositions with $d$ positive parts all those parts are one. For each of the $\binom md$ choices of moving slots pick, only for this lower-bound argument, a shortest path containing $V$. Its two incident edges are distinct and each cancels its corresponding kicked leading coefficient; all other slots, including stays, contribute zero difference. All single-edge histories contribute nonnegatively, and this selected path alone contributes at least
\[
 S_m=\frac{2}{m}\binom md j^{2d}.
\]
No path is selected by the experimental control. For adverse compositions with $1\le k<d$ positive lengths, let $n_i$ count shortest subpaths joining the tuple's $i$th endpoints (one for a stay), $n_{\mathbf x}=\prod_i n_i$. Formula \eqref{eq:geodesicbinom} implies
$0\le A_i,B_i\le (n_i J^{\ell_i}/\ell_i!)^2$. Therefore the magnitude of a single term of \eqref{eq:geodesicrawcoef}, before $1/m$ averaging, is at most $n_{\mathbf x}^2J^{2d}$, and it vanishes for the $m-k$ stays. For a fixed length composition the partition of all shortest $A$--$B$ paths by cutting indices has class sizes exactly $n_{\mathbf x}$: concatenating the chosen shortest chunks gives a length-$d$ walk, necessarily a simple geodesic, and the reverse cut is unique. Hence $\sum_{\mathbf x}n_{\mathbf x}^2\le D^{2d}$ by the degree bound. Counting positive compositions gives the absolute adverse sum
\[
 E_m\le \frac{D^{2d}J^{2d}}{m}
        \sum_{k=1}^{d-1} k\binom mk\binom{d-1}{k-1}.
\]
For $m\ge2d$, every ratio $\binom mk/\binom md$ with $k<d$ is a product of at least one factor bounded by $d/(m-d+1)\le2d/m\le1$. Consequently
\[
 E_m\le\frac{\binom md}{m}D^{2d}J^{2d}
            \frac{2d^2(2^{d-1}-1)}{m}\le S_m/2.
\]
Thus $C_m\ge \binom md j^{2d}/m$. The positive coefficient in powers of $T$ is at least $L_m=\binom md j^{2d}m^{-2d-1}$. If $g>d$, every concatenated shortest path avoids $V$ and \eqref{eq:geodesicbinom} has sign $+1$ at every visited site; even stays at $V$ are impossible for these tuples. Equation \eqref{eq:geodesicrawcoef} then gives exactly zero.

For the explicit per-control bound, split a matched unitary realization at its private command into $U_<$ and $U_>$ with free durations $t,T-t$, respectively. Then $u_0-u_1=2\bra B U_>\ket V\bra V U_<\ket A$, where $u_b=\bra B U_>M_bU_<\ket A$. The full schedule norm bound of Section~5 gives $|u_b|\le e^{KT}(KT)^d/d!$ and corresponding bounds $e^{Kt}(Kt)^{d_A}/d_A!$ and $e^{K(T-t)}[K(T-t)]^{d_B}/d_B!$ for the two legs. Using the reverse triangle inequality for the modulus difference proves \eqref{eq:geodesic-off}. For $0<T\le1$, the prefactor is at most $4e^{4K}K^d/d!$, since $K^{d_A}/d_A!,K^{d_B}/d_B!\le e^K$. This gives the uniform nonmember estimate $g\ge d+1$, without a fixed-volume or fixed-$g$ limit.

For the pooled protocol, use the full schedule Taylor estimate rather than summing a segmentwise remainder over graph-dependent tuples. Each total-degree-$n$ word norm sum is at most $(KT)^n/n!$ by the multinomial identity; each entry below its distance vanishes, and the tail beyond degree $d$ is at most $e^{KT}(KT)^{d+1}/(d+1)!$. Define
\[
 A_d=K^d/d!,\quad R_d=e^KK^{d+1}/(d+1)!,\quad
 B_d=2A_dR_d+R_d^2.
\]
For each seed and arm the order-$T^d$ amplitude coefficient has magnitude at most $A_d$, and the squared amplitude remainder is at most $B_dT^{2d+1}$ for $T\le1$. Bounded averaging, subtraction, and \eqref{eq:geodesicrawcoef} yield
\[
 |\Delta_V-m^{-2d}C_m T^{2d}|\le2B_d T^{2d+1}.
\]
Also $P_b\le e^{2K}K^{2d}T^{2d}/(d!)^2$. For $0<T\le \min\{1,L_m/(8B_d)\}$ the member contrast is at least $(3/4)L_m T^{2d}$ and the nonmember absolute contrast at most $(1/4)L_m T^{2d}$. The threshold $(1/2)L_m T^{2d}$ is uniform and positive, proving the decision claim. The sign assertion is for the pooled probabilities, not every public seed separately.
\end{proof}

Negative multiedge interference is a real obstruction to using the source-only positivity argument for internal labels. For example, take the physical diamond with paths $A$--$V$--$B$ and $A$--$W'$--$B$ and a leaf $O$ attached to $A$. Give forward edges weights $1,i$ along the first path and $1,-i$ along the second, and $i$ along $A$--$O$, with reverse conjugates. The direct distance-two coefficient is $a_2=(i-i)/2=0$, while the internal-kicked coefficient is $b_2=-i/2$, so its signed squared contribution is $-1/4$. For $m$ intervals the exact pooled degree-four coefficient in $s$ is $C_m(V)=m-5/4$, and $C_m(O)=0$. The independent density-matrix checker applies actual Liouvillian Taylor recursion, phase conjugation, and public averaging without path pruning, including nonzero diagonal entries; it agrees exactly for $m=1,2,3,5$. These are finite diagnostics supporting the analytical bounds, not extrapolated numerical conclusions.

The theorem supplies one fixed raw contrast with a sufficient, possibly large, mask budget. It uses the original labeled-graph prior. In the following distinct protocol the analyst is allowed finite duration tags and a signed combination of honest measured contrasts; its control-resource optimum is not inferred from the single raw contrast.

\subsection{Exact public mask depth with finite tagged contrasts}
\label{sec:geodesic-tagged-depth}

The preceding internal-geodesic witness uses a raw pooled occupation contrast.
We now keep the same physical access but allow a different classical
readout: finitely many predetermined duration tags, with a signed linear
combination of their conditional contrasts. All tags have the same total
free-evolution time $T$. This extra freedom changes neither the preparation
nor the number of private operations, but permits an exact worst-case
public-depth theorem for internal geodesic membership.

Use the physical graph prior of Section~\ref{sec:graph}: a finite, connected,
simple labeled graph with Hermitian $H$ in the physical site basis, degree
cap $D\ge4$, edge moduli $0<j\le |H_{uv}|\le J$ and real on-site potentials
$|H_{uu}|\le W$. The graph edges and their phases are unknown, while the
physical labels are addressable. Fix known
$d=\operatorname{dist}(A,B)\ge2$ and a marked label $V\ne A,B$.
Write $d_A=\operatorname{dist}(A,V)$ and
$d_B=\operatorname{dist}(V,B)$. The membership predicate is
$d_A+d_B=d$, equivalently that $V$ lies on at least one shortest
$A$--$B$ path. The input is $\ket A$ and the only measurement is terminal
occupation at $B$.

The public controls are at most $q$ layers of instantaneous site-diagonal
unitaries. There is one additional private command
$M_c=I-2c\ket V\bra V$ for $c\in\{0,1\}$, compared with identity.
No intermediate observation, additional injection, private call or
non-diagonal control is permitted. A tag specifies a sequence of positive
rational fractions of $T$ and a private-command placement; the tag and its ensemble of
public signs are independent of $c$. The permitted data are the tags and
terminal outcomes with their command assignments, from which the
conditional occupation probabilities $P_c$ (averaged over public masks)
give the contrast $\Delta=P_0-P_1$ at each tag. No favorable mask
realization or intermediate outcome is selected. We allow a real signed
classical linear functional of these contrasts, not a single compulsory
positive raw contrast.

\begin{theorem}[Exact tagged public depth for internal geodesic membership]
\label{thm:geodesic-tagged-depth}
In this enriched finite-tag contract the minimum worst-case number of
public mask layers per run is
\begin{equation}
 q^*_{\rm tag}(d)=d-2.
 \label{eq:gtd-depth}
\end{equation}
More precisely, at depth $d-2$ there is a finite graph-independent menu of
strictly positive rational duration fractions and a rational signed linear
functional $X_H(T)$ of its contrasts such that
\begin{equation}
 X_H(T)=T^{2d}C_H+E_H(T),\qquad |E_H(T)|\le R T^{2d+1}
 \quad(0<T\le1),
 \label{eq:gtd-expansion}
\end{equation}
where $R$ depends only on $d,D,j,J,W$ and the fixed design, not the graph
size, edge phases or potentials. The leading coefficient satisfies
\begin{equation}
 C_H=0\quad(d_A+d_B>d),\qquad
 C_H\ge4j^{2d}\quad(d_A+d_B=d).
 \label{eq:gtd-margin}
\end{equation}
Thus the exact tagged laws at any sufficiently small common positive $T$
separate membership by a known uniform threshold. With fresh independent
repetitions the finite collection of means can be estimated to any
prescribed statistical confidence.

For each nonnegative integer $q<d-2$, two admissible graphs with the
same physical label set and vertex count, the same endpoint distance and
opposite membership of $V$ have identical terminal laws for every
realization of the allowed controls and private command, at all times.
The alias persists under adaptive selection of schedules across runs
and adaptive stopping. For $d=2$ the resource lower bound is simply $q\ge0$.
\end{theorem}

\begin{proof}[Proof of sufficiency: the actual mask ensemble]
Choose a merged-block placement $r\in\{1,\ldots,d-1\}$. There are $d-1$
blocks: all blocks $i\ne r$ are single free intervals of lengths $t_i>0$;
block $r$ has duration $a>0$ before the private command and $b>0$ after it.
There are $d$ elementary durations in all, with
$a+b+\sum_{i\ne r}t_i=T$. At each of the $d-2$ inter-block boundaries
choose independent fair signs at all physical sites and actually implement
the corresponding diagonal unitary $Z$. There is no public mask at the
private split. In particular the split block remains coherent.

Write $F(t)=e^{-iHt}$ and $G_c(a,b)=F(b)M_cF(a)$. As in
Eq.~\eqref{eq:markov}, the exact ensemble channel is
$\mathbb E[Z\rho Z^\dagger]_{uv}=\delta_{uv}\rho_{uu}$.
Independence at successive boundaries permits averaging the actual
unitary protocol one boundary at a time, giving
\begin{equation}
 P_c=\sum_{v_1,\ldots,v_{d-2}}
  |(G_c)_{v_r v_{r-1}}|^2
  \prod_{i\ne r}|F(t_i)_{v_i v_{i-1}}|^2,
 \qquad v_0=A,\quad v_{d-1}=B.
 \label{eq:gtd-ensemble}
\end{equation}
For $d=2$ this is the single probability $|(G_c)_{BA}|^2$.
Equation~\eqref{eq:gtd-ensemble} expresses a marginal of the actual record,
not an intervention that measures the intermediate positions. No
graph-dependent routing or timing has been used.

\medskip\noindent
\emph{Total-degree selection.}
Treat the elementary durations initially as independent formal real
variables in the convergent Taylor series. For a tuple in
Eq.~\eqref{eq:gtd-ensemble} let
$\ell_i=\operatorname{dist}(v_{i-1},v_i)$. Every block amplitude
starts at degree at least $\ell_i$ in its own durations: each factor of
$H$ moves by at most one edge, while a diagonal phase or on-site potential
does not move. In the split block this follows term by term from
$H^n M_c H^m$ with $n+m$ Hamiltonian factors. The amplitude coefficient
at the lowest permitted degree can vanish by interference. Both the
amplitude and its complex conjugate have degree at least $\ell_i$,
so every probability factor has degree at least $2\ell_i$.
The triangle inequality gives $\sum_i\ell_i\ge d$. Hence the total
degree-$2d$ part of Eq.~\eqref{eq:gtd-ensemble} comes only from tuples
with $\sum_i\ell_i=d$ and, in each factor, the lowest distance-permitted
probability degree $2\ell_i$. In particular both amplitude factors
in any such product have degree $\ell_i$. If one uses a higher-order
factor, there is no lower-degree compensating factor. This excludes all
higher-order cross terms from the degree under consideration.

Let $p_r$ denote the real homogeneous degree-$2d$ part of $\Delta=P_0-P_1$
at placement $r$. For the single-interval blocks the relevant leading
probability factor at distance $\ell_i$ is
\[
 t_i^{2\ell_i}
 \left|\frac{(H^{\ell_i})_{v_i v_{i-1}}}{\ell_i!}\right|^2,
\]
including the constant for a stay ($\ell_i=0$).
We extract only the three monomials
\begin{equation}
 a^3b\prod_{i\ne r}t_i^2,\qquad
 ab^3\prod_{i\ne r}t_i^2,\qquad
 a^2b^2\prod_{i\ne r}t_i^2.
 \label{eq:gtd-monomials}
\end{equation}
Their coefficients in $p_r$ are denoted by $c^{(r)}_{31},c^{(r)}_{13}$
and $c^{(r)}_{22}$. Because their total block degrees are two for each
ordinary block and four for the merged block, the preceding
sum-of-distances argument forces $\ell_i=1$ for $i\ne r$ and
$\ell_r=2$. In particular all stays, longer blocks and positive-degree
on-site corrections are excluded from these three coefficients.
Stays at degree zero can appear in other monomials, but cannot
supply a positive degree here; a higher-degree correction would
exceed the total degree. Shortest words within any selected block
cannot have an on-site stay or backtracking, since either would
leave insufficient actual edge moves. Each ordinary block contributes
exactly $|H_{v_i v_{i-1}}|^2$.

Concatenating arbitrary shortest routes for the selected block endpoints
gives a length-$d$ walk from $A$ to $B$. It is a geodesic: a nontrivial
closed subwalk or shortcut would contradict the distance $d$. This
also holds when the coherent sum of route amplitudes vanishes.
Consequently any selected boundary vertex lies on some geodesic, and
any common neighbor of the distance-two merged endpoints can replace
the middle of that block to give an actual geodesic.

\medskip\noindent
\emph{Complex two-edge algebra.}
Fix one selected tuple and put $u=v_{r-1}$, $w=v_r$, so that
$\operatorname{dist}(u,w)=2$ and $H_{wu}=0$. Define
$S=(H^2)_{wu}$, $K_V=H_{wV}H_{Vu}$ and
$\sigma_z=1-2\mathbf 1_{z=V}$.
The row index is the destination. The degree-two amplitudes,
after removing the common factor $(-i)^2$, are
\begin{equation}
 \begin{split}
 f_0&=S(a^2/2+ab+b^2/2),\\
 f_1&=\sigma_w S a^2/2+(S-2K_V)ab+\sigma_u S b^2/2 .
 \end{split}
 \label{eq:gtd-merged}
\end{equation}
The $a^2$ term reaches $w$ before the kick, the $b^2$ term leaves $u$
after the kick, and the mixed coefficient is $(HM_1H)_{wu}$.
If $V=u$ or $w$ then $K_V=0$, even for nonzero on-site
potentials, because one factor is $H_{wu}=0$.
If $V$ is neither endpoint nor a common neighbor, $K_V=0$ and
both endpoint signs are $+1$.

For a polynomial $A_2a^2+B_2ab+C_2b^2$ with complex coefficients, the
$a^3b,ab^3,a^2b^2$ coefficients of its squared modulus are,
respectively,
$2\operatorname{Re}(\overline{A_2}B_2)$,
$2\operatorname{Re}(\overline{B_2}C_2)$ and
$|B_2|^2+2\operatorname{Re}(\overline{A_2}C_2)$.
Apply this identity to $|f_0|^2-|f_1|^2$; set
$h=\operatorname{Re}(\overline S K_V)$.
Writing $c_{kl}$ for the local coefficients (without the ordinary
edge factors) gives the following exact table:
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Position of $V$ & $c_{31}$ & $c_{13}$ & $c_{22}$
 & $g:=c_{31}+c_{13}-c_{22}$\\
\midrule
Internal common neighbor & $2h$ & $2h$ & $4h-4|K_V|^2$ & $4|K_V|^2$\\
$V=u$ & $0$ & $2|S|^2$ & $|S|^2$ & $|S|^2$\\
$V=w$ & $2|S|^2$ & $0$ & $|S|^2$ & $|S|^2$\\
Absent & $0$ & $0$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The sign change of the $a^2b^2$ cross term at a block endpoint
is included. No assumption on the phase of $S$ or $K_V$ is made,
and no division by $S$ is used. For an internal common neighbor,
the mixed real interference cancels exactly in $g$;
even if $S=0$ and $K_V\ne0$, the three local coefficients
$(0,0,-4|K_V|^2)$ still give $g=4|K_V|^2$.

Define the linear functional
$\mathcal L_r(p_r)=c^{(r)}_{31}+c^{(r)}_{13}-c^{(r)}_{22}$.
By the monomial selection just proved,
\begin{equation}
 \mathcal L_r(p_r)=
 \sum_{\substack{\ell_r=2,\,\ell_i=1\ (i\ne r)}}
 g(v_{r-1},v_r;V)
 \prod_{i\ne r}|H_{v_i v_{i-1}}|^2\ge0 .
 \label{eq:gtd-functional}
\end{equation}
Every potentially nonzero summand certifies membership: a selected
boundary vertex is on a geodesic, and a nonzero internal $K_V$
means the actual two-edge route through $V$ can replace the merged
block. This gives zero for all $r$ off membership.

For membership, choose in the proof a geodesic
$x_0=A,\ldots,x_d=B$ with $V=x_k$ for $1\le k\le d-1$.
The predetermined placement $r=k$ merges the edges
$x_{k-1}\to V\to x_{k+1}$. Their endpoints are at distance two, or
the full path could be shortened. The selected tuple using this
geodesic contributes
\[
 4|H_{x_{k+1}V}H_{Vx_{k-1}}|^2
 \prod_{\text{other edges}}|H_{x_i x_{i-1}}|^2\ge4j^{2d}.
\]
Since all other summands are nonnegative, summing over the
$d-1$ prescribed placements proves that
$C_H:=\sum_r\mathcal L_r(p_r)$ has Eq.~\eqref{eq:gtd-margin}.
The protocol need not know the chosen geodesic or its marked position.

\medskip\noindent
\emph{Finite rational tags on the positive simplex.}
Put $n=2d$ and write $x=(x_1,\ldots,x_d)$ for the
chronologically ordered fractions of the elementary durations,
with $x_i>0$ and $\sum_i x_i=1$. The same homogeneous polynomial
$p_r$ is evaluated in these dimensionless variables when
$\Delta_r(Tx)$ is expanded in powers of $T$.
A homogeneous polynomial of degree $n$ is determined by its
restriction to this simplex: vanishing there implies vanishing
on the whole positive orthant by positive rescaling and hence
identical vanishing. Restriction has as its image all polynomials
of degree at most $n$ in the first $d-1$ coordinates, since
homogenization using $\sum_i x_i$ supplies the inverse. The
dimension is $N=\binom{n+d-1}{d-1}$.

For every weak composition $\beta$ of $n$ into $d$ nonnegative
parts set
\begin{equation}
 x_i^{(\beta)}=\frac{\beta_i+1}{n+d}.
 \label{eq:gtd-nodes}
\end{equation}
These $N$ nodes are rational, strictly interior and each sums
to one. In the first $d-1$ coordinates apply the affine change
$y_i=(n+d)x_i-1$. The resulting nodes are precisely the nonnegative
integer vectors $y$ with $\sum_i y_i\le n$. The polynomials
$\prod_{i=1}^{d-1}\binom{y_i}{\alpha_i}$ for $|\alpha|\le n$
form a basis by their leading monomials. Their evaluations on
the lattice are zero unless $\alpha_i\le y_i$ for all $i$.
Ordering nodes and basis by total degree gives a triangular
matrix with identity blocks at equal degree, where a nonzero
entry requires $\alpha=y$. Thus the lattice is unisolvent.
The matrix $E$ of evaluations of all homogeneous degree-$n$
monomials at the nodes~\eqref{eq:gtd-nodes} is consequently square
and invertible over the rationals.

For placement $r$ let $l_r$ be the coefficient row that applies
$(1,1,-1)$ to the monomials~\eqref{eq:gtd-monomials} and zero
to all others, in chronological order. The fixed rational
row $\lambda_r=l_rE^{-1}$ has the exact identity
\[
 \mathcal L_r(p)=\sum_\beta\lambda_{r\beta}p(x^{(\beta)})
\]
for every homogeneous degree-$n$ polynomial $p$. (Equivalently,
one may use exact finite differences in the above lattice
basis.) No tag requires a zero or negative duration or a change
in total time. The weights may be negative or large: they are
applied in the classical record, not implemented as probabilities
or as quantum operations. Define the actual finite-time functional
\begin{equation}
 X_H(T)=\sum_{r=1}^{d-1}\sum_\beta
 \lambda_{r\beta}\Delta_r(T x^{(\beta)}).
 \label{eq:gtd-estimator}
\end{equation}
This extracts the polynomial functional from the leading term,
not the exact Taylor coefficient of an arbitrary analytic
function from its finite-time values. The remainder is controlled
next.

\medskip\noindent
\emph{Uniform finite-time estimate.}
Let $K=W+DJ>0$ as in Section~\ref{sec:graph}, so that
$\norm H\le K$. For each full realized schedule and either
command, the norm bounds on terms of amplitude degree $h$ sum to
\[
 \sum_{k_1+\cdots+k_d=h}\prod_i
 \frac{(KT x_i)^{k_i}}{k_i!}=\frac{(KT)^h}{h!}.
\]
All inserts are norm-one diagonal unitaries. Every word of
degree below $d$ has vanishing $A$--$B$ entry, by the physical
distance. Write the amplitude $z=T^d f(x)+e$, where $f$
is homogeneous degree $d$ (possibly zero). By the exponential
tail and the multinomial bound,
\[
 |f(x)|\le A_d=K^d/d!,\qquad
 |e|\le R_d T^{d+1},\qquad R_d=e^K K^{d+1}/(d+1)!
 \quad(0<T\le1).
\]
As in Eq.~\eqref{eq:remainder}, this implies
\[
 \big||z|^2-T^{2d}|f(x)|^2\big|
 \le (2A_d R_d+R_d^2)T^{2d+1}.
\]
Averaging over actual masks and subtracting the two arms gives
$\Delta_r(Tx)=T^{2d}p_r(x)+O(T^{2d+1})$ with absolute
remainder at most $2(2A_d R_d+R_d^2)T^{2d+1}$.
Crucially the expansion of Eq.~\eqref{eq:gtd-ensemble} was used
only to identify its coefficient; the estimate here is on the full
pre-averaged schedule, rather than a sum of local errors over an
unbounded number of sites.

With $L=\sum_{r,\beta}|\lambda_{r\beta}|$ put
$R=2L(2A_dR_d+R_d^2)>0$. Equations~\eqref{eq:gtd-functional}
and \eqref{eq:gtd-estimator} give Eq.~\eqref{eq:gtd-expansion}
uniformly. For $0<T\le\min\{1,j^{2d}/R\}$, the normalized
functional is at most $j^{2d}$ off membership and at least
$3j^{2d}$ on membership: $2j^{2d}$ is a separating threshold.
A finite uniform upper bound follows from $|p_r(x)|\le2A_d^2$
at every chosen tag. In particular the separation is already
valid at a single known positive time in the common range.

Sample means in each command arm and each tag, with independent
repetitions, estimate the finite-time functional by Eq.~\eqref{eq:gtd-estimator}.
They are bounded random-variable averages. Since the number
of means and the sum of absolute weights are finite, and the
finite-time margin is positive, elementary concentration and
a union bound permit arbitrarily small errors uniformly in
the unknown rates with sufficiently many trials. This observation
does not optimize the tag count, weight conditioning or sample
budget, and does not assert deterministic finite-shot certainty.
\end{proof}

\begin{proof}[Necessity: a same-label pendant-cage alias at all times]
Use the physical width-two chain of Eq.~\eqref{eq:blocks},
with terminals $A,B$ and interior pairs $(x_k,y_k)$ for
$1\le k\le d-1$. Add a single site $P$ coupled only to $A$
with real hopping $j$. All original edges retain the source
blocks
\[
 j\begin{pmatrix}1\\1\end{pmatrix},\qquad
 j\begin{pmatrix}1&-1\\1&-1\end{pmatrix}
 \ (1\le k\le d-2),\qquad j\begin{pmatrix}1&-1\end{pmatrix}.
\]
Reverse blocks are transposes, every nonzero edge has modulus $j$,
and all diagonal potentials are zero. There are $2d+1$ physical
sites. The graph is simple and connected; the endpoint degrees
are three at $A$ and two at $B$, the pendant has degree one
and all internal degrees are at most four. Thus the example
obeys the stipulated bounds, including $J=j$ and $W=0$ if allowed.
Layer index forces at least $d$ edges in any terminal path, and
one vertex per layer realizes that length; visiting the pendant
cannot shorten the path. Every interior site belongs to a geodesic.
In contrast, $\operatorname{dist}(A,P)=1$ and
$\operatorname{dist}(P,B)=d+1$, so the pendant is not on a geodesic.

As in Eq.~\eqref{eq:cage}, use normalized modes
$\ket{\pm_k}=(\ket{x_k}\pm\ket{y_k})/\sqrt2$. Directly in
the full physical space the only terms are
\begin{equation}
 \begin{split}
 H={}&\sqrt2j(\ket{+_1}\bra A+\ket B\bra{-_{d-1}})
   +2j\sum_{k=1}^{d-2}\ket{+_{k+1}}\bra{-_k}\\
 &+j\ket P\bra A+\text{h.c.}
 \end{split}
 \label{eq:gtd-pendant}
\end{equation}
The exact orthogonal invariant cages are
\[
 \CC_0=\operatorname{span}(A,+_1,P),\qquad
 \CC_k=\operatorname{span}(-_k,+_{k+1})\ (1\le k\le d-2),\qquad
 \CC_{d-1}=\operatorname{span}(-_{d-1},B).
\]
Their dimensions sum to $3+2(d-2)+2=2d+1$. In particular
the first cage is now three-dimensional, not the original
two-dimensional block, but it is still strictly invariant
under every free propagator. No mode has been discarded.
For $d=2$ the middle family is empty.

Let $\Pi_i$ project onto $\CC_i$. On layer $k$ any physical
site-diagonal mask with phases $z_x,z_y$ has in the $(+,-)$
basis matrix
\[
 \tfrac12\begin{pmatrix}z_x+z_y&z_x-z_y\\z_x-z_y&z_x+z_y\end{pmatrix}.
\]
These two modes belong to the adjacent cages $\CC_{k-1}$ and
$\CC_k$. The physical sites $A,P,B$ each lie in a single cage.
Therefore every diagonal unitary $Z$ has cage bandwidth one,
$\Pi_i Z\Pi_l=0$ for $|i-l|>1$, including the private
rank-one phase at any marked label. The statement is for
arbitrary complex diagonal phases, not just the signs used
in the upper bound. A simultaneous layer cannot cross
multiple cage boundaries.

Use one common physical label set: assign the marked label $V$
to $x_1$ in the on-geodesic world, and interchange the labels
of this site and the pendant in the off-geodesic world. The
label permutation fixes $A,B$, preserves the vertex count,
degree cap, weights, diagonals and known distance, but toggles
membership. Equivalently the two physical labeled Hamiltonians
are conjugated by the fixed permutation; this is the construction
of the comparator, not an extra experimental operation.
The cage projectors are correspondingly relabeled, so the
bandwidth assertion holds for every allowed choice of public
masks on the common label set. The marked label's actual
topological neighbors are not supplied by this interface.

Starting from $\ket A\in\CC_0$, a free interval does not enlarge
the set of occupied cages and each diagonal layer increases the
maximum possible cage index by at most one. After at most $q$
public layers and one private layer, irrespective of their order
or duration, the state lies in
$\bigoplus_{k=0}^{\min(q+1,d-1)}\CC_k$. If $q<d-2$ then this
subspace is orthogonal to $\ket B\in\CC_{d-1}$. In both worlds
terminal occupation is exactly zero for either command, for
every realization of public controls, and at every time, not
merely to a given Taylor degree.

The equality is therefore of full allowed records, including
the chosen tags, masks and terminal outcomes, not only of
the particular signed contrasts. In an adaptive strategy across
runs, conditioned on any common observed history and controller
coins, the next allowed controls have the same choice law in
both worlds and the next terminal occupation law is the same
point mass at zero. Induction gives equality of the finite
adaptive transcripts, including stopping. There is no intermediate
measurement within a run; any allowed timing chosen from previous
records or randomness is already covered pathwise by the support
argument. This rules out all processing at the insufficient depth,
not just the construction in Eq.~\eqref{eq:gtd-estimator}. For $d=2$,
the lower bound is the nonnegative resource floor and the upper
construction uses only the one private split of a single block.
Together the two proofs establish Eq.~\eqref{eq:gtd-depth}.
\end{proof}

The depth is a worst-case per-run public layer count, not the
minimum for each individual graph or the number of sign actuators
or random bits. The coefficient functional removes indefinite
interference in the classical tagged record; a raw contrast
need not be nonnegative at an individual tag, and even the summed
finite-time statistic need not be nonnegative off membership. Theorem~\ref{thm:geodesic-tagged-depth}
therefore does not determine the optimal depth for the earlier
positive raw-contrast design, nor alter Theorems~\ref{thm:depth}
and \ref{thm:private} for public endpoint occupancy and the private
\emph{source} witness. No optimal tag or trial count, unknown-distance
extension, noisy-reporting theorem for membership, or additional
dynamical identification is inferred here. In particular the
result distinguishes one marked label's membership in some
shortest path; it does not recover the whole graph or the actual
trajectory of the excitation.

The companion exact diagnostics check the three coefficients
on actual complex Hermitian matrices, including cancellation
and endpoint contributions, rational tag reconstruction, and
the two legal labeled pendant cages. The independent audit
uses density-matrix commutator derivatives and exact simplex
finite differences as a separate check of the amplitude-series
calculation, and verifies the full orthogonal cage projectors
and site-diagonal bandwidth. These finite checks supplement,
rather than replace, the analytic quantifiers above.

\subsection{Two marked labels: the common-geodesic relation}
\label{sec:geodesic-pair}
A decision for each of two labels separately does not in general decide whether
they occur on the \emph{same} shortest path. Parallel routes may pass through
different marks. We now ask for this relational target, retaining the physical
graph prior of Section~\ref{sec:graph}. The endpoint distance $d\ge3$ is known;
$V,U$ are distinct internal candidate labels different from $A,B$. They need
not individually be on any geodesic. The input is still $\ket A$, with only
terminal occupation at $B$ available. In addition to $q$ public site-diagonal
phase layers we allow two separate private binary calls
$M_V^r=I-2r\ket V\bra V$, $M_U^s=I-2s\ket U\bra U$, each used once, with
$r,s\in\{0,1\}$. As before, the causal access and the diagonal physical
operations are calibrated; no intermediate readout or injection is introduced.
A tag designates the two chronological call placements, and strictly
positive rational fractions of total free time $T$. The tag and the
independent fair public signs are independent of the private bits. Let
$P_{rs}$ denote the terminal probability (averaged over the public signs),
and let
\[
 \Delta_{VU}=P_{00}-P_{10}-P_{01}+P_{11}.
\]
The subscript will indicate the chronological order when both calls are in
the same block. We can use finitely many such tags and a signed classical
linear combination of their conditional double contrasts.

\begin{theorem}[Sharp depth for common-geodesic membership]
\label{thm:geodesic-pair}
For the stated interface the exact worst-case public depth is
\[
 q^*_{\rm pair}(d)=d-3,\qquad d\ge3 .
\]
At depth $d-3$ a graph-independent finite rational tagged functional
$X_H(T)$ satisfies
\[
 X_H(T)=T^{2d}C_H+E_H(T),\qquad |E_H(T)|\le R T^{2d+1},\quad 0<T\le1,
\]
where $R$ is independent of graph size, phases and potentials, and
\[
 C_H=0\quad\text{if no common geodesic exists},\qquad
 C_H\ge j^{2d}\quad\text{if a common geodesic exists}.
\]
A uniform known small positive time and threshold thus separate the two
predicates. At each nonnegative integer $q<d-3$ there are two admissible
graphs on the same labels and of the same size, with the prescribed distance
and opposite predicate, whose allowed full records are identical at all
times, even with arbitrary complex diagonal masks and adaptive schedules
across runs. At $d=3$ the lower bound is the nonnegative resource floor.
\end{theorem}

\begin{proof}[Sufficiency: block reduction]
Split $d$ chronologically ordered elementary positive free intervals into
$d-2$ blocks, using either two disjoint double blocks (if $d\ge4$) or a
single triple block, and single intervals elsewhere. The two private calls
split the two double blocks respectively, in either assignment of labels, or
split the triple into its three elementary intervals, in either chronological
order. Use every such placement. Each run has precisely $d-3$ boundaries
at which we implement independent fair site signs. The exact dephasing
identity preceding Eq.~\eqref{eq:markov} implies that the averaged
probability is a sum over intermediate boundary labels of products of
squared block amplitudes. No intermediate observation is made.

For a fixed tuple of boundaries, denote the graph distance in block $i$ by
$\ell_i$. Every Taylor word of degree lower than $\ell_i$ in that block has
zero amplitude: a Hamiltonian factor moves at most one edge and a diagonal
operation does not move. Both amplitude factors in a probability thus have
degree at least $\ell_i$. Since $\sum_i\ell_i\ge d$, total degree $2d$
requires equality, and in each block only its leading
(distance-permitted) amplitude degree can contribute. In particular,
selecting total block degrees $2,4,6$ for single, double and triple
blocks respectively forces $\ell_i=1,2,3$ in these blocks; there are no
diagonal stays, backtracking or higher-order contributions. Concatenating
any shortest routes for a selected boundary tuple gives a true length-$d$
geodesic; minimality excludes loops or shortcuts. An ordinary single
interval contributes the nonnegative edge modulus squared.

For two double blocks, apply the coefficient functional
$c_{31}+c_{13}-c_{22}$ from the proof of
Theorem~\ref{thm:geodesic-tagged-depth} to the single private contrast in
each block. The double contrast at a fixed tuple factors as the product
of those single contrasts times all ordinary probabilities. Their tensor
product yields a nonnegative product of local $g$ values and ordinary
edge moduli squared. A nonzero $g$ identifies a common neighbor of the
distance-two endpoints or a marked endpoint, so nonzero product supplies
a shortest route in each block containing its respective label. The
routes can be concatenated; hence the functional vanishes if there is
no common geodesic. Conversely, on a common geodesic with marks at
nonadjacent internal positions, choose the two double blocks centered
on those positions. Their two edge pairs are disjoint (they may share a
boundary vertex), so this placement is in our menu and gives one
contribution at least $16j^{2d}$.
\end{proof}

\begin{proof}[Sufficiency: the coherent triple-block functional]
For marks at consecutive internal positions, the two double blocks would
overlap. The double contrast in a coherent triple can include pairs of
\emph{different} paths, one visiting each mark. We remove this
interference by using both chronological orders and a single fixed
linear functional of duration coefficients.

Fix selected block endpoints $x,y$ at distance three, with elementary
durations $a,b,c$. If a mark occurs on any shortest $x$--$y$ route its
position is fixed by its distance from $x$. Write $p,q\in\{0,1,2,3\}$
for the positions of $V,U$ respectively. If either is absent from all
shortest block routes the leading double contrast is zero. Otherwise a
three-edge path $\gamma$ has type $P=(P_V,P_U)\in\{0,1\}^2$, indicating
which labels occur in it, and oriented hopping product $z_\gamma$.
All paths include a marked endpoint; if $p=q$ is an interior position,
no path contains both distinct marks. The case $p=q$ at a block
endpoint cannot occur.

Remove the common phase $(-i)^3$ from the degree-three amplitude.
For a chronological $V,U$ order and bits $r,s$, an allocation
$n=(n_1,n_2,n_3)\in\mathbb Z_{\ge0}^3$ with $|n|=3$ gives the term
\begin{equation}
 \frac{z_\gamma a^{n_1}b^{n_2}c^{n_3}}{n_1!n_2!n_3!}
 (-1)^{r P_V\mathbf1_{n_1=p}
       +s P_U\mathbf1_{n_1+n_2=q}}.
 \label{eq:pair-allocation}
\end{equation}
This follows from the Taylor word
$H^{n_3}M_U^s H^{n_2}M_V^r H^{n_1}$ and the fact that all three moves
are actual edges of the path; zero allocations remain in the sum. The
degree-six probability is obtained by pairing with the conjugate
amplitude, and the double contrast multiplies an ordered path and
allocation pair by four precisely when the two private sign indicators
differ for each mark, and zero otherwise. For the reversed order
exchange the two mark positions and type coordinates.

For a homogeneous degree-six polynomial in $a,b,c$, define $L$ to sum
its monomial coefficients with the following weights; unlisted weights
are zero. The entries are exact integers divided by $1408$.
\begin{center}
\small
\begin{tabular}{@{}rrrr|rrrr@{}}
\toprule
$i$&$j$&$k$&$1408w_{ijk}$&$i$&$j$&$k$&$1408w_{ijk}$\\
\midrule
1&1&4&$-5$&2&2&2&88\\
1&2&3&48&2&3&1&$-135$\\
1&3&2&$-135$&3&1&2&$-41$\\
1&4&1&250&3&2&1&48\\
2&0&4&38&4&0&2&38\\
2&1&3&$-41$&4&1&1&$-5$\\
\bottomrule
\end{tabular}
\end{center}
Here the indices $i,j,k$ of the table are monomial exponents, not
hopping bounds. For explicit verification let $Q$ be the second path's
type and write
\begin{align*}
 K(p,q;P,Q)
 &=\sum_{|n|=|m|=3}\frac{4w_{n+m}}{n!m!}
 \mathbf1_{P_V\mathbf1_{n_1=p}\ne Q_V\mathbf1_{m_1=p}}\,
 \mathbf1_{P_U\mathbf1_{n_1+n_2=q}\ne Q_U\mathbf1_{m_1+m_2=q}},
\end{align*}
where factorials are componentwise products. Summing the two physical
chronological records gives the following finite rational identity:
\begin{equation}
 K(p,q;P,Q)+K(q,p;P^{\rm rev},Q^{\rm rev})=
 \begin{cases}
 c_{pq},&P=Q=(1,1),\\
 0,&\text{otherwise},
 \end{cases}
 \label{eq:pair-kernel}
\end{equation}
with $c_{pq}=c_{qp}$ and
\[
\begin{array}{c|cccccc}
 \{p,q\}&\{0,1\}&\{0,2\}&\{0,3\}&\{1,2\}&\{1,3\}&\{2,3\}\\\hline
 c_{pq}&5/352&91/176&7/33&1&91/176&5/352
\end{array}
\]
for distinct positions. The right side is zero for the legal
same-position interior types. Equation~\eqref{eq:pair-kernel} can be verified
directly by the ten three-move allocations for each path and the legal
endpoint/type conditions; the companion exact rational diagnostic tests
all 84 ordered legal type pairs. An independent closed-form calculation obtains the same kernel without
pair-of-allocation summation. In chronological order $V,U$, let
\[
 F=(a+b+c)^3/6,\quad
 A_p=\frac{a^p(b+c)^{3-p}}{p!(3-p)!},\quad
 B_q=\frac{(a+b)^q c^{3-q}}{q!(3-q)!},
\]
and set $C_{pq}=a^p b^{q-p}c^{3-q}/[p!(q-p)!(3-q)!]$ if $p\le q$,
zero otherwise. The route polynomial is exactly
$f_P=F-2rP_V A_p-2sP_U B_q+4rsP_VP_U C_{pq}$.
In the Boolean quotient $r^2=r,s^2=s$, the mixed contrast of a
path-pair polynomial is the coefficient of $rs$ in $f_P f_Q$.
It is the sum of the nine coefficient products whose Boolean
index union is $rs$. Add the reversed-order version. On the
twelve displayed monomials, cancellation for all pairs other
than $(11,11)$ and normalization for internal adjacent positions
give a rational linear system of rank eleven; adding reversal
symmetry of $a,c$ gives rank twelve and independently recovers the
displayed weights without using any endpoint value constraint.
Evaluating those six endpoint pairs gives Eq.~\eqref{eq:pair-kernel}.
There are sixteen ordered type pairs for each of the two
different internal position assignments, nine for each of the two
equal internal positions, four for each of eight internal--endpoint
assignments, and one for each of the two different endpoint assignments:
$32+18+32+2=84$. Hence this calculation exhausts all legal cases,
including zero-move end segments. The independent code in the source
bundle performs these exact polynomial operations; a separate
density-matrix commutator calculation checks actual complex-weight
graphs. This finite identity has no assumption on
the complex hopping products.

Consequently for each selected tuple the functional of the two-order
mixed probability has the local value
\[
 c_{pq}\left|\sum_{\gamma:\;P(\gamma)=(1,1)} z_\gamma\right|^2 .
\]
It vanishes if there is no joint path, and otherwise is nonnegative.
When the two positions are the two internal sites of the triple
($\{p,q\}=\{1,2\}$), the route containing both marks is unique and
the coefficient is one; hence it cannot be cancelled by the
other routes. For a common global geodesic with adjacent internal
marks, choose the triple beginning immediately before the earlier mark
and ending immediately after the later mark. This is a selected
placement and its endpoints have distance three. That tuple and
the other single intervals contribute at least $j^{2d}$. All other
terms are nonnegative. This also covers $d=3$, when there is a
single coherent triple block and no public boundaries.
\end{proof}

\begin{proof}[Finite positive-time implementation and uniform remainder]
Sum the coefficient functionals from both double and triple families
over all allowed placements. They apply to the homogeneous polynomial
of total degree $2d$ in all $d$ elementary durations. Each is a rational
linear combination of evaluations on the same strictly positive
rational simplex tags $x=(\beta+1)/(3d)$ over weak compositions
$|\beta|=2d$ of nonnegative integers into $d$ parts.
The unisolvency proof of Theorem~\ref{thm:geodesic-tagged-depth}
applies unchanged: homogenization, then the multivariate binomial
basis on the integer simplex, gives an invertible rational evaluation
matrix. Thus one evaluates the actual mixed contrasts at durations
$Tx$, with fixed rational signed weights. Write $L_{\rm tot}$ for
the sum of their absolute values, including both chronological orders.
These weights do not represent negative physical probabilities or
negative duration gates.

For each realized unitary word (before sign averaging), $\norm H\le
K=W+DJ$, all diagonal inserts have norm one, and distance forbids
all degrees lower than $d$ in the $A$--$B$ amplitude. By the multinomial
bound the degree-$d$ part is at most $A_d T^d$, $A_d=K^d/d!$ in
modulus, and the tail is at most $R_dT^{d+1}$ with
$R_d=e^KK^{d+1}/(d+1)!$ for $T\le1$. Each arm probability differs
from its leading homogeneous value by at most
$(2A_dR_d+R_d^2)T^{2d+1}$. Averaging and subtracting four arms
and summing the signed weights gives $R=4L_{\rm tot}
(2A_dR_d+R_d^2)$. This estimate is on the full pre-averaged
amplitude, not a termwise volume-dependent bound on the intermediate
site sum.

The foregoing nonnegative identities give the theorem's coefficient
margin. For $T\le\min(1,j^{2d}/(4R))$, the normalized statistic is
at most $j^{2d}/4$ off the predicate and at least $3j^{2d}/4$ on it.
Threshold $j^{2d}/2$ separates. With independent fresh repetitions
there are finitely many bounded sample means to estimate, so
elementary concentration and a union bound give arbitrary fixed
confidence; no optimal tag conditioning or shot budget is asserted.
\end{proof}

\begin{proof}[Necessity: all-time common-path alias]
Use the same width-two chain and source pendant $P$ of the
necessity construction of Theorem~\ref{thm:geodesic-tagged-depth},
with $2d+1$ sites and actual hopping blocks
$j(1,1)^\top$, $j\left(\begin{smallmatrix}1&-1\\1&-1\end{smallmatrix}\right)$
between successive interior pairs, and $j(1,-1)$ to $B$, with
Hermitian reverse blocks and zero diagonal potentials. The pendant
connects only to $A$ by $j$. All degrees are $\le4$, and graph distance
is $d$ by layering. Its exact orthogonal free cages are
$\CC_0=\operatorname{span}(A,+_1,P)$,
$\CC_k=\operatorname{span}(-_k,+_{k+1})$ for $1\le k\le d-2$,
and $\CC_{d-1}=\operatorname{span}(-_{d-1},B)$.
Every physical diagonal layer has cage bandwidth one by the
two-mode transformation in the preceding converse. This holds even
for arbitrary complex phases simultaneously applied at all sites
and includes either rank-one private call.

On a single physical label set assign $V=x_1,U=x_2$ in one world;
a shortest length-$d$ path contains both because all successive
interpair edges are nonzero. In the second world interchange $V$
and the pendant label $P$, leaving $U$ fixed. This preserves all
bounds, labels, cardinality and endpoint distance, but no shortest
path contains the pendant. In each world the relabelled cage
decomposition still has bandwidth one. Starting at $\ket A$ and
applying at most $q+2$ diagonal layers in any order, with arbitrary
free durations, can reach at most cage $q+2$. At $q<d-3$ the receiver
$\ket B$ in cage $d-1$ has exactly zero occupation, pathwise for every
mask realization and for all four private bits, at all times.
Given any common previous experiment record, the controller chooses
the next allowed controls with the same conditional law in the
two worlds and the subsequent outcome is zero in both. Induction
gives equality of adaptive records and stopping laws as well.
For $d=3$ the lower bound is simply $q\ge0$. This proves minimality.
\end{proof}

In this theorem the two marks are independent local phase commands, not
public masks or a simultaneous multi-site private command. The observable is
a signed tagged double contrast from two chronological orders, not one
positive raw mixed contrast. The theorem establishes co-membership in some
geodesic of the specified physical Hamiltonian, not the chronological order
of marks, the realized motion of the excitation, or a complete reconstruction
of the graph. The lower graph pair changes one label's individual membership;
it does not assert the same sharp lower bound under an additional promise
that both marks individually lie on geodesics in both worlds. Nor does this
determine a hierarchy for an arbitrary number of private marks, unknown
distance, optimized tag count, or an apparatus-level noisy trial theorem.

\section{Finite-strength diagonal control and physical propagation}
\label{sec:finite-strength}
The preceding sharp layer counts permit instantaneous diagonal phase
operations. Such operations can have a diverging physical strength when
the total experimental time decreases. We now ask whether the same
short-time propagation law can be restored if the hopping Hamiltonian
remains active and diagonal control is bounded in amplitude. This is
a different interface: it concerns terminal occupation, not the private
phase contrast or internal membership witnesses of earlier sections.

Keep the unknown finite simple connected physical graph and Hermitian
one-excitation hopping Hamiltonian of Section~\ref{sec:graph}.
The degree bound is $D\ge4$, edge moduli obey $0<j\le |H_{xy}|\le J$,
and on-site potentials have modulus at most $W$. The physical labels
are addressable, the graph edges and phases unknown, and
$d=\operatorname{dist}(A,B)\ge1$ is known. Set $K=W+DJ$, so
$\norm H\le K$ by the row-sum bound. Prepare $\ket A$ and read only
terminal occupation of $B$ at a total time $T$. The allowed
Hamiltonian is
\begin{equation}
 H+V(t),\qquad V(t)=\operatorname{diag}(v_x(t)),\qquad
 v_x(t)\in\mathbb R,\quad |v_x(t)|\le v\quad(0\le t\le T).
 \label{eq:bounded-drive}
\end{equation}
Here the cap $v\ge0$ is known, may vary with $T$, and the controls
are arbitrary measurable bounded functions. In particular, $H$ is
never switched off, no instantaneous phase layer is allowed, no
intermediate measurements or private calls are present, and neither
slew rate, spatial addressing count, nor a global energy budget
is separately constrained. Finite predetermined randomization of
the allowed potentials is permitted; all terminal outcomes are
averaged, not postselected.

\begin{theorem}[Uniform worst-case finite-strength propagation]
\label{thm:finite-strength}
For known $d\ge2$, the sharp worst-case success order, uniformly
as $T\to0^+$ and over all $v\ge0$, is
\begin{equation}
 S_d(T,v)=T^{2d}\min\{1,(vT)^{2d-2}\}.
 \label{eq:bounded-order}
\end{equation}
More precisely, constants $c_*,C_*,T_*>0$ depending only on
$d,D,j,J,W$ give, for each $0<T\le T_*$ and all $v\ge0$:
\begin{enumerate}
 \item A graph-independent ensemble of \emph{static} bounded
 diagonal potentials has mean probability at least $c_* S_d(T,v)$
 on every admissible graph, including arbitrary complex hopping.
 A common smooth nonnegative envelope can replace the rectangular
 switch at the same order.
 \item One admissible width-two signed cage of the stated distance
 has probability at most $C_* S_d(T,v)$ for every permitted
 measurable diagonal schedule, even one that knows the graph.
 The bound is therefore also true after arbitrary randomization or
 adaptive schedule selection across fresh runs. At $v=0$ its
 terminal occupancy is exactly zero.
\end{enumerate}
For $d=1$ the sharp order is $T^2$, including $v=0$.
The worst case is taken over all admissible finite graph sizes;
no additional prior excluding the signed cage is assumed.
At fixed nonzero $v$ the exponent for $d\ge2$ is $4d-2$.
To restore a probability uniformly bounded below by a positive
multiple of $T^{2d}$, bounded-strength control must have
$vT$ bounded below, and this scale suffices.
\end{theorem}

\begin{proof}[Converse: simultaneous physical and cage support]
First remove $V(t)$ by its exact diagonal propagator
\[
 U_V(t)=\operatorname{diag}\left(e^{-i\int_0^t v_x(s)\,\dd s}\right).
\]
In this interaction picture $H_I(t)=U_V(t)^*HU_V(t)$ retains
precisely the hopping support of $H$ and its norm is at most $K$.
A product with fewer than $d$ such factors has zero $BA$ entry.
The norm-convergent time-ordered Dyson series on $[0,T]$ implies
\begin{equation}
 |U_{BA}(T)|\le\sum_{h\ge d}\frac{(KT)^h}{h!}
 \le e^{KT}\frac{(KT)^d}{d!}.
 \label{eq:bounded-ip}
\end{equation}
This is uniform even as the cap becomes large, and for $d=1$
gives the desired converse directly.

For $d\ge2$ choose the actual signed cage of
Theorem~\ref{thm:depth}, without the source pendant. The $2d$
vertices consist of terminals $A,B$ and pairs $(x_k,y_k)$,
$1\le k\le d-1$. Its forward blocks from $A$ to pair one,
between pairs and from the last pair to $B$ are respectively
\[
 j\binom{1}{1},\qquad
 j\begin{pmatrix}1&-1\\1&-1\end{pmatrix},\qquad
 j(1,-1).
\]
Reverse blocks are transposes; on-site terms vanish. It has
degree at most four, is connected, and has physical terminal
distance $d$ by layer structure. With
$\ket{\pm_k}=(\ket{x_k}\pm\ket{y_k})/\sqrt2$ its exact mutually
orthogonal invariant free cages are
\[
 \CC_0=\operatorname{span}(A,+_1),\quad
 \CC_k=\operatorname{span}(-_k,+_{k+1})\ (1\le k\le d-2),\quad
 \CC_{d-1}=\operatorname{span}(-_{d-1},B).
\]
This follows by direct block multiplication; the only nonzero
couplings between these displayed modes lie inside the respective
cages. In pair $k$ the diagonal potential has both diagonal entries
$(v_{x_k}+v_{y_k})/2$ and off-diagonal entries
$(v_{x_k}-v_{y_k})/2$ in the plus/minus basis. Consequently it
has cage bandwidth one, connecting only neighboring cages,
and cannot move the physical site. Therefore in any
time-ordered word consisting of $h$ factors of $H$ and $k$
factors of $V(t)$, a nonzero $BA$ entry requires both
\[
 h\ge d \qquad\text{and}\qquad k\ge d-1 .
\]
The first restriction uses the physical graph distance since every
$V$ factor is diagonal there, and the second uses cage distance
since every $H$ factor preserves cages. They hold simultaneously
for the same word; no time-average or commuting assumption
is needed.

Expand the exact Dyson series keeping the two counts separate.
Each ordered term is bounded in norm by $K^h v^k$ and its
simplex has volume $T^{h+k}/(h+k)!$. There are
$\binom{h+k}{h}$ words with these counts. Absolute summation
therefore bounds the hard-graph amplitude by
\begin{equation}
 |U_{BA}(T)|\le
 \left(\sum_{h\ge d}\frac{(KT)^h}{h!}\right)
 \left(\sum_{k\ge d-1}\frac{(vT)^k}{k!}\right).
 \label{eq:bounded-two-count}
\end{equation}
These are full operator norm products, independent of graph
volume; the series converges for each finite cap. For $vT\le1$
and $KT\le1$, the right side is at most
$e^2(KT)^d(vT)^{d-1}/[d!(d-1)!]$. For $vT>1$ use
\eqref{eq:bounded-ip} instead. Squaring gives the claimed
upper for all caps. For $v=0$ the cage decouples exactly.
This is pathwise for every permitted schedule, hence also for
randomized and history-dependent choices with fresh preparation.
\end{proof}

\begin{proof}[Universal achievability by a static random field]
Assume $d\ge2$ and let $0<\eta\le1$ be a sufficiently small fixed
constant specified below. Independently choose a fair sign
$z_x\in\{-1,+1\}$ at each physical site and use the constant
potential $b Z$, where $Z=\operatorname{diag}(z_x)$ and
$b=\min(v,\eta/T)$. This is bounded by the declared cap and
the whole actual evolution is $e^{-iT(H+bZ)}$.

Let $u_z=\bra B e^{-iT(H+bZ)}\ket A$. For any subset $M$ of
sites the Walsh character is $\chi_M(z)=\prod_{x\in M}z_x$.
Define its amplitude coefficient $\widehat u_M=\mathbb E_z[\chi_M u_z]$.
Cauchy--Schwarz gives
\begin{equation}
 \mathbb E_z|u_z|^2\ge |\widehat u_M|^2 .
 \label{eq:bounded-walsh}
\end{equation}
This inequality is only a proof of the lower bound on the actual
mean probability; neither the character nor a complex amplitude
is measured and the physical experiment does not select seeds.

For analysis choose any shortest path
$x_0=A,x_1,\ldots,x_d=B$ and take $M$ to be its $d-1$ distinct
interior vertices. The controller need not know $M$ or the path.
In the noncommuting power-series expansion of $e^{-iT(H+bZ)}$,
a term with $h$ factors $H$ and $k$ factors $Z$ can have
nonzero $BA$ entry only when $h\ge d$. In a vertex sequence
each diagonal $Z$ factor multiplies the sign of its current
site. Walsh averaging selects parity equal to $M$, so surviving
terms require $k\ge d-1$. At the minimum counts $h=d,k=d-1$
each $H$ moves one edge of a shortest path and each marked site
must occur exactly once as a diagonal insertion. Every shortest
$A$--$B$ path that includes these $d-1$ marks must pass through
them in their fixed distance-from-$A$ positions. These exhaust
all interior positions, so the path is unique. The insertion
at each marked site occurs just after its arrival and before
the next hop. Thus the only possible word at these minimum
counts is the alternating chronological word
$H,Z,H,\ldots,Z,H$ with that vertex sequence. Its phase is
common and no other paths can cancel it, regardless of the
phases of the original hopping weights.

Consequently the selected leading amplitude contribution is exactly
\begin{equation}
 \widehat u^{(0)}_M=
 \frac{(-i)^{2d-1}T^d(bT)^{d-1}}{(2d-1)!}
 \prod_{i=1}^d H_{x_i x_{i-1}},\qquad
 |\widehat u^{(0)}_M|\ge L T^d(bT)^{d-1},
 \quad L=\frac{j^d}{(2d-1)!}.
 \label{eq:bounded-leading}
\end{equation}
The square of this amplitude coefficient will suffice even if the
uncontrolled coherent sum of geodesics vanishes.

A remainder estimate depending arbitrarily on $b$ would be
inadequate when $v\to0$ or $vT$ is finite. Every higher
contributing term obeys the two separate count lower bounds
above. The sum over all arrangements with counts $h,k$, after
averaging the character, is bounded by
$(KT)^h(bT)^k/(h!k!)$ using $\norm Z=1$, $|\chi_M|=1$ and
$\norm H\le K$. This is an estimate of full matrix products,
not a volume-dependent count of paths. Put $x=KT\le1$ and
$y=bT\le\eta\le1$. Summing the two higher-count branches
($h\ge d+1$ or $k\ge d$) and using the exponential tail
bound separately gives
\begin{align}
 |\widehat u_M-\widehat u^{(0)}_M|
 &\le \frac{e^2 x^d y^{d-1}}{d!(d-1)!}
          \left(\frac{x}{d+1}+\frac{y}{d}\right) \notag\\
 &\le C_1 T^d y^{d-1}(KT+y),
 \qquad C_1=\frac{e^2 K^d}{d!(d-1)!}.
 \label{eq:bounded-tail}
\end{align}
Overcounting the intersection of the two higher branches only
increases the bound. The Walsh expectation and the exponentially
absolutely convergent word series can be interchanged for each
finite cap. Choose $\eta\le\min(1,L/(4C_1))$ and
$T_*\le\min(1/K,L/(4KC_1))$. For every $v>0$,
\[
 |\widehat u_M|\ge (L/2)T^d\min(vT,\eta)^{d-1}.
\]
Since $\min(u,\eta)\ge\eta\min(u,1)$ for $u\ge0$,
\eqref{eq:bounded-walsh} proves the uniform lower with
$c_*=(L^2/4)\eta^{2d-2}$. At $v=0$ the lower is trivially
zero and the actual hard cage achieves it. The constants hold
on all joint paths $T\to0$, $v\to0$, $v$ fixed, $vT$ fixed,
or $vT\to\infty$. For $d=1$ choose no control:
the leading amplitude has modulus at least $jT$, while the
uniform exponential tail beyond degree one is $O(T^2)$.
Reduction of $T_*$ gives a lower $j^2T^2/4$.
\end{proof}

\paragraph{Bounded smooth envelope.}
A constant switched potential is already a bounded-amplitude
Hamiltonian, rather than an instantaneous phase. To obtain
continuous turn-on and turn-off, choose a fixed smooth $f$ on
$[0,1]$ with $0\le f\le1$, zero near the endpoints and positive
on an open interval; set $V(t)=b f(t/T)Z$ with the same one
static selection of signs. The unique minimum-count word
remains exactly the alternating path coefficient, now with
dimensionless integral
\[
 C_f(d)=\int_{0<s_1<\cdots<s_{2d-1}<1}
              \prod_{k=1}^{d-1} f(s_{2k})\,\dd s_1\cdots\dd s_{2d-1}>0.
\]
For example the ordered simplex with all its points in an interval
of positivity has positive measure and strictly positive integral.
All these words have the same complex path phase.
Replace $1/(2d-1)!$ by $C_f(d)$ in the definition of $L$; the
higher-count majorant is unchanged because $f\le1$.
This proves the same joint order for smooth bounded potentials.
It does not impose a fixed slew bound as the time is reduced.

\begin{proof}[Independent achievability by exact residence-time phases]
There is also a direct proof with the potentially larger
bounded field $b=\min(v,1/T)$, valid for both the rectangular
and smooth envelopes. This proof expands only in powers of
$H$, keeping the diagonal control phases exact. Put $y=bT\le1$.
In normalized time, an $h$-factor term is a physical walk
$x_0=A,\ldots,x_h=B$, with ordered times
$0=s_0<s_1<\ldots<s_h<s_{h+1}=1$. Define the weighted
residence at any site $x$ by
\[
 L_x=\sum_{i:x_i=x}\int_{s_i}^{s_{i+1}}f(s)\,\dd s.
\]
The exact diagonal phase in the physical propagator is
$\exp(-iy\sum_x z_x L_x)$; this includes both endpoint
residences, not just relative interior phases. For the character
of the chosen geodesic's internal marks, independence gives
\begin{equation}
 \mathbb E_z\!\left[\chi_M(z)e^{-iy\sum_x z_xL_x}\right]
 =(-i)^{d-1}\prod_{x\in M}\sin(yL_x)
              \prod_{x\notin M}\cos(yL_x).
 \label{eq:bounded-residence}
\end{equation}
If a marked vertex is not visited the expression vanishes.
For $h=d$ there is only the chosen shortest route visiting
every mark, as proved above. Its edge product has a common
complex phase, and all integrands after that phase is removed
are nonnegative for $0\le y\le1$. By concavity of sine on
$[0,1]$, $\sin(yL_x)\ge(\sin1)yL_x$, and
$\cos(yL_x)\ge\cos1$. There are only two unmarked visited
vertices for this minimum-hop route, the endpoints. Thus the
modulus of this full $h=d$ contribution (with all control
orders included) is at least
\[
 j^d T^d y^{d-1}(\sin1)^{d-1}(\cos1)^2 I_f,qquad
 I_f=\int_{0<s_1<\cdots<s_d<1}
         \prod_{i=1}^{d-1}\left(\int_{s_i}^{s_{i+1}}f(s)\,\dd s\right)
         \dd s_1\cdots\dd s_d>0.
\]
For $f=1$ the Dirichlet simplex integral is
$I_1=1/(2d-1)!$; the coefficient is the same alternating-word
coefficient as Eq.~\eqref{eq:bounded-leading}. For the smooth
envelope, positivity follows by placing all ordered times
inside the open interval of positive $f$.

Any higher-hop projected term from \eqref{eq:bounded-residence}
has absolute phase factor at most $y^{d-1}$, since
$|\sin(yL_x)|\le y$ and $|\cos(yL_x)|\le1$. The nonnegative
entrywise modulus matrix $\widehat H=(|H_{xy}|)$ has row
sums at most $K$; the sum of absolute walk products at
order $h$ is at most $K^h$, uniformly in volume, including
allowed on-site factors. The total higher-hop remainder is
then at most
\[
 y^{d-1}\sum_{h\ge d+1}\frac{(KT)^h}{h!}
 \le y^{d-1}e^{KT}\frac{(KT)^{d+1}}{(d+1)!}.
\]
For fixed $f,d,j,J,W,D$ and all sufficiently small $T$ this
is less than half the preceding leading lower bound uniformly
over $y\in(0,1]$. For $y=0$ the lower is trivial. Equation
\eqref{eq:bounded-walsh} gives exactly the same two-parameter
achievability order, with no small-$y$ expansion at all.
This second derivation exhibits why the small-cap remainder
retains the necessary power of $vT$ even as $v$ tends to zero
arbitrarily fast. It permits the stronger explicit choice
$b=\min(v,1/T)$ without the small universal prefactor $\eta$.
\end{proof}

The exact diagnostics accompanying the finite-strength theorem verify
the alternating-path Walsh coefficient and the simultaneous word-count
restrictions in actual signed cages and complex Hermitian examples.
The results separate an ideal public phase-layer resource from a
finite physical strength resource: even unlimited scheduling of a
bounded potential cannot beat the hard-graph exponent. They concern
publicly induced terminal propagation for a known endpoint distance,
not a private causal contrast under bounded controls, membership
tests, independent-trial costs with noisy detectors, an apparatus-level
speed limit, or general causal spacetime reconstruction. The static
randomization is finite for every label set; the number of independent
signs and the constants' dependence on $d$ are not optimized.

\section{A separate continuum-order interface: robust dimension certification}
\label{sec:continuum}
The preceding graph theorems identify conditional geometry from calibrated Hamiltonian interventions. They do not supply a continuum causal order. We now ask what geometry is identifiable if a different observation interface supplies a possibly corrupted, globally labeled finite causal order. The question is not whether known dimension estimators work under independent thinning, but whether dimension remains identifiable under globally correlated, unmarked deletion of comparisons and unknown inhomogeneous event sampling.

Chain-count estimators in causal-set geometry have a long history; see \cite{roy,sphere-meyer}. A useful independent geometric obstruction is that the vertex--edge incidence order of a finite graph admits a planar disk-containment representation precisely when the graph is planar \cite{circle-scheinerman}. Such incidence orders admit three-dimensional ball-containment representations \cite{sphere-scheinerman}. We use this established obstruction, rather than claim it as a new result. Our contribution is a balanced group certificate robust to a quadratic scale of adversarial comparison errors, and a matched minimax scaling under a density floor alone.

\subsection{Observation contract and minimax frontier}
Let $D\in\{3,4\}$ denote spacetime dimension, in units with light speed one. The sampling region is the normalized flat diamond
\[
 \Omega_D=\{(t,x)\in\mathbb R\times\mathbb R^{D-1}:|t|+\|x\|_2<1\}.
\]
Write $\mu_D$ for normalized proper volume and fix a known $0<\lambda\le1$. Sample $n$ iid points from an unknown density $f_D\ge\lambda$ almost everywhere relative to $\mu_D$. The two hypotheses may use different densities. The observer receives only a labeled partial order on the $n$ events, not coordinates. A pathwise adversary sees all events and may delete at most $\delta\binom n2$ final unordered comparison entries, preserving a valid partial order. The observer is not told which comparisons were changed. This is a budget on the \emph{final pair record}, not simply removal of Hasse edges, and not a separate budget for every subset. The maximal risk is the maximum of the two worst-case error probabilities, allowing randomization.

\begin{theorem}[Dimension under globally corrupted causal orders]\label{thm:causal-order}
Put $\mu_0=3/2^{27}$ and $p=\lambda\mu_0$. If
\begin{equation}
 \delta\le p^2/8,\qquad
 n\ge\max\left(30,\left\lceil\frac{8}{p}\log\frac{15}{\alpha}\right\rceil\right),
 \quad 0<\alpha<1/2,\label{eq:causal-upper}
\end{equation}
there is a deterministic order-only test with zero false positives for $D=3$ and false-negative probability at most $\alpha$ for $D=4$, uniformly over allowed densities and corruption. This positive assertion also holds for arbitrary edits of comparison entries within the same final-pair budget.

In the full density-floor-only class, if $\delta>(8/35)\lambda^2$, legal smooth densities and a common valid deletion policy give observed order laws in both dimensions converging in total variation to the labeled antichain as $n\to\infty$. Moreover at any $n$, even with no deletions, minimax error is at least $(1-\lambda)^n/2$ for $0<\lambda<1$. Hence for $\lambda\le1/2$ and $\alpha\le1/4$, the event count in the sufficient corruption regime has optimal order $\Theta(\lambda^{-1}\log(1/\alpha))$, and the scale of tolerable corruption is $\Theta(\lambda^2)$ as $\lambda\downarrow0$. The exact corruption prefactor remains undetermined. The negative assertions do not assume, and need not hold under, an extra upper density cap.
\end{theorem}

\subsection{A strict rational certificate in four dimensions}
Let $P$ be the 15-element incidence order of $K_5$, with five minimal vertex roles and ten maximal edge roles. There are 20 directed comparisons and 85 incomparable unordered pairs. Any finite set of distinct events in $2+1$ dimensions, with no null ties, can be shifted by a common time constant to positive times and represented by disks of radii equal to these shifted times. A future causal comparison is exactly disk containment. A realization of $P$ would therefore make $K_5$ planar by \cite{circle-scheinerman}, contrary to the planar edge bound $10>3\cdot5-6$. The clean three-dimensional null excludes every labeled transversal of this order, independently of sampling density. Absolute continuity removes null ties almost surely.

For the four-dimensional positive witness, take five raw vertex roles at time zero with spatial coordinates
\[
\begin{gathered}
 x_0=(1,0,0),\quad x_1=(-1/2,7/8,0),\quad x_2=(-1/2,-7/8,0),\\
 x_3=(0,0,1/2),\quad x_4=(0,0,-1/2).
\end{gathered}
\]
For each edge $(i,j)$, $i<j$, define the remaining ten raw events by
\[
\begin{array}{c|c|c}
\text{role}&\text{spatial center}&\text{time}\\
i,j\in\{0,1,2\}&3(x_i+x_j)/2&23/16\\
i\in\{0,1,2\},\ j\in\{3,4\}&(x_i+x_j)/2&11/16\\
(3,4)&0&5/8
\end{array}
\]
Apply $(t,x)\mapsto(3(t-1/2)/8,3x/8)$ to all 15 centers and form closed four-dimensional Cartesian cubes of coordinate half-width $e=1/128$ about the results.

Here are explicit rational inequalities verifying simultaneously every pair, not only distances between centers. For two transformed centers with time difference $\Delta t=t_b-t_a$ and $u_k=|x_{bk}-x_{ak}|$, define $D_{\max}^2=\sum_k(u_k+2e)^2$ and $D_{\min}^2=\sum_k\max(0,u_k-2e)^2$. Substitution into these finite expressions gives
\[
\begin{array}{ll}
\Delta t>2e,\quad (\Delta t-2e)^2-D_{\max}^2\ge5/2048
   &\text{for all 20 intended comparisons},\\
D_{\min}^2-(|\Delta t|+2e)^2\ge5/256
   &\text{for all 85 incomparable pairs}.
\end{array}
\]
For every center, $1-|t|-e>0$ and $\sum_k(|x_k|+e)^2<(1-|t|-e)^2$. These inequalities establish strict signs throughout the cubes, their containment in $\Omega_4$ and their pairwise disjointness. The complete finite rational substitutions are supplied in \texttt{checks/check\_qcsr10.py}. Each cube has volume $(2e)^4=2^{-24}$; the diamond has volume $2\pi/3<8/3$. Thus the normalized volume of every cube exceeds $\mu_0=3/2^{27}$; each individual sampling probability is at least $p=\lambda\mu_0$.

\subsection{Proof of the robust upper bound}
Let $m=\lceil np/2\rceil$ and consider 15 disjoint groups $S_a$, each of $m$ observed labels, indexed by the roles of $P$. For a relation record $R$ define
\begin{equation}
 M(S;R)=\sum_{a<b}\frac1{m^2}\sum_{u\in S_a,\,v\in S_b}
  \boldsymbol 1\{R(u,v)\ne P(a,b)\}.\label{eq:blowup}
\end{equation}
Comparison direction and incomparability are both part of the record. This is a sum of 105 fractions, not their mean. Minimize over all such disjoint groupings (infinity if none); choose $D=4$ iff the minimum is below $1/2$.

For every clean $D=3$ record and every grouping, choose one label uniformly and independently from each group. Each resulting 15-label transversal must contain a mismatch, as it cannot realize $P$. Its expected mismatch count is exactly $M(S;R)$ by linearity. Thus $M(S;R)\ge1$ holds simultaneously for every possible grouping, including those chosen using the corrupted record. There is no probability union bound on groupings.

Every edited entry changes at most one cross-group term, by at most $1/m^2$. Uniformly over all groupings, pathwise,
\[
 |M(S;R_{\rm obs})-M(S;R)|\le
 \frac{\delta\binom n2}{m^2}\le\frac{2\delta}{p^2}\le\frac14 .
\]
The null minimum is therefore at least $3/4$, without any independence assumption on the corruptions.

In $D=4$, for each of the 15 disjoint cubes the number $N_a$ of sampled events has a binomial marginal with mean at least $np$. By the multiplicative Chernoff bound, $\Pr(N_a<np/2)\le e^{-np/8}$. Since $N_a$ is integer, $N_a\ge np/2$ implies $N_a\ge m$. All cubes contain at least this many labels with probability at least $1-15e^{-np/8}$. On that event choose $m$ labels from each cube in the existence argument. Every cross-group pair satisfies $P$, so the clean cost of this grouping is zero and its edited cost is at most $1/4$. Minimization over groupings uses no geometric coordinates; Eq.~\eqref{eq:causal-upper} proves the claimed risk. The test need not be computationally efficient.

This group construction is important because a random 15-label motif has a tiny certified occurrence probability $15!p^{15}$, whereas the group-based robustness bound pays only $p^2$. The explicit numerical constants remain conservative: for $\lambda=1$, $\delta=\mu_0^2/8\simeq6.25\times10^{-17}$ and $\alpha=0.05$ the sufficient event count is about $2.04\times10^9$. Neither is an empirical estimate or an optimized practical protocol.

\subsection{Proof of the two lower bounds}
Set $s=D-1$ and let $\nu_{D,\varepsilon}$ be a smooth probability distribution supported on the product of the time interval $|t|<\varepsilon^4$ and a spatial ball of radius $\varepsilon^2$ centered at $(1-\varepsilon,0,\ldots,0)$. Use fixed smooth bounded normalized bump profiles in the rescaled coordinates, with independent time and spatial variables. For small $\varepsilon$ the product is wholly inside the diamond since $\varepsilon^4+1-\varepsilon+\varepsilon^2<1$. The legal mixture is
\[
 P_{D,\lambda,\varepsilon}=\lambda\mu_D+(1-\lambda)\nu_{D,\varepsilon}.
\]
Within the concentration component a comparable pair must have spatial separation at most $2\varepsilon^4$. Since its spatial density is bounded by $C\varepsilon^{-2s}$, the comparison probability is at most $C_D\varepsilon^{2s}$.

For a uniform event compared with a point $q$ from the concentration component, the comparable sets inside $\Omega_D$ are the intervals from the bottom tip to $q$ and from $q$ to the top tip. Their squared proper durations are $(1\pm t_q)^2-\|x_q\|^2=O(\varepsilon)$ uniformly on the support. Flat diamond volume scales as proper duration to the $D$th power, so the conditional comparison probability is $O(\varepsilon^{D/2})$. This proves for the actual iid mixture that its unordered pair-comparison probability $q_D$ obeys
\[
 q_D\le\lambda^2 q_D^{\rm unif}
 +2\lambda(1-\lambda) C_D\varepsilon^{D/2}
 +(1-\lambda)^2 C_D\varepsilon^{2(D-1)}.
\]
For completeness, the uniform Myrheim--Meyer pair fraction can be computed directly (compare the chain formula in \cite{roy}). Write $r=\|x\|_2$ and set $a=(1-t-r)/2$, $b=(1-t+r)/2$. The diamond becomes $0<a<b<1$, with radial volume proportional to $(b-a)^{D-2}\,\dd a\,\dd b$. The normalized future interval volume from $(t,x)$ to the top tip is $(ab)^{D/2}$. By symmetry between the two directions the unordered comparison probability is
\[
q_D^{\rm unif}
=2\frac{\displaystyle\int_0^1\int_0^b(b-a)^{D-2}(ab)^{D/2}\,\dd a\,\dd b}
{\displaystyle\int_0^1\int_0^b(b-a)^{D-2}\,\dd a\,\dd b}.
\]
Substituting $a=bx$ gives $(D-1)B(D/2+1,D-1)=\Gamma(D+1)\Gamma(D/2)/(2\Gamma(3D/2))$, yielding $q_3^{\rm unif}=8/35$, $q_4^{\rm unif}=1/10$. The cruder upper bound 1 would also suffice to prove order-sharp density scaling, with a larger impossibility constant. Given $\delta>(8/35)\lambda^2$, choose small enough $\varepsilon$ in both dimensions that $q_D<\delta$ by a fixed margin. For $\lambda=1$ use the uniform component alone.

The same adversarial rule in both geometries is to erase \emph{all} comparisons if the clean count is at most $\delta\binom n2$, and otherwise keep the record unchanged. Every outcome is a valid partial order and meets the hard budget. The clean comparison fraction is the permutation average of means on $\lfloor n/2\rfloor$ disjoint pairs of independent events. Applying Jensen to the exponential moment and Hoeffding to the disjoint pairs gives a probability at most $\exp[-2\lfloor n/2\rfloor(\delta-q_D)^2]$ that the fraction exceeds $\delta$. Consequently both observed laws converge to the same antichain, in total variation. Their pairwise total variation tends to zero and the equal-prior Bayes error tends to $1/2$, lower bounding maximal risk.

For the finite-event lower bound take no corruption. Both legal mixtures assign probability $(1-\lambda)^n$ to all events coming from the concentration component. Conditional on that event the union bound gives antichain probability at least $1-C_D\binom n2\varepsilon^{2(D-1)}$. For each $n$ let $\varepsilon\downarrow0$ in the supremum over the legal smooth densities, without requiring a singular density to belong to the class. Common labeled antichain mass gives minimax error at least $(1-\lambda)^n/2$. Thus $n\ge\log(1/(2\alpha))/[-\log(1-\lambda)]$ is necessary, at least $(2\lambda)^{-1}\log(1/(2\alpha))$ when $\lambda\le1/2$. This completes the proof of Theorem~\ref{thm:causal-order}.

The upper certificate works under any narrower sampling class with the same floor; our matching lower construction uses an increasingly high density peak and does not establish that exponent for a fixed upper density or ratio bound. The output is discrimination of two flat causal-order models, not recovery of an arbitrary Lorentzian metric or its dynamics, and not a derivation of the continuum order from the quantum graph.

\section{Curvature sign needs volume calibration: a finite-resource distinction}
\label{sec:curvature-sign}
The flat dimension theorem does not reconstruct a conformal metric within a fixed causal structure. Braun's reconstruction theorem \cite{braun-order} recovers a smooth isometry from equality of all finite chronological adjacency laws under the stated causality, completion, equal-volume and exact volume-measure assumptions. Its weighted extension (Theorem 1.5 and Remark 1.6) identifies a weighted conformal geometry. Neither conformal invariance of chronology nor compensation by sampling weights is claimed as new. We ask a finite statistical question: can opposite physical scalar-curvature signs be decided robustly when volume sampling is imperfect?

Take the same coordinate diamond $\Omega_4$ and normalized flat measure $\mu$ as Section~\ref{sec:continuum}, with Minkowski metric $\eta$ of signature $(-+++)$,
\[
 h(t)=t^2-1/15,\quad w_\sigma=1+\sigma s h,\quad
 g_\sigma=w_\sigma^{1/2}\eta,\qquad 0<s\le1/4,\quad \sigma=\pm1 .
\]
The chronology of coordinates is identical in both worlds. Sample $n$ iid coordinates from a normalized density $f_\sigma w_\sigma$ relative to $\mu$, with unknown $|f_\sigma-1|\le\epsilon$ almost everywhere (nuisance may differ between worlds). Observe only the labeled partial order, with at most $\delta\binom n2$ final-pair comparisons deleted, unmarked and preserving a valid order, as before.

\begin{theorem}[Curvature sign with finite calibration and global pair deletion]\label{thm:curvature-sign}
The actual scalar curvature has sign $\sigma$ and magnitude $\Theta(s)$ uniformly in the diamond, with both total proper volumes equal. For
\[
 \epsilon+\delta\le s/210,\qquad
 n\ge1+2\left\lceil\frac{210^2}{2s^2}\log(1/\alpha)\right\rceil,\qquad
 0<\alpha\le1/4,
\]
a deterministic order-only test has maximal error at most $\alpha$, even for arbitrary final-pair edits in that budget. Every such test requires $n\ge c s^{-2}\log(1/\alpha)$ already with clean calibrated volume sampling.

Let $H=14/15$ and $A=\int|h|\,\dd\mu$. Exact equality of both coordinate sampling laws, hence of every order law, is possible without deletion for $\epsilon\ge sH$; this is the least tolerance allowing this particular same-coordinate-law alias. For $0\le\epsilon<sH$, put $\tau=(1-\epsilon/(sH))sA$. For any fixed $\gamma>0$, if $\delta\ge 2(1+\gamma)\tau$ (and the budget is legal), valid global deletion adversaries give reported order laws of total variation at most
\begin{equation}
 \exp[-n\tau((1+\gamma)\log(1+\gamma)-\gamma)].
 \label{eq:curvature-delete}
\end{equation}
For fixed $\tau>0$ the risk tends to $1/2$ as $n\to\infty$; when $\tau\downarrow0$ under the same deletion condition the risk tends to $1/2$ at arbitrary event counts, combining this bound with the clean-law bound below. Thus the calibration and deletion tolerances have scale $s$, and the event count in the sufficient regime has sharp order $s^{-2}\log(1/\alpha)$. Neither the exact joint order-law threshold nor a general curvature reconstruction theorem is asserted.
\end{theorem}

\subsection{Physical curvature and the pair statistic}
For $R_{\omega^2\eta}=-6\omega^{-3}\Box_\eta\omega$, $\Box_\eta=-\partial_t^2+\Delta_x$, the conformal factor $\omega=w_\sigma^{1/4}$ gives
\[
 R_\sigma=6\omega^{-3}\omega''=3\sigma s w_\sigma^{-5/2}
 (1-\sigma s/15-\sigma s t^2/2).
\]
The bracket is at least $103/120$ for $\sigma=+$ and one for $\sigma=-$, while $w_\sigma$ is uniformly positive and bounded. This establishes physical opposite curvature signs. The four-volume multiplier is $\omega^4=w_\sigma$, and the normalized flat $|t|$-density $4(1-t)^3$ on $[0,1]$ gives $\int h\,\dd\mu=0$. Both total proper volumes are exactly $2\pi/3$.

Let $K(z,z')$ denote the unordered pair comparison indicator and $q(z)=\int K(z,z')\,\dd\mu(z')$. The comparable regions are intervals to the two diamond tips, so for $r=\|x\|$,
\[
 q(t,r)=\frac{((1-t)^2-r^2)^2+((1+t)^2-r^2)^2}{16}.
\]
Integrating the even radial moments gives
\[
 \int t^{2a}r^{2b}\,\dd\mu
 =12\int_0^1\int_0^{1-t} t^{2a}r^{2b+2}\,\dd r\,\dd t
 =\frac{12(2a)!(2b+2)!}{(2a+2b+4)!}.
\]
Thus $\int q=1/10$, $\int t^2 q=17/1050$, $\int hq=1/105$, and $B:=\int h^2=31/3150$, with all integrals against $\mu$. For calibrated sampling the comparison mean is exactly
\[
 P_\sigma=1/10+2\sigma s/105+s^2 B_0,\qquad
 B_0=\iint K(z,z')h(z)h(z')\,\dd\mu(z)\,\dd\mu(z').
\]
Since $|B_0|\le(\int|h|)^2\le B$, $s^2|B_0|\le31s/12600<s/105$; the two means are on opposite sides of $1/10$ with margins at least $s/105$.

The nuisance changes the calibrated one-coordinate law in total variation by at most $\epsilon/2$, and its two-coordinate law by at most $\epsilon$, hence the mean of $K$ by at most $\epsilon$. A pathwise edit changes the pair proportion at most $\delta$. Declare $+$ iff the observed comparable-pair fraction exceeds $1/10$. Every error requires a clean one-sided deviation at least $s/105-\epsilon-\delta\ge s/210$. The clean fraction is the permutation average over $\lfloor n/2\rfloor$ disjoint independent pairs; Jensen on its exponential moment and Hoeffding give error $\le\exp[-2\lfloor n/2\rfloor(s/210)^2]$. This respects pair dependence and arbitrary correlation of the edits.

For the converse give the observer all clean calibrated coordinates, a more informative experiment. Since $w_-\ge3/4$, the one-sample relative entropy is
\[
 D(w_+\mu\|w_-\mu)\le \int\frac{(w_+-w_-)^2}{w_-}\,\dd\mu
 \le (16/3)s^2 B.
\]
Multiply by $n$ for the independent coordinates. Binary data processing for both errors $\le\alpha$ yields divergence at least
$(1-2\alpha)\log((1-\alpha)/\alpha)\ge\tfrac14\log(1/\alpha)$, so $n\ge3s^{-2}\log(1/\alpha)/(64B)$.

\subsection{Exact same-coordinate alias and a joint obstruction}
The inverse-volume choice $f_\sigma=1/w_\sigma$ is a special case of the weighted reconstruction framework \cite{braun-order}: weight potential $-\log w_\sigma$ selects the same flat rescaled metric. We refine its calibration tolerance for the specified pair. Set $b=B/H^2=31/2744$, $\epsilon_*=sH$, and
\[
 c(z)=1+s^2(B-h(z)^2)/(1-b).
\]
At tolerance $\epsilon_*$, the permitted coordinate-density bands are $[(1-\epsilon_*)w_\sigma,(1+\epsilon_*)w_\sigma]$. Their intersection is centered at $1-s^2H|h|$ with half-width $s(H-|h|)$. With $y=|h|/H$, the identity
\[
 c-1+s^2H|h|=\frac{s^2H^2(1-y)(y+b)}{1-b}
\]
shows that $c$ lies in the intersection, since $sH(1+b)/(1-b)<1$. Smoothness and positivity follow, and $\int c=1$. Both relative sampling densities $c/w_\sigma$ are admissible and give the same coordinate law. Conversely the bands intersect only when $\epsilon\ge s|h|$ almost everywhere, hence $\epsilon\ge sH$ by essential supremum. This does not exclude other exact order aliases via nonidentity chronological relabelings.

For $0\le\epsilon<sH$ put $\theta=\epsilon/(sH)$, $p_\sigma=(1-\theta)w_\sigma+\theta c$. Both $p_\sigma/w_\sigma$ meet the error $\epsilon$, and the one-coordinate TV is exactly $\tau=(1-\theta)sA$, where
\[
 A=8\left(\tfrac23 z^3-\tfrac34 z^4+\tfrac25 z^5-\tfrac1{12}z^6\right),
 \qquad z=1/\sqrt{15}.
\]
This integral follows from $4(1-t)^3$ by the split at the zero of $h$ and $\int h=0$.

Couple the two iid coordinate records maximally, independently for every label. With probability $1-\tau$ the coordinates agree, drawn from normalized common density $m_0=\min(p_+,p_-)$; the residual draws are marked unmatched. An adversary in each actual world produces the correct flag marginal using conditional matched probability $m_0(z)/p_\sigma(z)$, without observing the other experiment. Let $N_{\rm bad}$ be the unmatched count. If $N_{\rm bad}\le\delta n/2$, erase every comparison incident to these labels; otherwise keep the whole original order. The budget holds pathwise by $N_{\rm bad}(n-1)\le\delta\binom n2$. The output is a valid induced suborder of matched labels with isolated unmatched labels, and on the good event the two outputs agree globally. Since $N_{\rm bad}\sim{\rm Bin}(n,\tau)$, the exponential moment with parameter $\log(1+\gamma)$ bounds the bad event by \eqref{eq:curvature-delete}. This proves the claimed TV bound.

Both mixed densities are uniformly bounded below by $9/16$, from the lower calibration band and $w_\sigma\ge3/4$. Their difference is $2(1-\theta)sh$, so their clean one-coordinate KL is at most $C (1-\theta)^2s^2=C'\tau^2$. At $\tau\downarrow0$ split at $n\tau=\tau^{-1/2}$: above use \eqref{eq:curvature-delete}, below clean KL is $O(\sqrt{\tau})$ and Pinsker applies (no deletion is allowed as a comparator). Both give maximal minimax risk tending to $1/2$, for any count path; if $\theta=1$ there is exact equality. This proves the theorem. The joint obstruction is sufficient for an alias, not an optimal arbitrary-deletion frontier. No quantum-to-continuum, general metric or experimental reconstruction claim follows.

\section{A physical free-field interface for robust chronology}
\label{sec:physical-chronology}

Section~\ref{sec:continuum} assumes a reported continuum order; neither the
hopping models nor the curvature-sign experiment of
Section~\ref{sec:curvature-sign} constructs such a record. We now give
a separate calibrated intervention model in which approximate chronology
in the two flat diamonds is acquired through a physical free scalar field.
Timelike signalling through field commutators and the strong Huygens
principle are established phenomena
\cite{jonsson-huygens,blasco-huygens,jonsson-blackhole}; the cited studies
concern massless fields and/or curved backgrounds and local detector models.
Our question is the uniform worst-case trial cost for fixed spacetime
templates, an energy-capped Weyl source and a spectral quadrature receiver,
and its sufficient transfer to the existing balanced group test.
No curved-field acquisition theorem is asserted.

\subsection{Calibrated source, receiver and time ordering}
\label{subsec:physical-contract}

Use the diamonds $\Omega_D$ of Section~\ref{sec:continuum}, $D\in\{3,4\}$,
with $d=D-1$ spatial dimensions and $c=\hbar=1$. The field lives in full
Minkowski space, not in a cavity; the diamond specifies the event
centres, and the smears need not be confined within its boundary.
The Hamiltonian on the vacuum Fock space is the nonnegative
normal-ordered free Hamiltonian $H=\dd\Gamma(\omega_m)$, with
$\omega_m(k)=(|k|^2+m^2)^{1/2}$. Here $m$ denotes the field mass, not the
group size in Section~\ref{sec:continuum}.
Fix $0<m\le m_0=1/4$ (calibrated), $0<a\le1/32$, and
$0<E\le E_{\max}<\infty$. In each dimension fix real nonnegative
$f,g\in C_c^\infty(\mathbb R^D)$ of integral one supported in the
Euclidean unit ball. At event $x$ use the actual source template
$f_{a,x}(z)=a^{-D} f((z-x)/a)$, and at event $y$ use
$g_{a,y}(z)=a^{-D}g((z-y)/a)$.

Each trial starts in a fresh vacuum $\ket{\Omega}$. At the source a
fair sign $B=\pm1$ is chosen independently of the complete prechoice
state and public settings. Apply the actual Weyl unitary
\[
 W(Bu f_{a,x})=\exp(iBu\phi(f_{a,x})),\qquad
 \bra{\Omega}W(Bu f_{a,x})^\dagger H W(Bu f_{a,x})\ket{\Omega}\le E
 \quad(B=\pm1).
\]
The amplitude magnitude $u\ge0$ is the same for the two signs and may
be chosen from prior trial records subject to this hard per-trial cap.
This is a cap on the \emph{mean added global field energy of the
completed source excitation}, not on outcomes of an energy
measurement, intermediate source work, detector energy or preparation
cost. The receiver reads only the calibrated local spectral
quadrature $Y=\phi(g_{a,y})$. The fresh private sign is unavailable to
the receiver during readout; sign and receiver records are reunited
afterward. There is no other carrier, postselection, extra observable
or hidden geometric information in the testing record. The spectral
measurement and localization of the source and detector are trusted
ideal operations of this model, not an apparatus construction.
A time-ordered classical linear source gives the same unitary up to a
scalar phase, since the commutators of its linear generators are
central.

Write $T=|t_y-t_x|$ and $r=\norm{\mathbf y-\mathbf x}$ for centre
differences. The public schedule supplies the earlier/later label
and whether $T>2a$, not the spatial separation. If $T>2a$, take the
earlier event as source and the later as detector (calling these
$x,y$ respectively); their time supports are disjoint and ordered.
If $T\le2a$, report incomparable without a directed trial. In
particular a source is never used to predict a detector outcome in
its past from the final displaced state. A comparison has three
symbols: either directed order or incomparable. It is called robust
if $T-r>5a$ or $T-r<-5a$; the middle band has no promised report.
A robust timelike pair necessarily avoids the time guard. A robust
spacelike pair in the guard is classified correctly without a
directed test, and its local algebras commute by microcausality.
No position or distance information is needed to apply the guard,
and no knowledge of which pairs lie in the middle band is assumed.
The direction of a certified relation comes from the actual
schedule, not the sign of the field response. The dimension
classifier below receives only the three-symbol reports, not the
scheduling times, calibration values or coordinates.

\begin{theorem}[Energy-capped physical chronology test]
\label{thm:physical-chronology}
For the preceding fixed-template experiment, with $0<\alpha\le1/4$,
there is a robust pair test of error at most $\alpha$ on each robust
pair. Uniformly for sufficiently small $a$ (depending only on the
templates, dimension and $E_{\max}$), the sharp worst-case hard trial
orders are
\begin{equation}
 \begin{split}
 N_4&=\Theta\!\left(\frac{\log(1/\alpha)}{E a^5m^4}\right),\\
 N_3&=\Theta\!\left(\frac{\log(1/\alpha)}{E a^3}\right).
 \end{split}\label{eq:pc-orders}
\end{equation}
Constants are independent of centres, $a,m,E,\alpha$ in the stated
joint regime. The converse includes all adaptive policies and
pathwise stopping within the fixed-template, fresh-vacuum
single-Weyl/single-quadrature class, with the same public temporal
schedule and no spatial coordinates in the inference record.
The positive test can also reject the private no-communication null
of Lemma~\ref{lem:null}, including arbitrary receiver laws subject to
conditional freshness and no-message independence, without assuming
Gaussian noise in that null.
At $m=0$ in $D=4$, strictly region-to-region timelike-separated free
local algebras commute, so the analogous robust pair certification
fails even with arbitrary repetition. The $D=3$ estimates extend
continuously to zero mass.
\end{theorem}

\subsection{Exact coherent energy and vacuum noise}
\label{subsec:pc-energy}

We prove the theorem in steps. Use the Fourier convention
$\widehat h(p^0,k)=\int h(t,x)e^{i(p^0t-k\cdot x)}\dd t\,\dd^dx$ and
$[b(k),b^\dagger(q)]=\delta(k-q)$. Thus
\[
 \phi(t,x)=\int\frac{\dd^dk}{(2\pi)^{d/2}\sqrt{2\omega_m(k)}}
 \left[b(k)e^{-i\omega_m(k)t+ik\cdot x}
       +b^\dagger(k)e^{i\omega_m(k)t-ik\cdot x}\right].
\]
For real $h$ put
$v_h(k)=\widehat h(\omega_m(k),k)/[(2\pi)^{d/2}\sqrt{2\omega_m(k)}]$.
Then $\phi(h)=b^\dagger(v_h)+b(v_h)$ with the antilinear
annihilator convention. A normal-order decomposition of the Weyl
unitary yields the coherent vector of displacement
$iBu v_{f_{a,x}}$. Its energy is
$u^2\norm{\omega_m^{1/2}v_{f_{a,x}}}^2$, not the one-particle
norm of the displacement. Translation phases cancel in the energy
and noise integrals. Consequently the exact source energy and vacuum
detector variance are
\begin{align}
 \langle H\rangle_{W(Bu f_{a,x})\Omega}&=u^2 A_D(a,m),\notag\\
 A_D(a,m)&=\frac{1}{2(2\pi)^d}
       \int|\widehat f(a\omega_m(k),ak)|^2\dd^dk,
       \label{eq:pc-energy}\\
 V_D(a,m)&=\norm{v_{g_{a,y}}}^2
 =\frac{1}{2(2\pi)^d}
 \int\frac{|\widehat g(a\omega_m(k),ak)|^2}{\omega_m(k)}\,\dd^dk .
       \label{eq:pc-variance}
\end{align}
The $\omega_m$ in $H$ cancels the inverse-frequency factor in the
mass-shell energy measure. No equal-time approximation has been made.

Let $q=ak$, $\rho=am$, $\kappa=(|q|^2+\rho^2)^{1/2}$, and write
\[
 A_*(\rho)=\frac{1}{2(2\pi)^d}\int|\widehat f(\kappa,q)|^2\dd^dq,
 \qquad
 V_*(\rho)=\frac{1}{2(2\pi)^d}\int
       \frac{|\widehat g(\kappa,q)|^2}{\kappa}\dd^dq .
\]
Then exactly
\begin{equation}
 A_D=a^{-d}A_*(am),\qquad V_D=a^{-(d-1)}V_*(am).
 \label{eq:pc-shellscales}
\end{equation}
Both starred integrals have finite strictly positive limits at
$\rho=0$ and uniform bounds
$0<A_-\le A_*\le A_+$ and $0<V_-\le V_*\le V_+$ for
$0\le\rho\le1/128$. Indeed the Fourier transforms are Schwartz, so
on $|q|\ge1$ arbitrary inverse powers of $|q|$ dominate, since
$|(\kappa,q)|\ge |q|$. On $0<|q|<1$ the energy integrand is bounded
and the noise integrand is dominated by a constant times
$1/|q|$, whose radial integral $\int_0^1 r^{d-2}\dd r$ is finite
for $d=2,3$. Dominated convergence gives continuity, including the
massless endpoints. For positivity, on $|q|\le1/8$ the phase on
unit support is bounded in absolute value by
$(2|q|^2+\rho^2)^{1/2}<1/4$. Nonnegativity and unit integral give
$\operatorname{Re}\widehat h(\kappa,q)\ge\cos(1/4)$ for $h=f,g$.
Integrating on $1/16\le |q|\le1/8$, where $\kappa$ is also bounded
above, gives explicit positive lower bounds independent of $\rho$.
Thus the cap is saturated by $u=\sqrt{E/A_D}=\Theta(\sqrt E\,a^{d/2})$
for either sign.

Set $[\phi(f_{a,x}),\phi(g_{a,y})]=iK I$. The Weyl relation gives,
for every real $s$,
\[
 W(Bu f_{a,x})^\dagger e^{is\phi(g_{a,y})}W(Bu f_{a,x})
     =e^{isBuK}e^{is\phi(g_{a,y})}.
\]
Equivalently the self-adjoint spectral generator is shifted by $BuK$;
this follows from the bounded exponentials without a domain
assumption on formal unbounded commutators. The sign is fixed by
$[-iBu\phi(f_{a,x}),\phi(g_{a,y})]=BuK I$. The vacuum characteristic
function is $\exp(-s^2 V_D/2)$. In particular
\begin{equation}
       Y\mid B=b\ \sim\ {\cal N}(buK,V_D).
       \label{eq:pc-gaussian}
\end{equation}
There is no extra stimulated variance. The coherent state shifts
the entire spectral law and preserves its vacuum covariance.
The evidence of private influence is in the joint record of sign
and quadrature, not merely the unconditional mixture of outcomes.

\subsection{Retarded tails, strict separation and Huygens failure}
\label{subsec:pc-retarded}

For the above field convention the earlier-to-later commutator is
$iS_m(t,\mathbf x)$, where
\[
 S_m(t,\mathbf x)=\frac{1}{(2\pi)^d}\int
       e^{ik\cdot\mathbf x}\frac{\sin(\omega_m(k)t)}{\omega_m(k)}
       \dd^dk
\]
as a distribution. Its retarded version $G_D=\theta(t)S_m$
is the fundamental solution of
$\partial_t^2-\Delta_{\mathbf x}+m^2$ with zero initial displacement
and spatial-delta initial velocity. On time-ordered supports the
actual signed shift kernel is
\[
 K=\iint f_{a,x}(z)\,g_{a,y}(z')\,G_D(z'-z)\dd^Dz\,\dd^Dz'.
\]
The two relevant retarded solutions, with $s=t^2-r^2$, are
\begin{align}
 G_4(t,r)&=\theta(t)\left[
  \frac{\delta(s)}{2\pi}
  -\theta(s)\frac{m^2}{4\pi}\frac{J_1(m\sqrt{s})}{m\sqrt{s}}\right],
  \label{eq:pc-g4}\\
 G_3(t,r)&=\frac{\theta(t)\theta(s)}{2\pi\sqrt{s}}\cos(m\sqrt{s}).
  \label{eq:pc-g3}
\end{align}
The $\delta(s)$ term in \eqref{eq:pc-g4} is understood with retarded
normalization $\delta(t-r)/(4\pi r)$ for positive time.

Here is a distributional verification including the cone
normalization. In four spacetime dimensions the massless retarded
wave solution has exactly the displayed null term and the required
initial velocity. For $t>0$ an interior function of $s$ is acted
on by $4s\partial_s^2+8\partial_s+m^2$. Adding
$\theta(t)\theta(s)F(s)$ with $F$ regular at zero produces on the
null boundary away from the tip a term $4F(0)\delta(s)$:
differentiate twice and use $s\delta=0$, $s\delta'=-\delta$.
The mass term on the massless propagator is
$m^2\delta(s)/(2\pi)$, so cancellation requires
$F(0)=-m^2/(8\pi)$. The interior equation
$4sF''+8F'+m^2F=0$ gives the regular solution in
\eqref{eq:pc-g4}, using
\begin{equation}
 \frac{J_1(z)}{z}=\sum_{j\ge0}\frac{(-1)^j z^{2j}}
                            {2^{2j+1}j!(j+1)!}.
 \label{eq:pc-bessel}
\end{equation}
The regular correction pairs with a smooth spatial test function
as $O(t^3)$, with derivative $O(t^2)$ as $t\downarrow0$, since
its support is the three-dimensional ball of radius $t$ and $F$
is analytic there. It therefore adds no initial displacement or
velocity at the tip. Spatial Fourier transformation and uniqueness
of the initial-value ODE identify the full retarded solution.

For three spacetime dimensions integrate this verified solution
over the extra spatial variable $\zeta$. At each bounded positive
time its support is compact and the integrated extra Laplacian
vanishes in the distributional equation; the delta initial velocity
descends to the two-dimensional spatial delta. The cone term pushes
forward to $\theta(s)/(2\pi\sqrt{s})$: this locally integrable
distribution follows from integrating $\delta(s-\zeta^2)$ in
$\zeta$, with no added delta on the new cone. For $s>0$ expand the
second term under the $\zeta$ integral using \eqref{eq:pc-bessel};
the expansion converges uniformly on compact $s$ ranges, and
\[
 \int_{-\sqrt{s}}^{\sqrt{s}}(s-\zeta^2)^j\dd\zeta
 =s^{j+1/2}\frac{2^{2j+1}(j!)^2}{(2j+1)!}.
\]
The integrated tail coefficient of $m^{2j+2}s^{j+1/2}$ is thus
$(-1)^{j+1}/[2\pi(2j+2)!]$. Adding the cone term gives
\eqref{eq:pc-g3} exactly, with the correct support and no additional
null-supported piece. The initial velocity can also be checked
directly: the leading radial integral in spatial dimension two is
$\int_0^t r\,\dd r/\sqrt{t^2-r^2}=t$, the mass correction is
$O(m^2t^3)$, and replacing a smooth spatial test function by its
value at zero incurs $O(t^2)$. This confirms the normalization
including the tip.

Moving the two centres within their support balls changes the
absolute temporal gap by at most $2a$ and the spatial gap by at
most $2a$. Hence the robust $5a$ margins ensure that \emph{every}
cross-support point pair is strictly timelike in the forward
direction, or every pair is spacelike. In the latter case $K=0$
exactly, by microcausality. On a robust timelike pair the
proper-time separation of any cross-support difference satisfies
$0<\tau=\sqrt{s}\le 2+2a\le5/2$; hence $0<m\tau\le5/8<1$.
The alternating series \eqref{eq:pc-bessel} has consecutive
absolute term ratio at most $1/[4(j+1)(j+2)]\le1/8$ on $[0,1]$.
Its first two terms give $7/16\le J_1(z)/z\le1/2$ there, with
the endpoint value $1/2$. Also $\cos z\ge1-z^2/2\ge1/2$.
Since the smears are nonnegative and integral one, no cancellation
is possible and
\begin{equation}
 -\frac{m^2}{8\pi}\le K_4\le-\frac{7m^2}{64\pi},
 \qquad K_3\ge\frac{1}{10\pi}.
 \label{eq:pc-tailbounds}
\end{equation}
The null term vanishes identically for a strict timelike pair.
The possible increase of the $D=3$ tail towards the cone does not
weaken this least-signal guarantee.

At zero mass in four spacetime dimensions the sine commutator is
supported only on the positive and negative null cones, including
their tip. Let $O_1,O_2$ be two open regions such that every
cross-region point pair is strictly timelike separated. Every pair
of compactly supported real test functions respectively in these
regions has vanishing commutator symplectic form, since its
difference support misses the null cones. Thus all corresponding
Weyl generators commute across the two regions, as do the
represented norm-closed local algebras and their von Neumann
closures (commutants are weakly closed). This includes the bounded
spectral projections of affiliated local fields. For a receiver
effect $F$ and any source operation with local Kraus operators
$K_j$ and $\sum_j K_j^\dagger K_j=I$ strongly, the unconditioned
effect is $\sum_j K_j^\dagger F K_j=F$. Unitaries are the special
case of a single such operator. No information about the fresh
private bit reaches the other strictly timelike region by these
unconditioned local operations; selective correlations are
different. In particular the specified massless quadrature law
is exactly the same as the zero-signal spacelike law, at every
trial count. This is the known strong Huygens property
\cite[Sec.~II]{jonsson-huygens}; it is not a claim that vacuum
correlations vanish, that regions containing null-related pairs
commute, or that interacting or curved fields have the same
property. In three spacetime dimensions \eqref{eq:pc-g3} retains
a massless interior tail and the mass-shell norms are infrared
regular as above.

\subsection{Signed tests and the matched hard-budget converse}
\label{subsec:pc-trials}

Define $L_4=m^2$, $L_3=1$, $k_4=7/(64\pi)$, $k_3=1/(10\pi)$
and, at the cap-saturating amplitude, put
\begin{equation}
 R_D=\frac{u|K|}{\sqrt{V_D}},\qquad
 r_D=\frac{k_D}{\sqrt{A_+ V_+}}\sqrt E\,a^{d-1/2}L_D.
 \label{eq:pc-r}
\end{equation}
The constants $A_+,V_+$ are those in the particular dimension.
By \eqref{eq:pc-shellscales} and \eqref{eq:pc-tailbounds},
$R_D\ge r_D$ at every robust timelike pair and $R_D=0$ at every
robust spacelike active pair. Choose $a$ small enough uniformly
under $E\le E_{\max}$, $m\le1/4$ that $0<r_D\le1$.
The squared least-signal scale is
$E a^{2d-1}L_D^2$.

First, in the matched Gaussian experiment
$Z_i=B_iY_i/\sqrt{V_D}$ are iid unit-variance Gaussians with
mean $uK/\sqrt{V_D}$. Report the scheduled directed relation iff
$|\overline Z|\ge r_D/2$, and otherwise incomparable. Both robust
errors are at most $2\exp(-Nr_D^2/8)$ by the Gaussian tail bound.
Thus $\lceil8r_D^{-2}\log(2/\alpha)\rceil$ trials suffice.
For a non-Gaussian arbitrary private no-message null the same
Gaussian argument is not justified.

Instead use the bounded statistic
$X_i=B_i\operatorname{sgn}(Y_i)\in\{-1,1\}$, taking
$\operatorname{sgn}(0)=1$. Under the private no-message null,
Lemma~\ref{lem:null} gives receiver-marginal equality for both
sign choices, even with initial correlations and arbitrary
unconditioned trace-preserving source maps. For a conditional
version let $\mathcal H_{i-1}$ contain previous records and the
public settings and condition on it. Require the fresh bit to be
fair and independent of the complete prechoice state given that
history, with equal conditional receiver laws for its two choices.
Writing
$q_i=\Pr(Y_i\ge0\mid B_i=1,\mathcal H_{i-1})
     =\Pr(Y_i\ge0\mid B_i=-1,\mathcal H_{i-1})$ yields
\[
 \Pr(X_i=1\mid\mathcal H_{i-1})
   =\tfrac12 q_i+\tfrac12(1-q_i)=\tfrac12.
\]
Thus the conditional exponential moment is
$\cosh t\le\exp(t^2/2)$; iterating proves the fair-sign tail
bound with arbitrary history-dependent conditional receiver
kernels. Marginal bit fairness alone would not suffice in
correlated trials; the stipulated iid fresh trials or conditional
freshness/no-message independence are important.

In the genuine Gaussian field the mean of $X_i$ is
$2\Phi(uK/\sqrt{V_D})-1$, where $\Phi,\varphi$ are the standard normal
distribution and density. Its magnitude is at least
$b_D=2\varphi(1)r_D$ on robust timelike pairs, by integrating
$\varphi$ on $[0,r_D]$. The null mean is zero. The rule
$|\overline X|\ge b_D/2$ reports the earlier label as preceding
the later one, and otherwise reports incomparable. Hoeffding
for a range of length two (or the conditional exponential
bound under the null) gives both errors at most
$2\exp(-Nb_D^2/8)$. A sufficient integer budget is therefore
\begin{equation}
 N_D^{\rm sign}
 =\left\lceil\frac{8}{(2\varphi(1)r_D)^2}
                     \log\frac{2}{\alpha}\right\rceil .
 \label{eq:pc-signN}
\end{equation}
The guard uses no trial. This signed test is a test of private
influence against the no-message null independent of the
comparator's variance. Classification of spacelike chronology
additionally relies on the calibrated physical timelike lower
bound; an unrestricted no-influence inference is not justified
by a nonsignificant result.

For the converse take the actual fixed-separation timelike
centres $(-1/4,0),(1/4,0)$ in either dimension. They are robust,
and for all cross-support displacements
$\tau^2\ge(1/2-2a)^2-(2a)^2=1/4-2a\ge3/16$.
In particular $|K_3|\le2/\pi$, and $|K_4|\le m^2/(8\pi)$
by \eqref{eq:pc-tailbounds}. A genuine robust spacelike
zero-signal alternative has the same centre times and spatial
centres $-2e_1/5,+2e_1/5$, where $e_1$ is a unit coordinate
vector. Both centres are in the diamond and the spacelike
margin is $3/10>5a$. The temporal schedule, labels, template
calibration and detector variance are identical in the two
alternatives. Spatial geometry is not given as part of the
testing record.

Write $U_3=2/\pi$, $U_4=1/(8\pi)$, so on the timelike fixed
pair $|K|\le U_D L_D$. Conditional on a given history and an
admissible chosen amplitude $u$, the actual sign has the same
law in both alternatives and the quadratures in
\eqref{eq:pc-gaussian} are equal-variance Gaussians with means
$buK$ and zero. Their joint one-trial KL divergence in the
timelike-to-spacelike direction is exactly $u^2K^2/(2V_D)$.
Using the necessary per-trial constraint $u^2\le E/A_D$ gives
\begin{equation}
 D_{\rm KL}(P_1(B,Y\mid\mathcal H)\Vert P_0(B,Y\mid\mathcal H))
 \le \frac{U_D^2}{2A_- V_-} E a^{2d-1}L_D^2 .
 \label{eq:pc-kl}
\end{equation}
The bound is pointwise in the allowed history and amplitude.
For arbitrary randomized adaptive policies include their common
independent seed or condition on their common action kernels at
matching histories. The action kernel contributes zero KL there.
Pad a pathwise stopped transcript of maximum $N$ shots with
common dummy symbols; padded coordinates contribute zero.
The chain rule consequently bounds the full transcript KL by
$N$ times the right-hand side of \eqref{eq:pc-kl}. Postprocessing
and randomized decisions cannot increase it. A past readout is
not a readout of a future source's final displaced state.
No variation of the prescribed templates, additional source
pulses per trial, additional detector sites or joint quantum
measurements is admitted.

For any two errors at most $\alpha\le1/4$, binary data processing
for the timelike declaration gives a lower divergence
\[
 (1-2\alpha)\log\frac{1-\alpha}{\alpha}
    \ge\tfrac14\log(1/\alpha),
\]
since $1-2\alpha\ge1/2$ and $1-\alpha\ge\sqrt{\alpha}$.
Combining with \eqref{eq:pc-kl} gives the matching hard lower
order $(E a^{2d-1}L_D^2)^{-1}\log(1/\alpha)$, and
\eqref{eq:pc-signN} gives its upper order, uniformly in the
claimed regime. This proves Theorem~\ref{thm:physical-chronology}.
The lower bound is Gaussian-matched within the fixed physical
class, not a lower bound for arbitrary receivers or
unrestricted quantum resources.

\subsection{Transfer to the balanced group dimension certificate}
\label{subsec:pc-transfer}

Under the two flat hypotheses of Section~\ref{sec:continuum},
sample $n$ iid centres of unknown density $f_D$ relative to
$\mu_D$, now with the additional upper bound
$0<\lambda\le f_D\le\Lambda$ almost everywhere,
$0<\lambda\le1\le\Lambda<\infty$. With these centre samples, use
fresh independent pair experiments at the labeled centres;
there is no simultaneous many-pulse experiment or joint
measurement on one common vacuum state. The output is one
three-symbol report per unordered pair. Write
\[
 J=\binom n2,\qquad
 Q_n=\frac1J\sum_{i<j}
  \boldsymbol 1\left\{\big||t_i-t_j|-\norm{\mathbf x_i-\mathbf x_j}\big|
                                  \le5a\right\}.
\]
Here $Q_n$ is for analysis only. No geometric classification of
the uncertain band is part of the observation.

\begin{lemma}[Uniform null-band fraction]\label{lem:pc-band}
For these samples $q=\mathbb E Q_n$ satisfies
\begin{equation}
 q\le\min(1,10D\Lambda a)\le\min(1,40\Lambda^2a).
 \label{eq:pc-band}
\end{equation}
For $k=\lfloor n/2\rfloor$ and $q<\delta<1$,
\begin{equation}
 \Pr(Q_n>\delta)\le \exp[-k\,d_{\rm Bern}(\delta\Vert q)]
                 \le\exp[-2k(\delta-q)^2],
 \label{eq:pc-bandtail}
\end{equation}
where $d_{\rm Bern}$ is binary relative entropy (the zero-$q$
case has zero tail). Also $\Pr(Q_n>\delta)\le q/\delta$.
\end{lemma}
\begin{proof}
Let $v_d$ be the volume of the unit spatial ball. The diamond has
proper volume $\int_{-1}^1 v_d(1-|t|)^d\dd t=2v_d/D$.
Given a fixed first event and the second spatial position, the
second times in the band lie in two intervals of total length
at most $20a$, even when they overlap or are truncated by the
diamond. The second spatial position ranges over a subset of
the unit ball. Normalizing by diamond volume bounds the
uniform conditional band measure by $10Da$. Multiplication by
the upper density and averaging the normalized first law gives
\eqref{eq:pc-band}; the requested quadratic cap follows already
from the stronger linear bound.

For each permutation $\pi$ pair its first $2k$ labels
consecutively. The corresponding mean of $k$ indicators,
$Q_\pi$, satisfies $\mathbb E_\pi Q_\pi=Q_n$ for every realized
sample, since every unordered edge has inclusion probability
$k/J$, including when $n$ is odd. By Jensen and independence
of disjoint pairs of iid events,
\[
 \mathbb E e^{t k Q_n}
 \le\mathbb E_\pi\mathbb E e^{t k Q_\pi}
 =(1-q+qe^t)^k\quad(t>0).
\]
Optimizing $t$ gives the binary relative-entropy bound; the
Hoeffding bound also follows from the bounded independent
matching indicators. Markov gives the final statement. No
independence assumption on the $J$ overlapping pairs is used.
\end{proof}

\begin{theorem}[Sufficient physical-to-order transfer]
\label{thm:pc-transfer}
Let $\mu_0=3/2^{27}$, $p=\lambda\mu_0$,
$\delta=p^2/8$, as in Theorem~\ref{thm:causal-order}.
Given $0<\epsilon\le1/4$, choose positive
$\epsilon_{\rm geom},\epsilon_{\rm pair},\epsilon_{\rm occ}$
with sum at most $\epsilon$. It suffices to take
\begin{equation}
 \begin{gathered}
 n\ge\max\left(30,\left\lceil\frac8p
                       \log\frac{15}{\epsilon_{\rm occ}}\right\rceil\right),
 \qquad
 0<a\le\min\left(\frac1{32},
           \frac{\epsilon_{\rm geom}p^2}{320\Lambda^2}\right),
 \end{gathered}
 \label{eq:pc-transferchoice}
\end{equation}
with the smallness cutoff of Theorem~\ref{thm:physical-chronology}
in both dimensions. For a known common positive mass and both
predeclared physical calibrations, set
$r_{\min}=\min(r_3,r_4)>0$, $b_{\min}=2\varphi(1)r_{\min}$,
\begin{equation}
 N_{\max}=\left\lceil8b_{\min}^{-2}
                    \log(2J/\epsilon_{\rm pair})\right\rceil.
 \label{eq:pc-commonN}
\end{equation}
The common signed test with threshold $b_{\min}/2$ and budget
$N_{\max}$ on every nonguarded pair, followed by the unchanged
group cost \eqref{eq:blowup}, has maximal dimension error at
most $\epsilon$ and hard total trial count at most $JN_{\max}$.
Only raw three-symbol pair reports are used by the group
classifier, without a transitive closure or order repair.
This is a sufficient budget, not a total-pair optimum.
\end{theorem}
\begin{proof}
With \eqref{eq:pc-transferchoice},
\eqref{eq:pc-band} gives $q\le\epsilon_{\rm geom}\delta$ since
$40/320=1/8$. Thus the geometric bad event $Q_n>\delta$ has
probability at most $\epsilon_{\rm geom}$ by Markov.
Alternatively \eqref{eq:pc-bandtail} justifies taking
$40\Lambda^2a\le\delta/2$ if
$k d_{\rm Bern}(\delta\Vert\delta/2)\ge\log(1/\epsilon_{\rm geom})$.

The per-pair error allocation is $\alpha=\epsilon_{\rm pair}/J$.
At every robust nonguarded pair the common test based on
\eqref{eq:pc-commonN} has both required errors at most $\alpha$:
its signed mean has magnitude at least $b_{\min}$ in the
timelike case, and zero in the spacelike case. Each source
locally sets $u=\sqrt{E/A_D}$ using its independently calibrated
energy coefficient in the actual physical model. Thus the same
energy cap is imposed in both worlds, not an identical
uncalibrated numerical source amplitude. Neither this coefficient
nor the detector's variance is reported to the group estimator;
even the sign threshold and count are the same in both worlds.
There is no direct report encoding of the dimension. Known
positive common mass, or a certified strictly positive common
lower bound, is required for such a finite common budget: no
budget can be uniform over uncalibrated masses arbitrarily close
to zero in $D=4$. The pair rule does not know whether a pair
lies in the null band. All time-guarded robust pairs are
spacelike and correctly reported.

Conditional on the sampled centres the robust-pair guarantees
are uniform; a union bound over at most $J$ tests bounds the
probability of any robust-pair error by $\epsilon_{\rm pair}$.
On the good geometric and pair-testing events the entire report
differs from the true pair relation at at most $\delta J$
entries, even if every near-null report is wrong. This bound is
on \emph{final unordered entries}, not on relations after a
closure operation.

For clarity, reconstruct the deterministic group stability
argument of Section~\ref{sec:continuum}. The 15 roles of $P$
are the vertex--edge incidence order of $K_5$, with 20 directed
comparisons and 85 incomparable pairs. There is no induced
realization in a clean $D=3$ sample: shifting times to positive
radii gives a planar disk-containment representation, which
would contradict the incidence-order planarity theorem
\cite{circle-scheinerman}. Null ties occur with probability
zero by absolute continuity. In $D=4$ the actual disjoint
Cartesian cubes of coordinate halfwidth $1/128$ in
Section~\ref{sec:continuum} realize this incidence order with
squared strict timelike and spacelike margins $5/2048$ and
$5/256$ respectively; each has normalized mass at least
$\mu_0$ and sampling probability at least $p$.

Use group size $h=\lceil np/2\rceil$ (denoted $m$ in
\eqref{eq:blowup}), and minimize that same sum of mismatch
fractions over all 15 disjoint groups of size $h$:
\[
 M(S;R)=\sum_{i<j}\frac1{h^2}\sum_{u\in S_i,\,v\in S_j}
                \boldsymbol 1\{R(u,v)\ne P(i,j)\}.
\]
Uniformly and independently choosing one label per group in
a clean $D=3$ sample must produce at least one mismatch, so
averaging the count gives $M(S;R_{\rm true})\ge1$ for every
grouping simultaneously. In $D=4$ each cube's marginal
occupancy is binomial with mean at least $np$; the probability
it has fewer than $h$ labels is at most $\exp(-np/8)$, since
the integer event is exactly occupancy less than $np/2$.
Thus, except with probability $15e^{-np/8}\le\epsilon_{\rm occ}$,
there is a grouping from the 15 cubes with zero clean cost.
Cube membership is only an existence witness and is not
revealed to the estimator.

Every edited unordered pair belongs to at most one cross-group
cell, changing that grouping's cost by at most $1/h^2$. Hence
for arbitrary three-symbol reports, not necessarily valid
partial orders,
\[
 |M(S;R_{\rm obs})-M(S;R_{\rm true})|
       \le \delta J/h^2\le 2\delta/p^2=1/4 .
\]
This is a pathwise bound uniform in the data-dependent grouping;
the cost remains perfectly well defined on raw comparison
reports. The null minimum stays at least $3/4$ and in the
positive world the witness minimum is at most $1/4$ on the
occupancy event. Choose $D=4$ iff the minimum is below $1/2$,
with an empty choice of groups assigned infinite cost. Combining
the good events gives
\[
 \Pr_3(\widehat D=4)\le\epsilon_{\rm geom}+\epsilon_{\rm pair},
 \qquad
 \Pr_4(\widehat D=3)\le\epsilon_{\rm geom}+\epsilon_{\rm pair}
                                  +\epsilon_{\rm occ}.
\]
The product trial budget follows by counting at most
$N_{\max}$ trials per unordered pair. There is no assumed
ability to identify the uncertain pairs, and neither
independence of geometric comparisons nor a transitive closure
was used.
\end{proof}

The explicit sufficient constants in this transfer inherit the
very small witness-box probabilities of
Theorem~\ref{thm:causal-order}. Its density-floor-only
impossibility and event-count lower bound used concentrating
sampling laws and need not hold under a fixed upper density cap.
Neither the transfer nor Theorem~\ref{thm:physical-chronology}
asserts a universal detector, an optimal total trial budget,
unknown-calibration identifiability, or apparatus feasibility.
The two flat field models, known mass, source energy
calibration, temporal scheduling, fixed local quadrature
measurement and fresh vacuum trials are distinct physical
hypotheses from the earlier graph and curvature-sign contracts.
This supplies a sufficient intervention-to-order interface for
the flat-dimension test, not a derivation of geometry from the
graph or a reconstruction of arbitrary metrics or gravity.

\paragraph{Checks.}
The standard-library diagnostic \texttt{checks/check\_qcsr12.py}
checks the mass-shell powers, Bessel coefficient and cone
boundary identities, fixed hard-pair margins, shell constants,
and group-budget arithmetic. The independent mathematical audit
also reconstructed the full dimensional-descent normalization
and all 105 rational box signs; it reran the original diagnostic.
These checks support the algebra, while the proofs above
establish the continuous and statistical quantifiers.

\section{Two interior field-tail responses with metric-dependent calibration}
\label{sec:curvature-tail}

Section~\ref{sec:curvature-sign} concerns the curvature sign of an
equal-volume conformal pair under an order-sampling contract.
Section~\ref{sec:physical-chronology} supplies flat-spacetime
chronology reports under a different, energy-calibrated free-field
contract. Here we consider a third, more restricted interface: two
signed, strictly timelike scalar-field response coefficients for the
actual conformal pair, with an independently unknown constant mass
squared in each world. Curvature-induced violations of the strong
Huygens principle and state-independent timelike commutator responses
are established physical phenomena
\cite{jonsson-huygens,blasco-huygens,jonsson-blackhole}. Our question is
the sharp separation of two specified sets of scalar responses in the
presence of the mass nuisance, not the existence of timelike tails.

\subsection{Physical field and the trusted rescaling contract}
\label{subsec:ct-contract}

Retain the coordinates, signature and metric of
Section~\ref{sec:curvature-sign}:
\[
\begin{gathered}
 \Omega_4=\{(t,x):|t|+|x|<1\},\quad h(t)=t^2-a_0,\quad a_0=1/15,\\
 w_\sigma=1+\sigma s h,\quad \omega_\sigma=w_\sigma^{1/4},\quad
 g_\sigma=\omega_\sigma^2\eta,\\
 \sigma=\pm1,\quad 0<s\le1/4 .
\end{gathered}
\]
The symbol \(\omega_\sigma\) here is the conformal factor, not the flat
mode frequency in Section~\ref{sec:physical-chronology}.
The chronology agrees in both worlds, the volume factor is
\(\omega_\sigma^4=w_\sigma\), and the normalized flat second moment of
\(t\) is \(1/15\), so the two total proper volumes are \(2\pi/3\).
With the same curvature convention,
\[
 R_\sigma=6\omega_\sigma^{-3}\omega_\sigma''
 =3\sigma s w_\sigma^{-5/2}
       (1-\sigma s/15-\sigma st^2/2).
\]
The bracket is at least \(103/120\) for \(\sigma=+\) and one for
\(\sigma=-\), and \(w_\sigma\) is positive and uniformly bounded. Thus
\(\operatorname{sgn}R_\sigma=\sigma\) throughout the diamond. The
order-only sampling alias of Theorem~\ref{thm:curvature-sign} remains
unchanged.

Let \(\phi\) be a real, free, minimally coupled scalar field satisfying
\((\Box_{g_\sigma}-\mu)\phi=0\). In this section \(\mu\) denotes the
constant physical mass squared, not the normalized flat sampling
measure of Section~\ref{sec:curvature-sign}. Fix a known finite positive
cap \(\mu_0\), with \(0\le\mu\le\mu_0\); the two worlds may have
different values \(\mu_+,\mu_-\). At fixed \(s\) the calibrated field
is \(\chi=\omega_\sigma\phi\). The action and equation, writing
\(\omega=\omega_\sigma\), are
\[
 \begin{split}
 S[\phi]&=\frac12\int
  \{\omega^2[(\partial_t\phi)^2-|\nabla\phi|^2]
       -\mu\omega^4\phi^2\}\,\dd^4z,\\
 (\partial_t^2+2\omega'/\omega\,\partial_t
       -\Delta_x+\mu\omega^2)\phi&=0.
 \end{split}
\]
Substituting \(\chi=\omega\phi\) cancels the first time derivative.
The equation becomes \(P_{V_{\sigma,\mu}}\chi=0\), where
\begin{equation}
 \begin{split}
 P_V&=\partial_t^2-\Delta_x+V,\\
 V_{\sigma,\mu}(t)
 &=\mu\omega_\sigma^2-\omega_\sigma''/\omega_\sigma\\
 &=\mu\sqrt{w_\sigma}-\frac{\sigma s}{2w_\sigma}
                    +\frac{3s^2t^2}{4w_\sigma^2}.
 \end{split}
 \label{eq:ct-potential}
\end{equation}
In particular \(V=\omega_\sigma^2(\mu-R_\sigma/6)\): the curvature
term has a minus sign for minimal coupling. A negative effective
\(V\) is legal on the finite time interval and is not a negative
physical mass squared.

The canonical momentum of \(\phi\) is
\(\pi_\phi=\omega_\sigma^2\partial_t\phi\).
The equal-time relations
\([\phi(t,x),\pi_\phi(t,y)]=i\delta^3(x-y)I\) and
\([\phi(t,x),\phi(t,y)]=0\) give
\[
 [\chi(t,x),\partial_t\chi(t,y)]=i\delta^3(x-y)I,\qquad
 [\chi(t,x),\chi(t,y)]=0.
\]
For an earlier point \(x\) and a later point \(y\), the field equation
in \(y\) and these initial data give
\([\chi(x),\chi(y)]=iG_V(y,x)I\), where \(G_V\) is the retarded
fundamental solution of \(P_V\) with unit delta initial velocity.
This is the earlier-to-later sign convention of
Section~\ref{sec:physical-chronology}. We use the retarded kernel on
the causal convex interior, or equivalently the restriction of a
smooth globally hyperbolic conformal extension agreeing on the
causal hulls of the probes. There is no timelike reflecting boundary,
and the kernel between the probes is independent of the extension.

For a real coordinate test \(f\), the actual covariant smearing
that implements the rescaled field is
\begin{equation}
 \chi(f)=\int \chi(z) f(z)\,\dd^4z
 =\int\phi(z)\,\omega_\sigma(z)^{-3}f(z)\,\dd\mathrm{vol}_{g_\sigma}(z)
 =\phi(\omega_\sigma^{-3}f).
 \label{eq:ct-smearing}
\end{equation}
The equality uses the four-volume factor \(\omega_\sigma^4\).
This weighting is required pointwise at both source and detector;
it is not a multiplication of the resulting scalar by a single
central value.

\emph{Essential calibration restriction.}
The conformal coordinate schedule and the local weighting
in~\eqref{eq:ct-smearing} are supplied by a separately trusted,
exact, metric-dependent calibration. The common test functions are
common in the \(\chi\) variables; the physical covariant smear
weights are not the same in the two worlds. Access to the calibration
itself can disclose the sign: at any known point with \(h(t)\ne0\),
\(\omega_\sigma(t)^4-1=\sigma s h(t)\).
The inference record stipulated below contains only two signed
response coefficients, not the calibration metadata.
The result is therefore conditional scalar-response separation with
a sign-sensitive interface, \emph{not} noncircular discrimination of
an unknown geometry without that interface. We do not show how to
obtain such calibration independently of the metric.

For a time-ordered pair of tests \(f,g\), one ideal operational
interpretation of the coefficient \(K\), defined by
\([\chi(f),\chi(g)]=iKI\), is a fresh fair private sign \(B=\pm1\)
independent of the prechoice state and a Weyl source
\(W=\exp(iBu\chi(f))\), with fixed known \(u>0\), followed by a
spectral quadrature of \(\chi(g)\). The bounded Weyl relation
\[
 W^\dagger e^{iv\chi(g)}W=e^{ivBuK}e^{iv\chi(g)}
\]
gives a shift \(BuK\) of the spectral law. For a common prechoice
state in a regular representation with finite first detector
moment, the difference of the two conditional means divided by
\(2u\) is \(K\). This commutator coefficient is state independent.
We specify access to the coefficient (with deterministic absolute
precision below), not a finite-shot implementation or its variance.
No global time-dependent energy, fresh stationary vacuum,
noise calibration, or trial-cost assertion is used.

\subsection{Two fixed interior measurements and theorem}

For the given cap let
\[
 M=2(\mu_0+1),\qquad
 \ell=\min\{1/32,\ 1/(16\sqrt M)\},\quad D_*=2\ell,\qquad
 c_1=1/4,\quad c_2=1/2 .
\]
Here \(\ell\) is a length and \(D_*\) a duration bound, not the
spacetime dimension. Let \(b_0\) be the real nonnegative radial smooth
test on \(\mathbb R^4\) proportional to
\(\exp[-1/(1-|z|^2)]\) for \(|z|<1\), and zero otherwise,
normalized to integral one in the Euclidean coordinates. Put
\(b(z)=(8/\ell)^4 b_0(8z/\ell)\).
For \(j=1,2\) use
\begin{equation}
 f_j(t,x)=b(t-c_j+\ell/2,x),\qquad
 g_j(t,x)=b(t-c_j-\ell/2,x).
 \label{eq:ct-templates}
\end{equation}
These fixed positive templates are even about their own centre
times, and the early/late pair is jointly translated in time from
one reading to the other. For either pair, temporal separations between
arbitrary support points lie in \([3\ell/4,5\ell/4]\), and their
spatial separation is at most \(\ell/4\). All endpoint pairs are
strictly future timelike with squared conformal separation at least
\(\ell^2/2\). Both supports and their causal hull are in the small
causally convex diamond \(|t-c_j|+|x|<\ell\) inside \(\Omega_4\):
for either support the left side is at most \(3\ell/4\).
Neither the separation nor the support radius tends to zero with
\(s\). The two reported signed numbers are
\begin{equation}
 K_{\sigma,j}(s,\mu)=K_j(V_{\sigma,\mu}),\qquad
 K_j(V)=\iint g_j(y)G_V(y,x)f_j(x)\,\dd^4x\,\dd^4y.
 \label{eq:ct-observations}
\end{equation}
All direct-null contributions are absent; the measurements are
strictly interior retarded responses of the physical calibrated
smears, not evaluations of the effective potential.

\begin{theorem}[Conditional two-response separation of the fixed
conformal pair]\label{thm:curvature-tail}
Assume the exact sign-sensitive coordinate and rescaled-field
calibration~\eqref{eq:ct-smearing}, with only the two scalar
responses~\eqref{eq:ct-observations} reported. For fixed
\(0<\mu_0<\infty\), define at fixed known \(s\)
\begin{equation}
 d(s)=\min_{0\le\mu_+,\mu_-\le\mu_0}
   \max_{j=1,2}|K_{+,j}(s,\mu_+)-K_{-,j}(s,\mu_-)|.
 \label{eq:ct-distance}
\end{equation}
This minimum is attained, and uniformly over all legal masses,
\begin{equation}
 d(s)\ge\frac{s^2}{1920\pi},\qquad 0<s\le1/8192.
 \label{eq:ct-uniform-lower}
\end{equation}
As \(s\downarrow0\) with the cap and templates fixed,
\begin{equation}
 d(s)=\frac{3}{512\pi}s^2+O(s^3).
 \label{eq:ct-sharp}
\end{equation}
Each reading separately has an exact opposite-sign alias with
\(\mu_-=0\) and a legal \(\mu_+=s+O(s^2)>0\), for all sufficiently
small positive \(s\). The two readings together have none in the
range~\eqref{eq:ct-uniform-lower}. For deterministic componentwise
absolute response error at most \(\varepsilon\), the sign is
uniformly decidable when \(2\varepsilon<d(s)\); if
\(2\varepsilon\ge d(s)\), exact worst-case identification is
impossible. The positive fixed cap is essential to the matching
upper construction; for the degenerate prior \(\mu_0=0\) the
distance is \(s/(8\pi)+O(s^2)\).

These are response-precision statements within the stipulated
sign-sensitive calibration, not an unknown-geometry
discrimination theorem without that calibration, nor a curvature
reconstruction, detector-resource, curved chronology-acquisition
or general apparatus result.
\end{theorem}

\subsection{Exact retarded Volterra comparison}
\label{subsec:ct-volterra}

We first establish a comparison of the actual Green functionals
which remains valid when the two potentials nearly coincide.
Write \(T=t_y-t_x\), \(r=|y-x|\), \(z=T^2-r^2\).
The flat wave kernel, in the convention of
\eqref{eq:pc-g4}, is the retarded positive measure
\[
 G_0(T,r)=\frac{\theta(T)\delta(z)}{2\pi}
         =\frac{\delta(T-r)}{4\pi r}.
\]
Its spatial pairing at positive \(T\) is \(T\) times the average
of the test on the sphere of radius \(T\); its zero displacement and
delta initial velocity therefore include the correct source
normalization at the tip.

For \(n\ge1\) its retarded spacetime convolution powers are
\begin{equation}
 G_0^{*(n+1)}(T,r)
 =\frac{\theta(T)\theta(z)z^{n-1}}
          {2^{2n+1}\pi(n-1)!\,n!}.
 \label{eq:ct-convolution}
\end{equation}
For the first convolution, \((\partial_T^2-\Delta)\theta(z)
=4z\delta'(z)+8\delta(z)=4\delta(z)\) away from \(T=0\).
Hence \(\theta(T)\theta(z)/(8\pi)\) solves the retarded equation
with source \(G_0\). Its spatial test pairing near \(T=0^+\) is
\(O(T^3)\) and its first derivative \(O(T^2)\); it adds no origin
delta or initial data. Retarded uniqueness proves the first
identity as a distribution including the cone. For \(n\ge2\),
\((\partial_T^2-\Delta)\theta(z)z^{n-1}
=4(n-1)n\,\theta(z)z^{n-2}\) on \(T>0\); possible boundary terms
vanish using \(z\delta(z)=0\). The spatial pairing near the origin
is \(O(T^{2n+1})\), with derivative \(O(T^{2n})\).
Thus the constants follow by division by \(4(n-1)n\) at each
step, with zero extra initial data. This also matches the
constant-mass Bessel expansion~\eqref{eq:pc-bessel}.
For an independent normalization check the spatial integral of
\eqref{eq:ct-convolution} equals \(T^{2n+1}/(2n+1)!\) for \(T>0\).
The convolution uses locally finite positive measures, not
products of unregularized coincident cone distributions.

For a list of time profiles \(H_1,\ldots,H_n\), denote the
smeared ordered kernel \(G_0 H_1 G_0\cdots H_n G_0\) by
\(A_{j,n}(H_1,\ldots,H_n)\), inserting the \(H_i\) as
multipliers. All intermediate points are in the causal hull of
the endpoints. By positivity, the bound on duration \(D_*\), and
unit-integral nonnegative endpoints,
\begin{equation}
 |A_{j,n}(H_1,\ldots,H_n)|
 \le\frac{D_*^{2n-2}}{2^{2n+1}\pi(n-1)!\,n!}
     \prod_{i=1}^n\norm{H_i}_\infty .
 \label{eq:ct-chainbound}
\end{equation}
Sup norms may be taken on the hull time interval. These are
ordered retarded convolutions of the measures with smooth
multipliers and compact endpoint smears. For a bounded smooth
\(V\), the Volterra expansion is
\[
 G_V=G_0+\sum_{n\ge1}(-1)^nG_0(VG_0)^n .
\]
The local tail terms are dominated in absolute value by
\eqref{eq:ct-convolution} times \(\norm V_\infty^n\), so the
series converges locally as distributions and absolutely after
smearing. Acting by \(P_V\) telescopes consecutive terms to the
identity; retarded uniqueness identifies the sum with the true
kernel. No positivity assumption on \(V\) is needed.
In~\eqref{eq:ct-observations} the zeroth term is zero. The remaining
series is normally convergent on bounded profile balls, as are
the first and second derivative series (one or two selected
multiplier positions). In particular it defines a Fr\'echet
differentiable functional with a quadratic local remainder and
analytic dependence along the analytic parameter slices in
\eqref{eq:ct-potential}.

The one-insertion term defines a probability measure on the
insertion time \(u\):
\begin{equation}
 L_j(H):=8\pi A_{j,1}(H)=\int H(u)\,\dd\rho_j(u),
 \qquad L_j(1)=1 .
 \label{eq:ct-sensitivity}
\end{equation}
Indeed \(G_0*G_0=1/(8\pi)\) for every endpoint pair in the
supports; \(\rho_j\) is the positive two-link measure pushed
forward to the intermediate time. Its support is in
\([c_j-\ell,c_j+\ell]\). Reflecting all times about \(c_j\) and
exchanging earlier and later endpoints preserves the two-link
measure and the identical reflected templates. Translation of
the whole chain converts the first measure into the second.
For one common centered second moment \(v_*\in[0,\ell^2]\),
\begin{equation}
 m_j:=L_j(t^2)=c_j^2+v_*,
 \quad m_2-m_1=3/16,\qquad 0\le m_j\le1 .
 \label{eq:ct-moments}
\end{equation}
Even without the reflection identity the time intervals imply
\(m_2-m_1\ge(15/32)^2-(9/32)^2=9/64\).
The sensitivity is an actual integrated linear response on
interior-smear data, not an additional null-front measurement.

For profiles \(U,V\) both bounded by \(M'\), telescope their
\(n\) multiplier insertions. For \(n\ge2\) there are \(n\) terms,
each with one \(V-U\) and \(n-1\) bounded factors.
Multiplying~\eqref{eq:ct-chainbound} by \(8\pi\) and summing gives
\begin{equation}
 \begin{split}
 &\left|-8\pi\{K_j(V)-K_j(U)\}-L_j(V-U)\right|\\
 &\hspace{12mm}\le e(M',D_*)\norm{V-U}_\infty,\\
 &e(M',D_*):=\sum_{k\ge1}
     \frac{(M'D_*^2/4)^k}{(k!)^2}
 \le \exp(M'D_*^2/4)-1 .
 \end{split}
 \label{eq:ct-difference}
\end{equation}
In particular \(DK_j(0)[H]=-L_j(H)/(8\pi)\).
Equivalently the profile derivative of the retarded inverse is
\(-G_VHG_V\), with the factors in retarded order.
Every higher term in~\eqref{eq:ct-difference} contains the
actual potential difference. This is stronger than separately
bounding the errors of two linearizations at a fixed background.

On \(|t|\le1\), \(s\le1/4\), we have \(|h|\le1\) and
\(3/4\le w_\sigma\le5/4\). Equation~\eqref{eq:ct-potential} gives
\(\norm{V_{\sigma,\mu}}_\infty
 \le\mu_0\sqrt{5/4}+1/6+1/12<M\).
By design \(MD_*^2/4=M\ell^2\le1/256\), so
\(e(M,D_*)\le1/255<1/128\).
The comparison applies to all allowed masses, including fixed
positive masses, not just an expansion about \(\mu=0\).

For example, at fixed \((s,\sigma)\), increasing the physical
mass squared from \(\mu\) to \(\mu'>\mu\) changes the potential
by exactly \((\mu'-\mu)\sqrt{w_\sigma}\).
Writing \(e=e(M,D_*)\), \eqref{eq:ct-difference} implies
\[
 \sqrt{3/4}-e\sqrt{5/4}
 \le -8\pi\frac{K_{\sigma,j}(s,\mu')-K_{\sigma,j}(s,\mu)}
                  {\mu'-\mu}
 \le (1+e)\sqrt{5/4}.
\]
The lower bound is positive. In the flat case the corresponding
bounds are \(1-e\) and \(1+e\). Thus this fixed short menu avoids
mass-response cancellation; we do not claim such monotonicity
for arbitrary support scales or unbounded masses.

\subsection{Uniform exclusion with the mass nuisance}

Use the mass sum and difference
\(S=\mu_++\mu_-\), \(\delta_m=\mu_+-\mu_-\), so
\(S\ge|\delta_m|\) by nonnegativity. Put
\[
 B_m=sS/2,\qquad A_m=\delta_m-s-a_0B_m,\qquad
 N=|A_m|+B_m .
\]
The exact potential difference decomposes as
\begin{equation}
 V_{+,\mu_+}-V_{-,\mu_-}=A_m+B_m t^2+E(t),\qquad B_m\ge0 .
 \label{eq:ct-potentialdiff}
\end{equation}
To bound the remainder uniformly,
\(|\sqrt{1+x}-1-x/2|\le x^2/4\) for \(|x|\le1/4\)
by the second derivative bound. Hence the combined mass
remainder is at most \(s^2 S/4\).
The geometric terms in~\eqref{eq:ct-potential} subtract exactly to
\[
 -\frac{s}{1-s^2h^2}
 -\frac{3s^3t^2h}{(1-s^2h^2)^2}.
\]
Their difference from \(-s\) is at most \(5s^3\) on
\(|t|\le1\), using \(16/15+3(16/15)^2<5\).
In particular
\begin{equation}
 \norm E_\infty\le (s/2)B_m+5s^3,\qquad
 N\ge s^2/4,\qquad \norm E_\infty\le21sN .
 \label{eq:ct-remainder}
\end{equation}
For the last two inequalities, if \(S\ge s/2\) then
\(B_m\ge s^2/4\), and \(5s^3\le20sB_m\).
Otherwise \(\delta_m\le S<s/2\) gives \(A_m\le-s/2\),
so \(N\ge s/2\) and \(5s^3\le10s^2N\).
The shared quadratic geometric term cancels, but the residual
\(t^2\) coefficient involves the \emph{sum} of the nonnegative
physical masses squared. Negative physical mass squared or
another functional nuisance could change the conclusion.

By~\eqref{eq:ct-difference}--\eqref{eq:ct-remainder}, the
two actual normalized response differences are
\begin{equation}
 \begin{split}
 Y_j&=-8\pi(K_{+,j}-K_{-,j})=A_m+B_m m_j+e_j,\\
 |e_j|&\le\norm E_\infty
         +e(M,D_*)\bigl(N+\norm E_\infty\bigr).
 \end{split}
 \label{eq:ct-linearcompare}
\end{equation}
Let \(L=\max_j|A_m+B_m m_j|\). The moment gap is at least
\(9/64\), so \(|B_m|\le2L/(9/64)\), \(|A_m|\le L+|B_m|\)
and \(N\le30L\). For \(0<s\le1/8192\),
\(\norm E_\infty\le N/256\). Inserting the prescribed small
duration bound yields
\[
 \max_j|e_j|\le[1/256+(1+1/256)/128]N<N/60.
\]
Consequently
\[
 \max_j|Y_j|\ge N/60\ge s^2/240,
\]
which proves~\eqref{eq:ct-uniform-lower}.
For either mass bounded positively below, \(B_m=\Omega(s)\)
regardless of constant matching. If \(S=o(s)\), the constant
residual is \(-s+o(s)\). Even if \(S\to0\) but \(S/s\to\infty\),
\(B_m/s^2\to\infty\). No assumption that the minimizing masses
are small was made to prove this uniform estimate, and the
full endpoint of the prior is included.

\subsection{Exact one-reading alias and sharp distance}

For fixed positive \(\mu_0\), the simple legal pair
\(\mu_-=0,\ \mu_+=s\) for sufficiently small positive \(s\) has
\(B_m=s^2/2\), \(A_m=-a_0s^2/2\).
The separate potentials are \(O(s)\), the difference is
\(O(s^2)\), and \(\norm E_\infty=O(s^3)\).
Using~\eqref{eq:ct-difference} with the actual \(O(s)\) bound
instead of the large cap gives
\(Y_j=(s^2/2)(m_j-a_0)+O(s^3)\).
This already gives an order-\(s^2\) upper bound on \(d(s)\).

An exact equality of one response, not merely leading-order
matching, is possible. Fix \(\mu_-=0\) and define
\[
 F_j(s,\mu)=K_{+,j}(s,\mu)-K_{-,j}(s,0).
\]
The actual analytic functional satisfies \(F_j(0,0)=0\),
\(\partial_\mu F_j(0,0)=-1/(8\pi)\),
\(\partial_s F_j(0,0)=1/(8\pi)\), from
\eqref{eq:ct-potential} and the first variation computed above.
The analytic implicit function theorem supplies an exact root
\(\mu_j(s)=s+O(s^2)\). The real continuation about \(s=\mu=0\)
is a mathematical device; the positive-\(s\) root is physical,
with \(0<\mu_j(s)<\mu_0\) for sufficiently small positive \(s\).
One may also see existence on the explicit range
\(0<s\le\min(1/8192,\mu_0/2)\):
at \(\mu_+=0\) equation~\eqref{eq:ct-linearcompare} has
\(A_m=-s,\ B_m=0,\ N=s\) and \(Y_j<0\).
At \(\mu_+=2s\) it has \(B_m=s^2,\ A_m=s-a_0s^2>0\);
\(A_m>N/60\) on this range, so \(Y_j>0\).
Continuity and the monotonic bound give a unique root between
these legal values. Near zero, the exact root equation with
\eqref{eq:ct-difference} using the \(O(s)\) actual potential bound
then yields
\begin{equation}
 \mu_j(s)=s-\tfrac12(m_j-a_0)s^2+O(s^3).
 \label{eq:ct-singlealias}
\end{equation}
At the other midpoint \(k\ne j\), the signed difference is
\[
 K_{+,k}(s,\mu_j(s))-K_{-,k}(s,0)
 =-\frac{m_k-m_j}{16\pi}s^2+O(s^3).
\]
This is nonzero for small positive \(s\). The exact alias is
for either single reading of the specified menu, not every
possible one-reading apparatus.

We now determine the sharp leading distance. For each \(s\),
continuity on the compact mass rectangle supplies an actual
minimizing pair for~\eqref{eq:ct-distance}. The elementary legal
upper pair and the uniform bound \(\max_j|Y_j|\ge N/60\)
force \(N=O(s^2)\) along every minimizing sequence as
\(s\downarrow0\). Hence
\[
 S=O(s),\qquad \delta_m=s+O(s^2),\qquad
 S\ge\delta_m\ge s-O(s^2),\qquad
 B_m\ge s^2/2-O(s^3).
\]
In particular the near-matching condition and smallness of both
masses are conclusions of the uniform bound, not imposed
in the lower argument. For these pairs both potentials are
\(O(s)\), \(\norm E_\infty=O(s^3)\), and the true difference
is \(O(s^2)\); the actual norm in~\eqref{eq:ct-difference}
now gives \(e_j=O(s^3)\) uniformly for the minimizing pairs.
Subtracting the two responses eliminates the constant term:
\[
 \max_j |Y_j|\ge\tfrac12|Y_2-Y_1|
 \ge\tfrac12 B_m(m_2-m_1)-O(s^3)
 \ge s^2(m_2-m_1)/4-O(s^3).
\]
Dividing by \(8\pi\) produces the required max-norm lower
coefficient. For a matching upper choose the single physical
pair for both readings
\[
 \mu_-=0,\qquad
 \mu_+=s+\left(\frac{a_0}{2}-\frac{m_1+m_2}{4}\right)s^2.
\]
It is legal on \(0<s\le\min(1/8192,\mu_0/2)\), since the
coefficient is between \(-1/2\) and \(a_0/2\) by the moment
bounds. At this pair \(B_m=s^2/2+O(s^3)\) and
\(A_m=-B_m(m_1+m_2)/2+O(s^3)\).
The actual norm estimate yields
\[
 \begin{split}
 Y_1&=-s^2(m_2-m_1)/4+O(s^3),\\
 Y_2&=\phantom{-}s^2(m_2-m_1)/4+O(s^3).
 \end{split}
\]
The same mass is used at both times within each world.
Thus \(d(s)=(m_2-m_1)s^2/(32\pi)+O(s^3)\), and
\eqref{eq:ct-moments} proves~\eqref{eq:ct-sharp}.
The factors are \(1/(8\pi)\) from the retarded normalization,
\(1/2\) from the least possible mass sum at near-matching,
\(1/2\) from balancing in the two-component max norm, and
\(3/16\) from translating the moment. We do not assert a formula
for the exact finite-\(s\) minimizing pair. All remainder
constants may depend on the fixed cap and templates.
For \(\mu_0=0\), the legal upper construction is unavailable:
\(\Delta V=-s+O(s^3)\) and both backgrounds are \(O(s)\), giving
\(Y_j=-s+O(s^2)\) and the claimed first-order distance.

Finally, the two compact model curves of scalar vectors at
fixed \(s\) are separated in max norm by \(d(s)\).
Their error neighborhoods of radius \(\varepsilon\) are disjoint
when \(2\varepsilon<d(s)\), so choosing the nearer curve gives
exact uniform decision. When \(2\varepsilon\ge d(s)\) the midpoint
of an attained minimizing pair is a common legal reported vector,
precluding guaranteed exact decision. This proves the stated
deterministic precision threshold, with critical scale
\(3s^2/(1024\pi)\). It does not constitute a trial count or
a precision bound under unknown calibration, random errors,
or unknown \(s\). This completes the proof of
Theorem~\ref{thm:curvature-tail}.

\paragraph{Scope and checks.}
Unlike the flat-field trial theorem, the two numbers here are
calibrated curved-field interior commutator coefficients; their
absolute precision is the only resource quantified. The result
does not repair the order-sampling alias, construct curved
chronology reports, or infer a metric from fields generally.
In particular, eliminating the sign-sensitive calibration
would require a different observation contract and proof;
nothing here establishes that independence. The diagnostic
scripts \texttt{checks/check\_qcsr13\_r01.py} and
\texttt{checks/check\_qcsr13\_r02.py} replay the original symbolic
and rational checks of the derivation and its independent audit:
effective-potential signs, geometric difference, convolution
coefficients and spatial normalization, moment gap, and inverse
bounds. The checks support, but do not replace, the continuous
retarded and uniform nuisance estimates.

\section{Unrescaled physical scalar tails with common coordinate densities}
\label{sec:physical-curvature-tail}

The calibrated response contract of Section~\ref{sec:curvature-tail}
requires pointwise metric-dependent rescaling of the physical field at
both source and readout. Here we retain the same conformal pair and
interior windows but change the observation contract: both endpoints
couple to the unrescaled physical scalar with externally supplied,
identical coordinate densities in the two hypotheses. No
metric-sign-sensitive field calibration is supplied. The common
coordinate addressing, time schedule and density convention remain
trusted external controls; they are not inferred from the geometry.
We impose a strictly positive lower mass-squared bound and allow an
unknown positive scalar gain common to the two readings in each
world, independently variable between worlds. The result is a
two-response discrimination theorem for this changed contract, not a
calibration-free version of Theorem~\ref{thm:curvature-tail} on its
original prior.

\subsection{Fixed geometry, physical source and readout}

Retain the signature $(-+++)$ and the coordinates of
Section~\ref{sec:curvature-sign}. In this section write
\[
 \begin{gathered}
 \Omega_4=\{(t,\mathbf x): |t|+|\mathbf x|<1\},\qquad
 a_0=1/15,\quad h(t)=t^2-a_0,\\
 r=\sigma s,\quad \sigma=\pm1,\quad 0<s\le1/4,
 \end{gathered}
\]
\[
 w_r=1+rh,\qquad \omega_r=w_r^{1/4},\qquad g_r=\omega_r^2\eta .
\]
Here $s$ is known, and the sign $\sigma$ is unknown. The
coordinate dimension, origin, units, time orientation, addresses
and scheduling refer to the same externally specified coordinates
in either world. The conformal pair has identical causal order and
total proper volume $2\pi/3$: indeed
$\dd\mathrm{vol}_{g_r}=w_r\dd^4z$ and the normalized flat second
moment of $t$ is $1/15$. In the curvature convention used above,
\[
 R_r=6\omega_r^{-3}\omega_r''
     =3r w_r^{-5/2}(1-r/15-rt^2/2).
\]
The last factor is at least $103/120$ for $r=s$ and at least one
for $r=-s$, so the scalar-curvature sign is exactly $\sigma$
throughout the diamond.

Let $\phi$ be a real, minimally coupled free scalar satisfying
$(\Box_{g_r}-\mu)\phi=0$, with unknown constant physical mass
squared $\mu$ in the fixed nondegenerate compact interval
\[
 I=[m,\mu_0],\qquad 0<m<\mu_0<\infty .
\]
Here $m$ is the lower bound on mass \emph{squared}, not the mass
variable of Section~\ref{sec:physical-chronology}. Each world has
one $\mu_\sigma\in I$ for both its readings. Its gain
$a_\sigma\in[a_{\min},a_{\max}]$, where
$0<a_{\min}\le a_{\max}<\infty$, is also common to both readings;
the two worlds may have different gains. A singleton interval
(e.g.\ known unit gain) is allowed. No additive offset or
window-dependent gain is included.

Suppress the subscript $r$ on $w,\omega$. The coordinate action
and canonical momentum are
\[
 S[\phi]=\tfrac12\int
 \{\omega^2[(\partial_t\phi)^2-|\nabla\phi|^2]
       -\mu\omega^4\phi^2\}\,\dd^4z,\qquad
 \pi_\phi=\omega^2\partial_t\phi .
\]
The primitive physical smear is the scalar paired with an external
coordinate density:
\begin{equation}
  \Phi(f)=\int\phi(z)f(z)\,\dd^4z .
  \label{eq:pct-smear}
\end{equation}
The same positive normalized density $f(z)\dd^4z$ is supplied
under either sign. A linear source term $Bu\Phi(f)$, with
$B=\pm1$ and $u>0$ known, sources the density-form equation
\[
 L_\phi\phi=Bu f,\qquad
 L_\phi=\partial_t(\omega^2\partial_t)-\omega^2\Delta_{\mathbf x}
              +\mu\omega^4 .
\]
Readout is of the physical $\Phi(g)$ with another such density.
For analysis only, put $\chi=\omega\phi$. Product differentiation
gives
\begin{equation}
 \begin{split}
 L_\phi p&=\omega P_V(\omega p),\qquad
 P_V=\partial_t^2-\Delta_{\mathbf x}+V,\\
 V=V_{r,\mu}(t)&=\mu\omega^2-\omega''/\omega
    =\mu\sqrt w-\frac{r}{2w}+\frac{3r^2t^2}{4w^2}
    =\omega^2(\mu-R_r/6).
 \end{split}
 \label{eq:pct-potential}
\end{equation}
In particular the curvature term has the minus sign for minimal
coupling. The source in the analysis variable solves
$P_V\chi=Bu f/\omega$, whereas the readback uses
$\phi=\chi/\omega$. These two endpoint factors follow from the
physical action; they are not inserted by a calibration operation.

The equal-time canonical relations
$[\phi(t,\mathbf x),\pi_\phi(t,\mathbf y)]
 =i\delta^3(\mathbf x-\mathbf y)I_{\rm op}$,
$[\phi(t,\mathbf x),\phi(t,\mathbf y)]=0$ imply
\[
 [\chi(t,\mathbf x),\partial_t\chi(t,\mathbf y)]
 =i\delta^3(\mathbf x-\mathbf y)I_{\rm op},\qquad
 [\chi(t,\mathbf x),\chi(t,\mathbf y)]=0 .
\]
Here $I_{\rm op}$ is the identity operator, distinct from the
mass interval $I$. Let $G_V(y,x)$ be the retarded fundamental
solution of $P_V$ with zero displacement and unit delta initial
velocity. For $y$ to the future of $x$, the field equation and the
canonical data give $[\chi(x),\chi(y)]=iG_V(y,x)I_{\rm op}$ in
the earlier-to-later convention of Section~\ref{sec:curvature-tail}.
Thus the physical commutator is
\begin{equation}
 [\phi(x),\phi(y)]=
   i\,w(t_x)^{-1/4}w(t_y)^{-1/4}G_V(y,x)I_{\rm op}.
 \label{eq:pct-comm}
\end{equation}
Use the retarded kernel on the causally convex interior, or a
globally hyperbolic smooth conformal extension agreeing on the
causal hulls of the probes. There is no timelike reflecting
boundary; finite propagation and retarded uniqueness make the
restricted kernel independent of the extension.

For an earlier density $f$ and a later density $g$ let $F$ denote
the scalar in $[\Phi(f),\Phi(g)]=iF I_{\rm op}$. A fair private
sign $B=\pm1$, independent of the prechoice state, controls
$W_B=\exp(iBu\Phi(f))$; the readout is the spectral quadrature
$\Phi(g)$. The bounded Weyl relation
\[
 W_B^\dagger e^{iv\Phi(g)} W_B
       = e^{ivBuF} e^{iv\Phi(g)}
\]
implies that the law of the later quadrature is shifted by
$BuF$. In a regular representation and a common prechoice
state with finite first detector moment, the difference of
conditional means divided by $2u$ is exactly $F$. The prechoice
state can differ between the two windows and between worlds,
but cannot depend on the private sign for that contrast.
The readout gain multiplies this signed coefficient. We assume
access to these ideal real coefficients (with deterministic
absolute precision if specified below), not a finite-shot
instrument realization, detector variance or energy/trial budget.

\emph{External density restriction.}
In covariant scalar-test notation \eqref{eq:pct-smear} is
represented by the scalar test $f/w$ against
$\dd\mathrm{vol}_{g_r}$. This is an identity for pairing a scalar
with a density, not an instruction to measure $w$ or to apply a
sign-dependent test scalar. The primitive is $f\,\dd^4z$ itself,
with the same externally supplied coordinate clocks and locations
in both worlds. No sign-dependent preweight or postprocessing,
proper-volume determination, or $\chi$ calibration is used.
For a different apparatus whose fixed input is a scalar against
proper volume, or whose switching times are prescribed by proper
clocks, the applied densities need not be those in
\eqref{eq:pct-smear}. We do not derive the common external
controls from such an apparatus, or establish their availability
in an otherwise metric-blind laboratory.

\subsection{Fixed translated interior readings and theorem}

Use the actual templates of the preceding section with the
positive mass interval just specified:
\[
 M=2(\mu_0+1),\qquad
 \ell=\min\{1/32,1/(16\sqrt M)\},\qquad D_*=2\ell,\qquad
 c_1=1/4,\quad c_2=1/2 .
\]
Let $b_0$ be the nonnegative smooth Euclidean radial bump in
$\mathbb R^4$, proportional to $\exp[-1/(1-|z|^2)]$ for $|z|<1$
and zero outside, normalized to integral one. Put
$b(z)=(8/\ell)^4b_0(8z/\ell)$ and
\begin{equation}
 f_j(t,\mathbf x)=b(t-c_j+\ell/2,\mathbf x),\qquad
 g_j(t,\mathbf x)=b(t-c_j-\ell/2,\mathbf x),\quad j=1,2 .
 \label{eq:pct-templates}
\end{equation}
The densities are strictly positive inside their compact
supports and have coordinate integral one. They do not depend
on $\sigma,s,\mu_\sigma,a_\sigma$. Every endpoint pair in the
supports has $T=t_y-t_x\in[3\ell/4,5\ell/4]$,
$\rho=|\mathbf y-\mathbf x|\le\ell/4$, and
$z=T^2-\rho^2\ge\ell^2/2$. Here $z$ in a kernel expression is
the squared timelike coordinate separation. The endpoints
satisfy $|t-c_j|+|\mathbf x|\le\ell/2+\sqrt2\,\ell/8<\ell$.
The smaller open diamond $|t-c_j|+|\mathbf x|<\ell$ is causally
convex (an intersection of a future and past cone) and lies
inside $\Omega_4$. Hence the entire retarded causal hull is
interior. These properties are the same in both conformal
metrics. There is no direct-null contribution between endpoints,
and neither the smearing radius nor the duration shrinks with $s$.

By \eqref{eq:pct-comm}, the two physical response coefficients
and reported numbers are
\begin{equation}
 \begin{split}
 F_j(r,\mu)&=\iint f_j(x)g_j(y)\,
     w(t_x)^{-1/4}w(t_y)^{-1/4}G_{V_{r,\mu}}(y,x)
          \,\dd^4x\,\dd^4y,\\
 Y_{\sigma,j}&=a_\sigma F_j(\sigma s,\mu_\sigma).
 \end{split}
 \label{eq:pct-readings}
\end{equation}
Define the flat constant-potential response
$K(\mu)=F_1(0,\mu)=F_2(0,\mu)$, equal by translation, and
\[
 A(\mu)=\tfrac12[\mu K'(\mu)-K(\mu)],\qquad
 \Delta_c=c_2^2-c_1^2=3/16 .
\]
The following estimates use the constants
\[
 \begin{gathered}
 q=\mu_0\ell^2<1/512,\qquad
 A_L=\frac{m^2\ell^2}{256\pi}(1-q/2)>0,\\
 R_*=32M/\pi,\qquad
 s_{\rm safe}=\min\{1/8,\Delta_c A_L/(4R_*)\}.
 \end{gathered}
\]

\begin{theorem}[Physical two-response separation on a positive
mass-squared interval]\label{thm:physical-curvature-tail}
In the contract \eqref{eq:pct-smear}--\eqref{eq:pct-readings},
$A(\mu)$ is strictly positive and strictly increasing on
$I=[m,\mu_0]$, with $A(\mu)\ge A_L$. For all legal masses
and gains and every $0<s\le s_{\rm safe}$,
\begin{equation}
 \sigma(Y_{\sigma,2}-Y_{\sigma,1})
 \ge a_{\min}(s\Delta_c A_L-2R_*s^2)
 \ge \tfrac12 a_{\min}s\Delta_c A_L>0 .
 \label{eq:pct-contrast}
\end{equation}
Thus the sign of the difference of the two measured scalars
determines $\sigma$ without knowledge of either nuisance.

Let the max-norm distance between the two composite response sets
be
\begin{equation}
 d_{\rm phys}(s)=
 \min_{\substack{\mu_+,\mu_-\in I\\
                  a_+,a_-\in[a_{\min},a_{\max}]}}
       \max_{j=1,2}|a_+F_j(s,\mu_+)-a_-F_j(-s,\mu_-)| .
 \label{eq:pct-distance}
\end{equation}
The minimum exists. As $s\downarrow0$, with the templates,
positive interval and gain bounds fixed,
\begin{equation}
 d_{\rm phys}(s)=\frac{3a_{\min}}{16}A(m)s+O(s^2).
 \label{eq:pct-sharp}
\end{equation}
The coefficient involves the exact finite-window flat response,
not a short-duration approximation. Each of the two individual
readings separately admits an exact opposite-sign alias for
sufficiently small positive $s$, even with equal known gain.

Under componentwise deterministic absolute response error at
most $\epsilon$, uniform exact identification is possible if and
only if $2\epsilon<d_{\rm phys}(s)$. In particular the simple
contrast rule is sufficient when
$0<s\le s_{\rm safe}$ and
$2\epsilon<a_{\min}(s\Delta_c A_L-2R_*s^2)$.
These are response-set precision statements, not sampling or
hardware-resource bounds.
\end{theorem}

\subsection{Retarded Volterra normalization and uniform analytic remainder}

We give the full kernel proof, including the endpoint multipliers.
The flat retarded wave kernel in the same earlier-to-later
convention is the positive measure
\[
 G_0(T,\rho)=\frac{\theta(T)\delta(T^2-\rho^2)}{2\pi}
             =\frac{\delta(T-\rho)}{4\pi\rho}.
\]
At $T>0$ its pairing with a spatial test is $T$ times the
spherical average of that test; hence its displacement is zero
and its velocity is unit delta at $T=0^+$. Its retarded
space-time convolution powers, for $n\ge1$, are
\begin{equation}
 G_0^{*(n+1)}(T,\rho)=
 \frac{\theta(T)\theta(z) z^{n-1}}
      {2^{2n+1}\pi(n-1)!\,n!}.
 \label{eq:pct-convolution}
\end{equation}
To verify the distribution at the cone as well as in the interior,
on functions of $z$ the wave operator for $T>0$ acts as
$4z\partial_z^2+8\partial_z$. On $\theta(z)$ this is
$4\delta(z)$ using $z\delta'(z)=-\delta(z)$; thus the first
convolution has coefficient $1/(8\pi)$. On
$\theta(z)z^{n-1}$ for $n\ge2$ it gives
$4n(n-1)\theta(z)z^{n-2}$, with the boundary terms vanishing
by multiplication by $z$. Spatial test pairings at the tip of
the proposed $n$th convolution tail are $O(T^{2n+1})$ with
first derivative $O(T^{2n})$, by the spatial dilation
$\mathbf x=T\mathbf u$, so the retarded extension produces no
additional origin delta. Retarded uniqueness proves
\eqref{eq:pct-convolution} by induction. Independently its spatial
integral is $T^{2n+1}/(2n+1)!$, the time convolution of $n+1$
copies of $T\theta(T)$.

For any list of bounded smooth multipliers $H_i$ the ordered
retarded convolutions of $G_0$ with those insertions obey, after
smearing with either nonnegative unit-integral template, the
absolute bound
\begin{equation}
 \left|\left\langle g_j,G_0H_1G_0\cdots H_nG_0 f_j
                         \right\rangle\right|
 \le\frac{D_*^{2n-2}\prod_{i=1}^n\norm{H_i}_\infty}
             {2^{2n+1}\pi(n-1)!\,n!}.
 \label{eq:pct-chainbound}
\end{equation}
The norm may be taken on the causal hull. The proof uses
positivity of the free convolution measures and
\eqref{eq:pct-convolution}, not positivity of the massive
kernel, and does not multiply coincident cone distributions.
The bound also applies with an endpoint multiplier after
multiplication by its sup norm. Thus the Volterra series
\[
 G_V=G_0+\sum_{n\ge1}(-1)^nG_0(VG_0)^n
\]
converges locally in distributions (domination also follows from
the spatial integrals of \eqref{eq:pct-convolution}), and
absolutely after smearing. Applying $P_V$ telescopes to the
identity with retarded support, proving that it is the actual
retarded inverse, including for potentials of either sign.
On bounded profiles the derivative series with any fixed number
of selected multiplier positions converge as well, since the
extra polynomial factors in $n$ are dominated by the factorials.
The zeroth term between our strictly timelike endpoints vanishes,
including with the physical endpoint factors.

At $r=0$ the endpoints have unit weight and $V=\mu$ is constant.
Consequently
\begin{equation}
 K(\mu)=\sum_{n\ge1}(-1)^n C_n\mu^n,\qquad
 C_n=\frac{\langle z^{n-1}\rangle}{2^{2n+1}\pi(n-1)!\,n!}>0,
 \label{eq:pct-K}
\end{equation}
where $\langle\cdot\rangle$ is the positive unit-integral
two-endpoint pairing for either translated template.
In particular $C_1=1/(8\pi)$,
$C_2=\langle z\rangle/(64\pi)$. Equivalently this is the
smeared interior Bessel tail
$-\sqrt{\mu}J_1(\sqrt{\mu z})/(4\pi\sqrt z)$.
The series is entire in $\mu$, with derivatives obtained by
termwise differentiation.

For the actual curved response, allow complex $r$ with
$|r|\le1/4$, using the analytic branch of every power of $w$
at $r=0$. On the hull $|h|\le1$, $|t|\le1$, so
$3/4\le |w|\le5/4$. For every physical $\mu\in I$,
\[
 |V_{r,\mu}|\le\mu_0\sqrt{5/4}+1/6+1/12<M,\qquad
 |w(t_x)^{-1/4}w(t_y)^{-1/4}|
       \le(4/3)^{1/2}<2 .
\]
In fact the potential bound remains strictly below $M$ even
for complex $|\mu|\le\mu_0+1$, since
$\sqrt{5/4}+1/4<2$ and $\mu_0+1>1$. This mathematical
complexification is only for the estimates, not a physical
enlargement of the prior. Using \eqref{eq:pct-chainbound},
the endpoint bound, and $M D_*^2/4=M\ell^2\le1/256$ gives
\[
 |F_j(r,\mu)|\le\frac{2M}{8\pi}
   \sum_{k\ge0}\frac{(M\ell^2)^k}{k!(k+1)!}
 \le\frac{M}{4\pi}e^{1/256}<M/\pi .
\]
Normal convergence of the analytic terms holds on a neighborhood
of these closed disks (all bounds have room before singularities).
Thus the response is jointly analytic there. Write
$L_j(\mu)=\partial_rF_j(0,\mu)$. Cauchy's coefficient estimate
on the $r$-circle of radius $1/4$ gives for real $|r|\le1/8$,
uniformly for both windows and all physical masses,
\begin{equation}
 \begin{split}
 |F_j(r,\mu)-K(\mu)-rL_j(\mu)|
 &\le (M/\pi)\frac{(4|r|)^2}{1-4|r|}\\
 &\le R_*r^2 .
 \end{split}
 \label{eq:pct-remainder}
\end{equation}
The same bounds and Cauchy's $\mu$-circle of radius one about
each real $\mu\in I$ give
$|L_j(\mu)|,|L_j'(\mu)|\le4M/\pi$ and
$|K''(\mu)|\le2M/\pi$. In particular all first-order expansions
below have uniform fixed remainders, including at the mass
interval endpoints.

\subsection{Exact reflection cancellation and finite-duration slope}

Both endpoint factors in \eqref{eq:pct-readings} must be
differentiated as well as the potential:
\[
 \partial_rV_{0,\mu}(t)=\tfrac\mu2(t^2-a_0)-\tfrac12,\qquad
 \left.\partial_r w(t)^{-1/4}\right|_{r=0}
     =-(t^2-a_0)/4 .
\]
For a chain with $n$ internal insertions write its centered
times as $u_i=t_i-c$ for $0\le i\le n+1$, including the
endpoints. The derivative at $r=0$ of the two endpoint
multipliers and the $n$ potential factors, before the
$(-1)^n$ series sign, is exactly
\[
 \mu^n\left[
 -\tfrac14\{h(c+u_0)+h(c+u_{n+1})\}
 +\sum_{i=1}^n\{\tfrac12 h(c+u_i)-1/(2\mu)\}
 \right].
\]
Since $\mu>0$ this form is well defined; the unfactored
expression is polynomial in $\mu$. The underlying centered
free chain measure is unchanged by time translation of the
whole template. Under the involution
\[
 (u_i,\mathbf x_i)_{i=0}^{n+1}
 \longmapsto(-u_{n+1-i},\mathbf x_{n+1-i})_{i=0}^{n+1},
\]
each link stays future-directed: its time difference and spatial
distance equal those of the corresponding original link.
The reflected identical bumps exchange source and detector;
the integration measure and domain are invariant. A selected
insertion position is sent to its reversed position. Hence
the term linear in $c$, proportional to
$-(u_0+u_{n+1})/2+\sum_{i=1}^n u_i$, integrates to zero
after the complete reversal, including the endpoint
integrations. This is a symmetry of the flat-base derivative
integrand, not of the curved metric about either center.
The constant term in $c$ is common to the two templates and
the quadratic multiplier is exactly $\mu^n(n-1)c^2/2$.

Normal convergence justifies termwise differentiation and
reflection. Let $\beta(\mu)$ be the derivative for the
mathematically centered reference pair ($c=0$); it is analytic
and not an additional reading. Summing all orders yields
\begin{equation}
 \begin{split}
 L_j(\mu)&=\beta(\mu)+c_j^2 A(\mu),\\
 A(\mu)&=\sum_{n\ge1}\tfrac{n-1}{2}(-1)^n C_n\mu^n
       =\tfrac12\{\mu K'(\mu)-K(\mu)\}.
 \end{split}
 \label{eq:pct-A}
\end{equation}
Thus $L_2-L_1=\Delta_c A(\mu)$ exactly. Equivalently the
quadratic term from the potential is $(\mu/2)K'(\mu)$ and
from the physical endpoint factors is $-K(\mu)/2$.
The one-insertion term cancels identically:
$K\simeq-\mu/(8\pi)$ alone would give $A=0$. The first
surviving order is
\[
 A(\mu)=\frac{\mu^2\langle z\rangle}{128\pi}
            +\sum_{n\ge3}\tfrac{n-1}{2}(-1)^n C_n\mu^n .
\]
The finite-duration term is therefore of order the square
of physical mass squared at the first nonzero insertion
order; using the calibrated sensitivity from the preceding
section with these unrescaled physical observables would
give an incorrect slope.

To prove strict positivity for the \emph{exact} response, note
that $0<z\le D_*^2$ and the moments in \eqref{eq:pct-K}
are positive. Thus
\[
 \frac{C_{n+1}}{C_n}
 \le \frac{D_*^2}{4n(n+1)} .
\]
For $K'$ the successive absolute term ratio, starting at $n=1$,
is at most $\mu\ell^2/n^2\le q$; for $K''$ starting at $n=2$
it is at most $\mu\ell^2/[n(n-1)]\le q/2$.
Here $q\le\mu_0/[512(\mu_0+1)]<1/512$.
Alternating-series bounds, including continuity at $\mu=0$,
give for $0\le\mu\le\mu_0$
\[
 -C_1\le K'(\mu)\le-C_1(1-q)<0,\qquad
 2C_2(1-q/2)\le K''(\mu)\le2C_2 .
\]
Consequently $A(0)=0$, $A'(\mu)=\mu K''(\mu)/2>0$ for
$\mu>0$, and
\[
 \tfrac12 C_2\mu^2(1-q/2)\le A(\mu)\le\tfrac12 C_2\mu^2 .
\]
Since $C_2\ge\ell^2/(128\pi)$ and $\mu\ge m$, this proves the
stated $A_L$ lower bound. No small-mass or zero-duration limit
was taken.

Subtracting \eqref{eq:pct-remainder} for the two windows, using
\eqref{eq:pct-A}, gives the actual contrast
\[
 F_2(r,\mu)-F_1(r,\mu)=r\Delta_c A(\mu)+E(r,\mu),
 \qquad |E(r,\mu)|\le2R_*r^2 .
\]
At $r=\sigma s$, $0<s\le s_{\rm safe}$, the sign-adjusted
contrast is at least $s\Delta_c A(m)-2R_*s^2
\ge s\Delta_c A_L/2>0$. Multiplying by an arbitrary positive
gain common to both readings preserves its sign and allows the
lower bound with $a_{\min}$. This proves
\eqref{eq:pct-contrast}, including independent gains between
worlds.

\subsection{Sharp distance, one-reading aliases and precision}

For any opposite-sign nuisance pair set $D_j=Y_{+,j}-Y_{-,j}$.
On the safe interval, the two within-world contrasts have
opposite signs, each with magnitude at least
$a_{\min}(s\Delta_c A(m)-2R_*s^2)$. Thus
\begin{equation}
 \max_j|D_j|\ge\tfrac12|D_2-D_1|
       \ge a_{\min}\{s\Delta_c A(m)-2R_*s^2\}.
 \label{eq:pct-lower}
\end{equation}
This is uniform over the full nuisance rectangle, without
assuming matched gains, nearby masses or any restriction on
how a minimizer varies with $s$. The minimum exists by
continuity on the compact nuisance set.

For the matching upper bound both masses are allowed to
approach $m$, but neither may move below it. Set
\[
 \overline{c^2}=(c_1^2+c_2^2)/2,\qquad
 \delta=-\frac{2[\beta(m)+\overline{c^2}A(m)]}{K'(m)} .
\]
Since $K'(m)\ne0$, $\delta$ is a finite real number. Choose
one legal pair, used for both readings,
\[
 \mu_+=m+s\max(\delta,0),\qquad
 \mu_-=m+s\max(-\delta,0),\qquad a_+=a_-=a_{\min}.
\]
Both masses are in $I$ for all sufficiently small $s>0$:
their increments are nonnegative and no larger than
$s|\delta|$, which is eventually bounded by $\mu_0-m$.
This also covers either sign of $\delta$ and a singleton
fixed-gain interval. In fact the derivative bounds above imply
$|\delta|\le64M/(1-q)$, so
$s\le(\mu_0-m)(1-q)/(64M)$ suffices for legality.

Expanding \eqref{eq:pct-remainder} about the lower endpoint
$m$ for this pair gives
\[
 \begin{split}
 D_j/a_{\min}
 &=s\{\delta K'(m)+2L_j(m)\}+O(s^2)\\
 &=2s(c_j^2-\overline{c^2}) A(m)+O(s^2).
 \end{split}
\]
The two leading residuals are $-s\Delta_c A(m)$ and
$+s\Delta_c A(m)$. More explicitly the absolute error in each
$D_j$ is bounded by
\[
 a_{\min}s^2\left[
 \frac{M}{\pi}\delta^2+\frac{4M}{\pi}|\delta|+2R_*\right]:
\]
the quadratic flat Taylor error uses the two one-sided
increments (only one is nonzero), the linear coefficient
variation uses $|L_j'|\le4M/\pi$, and the two curved
remainders use \eqref{eq:pct-remainder}.
Combining this upper construction with \eqref{eq:pct-lower}
proves the exact leading distance \eqref{eq:pct-sharp}. No
formula for the exact finite-$s$ minimizing pair is asserted.

For each individual $j$ choose $\nu\in(m,\mu_0)$ for the
negative-world mass and equal legal gains. The real analytic
equation
\[
 F_j(s,x)-F_j(-s,\nu)=0
\]
passes through $(s,x)=(0,\nu)$ and has $x$-derivative
$K'(\nu)\ne0$. The implicit function theorem supplies the
exact root
\[
 x(s)=\nu-\frac{2L_j(\nu)}{K'(\nu)}s+O(s^2),
\]
which stays in $I$ for all sufficiently small $s>0$. Thus the
one scalar has an exact opposite-sign alias even at known
gain. The two scalars cannot both alias on the safe interval.
The separate one-reading aliases need not use the same
nuisance pair.

Finally, closed componentwise $\epsilon$-error neighborhoods
of the two compact response sets are disjoint precisely when
$2\epsilon<d_{\rm phys}(s)$: the triangle inequality proves
sufficiency, and the midpoint of an attained minimizing pair
is a common legal reported vector at equality or larger.
The simple contrast changes by at most $2\epsilon$ under such
errors, so \eqref{eq:pct-contrast} supplies the stated explicit
criterion for that classifier. This completes the proof of
Theorem~\ref{thm:physical-curvature-tail}.

\paragraph{Scope and scientific boundary.}
The explicit safe radius is deliberately conservative. The result
is noncircular with respect to the sign-sensitive physical-field
rescaling of Section~\ref{sec:curvature-tail}: it uses the same
unrescaled field/density operations in the two stipulated metrics.
It does not derive the common external addressing and clock
controls independently of the metric, or justify a replacement by
proper-time or proper-volume apparatus calibration. In particular
$A(0)=0$ so the strictly positive mass-squared lower bound is
essential to this uniform first-order proof; no zero-mass or
variable-mass extension is claimed. The result is not a same-prior
comparison of orders in $s$ with Theorem~\ref{thm:curvature-tail},
which remains a different calibrated contract. Curvature coupling,
window-dependent gains, offsets, unknown $s$, arbitrary metrics,
curved chronology acquisition, finite-shot statistics, energy
budgets and apparatus realization are outside the model.

Curvature-dependent field tails and the physical endpoint scale
factors in cosmological commutators are established
\cite{blasco-huygens,jonsson-blackhole}. The candidate
model-specific contribution here is the two fixed unrescaled
coordinate-density responses with nuisance elimination and the
sharp distance \eqref{eq:pct-sharp}, not discovery of such
tails. Much richer local source-to-solution maps for semilinear
Lorentzian wave inverse problems address different data
and reconstruction targets \cite{lassas-uhlmann-wang-semilinear};
the present finite-menu theorem does not assert priority
against general curved-field inverse problems. The diagnostic
scripts \texttt{checks/check\_qcsr14\_r01.py} and
\texttt{checks/check\_qcsr14\_r02.py} replay the original and
independently reconstructed exact action/endpoint derivatives,
convolution coefficients and differentiated ratios, translated
chain polynomials, margin arithmetic and one-sided boundary
construction. Those checks support, not replace, the analytic
proof and its continuous quantifiers.

\section{Fixed front-straddling physical readings without a positive mass floor}
\label{sec:front-curvature}

Theorem~\ref{thm:physical-curvature-tail} uses two strictly timelike
source/readout pairs and a strictly positive lower mass-squared
bound. Its translated linear coefficient is $(3/16)A(\mu)$, with
$A(0)=0$ for those templates. This does not imply Huygens propagation
for the actual curved minimally coupled massless scalar, or a
zero-mass discrimination no-go theorem for the interior interface.
Here we retain the metric pair and the unrescaled physical
coordinate-density interface of Section~\ref{sec:physical-curvature-tail},
but change the observation windows: each pair straddles the direct
null front with a smooth, nonzero aperture. A fixed sufficiently small
aperture gives a uniform order-$s$ separation on the enlarged
mass-squared interval including zero, with the same independently
unknown constant gains. The aperture is chosen before $s$ tends to
zero; no point-supported observation or sign-sensitive control is
introduced.

\subsection{Physical model and two fixed front-straddling templates}

Use the same signature $(-+++)$, open diamond, conformal pair and
curvature convention:
\[
 \Omega_4=\{(t,\mathbf x): |t|+|\mathbf x|<1\},\quad h(t)=t^2-1/15,
\]
\[
r=\sigma s,\quad \sigma\in\{-1,1\},\quad 0<s\le1/4,
\]
\[
w=1+rh,\qquad \omega=w^{1/4},\qquad g_r=\omega^2\eta .
\]
Here $s$ is known, $\sigma$ unknown, and the origin, units, coordinate
clocks, time orientation, addresses and external density convention
are common stipulated controls. The positive conformal factor
preserves causal order; $\dd\mathrm{vol}_{g_r}=w\dd^4z$, and the
flat diamond has volume $2\pi/3$ and mean $t^2=1/15$. Thus total
proper volume is the same in both worlds. The scalar curvature
\[
 R_r=6\omega^{-3}\omega''
     =3rw^{-5/2}(1-r/15-rt^2/2)
\]
has sign $\sigma$, because its bracket is at least $103/120$ for
$r=s$ and at least one for $r=-s$.

Let $\phi$ be a real minimally coupled free scalar,
$(\Box_{g_r}-\mu)\phi=0$. In this section each world has an
unknown \emph{constant physical mass squared}
$\mu_\sigma\in[0,\mu_0]$, with fixed finite $\mu_0\ge0$, and an
unknown positive gain $a_\sigma\in[a_{\min},a_{\max}]$ with
$0<a_{\min}\le a_{\max}<\infty$. The nuisance values can vary
independently between worlds, but each is constant across that
world's two readings. Singleton mass or gain intervals are allowed.
No additive offset or window-dependent gain is included.

For clarity, derive the physical kernel again. The coordinate
action and canonical momentum are
\[
 S[\phi]=\frac12\int
 \{\omega^2[(\partial_t\phi)^2-|\nabla\phi|^2]
                 -\mu\omega^4\phi^2\}\,\dd^4z,
 \qquad \pi_\phi=\omega^2\partial_t\phi .
\]
The same external density $f\dd^4z$ is supplied in both worlds;
the primitive is $\Phi(f)=\int\phi(z)f(z)\dd^4z$, not a
fixed scalar test against a varying proper volume. Adding the
linear source $B u\Phi(f)$ gives
\[
 L_\phi\phi=B u f,\qquad
 L_\phi=\partial_t(\omega^2\partial_t)-\omega^2\Delta+\mu\omega^4 .
\]
The variable $\chi=\omega\phi$ is used only for analysis:
for any smooth $p$,
\begin{align}
 L_\phi p&=\omega P_V(\omega p),\
 P_V&=\partial_t^2-\Delta+V_{r,\mu},\
 V_{r,\mu}(t)&=\mu\omega^2-\omega''/\omega=\omega^2(\mu-R_r/6)\nonumber\\
 &=\mu\sqrt w-\frac{r}{2w}+\frac{3r^2t^2}{4w^2}. \label{eq:fc-potential}
\end{align}
The last two terms are the actual minimal-coupling curvature terms.
The source for $\chi$ is $Bu f/\omega$, and readout uses
$\phi=\chi/\omega$. The canonical relation
$[\phi(t,\mathbf x),\pi_\phi(t,\mathbf y)]
=i\delta^3(\mathbf x-\mathbf y)I_{\rm op}$ and the vanishing
equal-time field commutator give
$[\chi(t,\mathbf x),\partial_t\chi(t,\mathbf y)]
=i\delta^3(\mathbf x-\mathbf y)I_{\rm op}$, since the remaining
ratio of endpoint scale factors is one on the delta. Propagating
in the later variable with zero initial displacement and unit
delta initial velocity yields, in the earlier-to-later convention,
\begin{equation}
 [\phi(x),\phi(y)]=i Q_r(x,y)G_V(y,x) I_{\rm op},
 \qquad Q_r(x,y)=w(t_x)^{-1/4}w(t_y)^{-1/4},
 \label{eq:fc-comm}
\end{equation}
for $t_y>t_x$, with zero value at spacelike separation. Here $G_V$
is the retarded inverse of $P_V$, without reflecting boundary.
Both factors in $Q_r$ follow from the physical action and are
not applied as calibration.

Choose the explicit centers using $L=1/8$, $d=1/4$ and spatial
unit vector $\mathbf e_1$:
\begin{equation}
 \begin{array}{c|cc}
 j & x_j & y_j\\ \hline
 1 &(L,\mathbf 0)&(2L,L\mathbf e_1)\\
 2 &(L+d,\mathbf 0)&(2L+d,L\mathbf e_1).
 \end{array}
 \label{eq:fc-centers}
\end{equation}
Let $p(z)=Z^{-1}\exp[-1/(1-|z|^2)]$ on the Euclidean unit
ball of $\mathbb R^4$, and zero outside, with $Z$ its positive
integral. This is smooth, strictly positive in the open ball
and has integral one. Define
\begin{equation}
 p_b(z)=b^{-4}p(z/b),\qquad f_j(z)=p_b(z-x_j),\qquad
 g_j(z)=p_b(z-y_j),\qquad 0<b\le L/8 .
 \label{eq:fc-templates}
\end{equation}
Later we fix $b>0$ once using only the prior and the profile.
For the whole range displayed, every support lies in
$|t|+|\mathbf x|\le5/8+\sqrt2 b\le21/32<1$ and has
$t\ge L-b\ge7/64$. The within-pair time difference
$T=t_y-t_x$ lies in $[L-2b,L+2b]\subset[3/32,5/32]$,
as does the spatial distance $\rho=|\mathbf y-\mathbf x|$.
The first read support precedes the second source support
by at least $d-L-2b\ge3/32$. Each center displacement is
$(L,L\mathbf e_1)$, future-null for both metrics. Read time
displacement $\pm b/2$ with zero spatial and source displacements
produces, respectively, timelike and spacelike endpoint pairs
in the positive interiors; openness gives nonzero ordinary
pair volume of each type. The coarea computation below
establishes genuine transverse sampling of the front.

The domain is causally convex:
$\Omega_4=I^+((-1,\mathbf0))\cap I^-((1,\mathbf0))$.
If $x\preceq z\preceq y$ with endpoints in this domain, then
$(-1,\mathbf0)\ll z\ll(1,\mathbf0)$. The compact endpoint
supports have a positive slack from these two null boundaries,
which is retained by all intermediate causal points.
Thus causal hulls of the supports lie in the interior of the
same diamond in both metrics. One may equivalently use a
smooth globally hyperbolic conformal extension agreeing on
the hulls; finite propagation and retarded uniqueness give
the same restricted kernel. Spacelike endpoints have no
retarded chain.

For the two physical Weyl/readout contrasts write
\begin{align}
 F_j(r,\mu)&=\iint f_j(x)g_j(y)Q_r(x,y)G_V(y,x)\,\dd^4x\dd^4y,
 \label{eq:fc-reading}\\
 Y_{\sigma,j}&=a_\sigma F_j(\sigma s,\mu_\sigma).
 \nonumber
\end{align}
The integral denotes distributional pairing in the two
endpoints. Equation~\eqref{eq:fc-comm} gives
$[\Phi(f_j),\Phi(g_j)]=iF_j I_{\rm op}$. The fair private
$B=\pm1$ controls $W_B=\exp(iBu\Phi(f_j))$, $u>0$ known, and
the actual readout is the spectral quadrature $\Phi(g_j)$.
The bounded Weyl relation is
\[
 W_B^\dagger e^{iv\Phi(g_j)}W_B
       =e^{ivBuF_j}e^{iv\Phi(g_j)} .
\]
It shifts the later law by $BuF_j$, including the sign.
For a regular representation and finite first detector moment,
the conditional mean difference divided by $2u$ is exactly
$F_j$. The prechoice state is independent of $B$; it may differ
between windows and worlds, and cross-window independence is not
required for this mean contrast. The same positive gain multiplies
the two coefficients in each world. As in the preceding section,
the observed record is the ideal real vector, with deterministic
absolute response precision if specified, not a finite-trial
implementation. No proper-time aiming, proper-volume measurement,
$\chi$ readout or sign-dependent density is supplied.

\subsection{The direct front and its translated derivative}

Use the positive massless \emph{flat} wave kernel
\[
 E(T,\rho)=\frac{\theta(T)\delta(T^2-\rho^2)}{2\pi}
           =\frac{\delta(T-\rho)}{4\pi\rho}\quad(T,\rho>0).
\]
It is the free unit-source retarded kernel, not the actual curved
massless kernel. On our supports $\rho\ge L-2b>0$, so there is no
cone tip in this direct pairing. Denote the mass-independent
front pairing with either pair by $D_b=\iint f_j g_j E$;
translation makes it identical in the two windows. Scale
$x=x_j+b u$, $y=y_j+b v$ with time components $u_0,v_0$ and
spatial components $\mathbf u,\mathbf v$ and put
$\mathbf q=\mathbf v-\mathbf u$,
$R_b=|L\mathbf e_1+b\mathbf q|$. The delta condition is
$L+b(v_0-u_0)-R_b=0$, with derivative in $v_0$ exactly $b$.
Consequently
\begin{equation}
 D_b=\frac1b\int_{|u|\le1,\,|\mathbf v|\le1}
       \frac{p(u)p(u_0+(R_b-L)/b,\mathbf v)}
            {4\pi R_b}\,\dd^4u\,\dd^3\mathbf v .
 \label{eq:fc-coarea}
\end{equation}
We have restricted the domain to the potentially nonzero
factors, with $p$ extended by zero. In this literal domain
$|\mathbf q|\le2$, hence $3L/4\le R_b\le5L/4$.
There is no singular denominator at remote, zero-density
arguments and no replacement of transverse motion by axial
motion.

Let $p_* =\min_{|z|\le1/2}p(z)>0$ and
$p^*=\max p$. On $u\in[-1/16,1/16]^4$ and
$\mathbf v\in[-1/16,1/16]^3$, the reverse triangle inequality
gives $|(R_b-L)/b|\le\sqrt3/8$. There $|u|\le1/8$ and
$|v_0|\le1/16+\sqrt3/8<5/16$ at the delta root, so
$|v|^2<28/256<1/4$. Both densities are at least $p_*$.
The seven-dimensional box has volume $8^{-7}$. The
upper bound uses $\int p(u)\dd^4u=1$, the spatial
integration volume at most $8$, and the uniform lower
bound on $R_b$. We obtain
\begin{equation}
 \frac{c_*}{b}\le D_b\le\frac{c^*}{b},
 \qquad c_* =\frac{p_*^2}{5\pi L\,8^7},
 \qquad c^*=\frac{8p^*}{3\pi L}.
 \label{eq:fc-direct-bounds}
\end{equation}
Thus the coarea mass is positive on an actual transverse
region, not just at the center.

Writing $\mathbf q=(q_1,\mathbf q_\perp)$ gives the exact
rationalization
\[
 \frac{R_b-L}{b}-q_1
 =\frac{b|\mathbf q_\perp|^2}{R_b+L+bq_1} .
\]
Its right side is at most $8b/(3L)$, and
$|R_b^{-1}-L^{-1}|\le8b/(3L^2)$.
The zero extension of $p$ is smooth with bounded derivatives,
so the endpoint support boundary causes no error in applying
these uniform inequalities. In particular
\begin{equation}
 \begin{aligned}
 D_b&=\frac{c_0}{b}+O(1),\
 c_0&=\frac1{4\pi L}\int_{|u|\le1,\,|\mathbf v|\le1}
          p(u)p(u_0+q_1,\mathbf v)\,\dd^4u\,\dd^3\mathbf v>0 .
 \end{aligned}
 \label{eq:fc-coarea-asymptotic}
\end{equation}
The same box gives the positivity at the limiting delta root.
For example, with $P_1=\|\partial_0p\|_\infty$,
\[
 |bD_b-c_0|
 \le \frac8{4\pi}
 \left(\frac8{3L}\frac4{3L}P_1+\frac8{3L^2}p^*\right)b .
\]
The error is independent of the mass and curvature.

Let $H_j(r)=\iint f_jg_jQ_r E$ be the physical direct part.
At zero curvature its derivative is the pairing with
$-[h(t_x)+h(t_y)]E/4$. Translating the second window back
to the first, the change in the sum of the two $h$'s is
\[
 \Delta H=2d(t_x+t_y)+2d^2,\qquad
 (\Delta H)_{\rm centers}=5/16 .
\]
On the supports $|\Delta H-5/16|\le4db=b$, so
$\Delta H\ge19/64>1/4$. By positivity of $E$,
\begin{equation}
 H'_2(0)-H'_1(0)
 =-\frac14\iint f_1g_1\Delta H\, E
 \le-\frac{D_b}{16}.
 \label{eq:fc-front-slope}
\end{equation}
Its difference from $-5D_b/64$ has magnitude at most
$bD_b/4\le c^*/4$. In particular,
\[
 H'_2(0)-H'_1(0)=-\frac{5c_0}{64b}+O(1).
\]
This is the physical endpoint amplitude difference of the
direct front. The coordinate characteristic surface is unchanged
by the conformal factor; there is no sign-dependent delay in a
coordinate delta and no calibration of its amplitude.

\subsection{Full retarded tail and uniform analyticity across the front}

We need the complete retarded inverse, rather than a small-mass
or single-insertion approximation. We first justify the relevant
convolutions also on the characteristic boundary. The positive
measure $E$ is represented on a test $\psi$ by
\[
 \int_0^\infty T\,\dd T\int_{S^2}
       \psi(T,T\mathbf n)\frac{\dd\Omega(\mathbf n)}{4\pi}.
\]
It has no origin atom, and its pairing with a spatial test at
$T>0$ has zero initial displacement and unit delta initial
velocity. Products of copies on successive forward increments
are locally finite when total time is bounded, since each
spatial increment is bounded by its nonnegative time increment.
Their pushforward to the total displacement defines the
retarded convolution. For $n\ge1$, with $z=T^2-\rho^2$,
\begin{equation}
 E^{*(n+1)}(T,\rho)
 =C_n\theta(T)\theta(z)z^{n-1},\qquad
 C_n=\frac1{2^{2n+1}\pi(n-1)!n!}.
 \label{eq:fc-power}
\end{equation}
Here the $n=1$ expression is the bounded step
$\theta(T)\theta(z)/(8\pi)$, not a second delta.

For a distribution depending on $z$ away from the cone tip,
the wave operator for $T>0$ acts as $4z\partial_z^2+8\partial_z$.
Applied to $\theta(z)$ it gives $4\delta(z)$ using
$z\delta'(z)=-\delta(z)$. Thus $C_1=1/(8\pi)$ gives
$E$ in the unit-source convention. For $n=2$ the derivative
$\partial_z^2(\theta(z)z)=\delta(z)$ is annihilated by $z$.
For all $n\ge2$ the result is
$4n(n-1)\theta(z)z^{n-2}$, so
$4n(n-1)C_n=C_{n-1}$. There is no spatial-origin singularity
at positive time inside the cone, where these expressions
are radial polynomials. To check the tip $T=0$, pair the proposed
right side against a smooth spatial test $\psi$ and substitute
$\mathbf x=T\mathbf u$ for $T>0$. The result is
\[
 C_n T^{2n+1}\int_{|\mathbf u|\le1}
       (1-|\mathbf u|^2)^{n-1}\psi(T\mathbf u)\,\dd^3\mathbf u.
\]
It and its time derivative are $O(T^{2n+1})$ and $O(T^{2n})$,
respectively (also for smooth time-dependent tests). Both traces
vanish at zero, so retarded extension generates no extra
point-supported delta or delta derivative there.
Retarded uniqueness proves \eqref{eq:fc-power} recursively.
An independent normalization is its spatial integral
$2\pi C_n\mathrm B(3/2,n)T^{2n+1}=T^{2n+1}/(2n+1)!$,
with $\mathrm B$ the beta function; this is also the time
convolution of $n+1$ copies of $T\theta(T)$.

For bounded, possibly complex, intermediate multipliers $A_i$,
the chain $E A_1 E\cdots A_n E$ is the pushforward of the product
of positive cone-increment measures, weighted by the multipliers
at the cumulative intermediate points, with the initial endpoint
integrated in ordinary coordinate volume. Its total variation is
dominated by the pushforward of the original total variation,
hence by $(\prod_i\|A_i\|_\infty)E^{*(n+1)}$ with the ordinary
initial endpoint measure. The norms can be taken on the
causal hull. In particular the resulting joint endpoint
measure for every $n\ge1$ has no singular component on
the front or its tip; the step boundary in
\eqref{eq:fc-power} has zero ordinary endpoint volume.
This argument uses well-defined forward measure convolutions,
not products of coincident delta distributions and not positivity
of the interacting kernel. Noncausal endpoints have no chain.
With $D=1/4$, all endpoint pairs here have $T\le5/32<D$.
For nonnegative normalized endpoint densities it follows that
\begin{equation}
 |\langle g_j,E A_1 E\cdots A_n E f_j\rangle|
 \le D^{2n-2}C_n\prod_{i=1}^n\|A_i\|_\infty .
 \label{eq:fc-chain}
\end{equation}
Multiplication by a bounded factor in the two endpoints
adds only its sup norm. Crucially, this bound is independent
of the aperture height and radius, including on the mixed
timelike/spacelike supports.

The resulting series with the actual potential
\begin{equation}
 G_V=E+\sum_{n\ge1}(-1)^n E(VE)^n
 \label{eq:fc-series}
\end{equation}
converges locally as a retarded distribution. Indeed the same
domination applies on compact bounded-time endpoint sets with
the corresponding time bound and absolute test weights;
the factorial denominator ensures summability.
Applying $P_V$ in the final endpoint to a partial sum telescopes
to the identity plus the signed final insertion, whose distributional
pairings tend to zero by the same bounds. Retarded uniqueness
identifies the real-potential sum with the actual inverse,
also for potentials of either sign. Causal convexity keeps
all chains between our supports in the interior, so no
exterior-potential choice or boundary reflection is used.

For a uniform analytic majorant, allow complex $|r|\le1/4$,
with the branch of all $w$ powers analytic at $r=0$, and keep
$0\le\mu\le\mu_0$ real. On the hull $|h|,|t|\le1$,
$3/4\le|w|\le5/4$ and
\[
 \begin{aligned}
 |V_{r,\mu}|&\le\mu_0\sqrt{5/4}+1/6+1/12
            < M:=2(\mu_0+1),\\
 |Q_r|&\le(4/3)^{1/2}<2 .
 \end{aligned}
\]
There is slack uniformly on a neighborhood of the closed disk.
This is a mathematical complexification of the chain sum,
not an enlargement of the physical prior. Define the full
physical tail $J_j=F_j-H_j$, namely all $n\ge1$ terms of
\eqref{eq:fc-series}, including $Q_r$. Equation~\eqref{eq:fc-chain}
implies
\begin{equation}
 \begin{aligned}
 |J_j(r,\mu)|
 &\le\frac{M}{4\pi}\sum_{k\ge0}
             \frac{(MD^2/4)^k}{k!(k+1)!}
 \le B_0,\\
 B_0&:=\frac{M}{4\pi}\exp(MD^2/4).
 \end{aligned}
 \label{eq:fc-tail-bound}
\end{equation}
This is uniform for every $0<b\le L/8$ and every
$\mu\in[0,\mu_0]$. Each integrated finite term is analytic in
$r$ and continuous in $\mu$ by bounded integration; normal
convergence yields the same properties for the sum. Cauchy's
coefficient estimates give
\begin{equation}
 |\partial_rJ_j(0,\mu)|\le4B_0,qquad
 |\partial_r(J_2-J_1)(0,\mu)|\le8B_0 .
 \label{eq:fc-tail-slope}
\end{equation}
Higher fixed-order derivatives at zero are bounded by
$k!4^kB_0$, and smaller closed disks have analogous Cauchy bounds,
all independent of $b$.

At $\mu=0$, $V_{0,0}=0$ but
$\partial_r V_{r,0}|_{r=0}=-1/2$. The first derivative of
the tail at this base is exactly the pairing of
$E^{*2}/2$, since higher insertions and the endpoint
derivative on the zero base tail vanish. This pairing is
strictly positive for both our windows (open timelike pairs
have positive density) and identical by translation. It cancels
in the translated first derivative, not in the individual
readings. The actual higher curvature terms are controlled by
\eqref{eq:fc-tail-bound}. No Huygens property for the curved
minimal massless scalar is invoked.

\subsection{Fixed aperture and separation theorem}

Choose, now and for both worlds, the positive aperture
\begin{equation}
 b=\min\{L/8,c_* /(256 B_0)\}.
 \label{eq:fc-b}
\end{equation}
This choice depends only on the profile, fixed centers and the
finite upper prior $\mu_0$, not on actual mass, gain, sign or
$s$. Keep it fixed. Define
\begin{equation}
 \lambda_b=D_b/32,\qquad U_b=2D_b+B_0,\qquad
 s_{\rm safe}=\min\{1/8,\lambda_b/(128U_b)\}.
 \label{eq:fc-safe}
\end{equation}
These are explicit positive finite constants: $D_b$ is the
coarea integral \eqref{eq:fc-coarea}. If desired one can use
$c_* /(32b)$ as a lower bound on $\lambda_b$ and
$2c^*/b+B_0$ as an upper bound on $U_b$.

\begin{theorem}[Physical front-straddling separation including mass zero]
 \label{thm:front-curvature}
In the contract \eqref{eq:fc-centers}--\eqref{eq:fc-reading},
with aperture \eqref{eq:fc-b}, for every legal independently
chosen $\mu_\sigma\in[0,\mu_0]$ and
$a_\sigma\in[a_{\min},a_{\max}]$ and every
$0<s\le s_{\rm safe}$,
\begin{equation}
 \sigma(Y_{\sigma,1}-Y_{\sigma,2})
       \ge\frac{a_{\min}\lambda_b}{2}s>0 .
 \label{eq:fc-contrast}
\end{equation}
The sign of the first-minus-second reading decides the curvature
sign without knowing either nuisance. Define the max-norm
separation of the two composite response sets by
\begin{equation}
 d_{\rm front}(s)=
 \min_{\substack{\mu_+,\mu_-\in[0,\mu_0]\\
                  a_+,a_-\in[a_{\min},a_{\max}]}}
 \max_{j=1,2}|a_+F_j(s,\mu_+)-a_-F_j(-s,\mu_-)| .
 \label{eq:fc-distance}
\end{equation}
The minimum exists, and uniformly on the stated range
\begin{equation}
 \frac{a_{\min}D_b}{64}s\le d_{\rm front}(s)
       \le16 a_{\min}U_b s .
 \label{eq:fc-bracket}
\end{equation}
Thus the exact order as $s\downarrow0$ at fixed aperture is
$\Theta(s)$, including singleton mass/gain priors. No exact
optimized leading coefficient is asserted.
\end{theorem}

\begin{proof}
The choice \eqref{eq:fc-b} and \eqref{eq:fc-direct-bounds}
give $D_b\ge256B_0$. By
\eqref{eq:fc-front-slope} and \eqref{eq:fc-tail-slope}, with
$L_j(\mu)=\partial_r F_j(0,\mu)$,
\begin{equation}
 L_2(\mu)-L_1(\mu)\le-D_b/16+8B_0
             \le-D_b/32=-\lambda_b .
 \label{eq:fc-total-slope}
\end{equation}
The baseline $F_1(0,\mu)=F_2(0,\mu)=K_b(\mu)$ is exact
by translation invariance at the flat constant potential,
including the direct term and all tail orders. That invariance
also follows on our restricted causal hulls from the chain
representation with constant intermediate multipliers; no
boundary effect is present.

On the complex disk, positivity of the direct measure and
the endpoint bound give $|H_j|\le2D_b$. Hence the complete
response is bounded by $U_b$, not just by the tail bound.
Cauchy's coefficient estimates imply $|L_j|\le4U_b$
and, uniformly for real $|r|\le1/8$ and all allowed masses,
\begin{equation}
 \begin{aligned}
 |F_j(r,\mu)-K_b(\mu)-rL_j(\mu)|
 &\le U_b\frac{(4|r|)^2}{1-4|r|}\\
 &\le32U_b r^2 .
 \end{aligned}
 \label{eq:fc-full-remainder}
\end{equation}
Now the two-entry contrast remainder is at most $64U_b s^2$.
For $r=\sigma s$, \eqref{eq:fc-total-slope} and
\eqref{eq:fc-safe} yield
\[
 \sigma\{F_1(\sigma s,\mu)-F_2(\sigma s,\mu)\}
 \ge\lambda_b s-64U_b s^2\ge\lambda_b s/2.
\]
Multiplication by the common positive gain proves
\eqref{eq:fc-contrast}.

For arbitrary independent nuisances in the opposite-sign worlds,
put $X_j=Y_{+,j}-Y_{-,j}$. Their within-world first-minus-second
contrasts have opposite signs with magnitudes each at least
$a_{\min}\lambda_b s/2$. Therefore
\[
 X_1-X_2\ge a_{\min}\lambda_b s,qquad
 \max_j|X_j|\ge\frac12|X_1-X_2|
           \ge\frac{a_{\min}D_b}{64}s .
\]
This lower bound holds for every nuisance pair, even if chosen
depending on $s$; there is no division by an individual reading
or assumption of matched baselines or gains. Continuity and
compactness imply that the minimum in \eqref{eq:fc-distance}
is attained.

For a matching order upper bound choose the legal pair
$\mu_+=\mu_-=0$, $a_+=a_-=a_{\min}$, including the singleton
cases. For each $j$ the common flat baseline cancels and
\eqref{eq:fc-full-remainder} gives
\[
 |Y_{+,j}-Y_{-,j}|\le a_{\min}(8U_b s+64U_b s^2)
                     \le16a_{\min}U_b s .
\]
The true curved massless tail is still included. This one
same-nuisance construction suffices for the upper bound of the
minimum, completing \eqref{eq:fc-bracket}.
\end{proof}

With componentwise deterministic absolute errors at most
$\epsilon$, \eqref{eq:fc-contrast} supplies a sufficient classifier
condition $2\epsilon<a_{\min}\lambda_b s/2$. More generally
uniform exact identification is possible if and only if
$2\epsilon<d_{\rm front}(s)$: the compact response sets have
disjoint closed max-norm error neighborhoods precisely under
that inequality, by the triangle inequality and the midpoint
of a minimizing pair at equality or larger. These are response
precision statements, not a trial bound.

\subsection{Scope and comparison}

The direct/tail distinction and physical scale factors of scalar
commutators are established in curved-field signalling studies
\cite{blasco-huygens,jonsson-blackhole}. The model-specific
contribution here is the pair of fixed front-straddling density
responses with independent mass and gain nuisances, not discovery
of null propagation or interior tails. The result is not a
comparison of arbitrary covariant source-to-solution maps or of
general metric reconstruction data such as
\cite{lassas-uhlmann-wang-semilinear}.
The positive aperture and safe radius are deliberately conservative,
not optimized. We do not extend the strictly interior result
of Theorem~\ref{thm:physical-curvature-tail} to a zero mass floor
at its original templates, and we do not assert a zero-mass
interior no-go. The common external coordinate-density control
and schedule remain essential; no proper-time or proper-volume
aiming is inferred. Curvature coupling other than minimal,
window-dependent gain, offsets, arbitrary geometry, curved
chronology acquisition, detector/trial costs and hardware are
outside the contract. No statement about the exact optimized
coefficient in \eqref{eq:fc-bracket} is made. The companion
diagnostic \texttt{checks/check\_qcsr15.py} checks the operator
identity, exact geometry and translated derivative factors,
convolution coefficients and spatial masses, analytic bounds
arithmetic and max-norm constants. These finite exact checks
support, not replace, the continuous proof above.

\section{One radar calibration and proper-clock worldline curvature contrasts}
\label{sec:relational-curvature}

Theorem~\ref{thm:front-curvature} removes the positive mass floor
for two fixed front-straddling, externally supplied
coordinate-density pairs. It does not construct the common
coordinate clocks or densities. Here we change the observation
contract again, for the same conformal pair. A trusted comoving
pair and time-reflection anchor, one matched symmetric radar
echo, and two point-worldline temporal smearings scheduled by
proper clocks suffice. The two worlds have the same calibration
record but generally different coordinate separations. In this
interface the front moves in the proper-clock variables: the
derivative of the massive tail's step is of the \emph{same}
aperture order as the direct-front derivative. We retain it
exactly. The result is a conditional $\Theta(s)$ scalar-response
separation, not a reconstruction of arbitrary trajectories or
metrics. The restriction to one matched echo is important.

\subsection{Matched radar preparation and fixed proper-clock schedule}

Use the preceding signature $(-+++)$, diamond, conformal pair
and curvature convention:
\[
 \begin{gathered}
 \Omega_4=\{(t,\mathbf x): |t|+|\mathbf x|<1\},
 \quad h(t)=t^2-1/15,\quad r=\sigma s,\quad
 \sigma\in\{-1,1\},\quad 0<s\le1/4,\\
 w=1+rh,\qquad \omega=w^{1/4},\qquad g_r=\omega^2\eta.
 \end{gathered}
\]
Here $s$ is known and $\sigma$ unknown. The curvature
$R_r=3rw^{-5/2}(1-r/15-rt^2/2)$ has sign $\sigma$ throughout
the diamond (the bracket is at least $103/120$ for $r=s$ and
at least one for $r=-s$). The conformal factors preserve
causal order and the two metrics have the same total proper
volume as before. Let $\phi$ be the real minimally coupled
scalar $(\Box_{g_r}-\mu)\phi=0$, with
$\mu_\sigma\in[0,\mu_0]$, fixed finite $\mu_0\ge0$, and
$a_\sigma\in[a_{\min},a_{\max}]$, $0<a_{\min}\le a_{\max}<\infty$.
Each world has one constant physical mass squared and one
constant readout gain for its two readings; they may vary
independently between worlds. Singleton mass or gain priors
are permitted. There is no additive offset or window-dependent
gain.

The trusted preparation consists of two comoving timelike
worldlines in this model, the time-reflection slice $t=0$
as a common anchor, proper clock units, and a single ideal
symmetric radar calibration. For the proof use a coordinate
representative $A$ at $\mathbf x=0$ and $B$ at
$\mathbf x=\ell_r\mathbf e_1$. This is an interior placement
for the choices below; common spatial translations with
interior causal hulls give the same scalar kernels. Neither
this spatial origin nor $\mathbf e_1$ is an extra calibration
record. The common proper time on the comoving lines anchored
at $t=0$ is
\begin{equation}
 \tau_r(t)=\int_0^t\omega_r(z)\,\dd z,\qquad
 t_r(u)=\tau_r^{-1}(u).
 \label{eq:rc-clock}
\end{equation}
Both maps are odd and strictly increasing. The time-only
metric and comoving premise, not an extra clock measurement,
give the same rate on both lines.

Fix a radar half-duration $L>0$. Observer $A$ emits at its
proper time $-L$ and receives an immediate reflection at
$+L$. Null coordinate durations on the outward and return
legs are both $\ell_r$, since the characteristic cones are
those of $\eta$. The endpoints are $-t_r(L)$ and $+t_r(L)$.
Consequently the reflection is at $t=0$, and its radar time
and distance are the usual midpoint and half-duration
\cite{dolby-gull-radar}. The required preparation is
\begin{equation}
 \ell_r=t_r(L),\qquad
 \tau_A\text{ at midpoint}=0,\qquad
 \tau_B\text{ at reflection}=0 .
 \label{eq:rc-radar}
\end{equation}
This matches the same record $(-L,+L,0)$ in both worlds
and sets $B$'s clock origin. The dependent $\ell_r$ is not
supplied as a coordinate distance to either controller.
The trusted class admits or stipulates a pair satisfying
\eqref{eq:rc-radar}; we do not give a procedure for placing
two arbitrary initially moving laboratories using one radar
echo. Neither the comoving class nor the time-reflection
anchor is inferred by these readings. A separately known
common coordinate separation, another distance measurement,
clock-rate comparison against an external clock, further
echo, or radar amplitude would be different data. The single
matched record in \eqref{eq:rc-radar} itself has no opposite-sign
separation. All scalar measurements below start after the
calibration return.

Choose the proper-duration parameters
\begin{equation}
 L=\min\{1/32,[2(\mu_0+1)]^{-1/2}\},\qquad c=d=2L,
 \qquad c_1=c,\quad c_2=c+d .
 \label{eq:rc-schedule}
\end{equation}
In particular $\mu_0 L^2/2\le1/4$. Let $f$ be the even
unit-integral bump $Z^{-1}\exp[-1/(1-z^2)]$ for $|z|<1$,
zero outside, with $Z$ its normalization. It is smooth and
positive on its open support. Put
\[
 f_b(u)=b^{-1}f(u/b),\qquad
 I_b=\int f_b^2=\kappa/b,\qquad \kappa=\int f^2>0 .
\]
First allow $0<b\le L/8$ to bound constants; later choose a
single positive $b$ independently of $s$ and the actual
nuisances. Use the same $f_b$ on $A$ centered at its proper
time $c_j$ and on $B$ centered at its proper time $c_j+L$.
For $|r|\le1/4$, $|t|\le1$ we have $1/2<\omega_r<2$.
In particular $\tau_r(1/2)>1/4$ and the latest prescribed
proper support time $5L+b\le(41/8)L<1/4$. Thus the relevant
inverses exist, $|t_r(u)|\le2|u|$ and
$L/2\le\ell_r\le2L$. All supports satisfy
\[
 |t|+|\mathbf x|\le2(5L+b)+2L\le49/128<1 .
\]
The radar events obey the same slack. Within each pair the
proper-time difference lies in $[L-2b,L+2b]$ and is strictly
positive, hence so is the coordinate time difference.
The first read precedes the second source by at least
$d-L-2b\ge3L/4$; the first source starts at $c-b>L$.
The diamond is causally convex:
$\Omega_4=I^+((-1,\mathbf0))\cap I^-((1,\mathbf0))$.
Consequently the causal hulls of compact ordered supports
(including the radar trip) are interior. Any smooth globally
hyperbolic extension agreeing on these hulls gives the same
restricted retarded answer; no reflecting boundary is imposed.

The physical source and readout are the temporal smears
\begin{equation}
 \begin{split}
 \Phi_{A,j}&=\int f_b(u-c_j)\phi(t_r(u),\mathbf0)\,\dd u,\\
 \Phi_{B,j}&=\int f_b(v-c_j-L)\phi(t_r(v),\ell_r\mathbf e_1)\,\dd v .
 \end{split}
 \label{eq:rc-smears}
\end{equation}
These denote worldline distributional smearings, justified
below, not bounded point fields. Their only programmed
weights are proper-time profiles; no external coordinate
densities, proper-volume calibration, or sign-dependent
realignment of the read center is supplied. Define the
earlier-to-later scalar commutator and reported values by
\begin{equation}
 [\Phi_{A,j},\Phi_{B,j}]=iF_j(r,\mu) I_{\rm op},\qquad
 Y_{\sigma,j}=a_\sigma F_j(\sigma s,\mu_\sigma).
 \label{eq:rc-readings}
\end{equation}
As in the preceding sections, a fresh private sign
$B_0=\pm1$ controls the Weyl intervention
$W_{B_0}=\exp(iB_0\eta_0\Phi_{A,j})$, with $\eta_0>0$ known.
The bounded Weyl relation
\[
 W_{B_0}^\dagger e^{iv\Phi_{B,j}}W_{B_0}
     =e^{ivB_0\eta_0F_j}e^{iv\Phi_{B,j}}
\]
shifts the later $\Phi_{B,j}$ law by $B_0\eta_0 F_j$. The conditional mean difference
divided by $2\eta_0$ is this scalar in a regular representation
admitting these smearings, with finite detector first
moments and a common prechoice state within the private
contrast. States can differ across windows and worlds.
The output is the ideal real contrast, not a claim about
detector dynamics, spatially finite apertures or trials.

\subsection{Physical kernel, smooth one-sided tail and timelike pullback}

The minimal-coupling action in coordinate form is
\[
 S[\phi]=\frac12\int
  \{\omega^2[(\partial_t\phi)^2-|\nabla\phi|^2]
            -\mu\omega^4\phi^2\}\,\dd^4x,\qquad
 \pi_\phi=\omega^2\partial_t\phi .
\]
Thus with $L_\phi=\partial_t(\omega^2\partial_t)-\omega^2\Delta
+\mu\omega^4$, the change to $\chi=\omega\phi$ for analysis
only gives
\begin{equation}
 L_\phi p=\omega P_V(\omega p),\quad
 P_V=\partial_t^2-\Delta+V,\quad
 V=\mu\sqrt{w}-\frac r{2w}+\frac{3r^2t^2}{4w^2}.
 \label{eq:rc-potential}
\end{equation}
This follows from $V=\mu\omega^2-\omega''/\omega$ by product
differentiation, with $\partial_r V|_0=\mu h/2-1/2$.
The potential is the actual minimal-coupling one, including
at $\mu=0$. In particular it is not replaced by a conformally
coupled wave equation. The canonical commutator of $\chi$
with $\partial_t\chi$ is $i\delta^3 I_{\rm op}$ at equal
times, since $[\phi,\pi_\phi]=i\delta^3 I_{\rm op}$,
$[\phi,\phi]=0$, and the remaining ratio of $\omega$'s
equals one on the delta. Propagating in the later variable
with zero initial displacement and unit delta initial
velocity gives, in the earlier-to-later convention,
\begin{equation}
 [\phi(x),\phi(y)]
    =i Q_r(x,y)G_V(y,x)I_{\rm op},\qquad
 Q_r(x,y)=[\omega(t_x)\omega(t_y)]^{-1},\qquad t_y>t_x .
 \label{eq:rc-kernel}
\end{equation}
The retarded inverse $G_V$ has zero spacelike contribution.
Its endpoint factors follow from the actual physical action,
not a reweighted field control.

We need a smooth coefficient up to the cone itself, rather
than only the coordinate-volume measure bounds of the preceding
section. The time-only potential admits an exact radial
construction. Fix the coordinate source time $t_0$, write
$T=t_y-t_0$, and use $\rho$ first as a signed spatial coordinate
in one space dimension. Set
$\alpha=(T+\rho)/2$, $\beta=(T-\rho)/2$.
The operator $\partial_T^2-\partial_\rho^2$ is
$\partial_\alpha\partial_\beta$. Define the characteristic
factor $U=U(r,\mu;t_0,\alpha,\beta)$ by
\begin{equation}
 \begin{split}
 U_{\alpha\beta}&=-V(t_0+\alpha+\beta)U,\qquad
 U(\alpha,0)=U(0,\beta)=1,\\
 U(\alpha,\beta)&=1-\int_0^\alpha\!\dd a\int_0^\beta\!\dd b'\,
          V(t_0+a+b')U(a,b').
 \end{split}
 \label{eq:rc-characteristic}
\end{equation}
We suppress common $r,\mu,t_0$ arguments in the right-hand
side. A smooth time-only extension may be used for the
calculation, with the actual potential on every time in
the causal hulls. Iterating \eqref{eq:rc-characteristic}
gives an absolutely convergent rectangular Volterra series:
the term with $n$ factors is $(-\alpha\beta)^n$ times the
integral of
\[
 \prod_{i=1}^n V(t_0+\alpha x_i+\beta y_i)
\]
over the two ordered simplices
$0\le x_n\le\cdots\le x_1\le1$,
$0\le y_n\le\cdots\le y_1\le1$.
Their total volume is $(n!)^{-2}$, giving an absolute
bound $(|\alpha\beta|M)^n/(n!)^2$ for bounded potential $M$.
The same expression defines a smooth extension to signed
$\alpha,\beta$ near the cone. On any fixed compact parameter
set, any fixed finite number of derivatives in $r,\mu,t_0,
\alpha,\beta$ has a summable majorant of the form a polynomial
in $n$ times $D_k^n/(n!)^2$, by Leibniz and the bounded
potential derivatives there. In differentiating powers one
uses their polynomial expressions, not division by
$\alpha\beta$ at zero. Thus the entire series is smooth with
uniform differentiated bounds on these sets, including
$\beta=0$ and $\mu=0$. Uniqueness and the symmetric
potential arguments imply $U(\alpha,\beta)=U(\beta,\alpha)$.

The one-dimensional retarded kernel is
\[
 G_1(T,\rho)=\tfrac12\theta(\alpha)\theta(\beta)U(\alpha,\beta).
\]
Indeed $P_1=\partial_\alpha\partial_\beta+V$ cancels its
interior by \eqref{eq:rc-characteristic}; the edge terms vanish
since the tangential boundary derivatives of $U$ are zero.
The remaining term is $\tfrac12\delta(\alpha)\delta(\beta)
=\delta(T)\delta(\rho)$ with absolute coordinate Jacobian
$1/2$. Retarded uniqueness fixes the kernel. In three
space dimensions for $\rho>0$, the radial descent operator
$D_\rho=-(2\pi\rho)^{-1}\partial_\rho$ intertwines
$P_1=\partial_T^2-\partial_\rho^2+V$ and
$P_3=P_1-(2/\rho)\partial_\rho$, since $V$ depends only on
time. Differentiating $G_1$ at $T>0$ gives
\begin{equation}
 \begin{split}
 G_V(T,\rho)&=\frac{\delta(T-\rho)}{4\pi\rho}
                +\theta(T-\rho)\mathcal W(r,\mu;t_0,T,\rho),\\
 \mathcal W&=-\frac{U_\alpha-U_\beta}{8\pi\rho},
 \qquad \alpha=(T+\rho)/2,\quad\beta=(T-\rho)/2 .
 \end{split}
 \label{eq:rc-descent}
\end{equation}
Here $\rho$ is the three-dimensional spatial distance. The
direct coefficient uses $U(\alpha,0)=1$, not a first-order
approximation. The entire one-sided smooth tail is retained.

There is no extra radial-origin or tip source in this
descent. For positive $T$, near $\rho=0$ the smooth
$U((T+\rho)/2,(T-\rho)/2)$ is even in signed $\rho$, so
$\partial_\rho U/\rho$ is smooth even and defines a smooth
radial function. To check the initial data with a spatial
test $\psi$ and its sphere average $\bar\psi$, the descended
kernel at $T>0$ has pairing
\[
 -2\int_0^\infty\rho\,(\partial_\rho G_1)\bar\psi\,\dd\rho
 =2\int_0^\infty G_1(\bar\psi+\rho\bar\psi')\,\dd\rho.
\]
There is no lower endpoint term because of $\rho$.
On $0\le\rho\le T$, $U-1=O(T^2)$ and its first $T$
derivative is $O(T)$, by the same characteristic series.
The pairing is $T\bar\psi(T)+O(T^3)$, with derivative of
the error $O(T^2)$ by bounded differentiation and the
moving upper limit. Thus initial displacement is zero and
initial velocity is the unit spatial delta. The
intertwining at positive time, including distributional
differentiation at the nonzero cone, and these initial data
give the actual retarded inverse by uniqueness. Retarded
extension generates no extra point-supported distribution
at the tip. Finite propagation on our causal hulls removes
any dependence on the smooth exterior extension.

On the forward cone $U_\alpha(\alpha,0)=0$ and
$U_\beta(\alpha,0)=-\int_0^\alpha V(t_0+a)\dd a$. Hence
\begin{equation}
 \mathcal W(r,\mu;t_0,\rho,\rho)
    =-\frac1{8\pi\rho}\int_0^\rho V(t_0+a)\,\dd a,\qquad
 \mathcal W(0,\mu;t_0,L,L)=-\frac{\mu}{8\pi}.
 \label{eq:rc-conetrace}
\end{equation}
There is no extra cone delta from the tail. Higher
insertions have a factor $\beta^n$ and give zero first
characteristic derivative on $\beta=0$ for $n\ge2$.
At $\mu=0$, $r=0$ the base tail is zero, but
$\partial_r U|_{0,0}=\alpha\beta/2$ from
$\partial_r V|_{0,0}=-1/2$, giving
$\partial_r\mathcal W|_{0,0}=1/(16\pi)$.
Thus no Huygens property is assumed for the actual curved
minimal massless field.

We now justify the cross-worldline distributional pullback
in \eqref{eq:rc-smears}. Near the compact pair supports
$T>0$ and $\rho=\ell_r\ge L/2>0$. The direct delta and the
tail step in \eqref{eq:rc-descent}, with their smooth
coefficients, have wavefront set contained in the nonzero
conormal bundle of the smooth hypersurface $T-\rho=0$,
away from the tip. Under the embedding of the two proper
times into the two spacetime lines, the conormal
$\dd(T-\rho)$ pulls back to
$(-t_r'(u),t_r'(v))$. It is never zero, since the two
tangents are positive timelike. Thus the normal set of
the embedding misses the wavefront set; the distributional
pullback exists. The smooth endpoint factors in
\eqref{eq:rc-kernel} preserve this conclusion. This is a
pullback of distributions, not evaluation of a singular
kernel at a point. For the optional Weyl realization in
a regular Hadamard quasifree field representation,
the same microlocal nonintersection holds for the
two-point distribution along a timelike line (the nonzero
characteristic covectors are null, so cannot annihilate a
timelike tangent), including at coincident proper times.
The compact smooth temporal smear then has finite
two-point pairing and the corresponding one-particle
norm. This is the standard timelike restriction framework
\cite{fewster-worldline-qi}; it neither asserts a bounded
instantaneous point field nor permits arbitrary singular
states. Our theorem concerns the ideal scalar commutator
and finite-first-moment contrast stipulated above.

\subsection{Direct delta after clock integration and the translated slope}

The actual proper-time null arrival from $A$ at time $u$ is
\begin{equation}
 q_r(u)=\tau_r(t_r(u)+\ell_r).
 \label{eq:rc-arrival}
\end{equation}
In the direct term of \eqref{eq:rc-descent},
$\partial_v[t_r(v)-t_r(u)-\ell_r]=1/\omega_r(t_r(v))>0$.
Thus integrating the distributional delta in $B$'s proper
time $v$ cancels precisely the $B$ endpoint factor in
$Q_r$. For a source center $z=c_j$ the physical direct
contribution to $F_j$ is
\begin{equation}
 H_z(r)=\frac1{4\pi\ell_r}\int
 f_b(u-z) f_b(q_r(u)-z-L)\,
 \frac{\dd u}{\omega_r(t_r(u))}.
 \label{eq:rc-direct}
\end{equation}
No read center is changed to $q_r(u)$ in the experiment;
$q_r$ enters only through kernel evaluation.

For $K(t)=(t^3/3-t/15)/4$, implicit differentiation of the
clock relation gives the real Taylor expansions on our
compact time ranges
\[
 \begin{split}
 \tau_r(t)&=t+rK(t)+O(r^2),\\
 t_r(u)&=u-rK(u)+O(r^2),\qquad
 \ell_r=L-rK(L)+O(r^2),\\
 q_r(u)&=u+L+r A(u)+O(r^2),\\
 A(u)&=K(u+L)-K(u)-K(L)=Lu(u+L)/4 .
 \end{split}
\]
The last expression includes the world-dependent separation
from the one matched calibration. At $r=0$ each direct
reading is $I_b/(4\pi L)$. The derivative of the factor
$1/\ell_r$ is identical for both windows and cancels in
their difference; $\partial_r[\omega_r(t_r(u))^{-1}]|_0
=-h(u)/4$. Put $\Delta A(u)=A(u+d)-A(u)
=Ld(2u+d+L)/4$. Translate the second window back to
the first in the derivative of \eqref{eq:rc-direct}:
\[
 \begin{split}
 H'_{c+d}(0)-H'_c(0)=\frac1{4\pi L}\int
 \bigg\{&-\frac{h(u+d)-h(u)}4 f_b(u-c)^2\\
 &+\Delta A(u) f_b(u-c) f'_b(u-c)\bigg\}\,\dd u .
 \end{split}
\]
Evenness gives $\int u f_b(u-c)^2\dd u=c I_b$.
The second integral is $-\tfrac12\int \Delta A'(u)
f_b(u-c)^2\dd u=-Ld I_b/4$ by integration by parts:
the smooth compact support gives no boundary term.
Consequently the exact, mass-independent slope is
\begin{equation}
 H'_{c+d}(0)-H'_c(0)=-\gamma I_b,\qquad
 \gamma=\frac{d(2c+d+L)}{16\pi L}>0 .
 \label{eq:rc-front-slope}
\end{equation}
For the specified $c=d=2L$, $\gamma=7L/(8\pi)$.
This is exact at first order for the finite even
temporal aperture, without assuming a point limit.

\subsection{Moving massive step, fixed aperture and real uniform remainder}

Compose the smooth tail coefficient in \eqref{eq:rc-descent}
with the proper times and endpoints:
\[
 S(r,u,v;\mu)=
 \frac{\mathcal W(r,\mu;t_r(u),t_r(v)-t_r(u),\ell_r)}
      {\omega_r(t_r(u))\omega_r(t_r(v))}.
\]
Then the full physical tail contribution to the pair
centered at $z$ is
\begin{equation}
 J_z(r,\mu)=\iint f_b(u-z)f_b(v-z-L)
       \theta(v-q_r(u))S(r,u,v;\mu)\,\dd u\,\dd v .
 \label{eq:rc-tail}
\end{equation}
The step follows by monotonicity of $t_r$; unlike the delta,
there is no Jacobian in the step. Thus $F_j=H_{c_j}+J_{c_j}$.

The coefficient $S$ has a smooth extension from either side
of the arrival graph by \eqref{eq:rc-characteristic}.
On the two enlarged proper-time rectangles with widths
$L/8$ (rather than the final $b$), $|r|\le1/4$,
$\mu\in[0,\mu_0]$, the clock inverses are smooth and
the separation is bounded below by $L/2$. The source time
$t_0\le33L/4$, the pair time difference $0<T\le5L/2$, and
$\rho=\ell_r\le2L$ give $|\alpha|,|\beta|\le9L/4$.
All times in the characteristic integrals therefore have
$|t|\le51L/4\le51/128<1$. The short segment from a
supported read time to the arrival has positive coordinate
difference between its supported value and $\ell_r$, and
obeys the same bounds. Thus uniform smoothness of the
characteristic series and the clock inverses proves that
$S$ and each fixed finite order of its derivatives are
uniformly bounded on these real compact sets. In particular
define
\begin{equation}
 C=\max|\partial_r S(r,u,v;\mu)|
 \label{eq:rc-C}
\end{equation}
over the two enlarged pair rectangles and the stated compact
$r,\mu$ ranges, where the derivative holds $u,v$ fixed.
This is a finite prior-dependent supremum of the explicit
series formula and could equally be replaced by any upper
majorant obtained from its differentiated factorial bounds.
It is chosen before $b$ and independent of the smaller
aperture. There is no claim that the derivative of the full
step pairing is bounded independently of $b$.

At $r=0$, $q_0(u)=u+L$, $q'_0(u)=A(u)$ and by
\eqref{eq:rc-conetrace},
$S(0,u,u+L;\mu)=-\mu/(8\pi)$. Using the moving lower limit
in the $v$ integral gives exactly
\begin{align}
 J'_z(0,\mu)&=I_z(\mu)
       +\frac{\mu}{8\pi}\int f_b(u-z)^2 A(u)\,\dd u,
 \label{eq:rc-moving}\\
 I_z(\mu)&=\iint f_b(u-z)f_b(v-z-L)\theta(v-u-L)
                  \partial_r S(0,u,v;\mu)\,\dd u\,\dd v,
 \nonumber\\
 |I_z(\mu)|&\le C .
 \nonumber
\end{align}
The sign of the boundary contribution is positive:
$\partial_r\theta(v-q_r)=-q'_r\delta(v-q_r)$ and
the baseline cone coefficient is negative. The bound on
$I_z$ uses positive unit-integral temporal weights. On
subtracting the two translated readings, evenness of the
bump squared gives
\[
 J'_{c+d}(0,\mu)-J'_c(0,\mu)
 = I_{c+d}(\mu)-I_c(\mu)
   + \frac{\mu Ld(2c+d+L)}{32\pi} I_b .
\]
Thus by \eqref{eq:rc-front-slope}, the complete slope is
\begin{equation}
 \partial_r(F_2-F_1)(0,\mu)
   =-\gamma(1-\mu L^2/2) I_b + E(\mu,b),\qquad
 |E(\mu,b)|\le2C .
 \label{eq:rc-total-slope}
\end{equation}
The moving step term has order $I_b=\kappa/b$, and cannot
be absorbed in a width-independent error for positive
mass. The $O(1)$ bound applies to the nonboundary
derivative, including all curvature-dependent insertions,
clock changes, endpoint factors and displacement of the
smooth coefficient. At $\mu=0$ the moving baseline step
term vanishes, but the actual curvature tail need not:
its first insertion at the flat massless base is the
constant step described above, whose translated first
derivatives agree. Higher curvature terms remain in the
full retarded response.

By \eqref{eq:rc-schedule}, $1-\mu L^2/2\ge3/4$ on the
whole prior. Fix the positive aperture now:
\begin{equation}
 b=\min\{L/64,\gamma\kappa/[8(C+1)]\},\qquad
 \lambda_b=\gamma\kappa/(2b)>0 .
 \label{eq:rc-b}
\end{equation}
Then $2C\le\gamma I_b/4$ and
$\partial_r(F_2-F_1)(0,\mu)\le-\lambda_b$ for every
$\mu\in[0,\mu_0]$. Only the prior, even profile and
chosen proper durations enter this selection. Keep the
aperture fixed as $s\downarrow0$.

At zero curvature the complete baseline
$F_1(0,\mu)=F_2(0,\mu)=K_b(\mu)$ agrees by translation:
$t_r$ is the identity at zero, $\ell_0=L$, and the potential
is the constant $\mu$, including its entire massive tail.
To control the physical front at nonzero curvature put
\[
 M_q=\max|\partial_r q_r(u)|,\qquad
 r_b=\min\{1/8,b/[4(M_q+1)]\}>0 ,
\]
where the maximum is over the enlarged source intervals
$|u-c_j|\le L/8$ and $|r|\le1/4$, finite by
\eqref{eq:rc-clock} and \eqref{eq:rc-arrival}.
For $|r|\le r_b$, $|q_r(u)-u-L|\le b/4$.
At the actual source center $u=c_j$, the two times
$v=c_j+L\pm b/2$ in the open read support have opposite
signs of $v-q_r(u)$; hence open timelike and spacelike
regions both occur for each allowed sign on this radius.
It is a true front-straddling proper-time aperture, not
just a null-center calculation at $r=0$.

At fixed $b$ the direct expression \eqref{eq:rc-direct}
is twice continuously differentiable in real $r$ by ordinary
differentiation on the compact $u$ interval. The bumps
are smooth but generally not analytic, and no complex
analytic expansion of their moving arguments is used.
For \eqref{eq:rc-tail} write the inner integral with the
lower limit $q=q_r(u)$ and a fixed upper limit $V_*$ beyond
both the read support and arrival, within the enlarged
read interval (the arrival differs from its nominal read
center by at most $5b/4$). With $g(v)=f_b(v-z-L)$, the
integral $T_r(u)=\int_q^{V_*} g(v)S(r,u,v;\mu)\dd v$ has
derivatives
\begin{align*}
 \partial_r T_r
 &=\int_q^{V_*}g\,\partial_r S\,\dd v
   -q' g(q)S(r,u,q;\mu),\\
 \partial_r^2T_r
 &=\int_q^{V_*}g\,\partial_r^2 S\,\dd v
   -2q' g(q)\partial_r S(r,u,q;\mu)
   -q''g(q)S(r,u,q;\mu)\\
 &\hspace{1em}-(q')^2
     [g'(q)S(r,u,q;\mu)+g(q)\partial_v S(r,u,q;\mu)] .
\end{align*}
Here primes on $q$ mean $r$ derivatives at fixed $u$,
and derivatives of $S$ hold its other arguments fixed.
These formulas hold also if the arrival exits the smaller
bump support, since $g$ extends smoothly by zero. They
explicitly include the two mixed boundary derivatives
and the derivative of the bump on the boundary. Every
term is bounded for the fixed positive $b$ uniformly on
$|r|\le r_b$, the full mass interval and the compact
source interval. This follows from the smooth extension,
bounded derivatives of the characteristic series, clock
inverses and finite fixed-bump derivative norms; these
derivatives are also continuous in $\mu$.
There is no singular product on the moving boundary after
the proper time integration.

Define the finite constants (at the chosen $b$)
\begin{equation}
 P_b=\max|\partial_rF_j(r,\mu)|,\quad
 N_b=\tfrac12\max|\partial_r^2F_j(r,\mu)|,\quad
 s_{\rm safe}=\min\{r_b,\lambda_b/[4(N_b+1)]\},
 \label{eq:rc-safe}
\end{equation}
where the maxima range over both $j$, $|r|\le r_b$ and all
$\mu\in[0,\mu_0]$. They are explicit compact suprema of
the response formulas and may equally be bounded by the
differentiated series and the known bump norms. They need
not be independent of the finally fixed width, but do not
vary with the actual nuisance values. Real Taylor's theorem
now gives uniformly
\begin{equation}
 |F_j(r,\mu)-K_b(\mu)-r\partial_rF_j(0,\mu)|
 \le N_b r^2,\qquad |r|\le r_b .
 \label{eq:rc-remainder}
\end{equation}
No simultaneous $b\to0$ and $s\to0$ exchange is used.

\subsection{Composite response-set separation}

\begin{theorem}[Relational curvature-sign separation with one matched radar echo]
 \label{thm:relational-curvature}
In the contract \eqref{eq:rc-radar}--\eqref{eq:rc-readings},
with the fixed aperture \eqref{eq:rc-b}, for every legal
independent mass and gain selection and every
$0<s\le s_{\rm safe}$,
\begin{equation}
 \sigma(Y_{\sigma,1}-Y_{\sigma,2})
       \ge a_{\min}\lambda_b s/2>0 .
 \label{eq:rc-contrast}
\end{equation}
In particular the sign of the first-minus-second scalar
reading determines the curvature sign without either
nuisance. Define
\begin{equation}
 d_{\rm rad}(s)=
 \min_{\substack{\mu_+,\mu_-\in[0,\mu_0]\\
                  a_+,a_-\in[a_{\min},a_{\max}]}}
 \max_{j=1,2}|a_+ F_j(s,\mu_+)-a_-F_j(-s,\mu_-)| .
 \label{eq:rc-distance}
\end{equation}
The minimum is attained and
\begin{equation}
 \frac{a_{\min}\lambda_b}{2}s\le d_{\rm rad}(s)
                  \le2a_{\min}P_b s,\qquad
 0<s\le s_{\rm safe}.
 \label{eq:rc-bracket}
\end{equation}
The exact order is $\Theta(s)$, including the zero-mass
endpoint and singleton nuisance intervals. No optimized
leading coefficient is asserted.
\end{theorem}

\begin{proof}
By \eqref{eq:rc-total-slope}--\eqref{eq:rc-b}, the linear
coefficient of $F_2-F_1$ is at most $-\lambda_b$ for
every mass. The common baseline and
\eqref{eq:rc-remainder} imply, for $r=\sigma s$,
\[
 \sigma\{F_1(\sigma s,\mu)-F_2(\sigma s,\mu)\}
 \ge\lambda_b s-2N_b s^2\ge\lambda_b s/2,
\]
using \eqref{eq:rc-safe}. Multiplication by the common
positive gain proves \eqref{eq:rc-contrast}. For any
independent nuisance pairs in the two worlds put
$X_j=Y_{+,j}-Y_{-,j}$. The signed contrasts have opposite
signs each with magnitude at least $a_{\min}\lambda_b s/2$.
Consequently
\[
 X_1-X_2\ge a_{\min}\lambda_b s,\qquad
 \max_j |X_j|\ge \tfrac12|X_1-X_2|
                 \ge a_{\min}\lambda_b s/2 .
\]
This is the pointwise lower bound for every nuisance
pair, including pairs varying with $s$, with no division
by a reading and no assumption of common unknown
gains between worlds. Continuity of the integrated
responses and compactness of priors give attainment
of the minimum.

For a matching order upper bound choose the legal
same-nuisance pair $\mu_+=\mu_-=0$ and
$a_+=a_-=a_{\min}$, valid for singleton priors as well.
Using the mean-value bound for the \emph{complete}
responses on $[-s,s]$ gives
\[
 |Y_{+,j}-Y_{-,j}|
 \le a_{\min}|F_j(s,0)-F_j(-s,0)|
 \le 2a_{\min}P_b s .
\]
The curved massless tail is retained. This yields
the upper bound in \eqref{eq:rc-bracket}, completing
the proof. Positivity of $P_b$ follows also from the
nonzero translated slope. Appending the matched one
echo does not change the distance because its record
is identical in both worlds.
\end{proof}

\subsection{Boundary of the access contract: one echo, not a timetable}
\label{sec:rc-echo-scope}

The preceding theorem does not supply any later echo data.
To delimit the comparison, consider instead the \emph{different}
access to an emission-to-return timetable for the trusted
comoving reflector. With coordinate shift $\ell>0$ write
$R_\ell(u)=\tau_r(t_r(u)+\ell)$. For our matched preparation
this shift is $\ell_r=t_r(L)$, not the observed proper
half-duration $L$. If a fixed proper dwell $b_0\ge0$ is
allowed at $B$ (zero for immediate reflection), the
hypothetical echo map is $E(u)=R_\ell(R_\ell(u)+b_0)$.
Set $J(t)=\omega'(t)/\omega(t)$ (not the tail $J_z$). Then
\[
 J'(t)=\frac{r[1-r(t^2+1/15)]}{2w^2},
\]
\[
 R_\ell'(u)=\frac{\omega(t+\ell)}{\omega(t)},\qquad
 R_\ell''(u)=\frac{R_\ell'(u)}{\omega(t)}
                 [J(t+\ell)-J(t)],\quad t=t_r(u).
\]
For $|t|\le1$, $|r|\le1/4$ the bracket in $J'$ lies in
$[11/15,19/15]$, so $J'$ has sign $\sigma$ and
\[
 k_-s\le |J'(t)|\le k_+s,\qquad
 k_-=88/375,\quad k_+=152/135 .
\]
When all legs lie inside the stipulated region, $R_\ell'$
is between $1/4$ and $4$, and
$(k_-/8)s\ell\le|R_\ell''|\le8k_+s\ell$, with sign $\sigma$.
The two terms in
\[
 E''(u)=R_\ell''(R_\ell(u)+b_0)R_\ell'(u)^2
          +R_\ell'(R_\ell(u)+b_0)R_\ell''(u)
\]
have this same sign, giving
$(5k_-/128)s\ell\le |E''|\le160k_+s\ell$.
For three equally spaced \emph{emission} times
$u-\Delta,u,u+\Delta$ within a valid interval, the three
return readings have second difference
\[
 E(u+\Delta)-2E(u)+E(u-\Delta)
 =\int_{-\Delta}^{\Delta}(\Delta-|v|)E''(u+v)\,\dd v .
\]
It has sign $\sigma$ and magnitude $\Theta(sL\Delta^2)$ for
the matched $\ell=\ell_r\in[L/2,2L]$. (Equally spaced
return \emph{values} by definition would instead have
zero second difference.) Thus a richer comoving echo
timetable would already supply sign information; none
of those extra samples is in \eqref{eq:rc-readings}.
The proper read centers there are programmed durations,
not observed light-arrival times.

Conversely a general moving reflector outside the trusted
comoving class can imitate an echo-only timetable in flat
space: for any smooth local echo map $E(u)>u$ with
$E'(u)>0$, an instantaneous reflection on the curve
\[
 t_m(u)=\tfrac12(u+E(u)),\qquad
 x_m(u)=\tfrac12(E(u)-u)
\]
has the prescribed outward and return null legs, with
$t'_m>0$ and $|\dd x_m/\dd t_m|
=|(E'-1)/(E'+1)|<1$. This matches only the echo timetable,
not any scalar contrasts; if additional B-clock or dwell
records are fixed, more constraints are needed. It is not
a comparator within the comoving theorem. These observations
are a scope guardrail, not extra observations used in its
proof.

Radar time and distance are established relational controls
\cite{dolby-gull-radar}, as are microlocal timelike
restrictions \cite{fewster-worldline-qi}, physical endpoint
factors and characteristic/timelike field contributions
\cite{blasco-huygens,jonsson-blackhole}. Our narrower result
is the conditional two-scalar separation after the matched
single echo on this particular minimal-coupling conformal
pair, with the exact moving-boundary term in
\eqref{eq:rc-total-slope}. The aperture and constants are
sufficient, not optimal. Neither arbitrary geometry or
trajectory acquisition, a construction of the trusted anchor,
general detector controls, finite spatial aperture,
hardware or trial costs is established. The companion
\texttt{checks/check\_qcsr16.py} checks the clock and operator
identities, translated direct and moving-step coefficients,
radial normalization and variable-potential cone trace,
geometry, echo-guardrail arithmetic and max-norm factors.
These finite exact checks support, not replace, the analytic
proof.

\section{Finite physical Fermi apertures after one matched radar calibration}
\label{sec:finite-fermi-apertures}

The preceding proper-clock theorem uses spatially pointlike worldlines.
We now retain its matched preparation and replace each temporal worldline
smearing by a compact spacetime smearing with a strictly positive physical
spatial radius. The spatial profile is a prescribed density of displacement
labels under the exact spacelike Fermi exponential, not a common coordinate
density or an induced proper-volume profile. The new premise is trusted local
Fermi addressing. The radius is chosen once, after the temporal width and
before the curvature limit. No new calibration record is added. We prove the
same uniform order-$s$ composite separation for this physical aperture,
including zero mass squared.

\subsection{Matched preparation and physical displacement densities}
\label{ff:setup}

Use the signature $(-+++)$, curvature convention and conformal pair of
Section~15:
\[
\begin{gathered}
 \Omega_4=\{(t,\mathbf x): |t|+|\mathbf x|<1\},\qquad
 h(t)=t^2-1/15,\\
 w=1+rh,\quad \omega=w^{1/4},\quad g_r=\omega^2\eta,
 \qquad r=\sigma s,\quad \sigma\in\{-1,1\},\quad 0<s\leq1/4.
\end{gathered}
\]
The scalar curvature is
$3rw^{-5/2}(1-r/15-rt^2/2)$ and has sign $\sigma$ throughout the
diamond. Here $s$ is known and $\sigma$ is unknown. The field is the real
minimally coupled scalar $(\Box_{g_r}-\mu)\varphi=0$. Fix finite
$\mu_0\geq0$ and $0<a_{\min}\leq a_{\max}<\infty$. In each candidate
world the physical mass squared $\mu_\sigma\in[0,\mu_0]$ and gain
$G_\sigma\in[a_{\min},a_{\max}]$ are constant across its two readings
but are independently selectable in the two worlds. We allow singleton
priors. There is neither an additive offset nor a separate gain for each
window. The capital $G_\sigma$ denotes the gain to distinguish it from
the physical spatial aperture radius $a$.

The trusted class still consists of two comoving geodesics and a
time-reflection preparation anchor. For proof use representatives
$\mathbf x_A=0$ and $\mathbf x_B=\ell_r\mathbf e_1$; the coordinate
origin and orientation are not reported data. Common spatial translations
with interior causal hulls work equally well. Let
\[
 \tau_r(t)=\int_0^t\omega_r(z)\,dz,\qquad t_r=\tau_r^{-1}.
\]
These maps are odd and increasing. The conformal causal cones are those
of Minkowski space. Hence immediate radar reflection between comoving
worldlines takes coordinate time $\ell_r$ on each leg. If A emits at
proper time $-L$ and receives at $+L$, then the reflection is at $t=0$ and
\begin{equation}
 \ell_r=t_r(L),\qquad
 \tau_A(\text{midpoint})=0,\qquad \tau_B(\text{reflection})=0 .
 \label{ff:radar}
\end{equation}
The single calibration transcript $(-L,+L,0)$ agrees exactly in the two
worlds. The coordinate separation may differ; it is not an additional
input to the controller. The matched preparation is stipulated, not a
procedure to arrange arbitrary moving observers using a single echo.

As in the preceding theorem set
\begin{equation}
 L=\min\{1/32,[2(\mu_0+1)]^{-1/2}\},\qquad
 c=d=2L,\qquad c_1=c,\quad c_2=c+d .
 \label{ff:schedule}
\end{equation}
Let $f$ be the even unit-integral $C^\infty$ bump proportional to
$\exp[-1/(1-z^2)]$ on $|z|<1$ and zero elsewhere. Put
$f_b(u)=b^{-1}f(u/b)$, $\kappa=\int f^2>0$, and
$I_b=\int f_b^2=\kappa/b$. We will recover the preceding proper-clock
choice of $b>0$, with $b\leq L/64$, below. The read center for source
center $c_j$ is $c_j+L$.

For either central geodesic $X=A,B$, at central proper time $u$ let
$E_i(u)$ be a parallel transported orthonormal spatial triad orthogonal
to its four-velocity. The physical addressing map is the exact
spacelike exponential
\begin{equation}
 Z_X(r,u,\boldsymbol\xi)
 =\exp^{g_r}_{(t_r(u),\mathbf x_X)}
       \left(\sum_{i=1}^3\xi_i E_i(u)\right),\qquad
 |\boldsymbol\xi|\leq a .
 \label{ff:exponential}
\end{equation}
The geodesic is parametrized from affine parameter zero to one, so its
physical length is $|\boldsymbol\xi|$. The central proper clock label
$u$ is not the individual proper time of an off-axis particle.
Let $p$ be the radial unit-integral smooth density proportional to
$\exp[-1/(1-|\boldsymbol\xi|^2)]$ for $|\boldsymbol\xi|<1$, zero
outside, and $p_a(\boldsymbol\xi)=a^{-3}p(\boldsymbol\xi/a)$.
Define the two physical source/readout pairs by
\begin{align}
 \Phi_{A,j}^{(a)}
 &=\int du\,d^3\xi\, f_b(u-c_j)p_a(\boldsymbol\xi)
                       \varphi(Z_A(r,u,\boldsymbol\xi)),\\
 \Phi_{B,j}^{(a)}
 &=\int dv\,d^3\zeta\, f_b(v-c_j-L)p_a(\boldsymbol\zeta)
                       \varphi(Z_B(r,v,\boldsymbol\zeta)).
 \label{ff:smears}
\end{align}
These are pushforwards of the stated label densities. If expressed in
coordinates, the resulting test density is the original density
divided by $|\det DZ_X|$ at the inverse chart. As a scalar test relative
to invariant spacetime volume it is divided additionally by
$\sqrt{|\det g_r|}=\omega^4$. In the label integral itself there is no
additional endpoint Jacobian. We do not insert an induced slice-volume
factor or measure a separate volume normalization. The coordinate
pushforwards generally differ across worlds. Rotating either
transported triad by a constant rotation does not change the radial
density or the observable. Fermi addressing and the prescribed
displacement weights are trusted controls; ambient metric components,
the chart Jacobian, slice volumes, lapse, echo amplitudes or additional
clock timings are not separately reported. This is not a claim of
metric-blind construction of the addressing device.

\subsection{Uniform charts, tilted slices and ordered support}
\label{ff:chart}

We justify the exact exponential and compact support uniformly.
Write $J(t)=\omega'(t)/\omega(t)$. The nonzero Christoffel symbols,
up to lower-index symmetry, are
$\Gamma^0_{00}=J$, $\Gamma^0_{ij}=J\delta_{ij}$,
$\Gamma^i_{0j}=J\delta^i_j$. Thus
$U=\omega^{-1}\partial_t$ is a unit geodesic tangent, and
$E_i=\omega^{-1}\partial_{x_i}$ are orthogonal, orthonormal and
parallel along it: the derivative of $\omega^{-1}$ cancels the
connection term. For $|r|\leq1/4$, $|t|\leq1$,
$3/4\leq w\leq5/4$ and $1/2<\omega<4/3$.
On $I=[0,6L]$, with a slightly enlarged open interval understood,
$t_r(u)$ exists since $\tau_r(1/2)>1/4$ and $6L\leq3/16$.
In particular
\[
 |t_r(u)|\leq2u\leq12L<1/2,\qquad
 3L/4\leq\ell_r\leq2L,\qquad t_r'(u)=1/\omega_r(t_r(u)).
\]

Use affine parameter $l\in[0,1]$ in \eqref{ff:exponential}.
The exact equations and initial conditions are
\begin{align}
 \ddot t&=-J(t)(\dot t^2+|\dot{\mathbf x}|^2),&
 \ddot{\mathbf x}&=-2J(t)\dot t\,\dot{\mathbf x},\\
 (t,\mathbf x)(0)&=(t_r(u),\mathbf x_X),&
 (\dot t,\dot{\mathbf x})(0)&=(0,\boldsymbol\xi/\omega_r(t_r(u))).
 \label{ff:ode}
\end{align}
Differentiation using these equations yields
$\frac{d}{dl}[\omega^2(-\dot t^2+|\dot{\mathbf x}|^2)]=0$.
Its initial value is $|\boldsymbol\xi|^2$; for nonzero displacement the
geodesic is spacelike and normal to the central line at the base, with
length exactly $|\boldsymbol\xi|$. At zero displacement the solution is
constant in $l$. Smooth ODE dependence about these constant solutions,
on a slightly enlarged compact time slab and by a finite subcover of
the compact parameters $(r,u)$, gives a common $a_{\rm chart}>0$
with solutions on all of $[0,1]$, staying in the slab and smooth
jointly in $r,u,\boldsymbol\xi$. Every fixed-order derivative is
bounded on the resulting compact parameter sets. The smooth dependence
of the initial positions, including $\ell_r$, is included here.

Linearization at the constant solution gives
\begin{equation}
 \begin{gathered}
 Z_X(r,u,0)=(t_r(u),\mathbf x_X),\\
 \partial_u Z_X(r,u,0)=(t_r'(u),0),\qquad
 \partial_{\boldsymbol\xi} Z_X(r,u,0)
       =(0,\omega_r(t_r(u))^{-1}I_3).
 \end{gathered}
 \label{ff:chartdiff}
\end{equation}
In the last expression the variational geodesic is affine in $l$.
By strictness of the timelike and spacelike inequalities at the center,
the $u$ tangent remains future timelike and the fixed-$u$ slice
remains spacelike after a uniform shrinkage. To obtain injectivity on
the entire tube, compose $Z_X$ with
$(t,\mathbf x)\mapsto(\tau_r(t),\omega_r(t)(\mathbf x-\mathbf x_X))$,
a diffeomorphism on the slab. The composed map has value $(u,0)$ and
Jacobian $I_4$ at $\boldsymbol\xi=0$. Shrink the radius so its Jacobian
differs from $I_4$ in operator norm by less than $1/2$ uniformly
on the convex label domain $I\times B(a_{\rm chart})$. Integrating the
derivative on the segment joining two label points bounds their image
distance below by one half their label distance. This proves global
injectivity there; the inverse function theorem gives a smooth
inverse, with open enlargement at support endpoints. Each fixed-$u$
spatial Jacobian can likewise be kept uniformly close to
$\omega_r(t_r(u))^{-1} I_3$, while its time component is arbitrarily
small. The segment estimate makes distinct points of a slice spacelike
separated in the conformal coordinates.

The slices are in general \emph{not} equal-coordinate-time slices.
For an explicit verification, put $K(t)=t^3/12-t/60$.
At $r=0$, $\partial_r J(t)=t/2$, and differentiation of
\eqref{ff:ode} at fixed $u,\boldsymbol\xi$ gives
\begin{align}
 \left.\partial_r t(l)\right|_0
 &=-K(u)-u|\boldsymbol\xi|^2l^2/4,\\
 \left.\partial_r\mathbf x(l)\right|_0
 &=\mathbf x_X'(0)-l h(u)\boldsymbol\xi/4,
 \qquad
 \mathbf x_A'(0)=0,\quad \mathbf x_B'(0)=-K(L)\mathbf e_1 .
 \label{ff:tilt}
\end{align}
Indeed the linearized time acceleration is
$-u|\boldsymbol\xi|^2/2$, the spatial acceleration vanishes to first
order, and the initial coordinate tangent derivative is
$-h(u)\boldsymbol\xi/4$. The quadratic time shift is nonzero for
$u>0$ and nonzero displacement. This check is not used as an
approximate chart; all subsequent pullbacks use the exact ODE.

Shrink $a_{\rm chart}$ further, independently of the actual nuisances,
so that for either chart and all $u\in I$, $|\boldsymbol\xi|\leq
a_{\rm chart}$,
\begin{equation}
 \begin{split}
 |Z_X^0-t_r(u)|&\leq L/64,\\
 |Z_X^{\rm sp}-\mathbf x_X|&\leq L/8,\\
 |\partial_u Z_X^0-t_r'(u)|+|\partial_u Z_X^{\rm sp}|&\leq1/4 .
 \end{split}
 \label{ff:chartbounds}
\end{equation}
These inequalities follow uniformly from \eqref{ff:chartdiff}
and compactness. The test densities in \eqref{ff:smears} are then
smooth compact spacetime densities, extended by zero outside their
charts, since both bumps vanish to all orders at the support boundary.

Within each pair the clock gap is at least $L-2b$; the coordinate
time gap, including both shifts, is at least
$(L-2b)/2-2L/64\geq29L/64>0$. The same bound orders the first read
before the second source. The radar return precedes the first source
by at least $(c-b-L)/2-L/64\geq61L/128$ in coordinate time.
Define the enlarged receiver interval
\[
 V_j=[c_j+L-L/8,c_j+L+L/8].
\]
For every supported source time and every $v\in V_j$, the coordinate
gap $T$ is at least $(L-b-L/8)/2-2L/64\geq51L/128>0$.
The spatial distance
\begin{equation}
 \mathbf p=Z_B^{\rm sp}(r,v,\boldsymbol\zeta)
             -Z_A^{\rm sp}(r,u,\boldsymbol\xi),\qquad
 \rho=|\mathbf p|,\qquad
 L/2\leq\rho\leq9L/4
 \label{ff:distance}
\end{equation}
is bounded away from zero by \eqref{ff:chartbounds}, including
all displacement labels. All chart events in the chosen domain obey
$|t|+|\mathbf x|\leq(12+1/64+2+1/8)L<1$. The radar events and legs
are interior as well. The open diamond is the intersection of a
chronological future and past and is causally convex. By transitivity,
the causal hull of these compact supports is an interior compact set.
A smooth exterior extension agreeing there gives the same retarded
kernel on the tested events by finite propagation. No reflecting
boundary is imposed.

\subsection{The physical retarded kernel and the unique null root}
\label{ff:kernel}

The minimal-coupling action has coordinate form
\[
 S[\varphi]=\frac12\int
  \{\omega^2[(\partial_t\varphi)^2-|\nabla\varphi|^2]
                        -\mu\omega^4\varphi^2\}\,d^4x .
\]
Its canonical momentum is $\pi_\varphi=\omega^2\partial_t\varphi$.
With $\chi=\omega\varphi$ for analysis only, the density operator
factorizes as $L_\varphi p=\omega P_V(\omega p)$, where
\begin{equation}
 P_V=\partial_t^2-\Delta+V,qquad
 V=\mu\omega^2-\omega''/\omega
  =\mu\sqrt w-\frac{r}{2w}+\frac{3r^2t^2}{4w^2}.
 \label{ff:potential}
\end{equation}
The canonical commutator of $\chi$ and $\partial_t\chi$ is
$i\delta^3 I_{\rm op}$ at equal times: the ratio of scale factors
on the delta is one and the field-field equal-time commutator is
zero. Thus propagation in the later variable with zero initial
displacement and unit delta initial velocity gives
\begin{equation}
 [\varphi(x),\varphi(y)]
    = iQ G_V(y,x)I_{\rm op},\qquad
 Q=[\omega(t_x)\omega(t_y)]^{-1},\quad t_y>t_x ,
 \label{ff:physicalkernel}
\end{equation}
with $G_V$ the normalized retarded inverse of $P_V$.
This is the unrescaled physical field; in particular the curvature
potential at $\mu=0$ is retained.

For completeness we reconstruct the radial descent since smoothness
at the moving cone, not just interior bounds, is needed. In one
spatial dimension let $T=t_y-t_x$, use signed coordinate $R$,
and put $\alpha=(T+R)/2$, $\beta=(T-R)/2$.
Then $\partial_T^2-\partial_R^2=\partial_\alpha\partial_\beta$.
The characteristic factor with boundary values one on either axis
satisfies
\begin{equation}
 U(\alpha,\beta)=1-\int_0^\alpha\!ds\int_0^\beta\!dz\,
     V(t_x+s+z)U(s,z).
 \label{ff:volterra}
\end{equation}
Common arguments $r,\mu,t_x$ are suppressed. The $n$th insertion is
$(-\alpha\beta)^n$ times the integral of the product of
$V(t_x+\alpha x_i+\beta y_i)$ over the two ordered unit simplices
$0\leq x_n\leq\cdots\leq x_1\leq1$ and similarly for $y_i$,
of combined volume $1/(n!)^2$. It is bounded in modulus by
$(|\alpha\beta|M)^n/(n!)^2$ for bounded potential $M$.
On compact parameter sets, any fixed number of parameter derivatives
produces a summable bound of the form a polynomial in $n$ times
$D^n/(n!)^2$ with finite $D\geq1$, using bounded potential
derivatives and differentiated polynomial powers (not division by
$\alpha\beta$). This also defines a smooth extension to signed
$\alpha,\beta$, including zero, and to an open mass neighborhood
of $\mu=0$. A smooth time-only extension of $V$ can be used away from
the causal hull. Interchange of the two simplices gives symmetry
$U(\alpha,\beta)=U(\beta,\alpha)$.

The one-dimensional retarded kernel is
$G_1=\frac12\theta(\alpha)\theta(\beta)U$. The interior terms of
$(\partial_\alpha\partial_\beta+V)G_1$ cancel by
\eqref{ff:volterra}; the edge terms vanish because the tangential
derivatives of the constant boundary values vanish.
The tip is $\frac12\delta(\alpha)\delta(\beta)=\delta(T)\delta(R)$,
since the absolute coordinate Jacobian is $1/2$. For $\rho>0$ the
descent operator $D_\rho=-(2\pi\rho)^{-1}\partial_\rho$
intertwines the one- and three-dimensional radial wave operators with
the same time-only $V$. Direct differentiation of $G_1$ at $T>0$
therefore gives
\begin{equation}
 \begin{split}
 G_V(y,x)&=\frac{\delta(T-\rho)}{4\pi\rho}
                  +\theta(T-\rho)W(r,\mu;t_x,T,\rho),\\
 W&=-\frac{U_\alpha-U_\beta}{8\pi\rho},\\
 \alpha&=(T+\rho)/2,\qquad \beta=(T-\rho)/2 .
 \end{split}
 \label{ff:radial}
\end{equation}
There is no missing tip or radial-origin source. For $T>0$, symmetry
makes $U$ even in signed $\rho$, hence $\partial_\rho U/\rho$
smooth and even through zero, defining a smooth radial function on
three-space near zero. For a compact spatial test $\psi$ of sphere
average $\bar\psi$, the descended kernel pairs as
\[
 -2\int_0^\infty\rho(\partial_\rho G_1)\bar\psi\,d\rho
   =2\int_0^\infty G_1(\bar\psi+\rho\bar\psi')\,d\rho .
\]
There is no lower boundary term because of the factor $\rho$.
The series gives $U-1=O(T^2)$ and $\partial_T U=O(T)$ uniformly
on $0\leq\rho\leq T$ as $T\downarrow0$. Thus the pairing is
$T\bar\psi(T)+O(T^3)$, with derivative error $O(T^2)$ including the
moving upper endpoint. The initial displacement is zero and the
initial velocity the unit spatial delta. Together with intertwining
at positive time (including the nonzero cone), this proves the
normalization by retarded uniqueness. Extension by zero to negative
time produces the prescribed unit source, not an additional tip
distribution.

On the cone the characteristic boundary data give $U_\alpha=0$,
$U_\beta=-\int_0^\rho V(t_x+z)\,dz$ at $(\rho,0)$.
Consequently
\begin{equation}
 W(r,\mu;t_x,\rho,\rho)
 =-\frac1{8\pi\rho}\int_0^\rho V(t_x+z)\,dz,qquad
 W(0,\mu;t_x,\rho,\rho)=-\frac{\mu}{8\pi}.
 \label{ff:conetrace}
\end{equation}
Higher insertions give zero first $\beta$ derivative on the axis.
At $r=0,\mu=0$, the base tail vanishes but
$\partial_r V=-1/2$, $\partial_r U=\alpha\beta/2$ and
$\partial_r W=1/(16\pi)$. The actual minimally coupled curved
massless tail is not removed. On the compact label rectangles
\eqref{ff:distance} the smooth coefficient $W$ and all required
fixed-order derivatives have uniform bounds, including through
the cone and the mass-zero endpoint.

Write
\[
 T=Z_B^0(r,v,\boldsymbol\zeta)-Z_A^0(r,u,\boldsymbol\xi),
 \qquad D=T-\rho .
\]
From \eqref{ff:chartbounds},
\begin{equation}
 D_v=\partial_v Z_B^0-(\mathbf p/\rho)\cdot\partial_v Z_B^{\rm sp}
       \geq t_r'(v)-1/4\geq1/4 .
 \label{ff:transverse}
\end{equation}
This holds throughout the enlarged receiver interval for every
supported source time and both full displacement balls. It includes
the tilt and drift of the actual Fermi chart. The nonzero conormal
covectors of the delta and step in \eqref{ff:radial} cannot annihilate
the receiver tangent by \eqref{ff:transverse}; their distributional
pullback, even at fixed $u,\boldsymbol\xi,\boldsymbol\zeta$, is
well-defined. In particular we do not evaluate singular distributions
at individual events. For positive $a$ the spacetime test densities
are ordinary smooth compact smears, which also admit the usual
regular Hadamard representation.

At zero offsets the null arrival is
$q_c(r,u)=\tau_r(t_r(u)+\ell_r)$. This is smooth on the enlarged
source intervals $|u-c_j|\leq L/8$ and $|r|\leq1/4$,
where all times are interior. Let $M_q$ be the maximum of
$|\partial_r q_c|$ on these compact sets. For any fixed
$0<b\leq L/64$ put
\begin{equation}
 r_b=\min\{1/8,b/[4(M_q+1)]\}>0 .
 \label{ff:rb}
\end{equation}
Since $q_c(0,u)=u+L$, the arrival differs from $u+L$ by at most
$b/4$ for $|r|\leq r_b$. For supported source times it is thus
within $5b/4$ of the read center. Uniform continuity permits
a positive $a_0\leq a_{\rm chart}$ so that for all source and
enlarged receiver times, $|r|\leq r_b$ and both offsets at most
$a_0$, the finite-offset $D$ differs from its central value
by at most $b/16$. At the test times $q_c\pm b/4$ the central
$D$ has opposite signs and modulus at least $b/8$, by the clock
derivative bound. Both times lie within $3b/2$ of the read center
and strictly inside $V_j$. The offset $D$ has opposite signs
there as well, so \eqref{ff:transverse} gives a unique null root
\begin{equation}
 v=q(r,u,\boldsymbol\xi,\boldsymbol\zeta)
 \in(q_c-b/4,q_c+b/4)\subset\mathop{\rm int} V_j .
 \label{ff:root}
\end{equation}
The implicit function theorem and uniqueness give one smooth root
with uniformly bounded fixed-order derivatives on the compact domain.
The root can leave the actual read bump, but never the enlarged
interval. At central offsets and $u=c_j$, the read-center times
$\pm b/2$ from nominal center have opposite $D$ signs.
Continuity gives open subsets with both signs and positive weights
for every $a>0$ under consideration. Thus the physical smears genuinely
straddle the front, without a sign-dependent moving read center.

\subsection{Exact aperture formulas and moving boundary}
\label{ff:formulas}

Write $f_j(u)=f_b(u-c_j)$ and $g_j(v)=f_b(v-c_j-L)$; let
$S(r,\mu;u,v,\boldsymbol\xi,\boldsymbol\zeta)=QW$ with the
full arguments of \eqref{ff:radial} composed with the label maps.
For fixed $u,\boldsymbol\xi,\boldsymbol\zeta$ the exact inner
direct and tail contributions are
\begin{align}
 H_j&=\frac{g_j(q)Q(q)}{4\pi\rho(q)D_v(q)},\\
 J_j&=\int_q^{V_j^+} g_j(v)S(r,\mu;u,v,\boldsymbol\xi,\boldsymbol\zeta)
                  \,dv,\\
 B_j&=H_j+J_j.
 \label{ff:inner}
\end{align}
Here $V_j^+$ is the fixed upper endpoint of $V_j$; evaluations
at $q$ hold the other labels fixed. The direct coarea Jacobian
is precisely $1/D_v(q)$ by the unique simple root. The step
$\theta(D)=\theta(v-q)$ has no such Jacobian.
In particular the receiver factor in $Q$ cancels the Jacobian
only at zero offsets, where $D_v=1/\omega(t_r(v))$.
For displaced endpoints the full quotient in \eqref{ff:inner}
is required. The physical commutator and contrast are
\begin{equation}
 \begin{split}
 [\Phi_{A,j}^{(a)},\Phi_{B,j}^{(a)}]&=iF_j^{(a)}(r,\mu)I_{\rm op},\\
 F_j^{(a)}(r,\mu)&=\int du\, f_j(u)
     \int d^3\xi\,d^3\zeta\,p_a(\boldsymbol\xi)p_a(\boldsymbol\zeta)
                     B_j(r,\mu;u,\boldsymbol\xi,\boldsymbol\zeta).
 \end{split}
 \label{ff:response}
\end{equation}
The density rule in \eqref{ff:smears} introduces no other factors.

With subscripts $r$ denoting curvature derivatives holding the
displacement labels and source time fixed, the ordinary Leibniz
formulas for the complete step integral are
\begin{align}
 \partial_r J_j
 &=\int_q^{V_j^+} g_j S_r\,dv-q_r g_j(q)S(q),\\
 \partial_r^2 J_j
 &=\int_q^{V_j^+} g_j S_{rr}\,dv
   -2q_r g_j(q)S_r(q)-q_{rr}g_j(q)S(q)\notag\\
 &\hspace{1em}-q_r^2\{g_j'(q)S(q)+g_j(q)S_v(q)\}.
 \label{ff:leibniz}
\end{align}
The partial derivatives of $S$ inside these expressions fix its
remaining arguments; they include all curvature dependence of the
endpoints, potential, time difference and distance.
Since $g_j$ extends smoothly by zero, these expressions hold even
when $q$ crosses the smaller read support boundary. The same
reasoning applies to mixed displacement and curvature derivatives.
For fixed positive $b$, the chart, coefficient and root are smooth
with bounded derivatives on the compact ranges, and the denominator
in $H_j$ is bounded away from zero. Hence $B_j$ is jointly smooth
in $r,\mu,u,\boldsymbol\xi,\boldsymbol\zeta$, with bounded
derivatives of every required finite order, including the mixed
displacement and curvature derivatives. No analytic dependence of
the smooth compact bumps is needed. The full movement of the delta
and step has now been resolved before taking spatial averages.

\subsection{Exact flat equality and the pointline slope}
\label{ff:slope}

At $r=0$ the exact charts are
$Z_A=(u,\boldsymbol\xi)$,
$Z_B=(v,L\mathbf e_1+\boldsymbol\zeta)$, up to the inconsequential
triad rotations. Then $Q=1$, $V=\mu$, and $\rho$ is independent of
time. The entire direct-plus-tail kernel is invariant under simultaneous
translation $u,v\mapsto u+d,v+d$. Consequently for every allowed
$\mu$ and finite admissible $a$,
\begin{equation}
 F_1^{(a)}(0,\mu)=F_2^{(a)}(0,\mu)=K_{b,a}(\mu).
 \label{ff:flat}
\end{equation}
This is exact, not an $O(a)$ comparison. It does not require equal
mass or gain between worlds.

For the mathematical center comparison define $F_j^{(0)}$ by
evaluating $B_j$ at zero offsets in \eqref{ff:response}.
We reconstruct the actual pointline slope of the preceding
theorem, including the moving massive step. At zero curvature
$\partial_r\tau_r(t)|_0=K(t)$,
$\partial_r t_r(u)|_0=-K(u)$, $\partial_r\ell_r|_0=-K(L)$.
Thus
\[
 A(u)=\left.\partial_r q_c(r,u)\right|_0
   =K(u+L)-K(u)-K(L)=Lu(u+L)/4 .
\]
By the central receiver cancellation the integrated direct term is
\[
 H_j^{(0)}=\frac{1}{4\pi\ell_r}\int
     f_b(u-c_j) f_b(q_c(r,u)-c_j-L)
                     \frac{du}{\omega_r(t_r(u))}.
\]
Translate the derivative of window two back to center $c$.
The common derivative of $1/\ell_r$ cancels.
Using $\Delta A(u)=A(u+d)-A(u)=Ld(2u+d+L)/4$, the
translated direct derivative is
\[
 \frac1{4\pi L}\int\left\{
   -\frac{h(u+d)-h(u)}4 f_b(u-c)^2
    +\Delta A(u) f_b(u-c)f_b'(u-c)\right\}du .
\]
Evenness gives $\int u f_b(u-c)^2du=c I_b$, and compact support
allows integration by parts in the second term, giving
$-LdI_b/4$. The first term contributes $-d(2c+d)I_b/4$ before
the overall factor. Therefore the exact difference is
\begin{equation}
 (H_2^{(0)}-H_1^{(0)})'(0)=-\gamma I_b,qquad
 \gamma=\frac{d(2c+d+L)}{16\pi L}=\frac{7L}{8\pi}>0 .
 \label{ff:directslope}
\end{equation}
Here primes refer to $r$. The central step's boundary term in
\eqref{ff:leibniz} is $+\mu A(u)g_j(u+L)/(8\pi)$ at $r=0$,
because the massive flat cone trace is negative
(\eqref{ff:conetrace}). After source integration the translated
difference is $+\mu Ld(2c+d+L)I_b/(32\pi)$.
This term is of order $I_b$, not $O(1)$ for positive mass.

For the remaining integral of the derivative of the smooth central
$S$, let $C$ be the maximum of $|\partial_r S(r,\mu;u,v,0,0)|$
over $j$, $|r|\leq1/4$, all $\mu\in[0,\mu_0]$ and the two
enlarged proper-time rectangles
$|u-c_j|\leq L/8$, $|v-c_j-L|\leq L/8$.
This is the preceding theorem's coefficient bound, chosen before $b$.
The clock and potential arguments are interior, $T>0$ and
$\rho=\ell_r\geq3L/4$ there; the smooth characteristic series and
clock inverses give finite $C$. Only the smooth coefficient, not
the moving step, enters $C$. Positivity and unit normalization of
the two temporal weights bound each interior derivative integral
by $C$. Combining both contributions yields precisely
\begin{equation}
 \partial_r(F_2^{(0)}-F_1^{(0)})(0,\mu)
 =-\gamma(1-\mu L^2/2)I_b+E(\mu,b),\qquad |E(\mu,b)|\leq2C .
 \label{ff:fullslope}
\end{equation}
This includes the massless curvature tail, even though at $\mu=0$
the moving-boundary term vanishes.

Since $\mu_0L^2/2\leq1/4$, fix the same positive temporal width
as in Section~15:
\begin{equation}
 b=\min\{L/64,\gamma\kappa/[8(C+1)]\},\qquad
 \lambda_b=\gamma\kappa/(2b)>0 .
 \label{ff:b}
\end{equation}
Then $2C\leq\gamma I_b/4$, and \eqref{ff:fullslope}
is at most $-\lambda_b$ over the full mass interval.
Only the prior and the prescribed schedule/profile enter this
choice. The spatial radius has not yet been fixed.

\subsection{A strictly positive spatial radius and uniform remainder}
\label{ff:transfer}

With the width \eqref{ff:b} now fixed, take $r_b,a_0$ as in
\eqref{ff:rb}--\eqref{ff:root}. Define finite compact maxima
\begin{align*}
 M_b &=\max\bigl(|\nabla_{\xi}B_j|+|\nabla_{\zeta}B_j|\bigr),\\
 C_b &=\max\bigl(|\nabla_{\xi}\partial_r B_j|
                         +|\nabla_{\zeta}\partial_r B_j|\bigr),
\end{align*}
over both $j$, $|r|\leq r_b$, $\mu\in[0,\mu_0]$, supported
source times, and both closed displacement balls of radius $a_0$.
Their finiteness follows from the full root-resolved formula
\eqref{ff:inner} and \eqref{ff:leibniz}. For $0<a\leq a_0$
the segment from zero to any pair of offsets of size $\leq a$ lies
inside the domain, so the fundamental theorem of calculus along it
bounds the difference of $B_j$ from its center value by $M_b a$,
and similarly the difference of its curvature derivative by
$C_b a$. After integration with the positive unit weights,
\begin{equation}
 \begin{split}
 |F_j^{(a)}(r,\mu)-F_j^{(0)}(r,\mu)|&\leq M_b a,\\
 |\partial_r F_j^{(a)}(r,\mu)-\partial_r F_j^{(0)}(r,\mu)|
                       &\leq C_b a .
 \end{split}
 \label{ff:c1}
\end{equation}
This is actual uniform $C^1$ comparison in real $r$ for all masses,
not an inference from weak convergence of spatial deltas. Bounds
may depend strongly on the already fixed $b$; no joint shrinking
limit is taken. The integrations and their derivatives are
legitimate by boundedness on the compact domain.

Choose once and freeze the strictly positive physical radius
\begin{equation}
 a=\min\{a_0/2,\lambda_b/[4(C_b+1)]\}>0,\qquad
 \lambda_* = \lambda_b/2 .
 \label{ff:a}
\end{equation}
This choice is independent of $s$, actual mass, sign and gain.
Using \eqref{ff:fullslope}--\eqref{ff:c1},
\begin{equation}
 \partial_r(F_2^{(a)}-F_1^{(a)})(0,\mu)
   \leq-\lambda_b+2C_b a\leq-\lambda_*
 \label{ff:slopegap}
\end{equation}
uniformly on the entire closed mass interval. The final spatial
aperture will remain fixed for all actual experiments.

At this fixed $b,a$ the response is $C^2$ in real $r$, with
continuous mass dependence and uniform derivative bounds by
\eqref{ff:inner}--\eqref{ff:leibniz}. Set
\begin{equation}
 \begin{split}
 P_{b,a}&=\max |\partial_r F_j^{(a)}(r,\mu)|,\qquad
 N_{b,a}=\tfrac12\max |\partial_r^2 F_j^{(a)}(r,\mu)|,\\
 s_{\rm safe}&=\min\{r_b,\lambda_*/[4(N_{b,a}+1)]\}>0 .
 \end{split}
 \label{ff:remainderconst}
\end{equation}
Both maxima range over both $j$, $|r|\leq r_b$, and
$\mu\in[0,\mu_0]$. The constants are finite, with $P_{b,a}>0$
by \eqref{ff:slopegap}. Taylor's theorem and exact equality
\eqref{ff:flat} yield
\[
 |F_j^{(a)}(r,\mu)-K_{b,a}(\mu)
              -r\partial_r F_j^{(a)}(0,\mu)|\leq N_{b,a}r^2.
\]
Thus for $0<s\leq s_{\rm safe}$ and either sign,
\begin{equation}
 \sigma\{F_1^{(a)}(\sigma s,\mu)-F_2^{(a)}(\sigma s,\mu)\}
    \geq\lambda_*s-2N_{b,a}s^2\geq\lambda_*s/2 .
 \label{ff:worldgap}
\end{equation}
The order of choices is crucial: the prior and proper-clock
schedule, $C$, $b$, the chart/root radius and $r_b$, $C_b$, then
the single positive $a$, followed by the remainder bounds and
the safe $s$ range. These are sufficient compactness-defined radii,
not optima or numerical hardware specifications.

\subsection{Composite separation and limits of the access contract}
\label{ff:theoremsection}

Use the same ideal private Weyl contrast as in Section~15.
The fresh sign $B_0=\pm1$ chooses
$W_{B_0}=\exp(iB_0\eta_0\Phi_{A,j}^{(a)})$ with known $\eta_0>0$.
The central commutator \eqref{ff:response} implies
\[
 W_{B_0}^{\dagger} e^{iv\Phi_{B,j}^{(a)}} W_{B_0}
  =e^{iv B_0\eta_0 F_j^{(a)}}e^{iv\Phi_{B,j}^{(a)}} .
\]
In a regular representation with common prechoice state within
the private-sign contrast and finite readout first moments, the
conditional mean difference divided by $2\eta_0$ is $F_j^{(a)}$.
States need not coincide between windows or worlds. The ideal
reported scalar is $Y_{\sigma,j}=G_\sigma F_j^{(a)}
(\sigma s,\mu_\sigma)$. No energy or trial budget, finite-size
detector dynamics or calibrated interaction Hamiltonian is inferred.

\begin{theorem}[Finite physical Fermi-aperture curvature separation]
\label{ff:theorem}
In the matched comoving, anchored single-radar preparation
\eqref{ff:radar}, with the displacement-density controls
\eqref{ff:exponential}--\eqref{ff:smears}, the fixed temporal
width \eqref{ff:b} and fixed positive physical spatial radius
\eqref{ff:a}, the sign of $Y_{\sigma,1}-Y_{\sigma,2}$ equals
$\sigma$ for every legal independent nuisance selection on
$0<s\leq s_{\rm safe}$. Define
\begin{equation}
 d_{\rm Fermi}(s)=
 \min_{\substack{\mu_\pm\in[0,\mu_0]\\
                  G_\pm\in[a_{\min},a_{\max}]}}
 \max_{j=1,2}
   |G_+F_j^{(a)}(s,\mu_+)-G_-F_j^{(a)}(-s,\mu_-)|.
 \label{ff:distancecomposite}
\end{equation}
Then the minimum is attained and
\begin{equation}
 \frac{a_{\min}\lambda_b}{4}s
       \leq d_{\rm Fermi}(s)\leq 2a_{\min}P_{b,a}s ,
 \qquad 0<s\leq s_{\rm safe}.
 \label{ff:compositebounds}
\end{equation}
In particular $d_{\rm Fermi}(s)=\Theta(s)$, including the
mass-zero endpoint and singleton priors. No optimized leading
coefficient is asserted.
\end{theorem}

\begin{proof}
The preceding construction supplies the exact smears and the
uniform signed bound \eqref{ff:worldgap}. Multiplication by
the single common positive gain within a world gives
$\sigma(Y_{\sigma,1}-Y_{\sigma,2})\geq
a_{\min}\lambda_*s/2>0$, proving the sign assertion.
For arbitrary legal independent nuisance choices put
$X_j=Y_{+,j}-Y_{-,j}$. The opposite signed within-world gaps give
\[
 X_1-X_2\geq a_{\min}\lambda_*s,\qquad
 \max_j|X_j|\geq\tfrac12|X_1-X_2|
                 \geq a_{\min}\lambda_b s/4 .
\]
This holds for all choices including nuisance paths depending on
$s$. Neither equal unknown scales across worlds nor division by
a potentially vanishing reading is required. Continuity in the
compact priors ensures attainment of the minimum.

For the matching order upper bound, choose the admissible common
mass $\mu_+=\mu_-=0$ and gains $G_+=G_-=a_{\min}$. The full
curved massless kernel is used. The mean-value estimate on
$[-s,s]$ gives for either entry
\[
 |X_j|\leq a_{\min}|F_j^{(a)}(s,0)-F_j^{(a)}(-s,0)|
                   \leq 2a_{\min}P_{b,a}s .
\]
This legal witness proves the upper bound on the minimum, also for
singleton priors. The matched radar transcript is identical and
adds no separation. Both bounds are uniform for the one fixed
positive spatial aperture.
\end{proof}

Fermi normal coordinates about geodesics and the associated
normal spacelike exponential are established geometric constructions
\cite{qcsr17-manasse-misner}. Covariant finite-size field-detector
models address the dependence of spatial smearing and interaction
descriptions on frames and geometry
\cite{qcsr17-finite-size}. We use neither a truncated Fermi metric
expansion nor a derivation of a detector Hamiltonian from those
models. The radar-time, retarded-field and timelike-restriction
antecedents discussed in Section~15 remain applicable; curvature
tails for minimally coupled scalars are not new. The specific
result here is retention of the fixed-pair uniform composite gap
under a strictly positive physical displacement aperture after
the matched single echo.

The independent mass and gain parameters, comoving class, anchor,
proper clocks and local Fermi addressing are substantive premises.
The density rule is not common external coordinate weighting,
proper-volume weighting, or a readout of the metric used to define
Fermi labels. The richer comoving echo timetable in the scope
discussion of Section~15 is not data here. An unrestricted moving
flat reflector's echo-only alias does not imply an alias of the
scalar readout and is not a comparator within this contract.
There is no new sign-sensitive calibration, general trajectory
or geometry reconstruction, strict-interior massless no-go,
optimized aperture or coefficient, real-device design, global
energy accounting or finite-trial theorem. The two exact diagnostic
programs accompanying this section check the geodesic variation,
physical operator, radial normalization and cone terms, displaced
root and full direct Jacobian, moving-boundary derivative,
translated slope and rational support and two-world constants.
These finite checks support, not replace, the analytic uniform
estimates.

\section{Three finite physical Fermi apertures without a reflection anchor}
\label{sec:unknown-epoch-fermi}

The matched preparation in Section~16 uses a trusted time-reflection
anchor. We remove that anchor for the same explicit conformal pair,
with a bounded unknown coordinate epoch in each world. The single
matched immediate echo and the comoving proper-clock and physical
Fermi displacement controls remain. Three fixed, equally translated
source/readout pairs suffice for uniform order-$s$ composite
max-norm separation. The second difference eliminates the epoch
dependence of the leading singular terms, including the actual moving
massive step. No extra radar datum or moving read-center prescription
is supplied. We reconstruct the full response and the uniform estimates
because the two central clock origins no longer coincide.

\subsection{Preparation, clock offsets and fixed schedule}
\label{uef:setup}

Use signature $(-+++)$ and the same conformal family
\[
 \begin{gathered}
 \Omega_4=\{(t,\mathbf x): |t|+|\mathbf x|<1\},\quad h(t)=t^2-1/15,\\
 w=1+rh,\quad \omega=w^{1/4},\quad g_r=\omega^2\eta .
 \end{gathered}
\]
where $r=\sigma s$, $\sigma\in\{-1,1\}$ and $0<s\leq1/4$.
The scalar curvature is $3rw^{-5/2}(1-r/15-rt^2/2)$, of sign
$\sigma$ throughout the diamond. The field is the real minimally
coupled scalar $(\Box_{g_r}-\mu)\varphi=0$. Fix finite
$\mu_0\geq0$ and $0<a_{\min}\leq a_{\max}<\infty$. In the two worlds,
the parameters
\begin{equation}
 e_\sigma\in\mathcal E=[-1/16,1/16],\qquad
 \mu_\sigma\in[0,\mu_0],\qquad G_\sigma\in[a_{\min},a_{\max}]
 \label{uef:priors}
\end{equation}
are independent nuisance selections, possibly depending on $s$.
Here $e$ is the unknown coordinate time of A's proper clock zero,
$\mu$ is physical mass squared, and $G$ is a positive gain. Each
parameter is constant across the three readings within its own world.
Singleton mass and gain intervals are allowed. No additive offset or
window-dependent gain is assumed. The coordinate epoch is not an
unknown displacement of the apparatus in its own proper labels.

The trusted prepared class consists of two comoving geodesics.
Use a spatial representative $\mathbf x_A=0$,
$\mathbf x_B=\ell(r,e)\mathbf e_1$ with fixed unit vector $\mathbf e_1$,
not the scalar epoch $e$. A emits at its proper time $-L$ and receives
one immediate reflection at $+L$. B's zero is the reflection event.
Define
\begin{equation}
 \begin{split}
 \tau_A(r,e;t)&=\int_e^t\omega_r(z)\,dz,\qquad
 t_A(r,e;u)=\tau_A(r,e;\cdot)^{-1}(u),\\
 t_\pm&=t_A(r,e;\pm L),\qquad
 m=\tfrac12(t_++t_-),\qquad \ell=\tfrac12(t_+-t_-),\\
 \tau_B(r,e;t)&=\int_m^t\omega_r(z)\,dz
             =\tau_A(r,e;t)-k,\qquad k=\tau_A(r,e;m),\\
 t_B(r,e;v)&=t_A(r,e;v+k).
 \end{split}
 \label{uef:radar}
\end{equation}
The conformal null cones have unit coordinate speed. Thus both
coordinate travel times must equal the fixed separation $\ell$,
and the reflection is at $(m,\ell\mathbf e_1)$, not in general at
coordinate time $e$. The echo endpoints in A's proper labels and
the B-zero convention agree exactly across worlds. The proper
midpoint of A's echo times is zero, but its coordinate location
need not be the arithmetic coordinate midpoint $m$.
The common lapse on the two lines follows from the comoving class,
not from a further clock-rate comparison. None of $m,\ell,k,e$
or the spatial representative is an added reported calibration.
This is a class of stipulated prepared pairs, not a method of
placing general moving observers by one echo.

Choose
\begin{equation}
 \begin{gathered}
 L=\min\{1/64,[2(\mu_0+1)]^{-1/2}\},\\
 c=d=2L,\quad c_j=c+(j-1)d,\quad j=1,2,3.
 \end{gathered}
 \label{uef:schedule}
\end{equation}
The read center is $c_j+L$. Let $f$ be the even normalized bump
proportional to $\exp[-1/(1-z^2)]$ on $|z|<1$, zero otherwise;
$f_b(z)=b^{-1}f(z/b)$, $\kappa=\int f^2>0$, $I_b=\kappa/b$.
We will fix $0<b\le L/64$ after bounding the central smooth tail
on enlarged rectangles. Let $p$ be the normalized radial bump
proportional to $\exp[-1/(1-|\boldsymbol\xi|^2)]$ on the open unit
ball in $\mathbb R^3$, zero otherwise, and set
$p_a(\boldsymbol\xi)=a^{-3}p(\boldsymbol\xi/a)$. One strictly positive
$a$ will be chosen after $b$, before the $s$ limit.

The following bounds hold for all $|r|\le1/4$ and $e\in\mathcal E$.
On $|t|\le1$, $3/4\le w\le5/4$ and $1/2<\omega<4/3$.
Reaching $t=\pm1/2$ from $e$ takes magnitude of proper time greater
than $7/32$, whereas $9L\le9/64$. Hence the A inverse exists on
$[-2L,9L]$ with an open enlargement, and
\[
 3/4\le t_A'(u)\le2,\qquad |t_A(u)|\le|e|+2|u|,
 \qquad 3L/4\le\ell\le2L.
\]
Here the clock prime is a derivative in its proper label. By
differentiation of the inverse,
\[
 t_A''(u)=-\omega_r'(t_A(u))/\omega_r(t_A(u))^3
          =-\frac{r\,t_A(u)}{2w_r(t_A(u))^{3/2}} .
\]
Its magnitude is at most $2/9<1$ on the slab, using
$w^{3/2}\ge(3/4)^2$. Taylor's formula at $u=0$ and averaging
the two endpoints cancel the linear terms, giving
\begin{equation}
 |m-e|\le L^2/2,\qquad
 |k|\le(4/3)|m-e|\le(2/3)L^2<L/32 .
 \label{uef:offset}
\end{equation}
For $v\in I=[0,8L]$, $v+k$ is strictly within $[-2L,9L]$,
so the B inverse is smooth and has the same derivative bounds.
Both center times on $I$ satisfy $|t_X|\le |e|+18L\le22/64$.
Strict domain margins and the inverse function theorem give smoothness
of these functions on open neighborhoods of the compact parameters
and clock intervals, including the epoch endpoints.

\subsection{Actual first variation of the arrival}
\label{uef:arrivalsection}

Throughout the variation in $r$, hold the epoch and proper labels fixed.
Put
\[
 \begin{split}
 K_e(u)&=\frac14\int_0^u h(e+z)\,dz
       =\frac{(e^2-1/15)u+eu^2+u^3/3}{4},\\
 O_e(L)&=\frac{K_e(L)-K_e(-L)}2
       =\frac{(e^2-1/15)L+L^3/3}{4}.
 \end{split}
\]
The inverse equation and $\partial_r\omega|_0=h/4$ give,
uniformly on the preceding compact ranges,
\begin{equation}
 \begin{split}
 t_A(r,e;u)&=e+u-rK_e(u)+O(r^2),\\
 \ell(r,e)&=L-rO_e(L)+O(r^2),\\
 m(r,e)&=e+r m_1+O(r^2),\qquad m_1=-eL^2/4,\\
 t_B(r,e;v)&=e+v+r[m_1-K_e(v)]+O(r^2).
 \end{split}
 \label{uef:variation}
\end{equation}
The B variation follows by differentiating the proper integral
from the moving origin $m$; the term $m_1$ is indispensable to the
actual preparation. The central null arrival is
\[
 q_c(r,e;u)=\tau_B(r,e;t_A(r,e;u)+\ell(r,e)).
\]
It is smooth on the enlarged source intervals $|u-c_j|\le L/8$
for the full compact $r,e$ prior, since the arrival coordinate
time is interior. At zero curvature $q_c=u+L$. Differentiating
$t_B(q_c)-t_A(u)-\ell=0$ at zero, with $\partial_vt_B|_0=1$,
yields
\begin{equation}
 A_e(u):=\left.\partial_r q_c\right|_0
   =K_e(u+L)-K_e(u)-O_e(L)-m_1
   =\frac{L(u+L)(u+2e)}4 .
 \label{uef:qprime}
\end{equation}
This is an exact first derivative on the full epoch interval,
not an expansion about $e=0$. For instance $A_e(-L)=0$,
consistent with the exact matched echo. Replacing the reflection
midpoint by $e$ would generally give the wrong arrival.

\subsection{Uniform physical displacement charts and ordering}
\label{uef:chart}

For $X=A,B$ take the unit geodesic velocity
$U=\omega^{-1}\partial_t$ and the parallel transported orthonormal
spacelike frame $E_i=\omega^{-1}\partial_{x_i}$, orthogonal to $U$.
Indeed with $J=\omega'/\omega$ the nonzero Christoffels up to
lower-index symmetry are $\Gamma^0_{00}=J$, $\Gamma^0_{ij}=J\delta_{ij}$,
$\Gamma^i_{0j}=J\delta^i_j$; differentiation of the lapse factor
cancels the connection along $U$. Use the exact normal exponential
\begin{equation}
 Z_X(r,e,u,\boldsymbol\xi)=
 \exp^{g_r}_{(t_X(r,e;u),\mathbf x_X)}
 \left(\sum_{i=1}^3 \xi_i E_i(u)\right),\qquad |\boldsymbol\xi|\le a.
 \label{uef:exp}
\end{equation}
The B label is denoted $v$ below. The geodesic parameter $l\in[0,1]$
satisfies the exact equations
\[
 \begin{gathered}
 \ddot t=-J(t)(\dot t^2+|\dot{\mathbf x}|^2),\quad
 \ddot{\mathbf x}=-2J(t)\dot t\,\dot{\mathbf x},\\
 (t,\mathbf x)(0)=(t_X(u),\mathbf x_X),\\
 (\dot t,\dot{\mathbf x})(0)=(0,\boldsymbol\xi/\omega(t_X(u))).
 \end{gathered}
\]
Direct differentiation conserves $\omega^2(-\dot t^2+
|\dot{\mathbf x}|^2)=|\boldsymbol\xi|^2$, so the radial physical
length equals $|\boldsymbol\xi|$. At zero displacement the solution
is constant. Smooth dependence of the ODE near these constant
solutions on the compact $(r,e,u)$ ranges, by a finite subcover
on a slightly enlarged interior slab, supplies a common positive
radius $a_{\rm chart}$ for both charts, with solutions throughout
$0\le l\le1$ and uniform fixed-order derivative bounds.
The center differential is
\[
 \begin{gathered}
 Z_X(r,e,u,0)=(t_X(u),\mathbf x_X),\\
 \partial_u Z_X(r,e,u,0)=(t_X'(u),0),\\
 \partial_{\boldsymbol\xi}Z_X(r,e,u,0)=(0,\omega(t_X(u))^{-1}I_3).
 \end{gathered}
\]
The $u$ tangent remains future timelike on a uniformly shrunken
tube. Compose the chart with the coordinate diffeomorphism
$(t,\mathbf x)\mapsto(\tau_X(t),\omega(t)(\mathbf x-\mathbf x_X))$;
its composite Jacobian equals $I_4$ at zero displacement.
Shrink the radius so the deviation from $I_4$ is less than
$1/2$ in operator norm throughout the convex label domain
$I\times B(a_{\rm chart})$. Integrating the derivative along a
segment bounds image distance below by half the label distance.
This proves global injectivity and full rank, with smooth inverse
on an open enlargement by the inverse function theorem.
Likewise on each fixed-$u$ slice the spatial Jacobian is
uniformly close to $\omega(t_X(u))^{-1}I_3$ and the time
derivative in displacement directions can be made arbitrarily
small. Segment estimates make distinct slice points spacelike.

The slices generally tilt. For example differentiating the true
affine equations at $r=0$ gives
\[
 \left.\partial_r t(l)\right|_0
   =b_X-K_e(u)-(e+u)|\boldsymbol\xi|^2l^2/4,\qquad
 \left.\partial_r\mathbf x(l)\right|_0
   =\mathbf x_{X,1}-lh(e+u)\boldsymbol\xi/4,
\]
where $b_A=0,\ b_B=m_1$, $\mathbf x_{A,1}=0$,
$\mathbf x_{B,1}=-O_e(L)\mathbf e_1$ and $u$ denotes the
respective clock label in either chart. Here $b_X$ is the
origin variation, not the temporal width. The linearized time
acceleration is $-(e+u)|\boldsymbol\xi|^2/2$ and the spatial
acceleration vanishes. The proof uses the exact exponential and
not this first-order approximation.

Define the physical controls
\begin{equation}
 \begin{split}
 \Phi_{A,j}^{(a)}
   &=\int du\,d^3\xi\, f_b(u-c_j)p_a(\boldsymbol\xi)
                          \varphi(Z_A(r,e,u,\boldsymbol\xi)),\\
 \Phi_{B,j}^{(a)}
   &=\int dv\,d^3\zeta\, f_b(v-c_j-L)p_a(\boldsymbol\zeta)
                          \varphi(Z_B(r,e,v,\boldsymbol\zeta)).
 \end{split}
 \label{uef:smears}
\end{equation}
These are precisely the displacement-density pushforwards of
Section~16. In a coordinate representation, the test density is
the label density divided by $|\det DZ_X|$ at the inverse chart.
As a scalar test relative to invariant spacetime volume it is
divided additionally by $\omega^4$. There is no additional factor
in the displayed label integrals. In particular this is not
induced proper-volume weighting or a common external coordinate
density, and the local Fermi addressing is trusted, not
constructed metric-blindly. The central clock label is not the
proper time of an off-axis particle. Radial profiles make constant
frame rotations irrelevant; coordinate representatives, chart
Jacobians, slice volumes and lapse are not separately reported.
Both profiles extend smoothly by zero, so these are ordinary
compact smooth spacetime smearings when $a>0$.

By compactness and the center differential, shrink $a_{\rm chart}$
uniformly to enforce
\begin{equation}
 \begin{split}
 |Z_X^0-t_X(u)|&\le L/64,\quad
 |Z_X^{\rm sp}-\mathbf x_X|\le L/8,\\
 |\partial_u Z_X^0-t_X'(u)|+|\partial_u Z_X^{\rm sp}|&\le1/4
 \end{split}
 \label{uef:chartbounds}
\end{equation}
for both charts on $I$ and all $r,e$ in their compact ranges.
For every $b\le L/64$, within each pair $v-u\ge L-2b$.
Using $t_B(v)=t_A(v+k)$, \eqref{uef:offset} and the inverse
derivative bound $\ge1/2$, the offset event time gap is at least
$(L-2b-L/32)/2-2L/64\ge7L/16$. Between read $j$ and source
$j+1$ the label gap is at least $d-L-2b=L-2b$, so the same
estimate orders successive pairs. The first source follows the
radar return in coordinate time by at least
$(c-b-L)/2-L/64\ge61L/128$.
For the enlarged receiver interval
\[
 V_j=[c_j+L-L/8,c_j+L+L/8],
\]
the latest endpoint is $7L+L/8<8L$ and, for every supported
source and enlarged receiver label, the coordinate time gap is
\[
 T\ge(L-b-L/8-L/32)/2-2L/64\ge49L/128>0.
\]
On the two enlarged \emph{central} label intervals of half-width
$L/8$ in each pair, the central gap is at least
$(L-2L/8-L/32)/2=23L/64$, independently of $b$.
For the displaced spatial difference and its norm,
\[
 \mathbf p=Z_B^{\rm sp}-Z_A^{\rm sp},\qquad
 L/2\le\rho=|\mathbf p|\le9L/4 .
\]
All chart events obey
$|t|+|\mathbf x|\le1/16+(18+1/64+2+1/8)L<1$; the radar events
and legs are interior also. The diamond is causally convex
as the intersection of an open chronological future and past.
The causal hulls of the compact supports and radar trip are
compact and interior by transitivity and the strict margins to
both defining endpoints of the diamond. Thus exterior smooth
extensions for computing retarded propagation do not affect
the responses. No reflecting boundary is imposed.

\subsection{Actual retarded kernel and the displaced root}
\label{uef:kernel}

For clarity we reconstruct the normalized physical kernel used
in these charts. The coordinate action is
\[
 \frac12\int
 \{\omega^2[(\partial_t\varphi)^2-|\nabla\varphi|^2]
                     -\mu\omega^4\varphi^2\}\,d^4x ,
 \qquad \pi_\varphi=\omega^2\partial_t\varphi.
\]
For analysis only substitute $\chi=\omega\varphi$, obtaining
the operator $\partial_t^2-\Delta+V$ with
\begin{equation}
 V=\mu\omega^2-\omega''/\omega
   =\mu\sqrt w-\frac r{2w}+\frac{3r^2t^2}{4w^2},
 \qquad Q=(\omega(t_x)\omega(t_y))^{-1}.
 \label{uef:potential}
\end{equation}
The equal-time commutator of $\chi$ and $\partial_t\chi$ is
$i\delta^3 I_{\rm op}$: the ratio of endpoint factors equals
one on the delta, and the equal-time field-field commutator
vanishes. Propagating zero displacement and unit delta velocity
in the later coordinate time gives
\[
 [\varphi(x),\varphi(y)]=iQG_V(y,x)I_{\rm op},\qquad t_y>t_x ,
\]
with normalized retarded $G_V$. The controls in
\eqref{uef:smears} are still those of $\varphi$.

In one spatial dimension use signed $R$,
$T=t_y-t_x$, $\alpha=(T+R)/2$, $\beta=(T-R)/2$.
The characteristic solution is
\begin{equation}
 U(\alpha,\beta)=1-\int_0^\alpha ds'\int_0^\beta dz\,
                  V(t_x+s'+z)U(s',z).
 \label{uef:volterra}
\end{equation}
It has $U_{\alpha\beta}=-VU$ and unit data on both axes.
The $n$th insertion is $(-\alpha\beta)^n$ times the integral
of $\prod_{i=1}^n V(t_x+\alpha x_i+\beta y_i)$ over two ordered
unit simplices of combined volume $(n!)^{-2}$. Each fixed-order
derivative in $r,\mu,t_x,\alpha,\beta$ has on a compact domain
a summable bound of the form polynomial in $n$ times
$D_0^n/(n!)^2$, for some finite $D_0\ge1$, by bounded potential
derivatives and ordinary polynomial differentiation of the
powers, including at zero. A smooth time-only extension of $V$
away from the causal hull can be obtained with a fixed smooth
cutoff; it can be used for signed $\alpha,\beta$ and an open
mass neighborhood of zero. The resulting smooth coefficient
extends through the cone. Exchanging the two simplices gives
$U(\alpha,\beta)=U(\beta,\alpha)$.

The retarded $1+1$ kernel is
$G_1=\tfrac12\theta(\alpha)\theta(\beta)U$. Its interior
equation holds by \eqref{uef:volterra}; edge derivatives
vanish by the constant characteristic data and the normalized
tip is $\tfrac12\delta(\alpha)\delta(\beta)=\delta(T)\delta(R)$.
For $\rho>0$ the radial intertwiner
$-(2\pi\rho)^{-1}\partial_\rho$ commutes with the time-only
potential and descends the one-dimensional radial operator into
the three-dimensional one. Consequently at $T>0$,
\begin{equation}
 \begin{split}
 G_V&=\frac{\delta(T-\rho)}{4\pi\rho}+\theta(T-\rho)W,\\
 W&=-\frac{U_\alpha-U_\beta}{8\pi\rho},\\
 \alpha&=(T+\rho)/2,\quad\beta=(T-\rho)/2 .
 \end{split}
 \label{uef:radial}
\end{equation}
There is no extra radial-origin or tip source: for positive
$T$, evenness in signed $\rho$ makes $\partial_\rho U/\rho$
smooth and radial near zero. With sphere average $\bar\psi$
of a spatial test, the descended distribution pairs as
\[
 -2\int_0^\infty\rho\,(\partial_\rho G_1)\bar\psi\,d\rho
 =2\int_0^\infty G_1(\bar\psi+\rho\bar\psi')\,d\rho .
\]
The lower endpoint term vanishes by the factor $\rho$.
On $0\le\rho\le T$, the series gives $U-1=O(T^2)$ and
$\partial_TU=O(T)$; the pairing is $T\bar\psi(T)+O(T^3)$
with derivative error $O(T^2)$, including the moving upper
endpoint. Thus it has zero initial displacement and unit
delta velocity, establishing the retarded normalization by
uniqueness and the positive-time intertwining equation.

On the cone, $U_\alpha(\rho,0)=0$ and
$U_\beta(\rho,0)=-\int_0^\rho V(t_x+z)dz$. Hence
\begin{equation}
 W(r,\mu;t_x,\rho,\rho)=-\frac1{8\pi\rho}\int_0^\rho V(t_x+z)\,dz,
 \qquad W(0,\mu;t_x,\rho,\rho)=-\frac{\mu}{8\pi}.
 \label{uef:cone}
\end{equation}
Higher insertions vanish in the first $\beta$ derivative on the
axis. At $r=\mu=0$, $W=0$ but
$\partial_rV=-1/2$, $\partial_r U=\alpha\beta/2$ and
$\partial_rW=1/(16\pi)$. Thus the actual curved massless
minimal tail is not discarded. The compact geometry already
proved, with $\rho$ bounded below, gives uniform smooth
coefficient estimates for the entire label range.

Put $D=T-\rho$ at the exact offset events. By
\eqref{uef:chartbounds},
\begin{equation}
 D_v=\partial_vZ_B^0-(\mathbf p/\rho)\cdot\partial_vZ_B^{\rm sp}
       \ge t_B'(v)-1/4\ge1/4.
 \label{uef:transverse}
\end{equation}
This holds for supported $u$ and all $v\in V_j$ and offsets
covered by the chart bounds. It is transversality of the
genuinely displaced null surface. The nonzero conormal
covectors of the delta and step cannot annihilate the receiver
tangent, so their pullback exists even at fixed $u$ and both
displacements. This is not a point evaluation of a singular
kernel.

Let $M_q=\max|\partial_rq_c|$ on all enlarged source intervals
and the full compact $r,e$ rectangle, finite by its established
smoothness. After selecting $b$ below, set
\begin{equation}
 r_b=\min\{1/8,b/[4(M_q+1)]\}>0.
 \label{uef:rb}
\end{equation}
For $|r|\le r_b$, $|q_c-u-L|\le b/4$; for actual source labels
$q_c$ lies within $5b/4$ of the read center. Uniform continuity
on the full compact parameter set permits $0<a_0\le a_{\rm chart}$
such that $|D-D_{\rm center}|\le b/16$ for both offsets up to
$a_0$ on the pair rectangles. At $q_c\pm b/4$ the central $D$
has opposite signs with magnitudes at least $b/8$ by the
clock derivative bound. Those times are within $3b/2<L/8$
of the read center, hence inside $V_j$. The offset $D$ has the
same opposite signs there. By \eqref{uef:transverse} there is
a unique offset root
\begin{equation}
 q=q(r,e,u,\boldsymbol\xi,\boldsymbol\zeta)
   \in(q_c-b/4,q_c+b/4)\subset\operatorname{int}V_j .
 \label{uef:root}
\end{equation}
Uniqueness and the implicit function theorem give one smooth
root, with uniformly bounded fixed-order derivatives on the
compact domain. The root may leave the smaller bump support.
At zero offsets and $u=c_j$, the two read labels
$c_j+L\pm b/2$ have opposite $D$ signs. By continuity both
signs occur in open positive-weight neighborhoods for every
final $a>0$. The physical pairs really straddle their fronts
without any rescheduling to the moving root.

\subsection{Resolved delta and full moving-step derivatives}
\label{uef:resolved}

Write $f_j(u)=f_b(u-c_j)$ and $g_j(v)=f_b(v-c_j-L)$.
Let $S=QW$ denote the smooth coefficient composed with the
exact offset events, as a function of $r,e,\mu,u,v$ and both
displacement labels. Integrating in the receiver
label using the simple root \eqref{uef:root} gives
\begin{equation}
 \begin{split}
 H_j&=\frac{g_j(q)Q(q)}{4\pi\rho(q)D_v(q)},\\
 J_j&=\int_q^{V_j^+}g_j(v)S(r,e,\mu;u,v,\boldsymbol\xi,\boldsymbol\zeta)\,dv,
 \qquad B_j=H_j+J_j .
 \end{split}
 \label{uef:inner}
\end{equation}
The upper endpoint $V_j^+$ is fixed. The direct term has the
full positive reciprocal coarea derivative $1/D_v(q)$;
the step has no such Jacobian, since $\theta(D)=\theta(v-q)$.
Only at zero offsets does $D_v=1/\omega(t_B(v))$ cancel
the B endpoint factor in $Q$. The physical commutator is
\begin{equation}
 \begin{split}
 [\Phi_{A,j}^{(a)},\Phi_{B,j}^{(a)}]&=iF_j^{(a)}(r,e,\mu)I_{\rm op},\\
 F_j^{(a)}(r,e,\mu)&=\int du\, f_j(u)\!
 \int d^3\xi\,d^3\zeta\,p_a(\boldsymbol\xi)p_a(\boldsymbol\zeta)
                       B_j(r,e,\mu;u,\boldsymbol\xi,\boldsymbol\zeta).
 \end{split}
 \label{uef:response}
\end{equation}
No density factors beyond those specified in \eqref{uef:smears}
are inserted. Let $F_j^{(0)}$ denote the mathematical center
comparison (inner $B_j$ evaluated at zero displacements),
not the physical finite aperture.

At fixed $e,\mu,u,\boldsymbol\xi,\boldsymbol\zeta$,
with subscripts denoting curvature derivatives for $q$ and
partial derivatives at fixed $v$ for $S$, the exact derivatives
of the resolved moving step are
\begin{equation}
 \begin{split}
 J_{j,r}&=\int_q^{V_j^+}g_j S_r\,dv-q_r g_j(q)S(q),\\
 J_{j,rr}&=\int_q^{V_j^+}g_j S_{rr}\,dv
       -2q_r g_j(q)S_r(q)-q_{rr}g_j(q)S(q)\\
       &\hspace{1em}-q_r^2[g_j'(q)S(q)+g_j(q)S_v(q)].
 \end{split}
 \label{uef:leibniz}
\end{equation}
The prime on $g_j$ is its argument derivative. The derivatives
of the composed $S$ include all geometry dependence, the
two clock origins, endpoint factors and potential. Smooth
zero extension of $g_j$ makes these identities valid even
when the root leaves its support. Mixed displacement and
curvature derivatives are ordinary smooth derivatives after
root resolution. With $b$ fixed, $B_j$ is jointly smooth
on the full compact parameter and label domain with bounded
fixed-order derivatives: its direct denominator is bounded
away from zero, the tail coefficient is smooth through the
cone, and the root is smooth. No complex analyticity of
compact bumps, or inference from weak convergence alone, is
needed.

\subsection{Exact flat equality and the epoch-blind second difference}
\label{uef:slope}

Define the linear contrast
\begin{equation}
 D_2(F)=F_3-2F_2+F_1,\qquad
 |D_2(X)|\le4\max_j|X_j|.
 \label{uef:diff}
\end{equation}
At $r=0$ one has $\ell=L$, $m=e$, $t_A=e+u$ and $t_B=e+v$.
The exact flat charts are $(e+u,\boldsymbol\xi)$ and
$(e+v,L\mathbf e_1+\boldsymbol\zeta)$, up to irrelevant frame
rotations. Since $Q=1$ and $V=\mu$, the complete retarded
distribution, including its massive tail, is independent of
$e$ and invariant under simultaneous translation of $u,v$ by
$d$. Thus for finite $a$, and also for the center comparison,
\begin{equation}
 F_1^{(a)}(0,e,\mu)=F_2^{(a)}(0,e,\mu)
                  =F_3^{(a)}(0,e,\mu)=K_{b,a}(\mu).
 \label{uef:flat}
\end{equation}
The equality is exact, not a spatial-aperture error.
Independent baselines in the two worlds are allowed; the
second difference eliminates the baseline within each world.

At the center, integrating the direct delta cancels the B
endpoint as described above, giving the integrated direct
contribution
\[
 H_j^{(0)}(r,e)=\frac1{4\pi\ell}\int
       f_b(u-c_j) f_b(q_c(r,e;u)-c_j-L)
                        \frac{du}{\omega_r(t_A(r,e;u))}.
\]
At $r=0$ this is $I_b/(4\pi L)$. The derivative of $1/\ell$
is common across all windows (possibly epoch dependent)
and disappears in $D_2$. The derivative of the remaining
endpoint factor is $-h(e+u)/4$. For a function of $u$ write
$\Delta_d^2P(u)=P(u+2d)-2P(u+d)+P(u)$, and translate
windows two and three back to the first. The exact finite
temporal width direct derivative is
\begin{equation}
 \begin{split}
 \partial_r D_2(H^{(0)})|_0
  =\frac1{4\pi L}\int\bigg\{
    -\frac{\Delta_d^2h(e+u)}4 f_b(u-c)^2\\
    \hspace{4em}+\Delta_d^2 A_e(u)f_b(u-c)f_b'(u-c)
                           \bigg\}\,du .
 \end{split}
 \label{uef:directraw}
\end{equation}
By \eqref{uef:qprime}, $\Delta_d^2 h(e+u)=2d^2$ and
$\Delta_d^2 A_e(u)=Ld^2/2$, independent of epoch and $u$.
The moving-delta term integrates to zero:
$\int f_b f_b'=0$ by compact smooth support, equivalently
integration by parts of the constant translated arrival
coefficient. Thus
\begin{equation}
 \partial_r D_2(H^{(0)})|_0=-\gamma I_b,\qquad
 \gamma=d^2/(8\pi L)=L/(2\pi)>0.
 \label{uef:directslope}
\end{equation}
This does not use a thin-bump or small-epoch approximation.

The massive moving step is equally important. At the central
flat root $q_c=u+L$, $q_r=A_e(u)$ and the flat cone
coefficient is $S=-\mu/(8\pi)$ by \eqref{uef:cone}.
The boundary term in \eqref{uef:leibniz} at zero is therefore
$+\mu A_e(u)g_j(u+L)/(8\pi)$. Averaging in $u$ and taking
the translated second difference gives exactly
\begin{equation}
 \frac{\mu}{8\pi}\int\Delta_d^2 A_e(u)f_b(u-c)^2\,du
   =\frac{\mu Ld^2 I_b}{16\pi}
   =\gamma\,\frac{\mu L^2}{2}I_b .
 \label{uef:boundary}
\end{equation}
For positive mass squared this scales as $1/b$, with the
opposite sign to \eqref{uef:directslope}, and cannot be
absorbed into an aperture-independent remainder.

To control the remaining integral, define the \emph{central
smooth coefficient} bound
\begin{equation}
 C=\max|\partial_r S(r,e,\mu;u,v,0,0)| ,
 \label{uef:C}
\end{equation}
where the maximum ranges over all three enlarged pair
rectangles $|u-c_j|\le L/8$, $|v-c_j-L|\le L/8$ and all
$|r|\le1/4$, $e\in\mathcal E$, $\mu\in[0,\mu_0]$.
This is finite before $b$ is chosen: the clocks are smooth
uniformly, the central time difference and distance have
positive lower bounds proved above, and the signed
characteristic series is smooth with uniform differentiated
bounds. Here $\partial_r$ holds both clock labels fixed,
in particular the epoch fixed. It is not the derivative
of a moving Heaviside. The smooth bulk integral in each
central first derivative at zero is bounded by $C$ using
the flat indicator $\theta(v-u-L)$ and the positive unit-mass
temporal weights. The second difference therefore has
remainder $E$ of magnitude at most $4C$. Combining both
singular contributions,
\begin{equation}
 \partial_r D_2(F^{(0)})(0,e,\mu)
 =-\gamma(1-\mu L^2/2)I_b+E(e,\mu,b),\qquad |E|\le4C .
 \label{uef:fullslope}
\end{equation}
No assumption of exact epoch cancellation in the smooth
bulk term is needed. The formula includes zero mass squared:
the massive moving-boundary term then vanishes while the
actual minimal curvature tail is retained.

From \eqref{uef:schedule}, $\mu_0L^2/2\le1/4$. Fix
\begin{equation}
 b=\min\{L/64,\gamma\kappa/[16(C+1)]\}>0,\qquad
 \lambda_b=\gamma\kappa/(2b)>0 .
 \label{uef:b}
\end{equation}
Thus $4C\le\gamma I_b/4$ and \eqref{uef:fullslope}
is at most $-\lambda_b$ uniformly on the entire $e,\mu$
prior. The factor sixteen accounts for the weight four
of \eqref{uef:diff}. This single $b$ depends only on the
declared prior, profiles and schedule, not on actual
parameters or the curvature sign.

\subsection{Uniform transfer to a positive physical radius}
\label{uef:transfer}

With $b$ fixed by \eqref{uef:b}, take $r_b,a_0$ from
\eqref{uef:rb}--\eqref{uef:root}. Define the compact maxima
\[
 M_b=\max(|\nabla_{\xi}B_j|+|\nabla_{\zeta}B_j|),\qquad
 C_b=\max(|\nabla_{\xi}\partial_r B_j|
                           +|\nabla_{\zeta}\partial_r B_j|),
\]
over all three $j$, $|r|\le r_b$, $e\in\mathcal E$,
$\mu\in[0,\mu_0]$, supported source $u$ and both closed
displacement balls of radius $a_0$. They are finite by
\eqref{uef:inner}--\eqref{uef:leibniz}, including mixed
displacement derivatives of the genuinely moving delta
and step. For $0<a\le a_0$, integrate each displacement
gradient along the segment from $(0,0)$ to
$(\boldsymbol\xi,\boldsymbol\zeta)$; the result is bounded
by $M_b a$ for $B_j$ and by $C_b a$ for $\partial_r B_j$.
Taking the positive unit-mass label averages gives, uniformly,
\begin{equation}
 \begin{split}
 |F_j^{(a)}-F_j^{(0)}|&\le M_b a,\\
 |\partial_r F_j^{(a)}-\partial_r F_j^{(0)}|&\le C_b a .
 \end{split}
 \label{uef:c1}
\end{equation}
All derivatives can be taken under the fixed label weights
by compact uniform smoothness. This is a real $C^1$ bound
in $r$, uniformly over all epochs and masses, not weak
convergence of a singular spatial pairing. The constants
may depend strongly on the already fixed temporal width.

Choose and freeze
\begin{equation}
 a=\min\{a_0/2,\lambda_b/[8(C_b+1)]\}>0,\qquad
 \lambda_*=\lambda_b/2 .
 \label{uef:a}
\end{equation}
The spatial radius is fixed independently of actual nuisance
values and of $s$. Using the weight four of $D_2$,
\begin{equation}
 \partial_r D_2(F^{(a)})(0,e,\mu)
       \le-\lambda_b+4C_b a\le-\lambda_* .
 \label{uef:slopegap}
\end{equation}
There is no circular dependence: $C_b$ is bounded on the
larger $a_0$ ball, not on a ball whose radius must already
have been optimized for the actual nuisance.

At fixed positive $a,b$ the response is real $C^2$ in $r$
and jointly continuous in the nuisances; the root-resolved
formula provides uniform derivative bounds. Define
\begin{equation}
 \begin{split}
 P_{b,a}&=\max|\partial_r F_j^{(a)}(r,e,\mu)|,\qquad
 N_{b,a}=\tfrac12\max|\partial_r^2 F_j^{(a)}(r,e,\mu)|,\\
 s_{\rm safe}&=\min\{r_b,\lambda_* /[8(N_{b,a}+1)]\}>0 .
 \end{split}
 \label{uef:safe}
\end{equation}
Both maxima range over all $j$, $|r|\le r_b$,
$e\in\mathcal E$ and $\mu\in[0,\mu_0]$. They are finite,
with $P_{b,a}>0$ by \eqref{uef:slopegap}. Real Taylor's
theorem and the \emph{exact} flat equality \eqref{uef:flat}
give
\[
 |F_j^{(a)}(r,e,\mu)-K_{b,a}(\mu)
               -r\partial_r F_j^{(a)}(0,e,\mu)|\le N_{b,a}r^2 .
\]
Hence for $0<s\le s_{\rm safe}$, uniformly on the priors,
\begin{equation}
 \sigma\{2F_2^{(a)}(\sigma s,e,\mu)-F_1^{(a)}(\sigma s,e,\mu)
                         -F_3^{(a)}(\sigma s,e,\mu)\}
 \ge\lambda_* s-4N_{b,a}s^2\ge\lambda_*s/2 .
 \label{uef:worldgap}
\end{equation}
The order of choices is important: priors and schedule,
central smooth $C$, fixed $b$, chart/root radii and $r_b$,
mixed-gradient $C_b$, fixed positive $a$, then the remainder
and safe $s$. The aperture sizes and curvature radius are
sufficient compactness-defined constants, not numerical
optima.

\subsection{Composite separation and scope}
\label{uef:theoremsection}

Use the same ideal private Weyl interface as in Sections~15--16.
A fresh private $B_0=\pm1$ chooses
$W_{B_0}=\exp(iB_0\eta_0\Phi_{A,j}^{(a)})$ with $\eta_0>0$
known. The central commutator \eqref{uef:response} gives
\[
 W_{B_0}^{\dagger}e^{iv\Phi_{B,j}^{(a)}}W_{B_0}
     =e^{ivB_0\eta_0 F_j^{(a)}}e^{iv\Phi_{B,j}^{(a)}}.
\]
In a regular representation with finite first moments of the
readout and a common prechoice state within the private-sign
contrast, the conditional mean difference divided by $2\eta_0$
is the real coefficient $F_j^{(a)}$. States may differ between
windows and worlds. The reported reading is
\begin{equation}
 Y_{\sigma,j}=G_\sigma F_j^{(a)}(\sigma s,e_\sigma,\mu_\sigma).
 \label{uef:readings}
\end{equation}
This is the ideal physical scalar contrast, not a model of
detector dynamics, interaction energy or trial cost.

\begin{theorem}[Unknown-epoch finite Fermi-aperture separation]
\label{uef:theorem}
For the explicit conformal pair and independent priors
\eqref{uef:priors}, the matched single-echo preparation
\eqref{uef:radar} and the three fixed translated physical
label pairs \eqref{uef:schedule}, \eqref{uef:smears}, choose
$b$ and the strictly positive $a$ by \eqref{uef:b} and
\eqref{uef:a}. For all $0<s\le s_{\rm safe}$, the sign of
$2Y_{\sigma,2}-Y_{\sigma,1}-Y_{\sigma,3}$ equals $\sigma$,
for every legal independent choice of nuisances. Define
\begin{equation}
 \begin{split}
 d_{\rm unanchored}(s)=
 &\min_{\substack{e_\pm\in\mathcal E,\ \mu_\pm\in[0,\mu_0]\\
                 G_\pm\in[a_{\min},a_{\max}]}}\\
 &\quad\max_{1\le j\le3}
 |G_+F_j^{(a)}(s,e_+,\mu_+)-G_-F_j^{(a)}(-s,e_-,\mu_-)| .
 \end{split}
 \label{uef:distance}
\end{equation}
The minimum is attained, and
\begin{equation}
 \frac{a_{\min}\lambda_b}{8}s
 \le d_{\rm unanchored}(s)\le2a_{\min}P_{b,a}s,
 \qquad 0<s\le s_{\rm safe}.
 \label{uef:composite}
\end{equation}
In particular the separation is uniformly $\Theta(s)$,
including at zero mass squared and for nuisance paths varying
with $s$. The physical apertures do not shrink with $s$.
\end{theorem}

\begin{proof}
The signed within-world gap \eqref{uef:worldgap} multiplied by
the positive common gain gives
\[
 \sigma(2Y_{\sigma,2}-Y_{\sigma,1}-Y_{\sigma,3})
          \ge a_{\min}\lambda_*s/2>0 ,
\]
so the claimed fixed contrast classifies the sign. For
arbitrary independent choices let $X_j=Y_{+,j}-Y_{-,j}$.
Subtracting the opposite signed gaps gives
$2X_2-X_1-X_3\ge a_{\min}\lambda_*s$.
By \eqref{uef:diff},
\[
 \max_j|X_j|\ge\frac{a_{\min}\lambda_*}{4}s
             =\frac{a_{\min}\lambda_b}{8}s.
\]
This is a pointwise bound for every nuisance selection,
not an assumption of equal epochs, masses or gains between
worlds; no division by an individual reading is needed.
Continuity in the compact priors gives attainment.

For the upper bound select the legal common epoch
$e_+=e_-=0$, mass squared $\mu_+=\mu_-=0$ and gain
$G_+=G_-=a_{\min}$. This comparison is used only to upper-bound
the minimum, not to inform the controller. The full curved
minimal massless response is retained. The real mean-value
bound at these parameters yields for each entry
\[
 |X_j|\le a_{\min}|F_j^{(a)}(s,0,0)-F_j^{(a)}(-s,0,0)|
             \le 2a_{\min}P_{b,a}s .
\]
This proves \eqref{uef:composite}. Appending the single
calibration record adds no separation: by construction its
proper echo endpoints and B reflection-zero convention are
identical in both worlds.
\end{proof}

Radar time and distance, Fermi normal coordinates and
covariant finite-size profiles are established frameworks
\cite{dolby-gull-radar,qcsr17-manasse-misner,qcsr17-finite-size}.
Curvature tails and minimal physical endpoint factors are not
new effects \cite{blasco-huygens,jonsson-blackhole}. The
model-specific advance here, relative to Section~16, is that
the trusted coordinate reflection anchor is not needed over
the specified bounded independent epoch prior. The fixed
three-pair second difference, correct B clock origin, massive
moving boundary and uniform physical-aperture transfer together
give the stated composite inequality. No necessity or
optimality claim for the number three is made, and no
optimized coefficient or aperture is asserted. The epoch
prior is still a premise. The comoving and proper-clock class,
local Fermi displacement addressing, common gain and mass in
each world's readings, and regular private Weyl interface
remain trusted. The prescribed profiles are not an induced
proper-volume weighting, a measurement of coordinate
geometry, or a derivation of a finite-size detector Hamiltonian.
There is no further echo, clock-rate or coordinate calibration,
general trajectory or metric reconstruction, metric-blind
construction of Fermi controls, apparatus, energy or finite-trial
bound. The richer-echo guardrail of Section~15 remains in
force: scheduled read centers are not observed light arrivals.
This is an additional distinct access contract, not a
replacement for the earlier anchored theorems.

The independently audited result uses the exact symbolic
diagnostic \path{checks/check_qcsr18.py} for representative
clock and epoch identities, physical geodesic variation and
Jacobian, translated direct and moving-boundary coefficients,
minimal coupling and cone terms, rational support margins
and max-norm constants. These finite checks corroborate the
algebra; the analytic compactness, distributional and uniform
estimates above prove the continuous quantifiers.

\section{Bounded local Weyl readout of the curvature sign}
\label{sec:bounded-weyl-readout}

The preceding unknown-epoch theorem identifies the sign from three
ideal real scalar contrasts. We retain that actual physical
preparation and those smearing pairs, but stipulate a bounded
binary readout of the gained field at one fixed Weyl frequency.
No curved vacuum, unbounded quadrature measurement or mean bound
is required. A calibrated variance bound and fresh copies of a
common prechoice state within each window suffice. We prove a
matching hard independent-trial order against all adaptive
schedules of the specified finite menu, including pathwise
stopping. This is a new readout contract for the same conformal
pair, not a detector model inferred from the ideal scalar
contrasts of Section~\ref{sec:unknown-epoch-fermi}.

\subsection{Physical response and bounded-readout contract}
\label{bwr:contract}

Use the explicit diamond and metric of the preceding section,
\[
 \begin{gathered}
 \Omega_4=\{(t,\mathbf x):|t|+|\mathbf x|<1\},\\
 w=1+r(t^2-1/15),\quad \omega=w^{1/4},\quad
 g_r=\omega^2\eta,\quad r=\sigma s .
 \end{gathered}
\]
with $\sigma=\pm1$, signature $(-+++)$, and physical minimally
coupled real scalar $(\Box_{g_r}-\mu)\varphi=0$. In the safe
regime the scalar curvature has sign $\sigma$. Keep the
independent priors \eqref{uef:priors}:
\[
 \begin{gathered}
 e_\sigma\in[-1/16,1/16],\quad
 0\leq\mu_\sigma\leq\mu_0,\\
 G_\sigma\in[a_{\min},a_{\max}],\qquad
 0<a_{\min}\leq a_{\max}<\infty .
 \end{gathered}
\]
where $\mu_0$ is finite. Within each world the mass squared,
epoch and positive gain are common to all three windows; across
worlds they can be independently chosen, possibly depending on
$s$. The comoving pair, proper central clocks and physical
Fermi displacement addressing are trusted. The only radar
record is the immediate matched echo at A's proper $-L,+L$,
with B's zero at reflection, as in \eqref{uef:radar}. In
particular B's origin is the actual coordinate midpoint
$m=(t_A(L)+t_A(-L))/2$, generally not A's proper-zero epoch
$e$. Neither $m$ nor the separation $\ell=(t_A(L)-t_A(-L))/2$
is a further observable. Let
\[
 L=\min\{1/64,[2(\mu_0+1)]^{-1/2}\},\qquad
 c_j=2jL,\quad j=1,2,3.
\]
Source and readout centers are respectively $c_j,c_j+L$ in
their own proper labels. Keep the actual fixed positive temporal
width $b$ and spatial radius $a$ from \eqref{uef:b} and
\eqref{uef:a}, independent of $s$. Let $f_{A,j},f_{B,j}$ be
the real compact smooth scalar tests relative to invariant volume
whose label-density pushforwards are precisely \eqref{uef:smears}.
Thus $\Phi_{A,j}^{(a)}=\varphi(f_{A,j})$ and
$\Phi_{B,j}^{(a)}=\varphi(f_{B,j})$ integrate the unit-mass
temporal and spatial bumps over the actual orthonormal Fermi
exponentials. In coordinates, the density divides by the
chart determinant and the scalar test divides additionally by
$\omega^4$. There is no induced-volume or external coordinate
weight inserted into the label integrals. No center is retimed
to a displaced null root.

Abbreviate $F_j=F_j^{(a)}(r,e,\mu)$ and
$\Phi_{X,j}=\Phi_{X,j}^{(a)}$.
The coordinate time gap within a pair is at least $7L/16$ by
\eqref{uef:chartbounds} and the estimates following it. The
canonical momentum is $\omega^2\partial_t\varphi$, and the
analysis variable $\chi=\omega\varphi$ has the canonical
equal-time field/velocity commutator with positive $i\delta^3$.
Its later-time evolution with zero displacement and unit delta
velocity yields the earlier-to-later physical commutator
$i[\omega(t_x)\omega(t_y)]^{-1}G_V(y,x)I_{\rm op}$, with
potential $\mu\omega^2-\omega''/\omega$. Here $G_V$ is the
retarded kernel of \eqref{uef:potential}--\eqref{uef:radial}.
We retain the physical $\varphi$, not $\chi$, at both controls.
The exact smeared commutator \eqref{uef:response}, with its
displaced direct root and full moving step, is
\begin{equation}
 [\Phi_{A,j},\Phi_{B,j}]=iF_j I_{\rm op}.
 \label{bwr:comm}
\end{equation}
Commutators of unbounded fields are understood in their
central Weyl-relation sense. The curved minimal massless
tail is not discarded.

Set $Y_j=GF_j$ and
$\mathcal D(Y)=2Y_2-Y_1-Y_3=-D_2(Y)$. The exact flat equality
\eqref{uef:flat} and the uniform fixed-radius slope
\eqref{uef:slopegap} give
$\sigma\mathcal D(F(\sigma s,e,\mu))\geq
\lambda_*s-4N_{b,a}s^2\geq\lambda_*s/2$
by \eqref{uef:safe}--\eqref{uef:worldgap}. The slope includes
the direct term $-\gamma I_b$ and the opposite massive moving
boundary $+\gamma\mu L^2 I_b/2$ in $D_2$, not a tail omitted
at the front. Multiplying by the common positive gain, as in
Theorem~\ref{uef:theorem}, gives
\begin{equation}
 \sigma\mathcal D(Y)\geq k_*s,\qquad
 k_*=\frac{a_{\min}\lambda_*}{2}>0,\qquad
 \lambda_*=\lambda_b/2 .
 \label{bwr:gap}
\end{equation}
This is a signed \emph{within-world} inequality for every
legal selection, not an inference from unsigned composite-set
separation. The contrast satisfies
$|\mathcal D(Z)|\leq 4\max_j|Z_j|$.
For a legal matched comparison only, choose
$e_+=e_-=0$, $\mu_+=\mu_-=0$, $G_+=G_-=a_{\min}$.
The uniform derivative bound $P=P_{b,a}>0$ in
\eqref{uef:safe} gives
\begin{equation}
 |Y_{+,j}-Y_{-,j}|\leq Bs,\qquad B=2a_{\min}P>0.
 \label{bwr:comparison}
\end{equation}
This uses the integral of the derivative from $-s$ to $s$,
and the full physical kernel in both worlds.
The echo record is exactly the same. The controller is not
given this matched nuisance choice.

On a trial choose one of the three pairs $j$ and a readout
setting $q\in\{R,I\}$. A fresh fair private source sign
$S\in\{-1,1\}$, independent of the prechoice state and past,
applies
\[
 U_S=\exp(iS\eta_0\Phi_{A,j}),\qquad \eta_0>0
\]
with fixed known amplitude $\eta_0$, as in the preceding
scalar contrast. The actual receiver generator is
\begin{equation}
 X_j=G\Phi_{B,j},\qquad W_j(v)=\exp(ivX_j).
 \label{bwr:gain}
\end{equation}
The gain is genuinely \emph{inside} the Weyl exponent:
this stipulated receiver implements the Weyl element with
real test $vGf_{B,j}$, not binary readout of a gain-free
Weyl element followed by numerical multiplication. The
ideal scalar reporting gain in \eqref{uef:readings} would
not by itself imply this implementation. The experiment
reports no separate gain calibration; $G$ is unknown to
the controller. This new premise changes the readout
contract and is not a derivation of apparatus dynamics.

In each world, for each pair $j$, suppose one unknown normal
state in a nonzero regular representation of the actual field
Weyl algebra is supplied in fresh independent copies. Its
spectral second moment of $X_j$ exists and
\begin{equation}
 \operatorname{Var}(X_j)\leq V,\qquad 0<V<\infty,
 \label{bwr:variance}
\end{equation}
where $V$ is fixed and known (not the earlier kernel potential).
The mean is unrestricted. The state for a given $j$ is the
same across both signs and both readout settings, independent
of the choice and past. States can differ between windows and
worlds and vary with $s$. There is no single global state
required to match all three window marginals, and there is
no per-trial drift of states at a fixed window. The latter
restriction matters even for individually small variances,
since drifting means can average away a characteristic
function. No global quasifree, Hadamard, vacuum or energy
condition is imposed.

Let $M$ be a known conservative bound on $|\eta_0Y_j|$
over the compact safe domain of geometry and priors, available
from the model and the fixed profiles without additional
observations. Fix a single positive $v$ obeying
\begin{equation}
 v^2V\leq 1/4,\qquad vM\leq\pi/8 .
 \label{bwr:v}
\end{equation}
Such $v$ exists: take the smaller of $1/(2\sqrt V)$ and
$\pi/(8M)$ if $M>0$ (omit the latter constraint if $M=0$).
It is fixed before taking $s$ small. We do not optimize $v$.

The ideal receiver has just the two self-adjoint contractions
\begin{equation}
 \begin{split}
 Q_R&=(W_j(v)+W_j(v)^*)/2,\\
 Q_I&=(W_j(v)-W_j(v)^*)/(2i),\qquad
 E_{q,o}=(I_{\rm op}+oQ_q)/2,\quad o=\pm1.
 \end{split}
 \label{bwr:effects}
\end{equation}
They belong to the receiver local algebra because their
defining real test is receiver-supported. Each $E_{q,o}$
is positive and the two effects for fixed $q$ sum to
$I_{\rm op}$. The binary outcome $O$ has conditional mean
equal to the expectation of $Q_q$. Only one setting is
read per trial; there is no unbounded quadrature measurement
or simultaneous two-quadrature readout.

Let $\Sigma$ be the real test-quotient symplectic form with
sign fixed by \eqref{bwr:comm}, so that
$W(f)W(h)=e^{-i\Sigma(f,h)/2}W(f+h)$ for the
ungained field Weyl elements. For $u=S\eta_0f_{A,j}$ and
$h=vGf_{B,j}$, multiplication gives
\[
 W(-u)W(h)W(u)=
 e^{i\Sigma(u,h)/2} e^{-i\Sigma(h-u,u)/2} W(h)
 =e^{i\Sigma(u,h)}W(h).
\]
Thus, exactly,
\begin{equation}
 U_S^* W_j(v) U_S=e^{iSv\eta_0Y_j} W_j(v) .
 \label{bwr:weyl}
\end{equation}
The sign is positive; formally
$[-iS\eta_0\Phi_{A,j},X_j]=S\eta_0Y_jI_{\rm op}$.
The Weyl multiplication avoids assuming common domains of
unbounded field products. Both the intervention and effects
are in their actual support-local algebras, with the inherited
source/readout order. Write $\varpi_j$ for the prechoice
state (not the conformal factor), and
\begin{equation}
 \chi_j(v)=\varpi_j(W_j(v)),\quad
 \theta_j=v\eta_0Y_j,\quad
 z_{j,t}=e^{it\theta_j}\chi_j(v),\qquad t=\pm1.
 \label{bwr:z}
\end{equation}
The binary means conditional on $S=t$ are $\Re z_{j,t}$
or $\Im z_{j,t}$. This identity requires the common
prechoice state for the signs and settings.

\subsection{Hard trial theorem and deterministic six-cell protocol}
\label{bwr:upper}

Let $N^*(s,\alpha)$ be the minimum deterministic hard cap on
independent trials for a sign decision with error at most
$\alpha$ in each legal world, uniformly over its nuisances
and states. The controller knows the scale $s$, priors, the
actual model, fixed source amplitude and readout menu, but not
the realized nuisance values or states. The only live trial
action is a pair and one of its two quadratures; the private
sign is included in the record. Randomized adaptive selection,
common internal randomness and stopping on any path below
the hard cap are permitted. No additional reports besides
the fixed echo and trial records are available.

\begin{theorem}[Bounded local Weyl curvature-sign trial cost]
 \label{bwr:theorem}
 In the preceding physical contract, including
 \eqref{bwr:gain}--\eqref{bwr:v}, there exist
 $s_0\in(0,s_{\rm safe}]$ and constants $c_0,C_0>0$
 such that
 \begin{equation}
 c_0s^{-2}\log(1/\alpha)\ \leq\ N^*(s,\alpha)\
 \leq C_0s^{-2}\log(1/\alpha),
 \quad 0<s\leq s_0,\quad 0<\alpha\leq 1/4 .
 \label{bwr:order}
 \end{equation}
 Constants can depend on the frozen model, aperture, priors,
 $\eta_0,V,v$ but not on $s,\alpha$, the realized states or
 their unrestricted means. The upper bound is attained in
 order by a predetermined six-cell schedule with fair private
 signs. The lower bound includes randomized adaptive
 hard-cap schedules with pathwise stopping in the fixed menu,
 and even permits choosing the quadrature after the fresh
 sign. It is an order statement, not a leading coefficient
 optimum or a claim about unrestricted frequency controls.
\end{theorem}

\noindent\emph{Proof: visibility and phase.}
Let $m_j$ be the mean of $X_j$ in its prechoice state.
The spectral theorem and $\cos x\geq1-x^2/2$ give
\[
 \Re(e^{-ivm_j}\chi_j(v))
 \geq 1-\tfrac12v^2\operatorname{Var}(X_j)
 \geq 7/8 .
\]
The spectral second moment in \eqref{bwr:variance} suffices
for this inequality, with no bound at all on $m_j$. In
particular $|\chi_j(v)|\geq\rho_0$ with conservative
$\rho_0=1/2$. This is not positivity of the uncentered
real part. By \eqref{bwr:z},
\begin{equation}
 z_{j,+}\overline{z_{j,-}}
   =|\chi_j(v)|^2 e^{2i\theta_j},
 \qquad z_{j,+}/z_{j,-}=e^{2i\theta_j}.
 \label{bwr:ratio}
\end{equation}
The product is nonzero and its principal argument equals
$2\theta_j\in[-\pi/4,\pi/4]$ by \eqref{bwr:v}.
The common characteristic phase cancels even for arbitrarily
large (and arbitrarily wrapped) means.

\noindent\emph{Deterministic hard cap.}
Take each of the six cells $(j,q)$ exactly $n$ times on
independent fresh copies. The choice of cell is predetermined;
the private signs are independent fair signs within the cells.
For each $t=\pm1$ define
\[
 \widehat h_{j,q,t}
 =\frac1n\sum_{i=1}^n 2{\bf1}_{\{S_i=t\}}O_i .
\]
Its expectation is the sign-conditional binary mean, since
$\Pr(S_i=t)=1/2$. There is no division by a random sign
count, postselection of outcomes or waiting for equal sign
counts. Each summand lies in $[-2,2]$, so Hoeffding's
inequality gives failure probability at most
$2e^{-n\epsilon^2/8}$ for absolute real estimation error
greater than $\epsilon$. Choose
\begin{equation}
 \begin{split}
 \delta&=\min\{\rho_0/8,\rho_0 v\eta_0 k_* s/16\},\qquad
 \epsilon=\delta/\sqrt2,\\
 n&=\left\lceil\frac{8}{\epsilon^2}
                     \log\frac{24}{\alpha}\right\rceil .
 \end{split}
 \label{bwr:budget}
\end{equation}
The union bound over the twelve real estimates gives one
joint event of probability at least $1-\alpha$ on which
all real errors are at most $\epsilon$. This does not require
independence between the two sign estimators within a cell.
With $\widehat z_{j,t}=\widehat h_{j,R,t}
+i\widehat h_{j,I,t}$, all six complex errors are then at
most $\delta$.

If $|z|\geq\rho_0$ and $|\widehat z-z|\leq\delta$,
write $\widehat z/z=1+u$ with $|u|\leq\delta/\rho_0\leq1/8$.
Its real part is positive, and
\[
 |\arg(1+u)|\leq
 \arctan\frac{|u|}{1-|u|}\leq 2\delta/\rho_0 .
\]
Thus the estimated product in \eqref{bwr:ratio} has
phase error at most $4\delta/\rho_0\leq1/2$ radian,
with no principal-branch wrap because $\pi/4+1/2<\pi$.
Define
\begin{equation}
 \widehat Y_j=\frac{
 \arg(\widehat z_{j,+}\overline{\widehat z_{j,-}})}
 {2v\eta_0},
 \label{bwr:est}
\end{equation}
arbitrarily if the product is zero (which cannot happen on
the joint event). There,
\[
 |\widehat Y_j-Y_j|\leq
 \frac{2\delta}{\rho_0v\eta_0},\qquad
 |\mathcal D(\widehat Y)-\mathcal D(Y)|
 \leq\frac{8\delta}{\rho_0v\eta_0}\leq k_*s/2 .
\]
The weight four in the second inequality uses the absolute
weights $1,2,1$. By \eqref{bwr:gap},
$\sigma\mathcal D(\widehat Y)\geq k_*s/2>0$.
Report the sign of $\mathcal D(\widehat Y)$, with any tie
rule off the good event. This gives per-world error at most
$\alpha$ for every allowed nuisance path and state.
The explicit deterministic total cap is $6n$, not twelve
cells or random sign-count effort. By \eqref{bwr:budget},
$6n=O(s^{-2}\log(1/\alpha))$ for sufficiently small $s$,
uniformly for $0<\alpha\leq1/4$. A promised positive lower
scale for $s$ can be used instead for a sufficient schedule.
The converse below also rules out a single fixed cap for
the stated confidence range uniformly down to arbitrarily
small unpromised $s$.

\subsection{Receiver-local CCR plane and admissible comparison states}
\label{bwr:states}

For the lower bound use the matched nuisances in
\eqref{bwr:comparison}. We first construct actual legal
states for all three windows in each comparison world.
It is not sufficient to posit a detector oscillator or
a Gaussian receiver law abstractly.

At $r=e=\mu=0$ the actual Fermi charts are
$(u,\boldsymbol\xi)$ and $(v,L\mathbf e_1+\boldsymbol\zeta)$.
The flat massless tail is zero and the ordered direct
kernel is $\delta(T-\rho)/(4\pi\rho)$. At zero spatial
offsets and $u=c_j$ its root is $v=c_j+L$, strictly
inside the positive receive bump; $\rho=L>0$ and the
root derivative is one. By transversality and continuity
the root is in the positive bump on an open set of source
and spatial labels where all weight factors are positive.
The full smeared direct contribution is nonnegative
everywhere and strictly positive on that set. Hence
$F_j(0,0,0)>0$ at the actual fixed $a,b>0$.
By continuity of the complete response, there is $s_1>0$
such that $F_j(\sigma s,0,0)\ne0$ for both signs and
all three $j$, whenever $0<s\leq s_1$. Shrink $s_0$
to at most $\min(s_{\rm safe},s_1)$.
Only nonzero response in these legal matching worlds is
needed; no nonvanishing assumption on all nuisances is
made. Curved massless responses still include the tail.

\noindent\emph{A true local neighborhood.}
In each comparison world let $q_j$ be the coordinate
center $(t_B(c_j+L),\mathbf x_B)$, and set
\[
 O_j=\{(t,\mathbf x): |t-q_j^0|+|\mathbf x-\mathbf x_B|
                        <L/4\}.
\]
By the inherited clock derivative and chart bounds,
\begin{equation}
 |t-q_j^0|+|\mathbf x-\mathbf x_B|
 \leq 2b+L/64+L/8\leq 11L/64<L/4
 \label{bwr:contain}
\end{equation}
for all receiver support points. The entire closed cone
has the strict margin
\[
 |t|+|\mathbf x|
 \leq |e|+(18+2+1/4)L\leq97/256<1 .
\]
The open cone $O_j$ is the chronological future of its lower tip
intersected with the open chronological past of its upper
tip. The conformal change leaves causal relations unchanged.
Thus $O_j$ is causally convex and globally hyperbolic in
the actual ambient diamond: the causal interval of any two
interior points is compact in Minkowski coordinates and
remains between the tips by transitivity, with strong
causality inherited from Minkowski space. The full diamond
is likewise globally hyperbolic. The source support is
outside $O_j$ by the spatial lower bound
$\ell-L/8\geq5L/8>L/4$; this is disjointness, not a claim
of spacelike separation. The neighborhood is a proof
device containing the prescribed receiver support, not an
additional coordinate control or reported measurement.

\noindent\emph{Nontrivial local class.}
Let $\mathcal P=\Box_{g_r}-\mu$ be the real formally
self-adjoint normally hyperbolic operator. On either
globally hyperbolic domain the compact real test quotient
$C_c^\infty/\mathcal P C_c^\infty$ carries the
nondegenerate causal propagator pairing $\Sigma$ with
the commutator sign in \eqref{bwr:comm}.
For the standard Green-operator exact sequence see
\cite{qcsr19-fewster-rejzner}. The specific nondegeneracy
argument needed here is as follows. If the causal
propagator of a compact test vanishes, the advanced and
retarded solutions agree. Their common smooth solution is
supported in the compact intersection
$J^+(\operatorname{supp}f)\cap J^-(\operatorname{supp}f)$,
solves $\mathcal P h=f$,
and hence is a compact test. Conversely a compact
$\mathcal P$-exact test has zero causal propagator.
Skew adjointness of the propagator for compact tests
relative to invariant volume identifies its kernel with
the radical of the pairing. This argument applies to
$O_j$ as well as to $\Omega_4$.

Let $f=f_{B,j}$. In the full diamond its class is nonzero
since $\Sigma(f_{A,j},f)=F_j\ne0$. If the class of $f$
in $O_j$ were zero, then $f=\mathcal P h$ there for
some compact smooth $h$ on $O_j$. Extension by zero would
give a compact smooth globally $\mathcal P$-exact test,
contradicting the commutator. Thus the local causal
propagator of $f$ is nonzero, and there exists a real
$h_j\in C_c^\infty(O_j)$ pairing nontrivially with $f$
(for example, test the nonzero smooth real solution against a
real bump on a region of nonzero sign).
Causal convexity identifies these local and global
Green-operator pairings: restricting the global advanced
or retarded solution of an $O_j$-supported test satisfies
the local equation and the local causal support condition,
so agrees with the local Green solution by uniqueness.
Hence $\Sigma(f,h_j)\ne0$ for the global form as well.
Normalize the physical receiver-local generator
\begin{equation}
 P_j=\frac{\varphi(h_j)}{G\Sigma(f,h_j)},\qquad
 X_j=G\varphi(f),\qquad [X_j,P_j]=iI_{\rm op}.
 \label{bwr:partner}
\end{equation}
The last relation means the Weyl form of the normalized
CCR, so the two real classes span a genuine nondegenerate
symplectic plane. Both Weyl one-parameter groups are
receiver-local and use actual physical field tests. This
partner is used only for the existence of nuisance states,
not as an extra measurement or intervention in the
decision protocol. It need not be supported inside the
smaller smear, but is local to the containing receiver
neighborhood \eqref{bwr:contain}.

\noindent\emph{Regular full representation and normal
states.}
The free-field Weyl algebra on a globally hyperbolic
spacetime has nonzero regular representations; a regular
quasifree representation is one possible choice. In fact
the following construction works in any fixed nonzero
unital regular representation of the actual full algebra
in each comparison world. Restrict to the
two-dimensional nondegenerate plane \eqref{bwr:partner}.
Regularity is strong continuity of the represented
one-parameter Weyl groups; joint strong continuity on
the plane follows by expressing its Weyl elements as the
product of the two continuous unitary groups and a
continuous scalar phase. The finite-dimensional regular
Stone--von Neumann theorem with multiplicity
\cite{qcsr19-derezinski} therefore gives a unitary
identification of the full representation Hilbert space
with $L^2(\mathbb R)\otimes\mathcal K_j$, with
$\mathcal K_j\ne\{0\}$, in which the restricted CCR act
as the Schr\"odinger representation tensored with
identity. Stone's theorem identifies the generators
$X_j,P_j$ with multiplication by $x$ and
$-i\,d/dx$ on the first factor. No irreducibility of the
global field representation is assumed. This is a
multiplicity factor for the finite CCR plane only, not a
factorization of the full receiver local von Neumann
algebra or of spacetime into subsystems.

Let $\nu=V/2>0$ and choose the unit vector
\[
 \psi_\nu(x)=(2\pi\nu)^{-1/4}\exp[-x^2/(4\nu)]
\]
tensored with any unit vector of $\mathcal K_j$. Pulling
this vector back to the original full field representation
gives a normal vector state on its von Neumann algebra and
normal restrictions to the local algebras. It is regular
since the representation is regular. Its spectral marginal
for the actual gained generator has density
$|\psi_\nu(x)|^2$, the centered Gaussian of variance
$\nu$. Thus in both worlds and for every $j$,
\begin{equation}
 \begin{gathered}
 \varpi_j(X_j)=0,\qquad
 \operatorname{Var}(X_j)=\nu=V/2,\\
 \chi_j(v)=R=\exp(-\nu v^2/2)\in(0,1).
 \end{gathered}
 \label{bwr:matched}
\end{equation}
The variance and frequency refer to the gained $X_j$, not
to the ungained $\Phi_{B,j}$. The partners and multiplicity
vectors may differ by world and by window. The explicit
per-window state contract admits these choices and fresh
independent copies. The state is Gaussian on the tested
plane; no global quasifree or Hadamard property, finite
global energy, uniform partner energy, or natural curved
vacuum is asserted. Additional restrictions on these
properties or on a single common global preparation
would require a new analysis and are not imposed here.

\subsection{Adaptive hard-cap converse}
\label{bwr:lower}

For the actual states \eqref{bwr:matched} and matched
nuisances \eqref{bwr:comparison}, the conditional
probability of the $+1$ binary outcome is
\begin{equation}
 \begin{split}
 p_\sigma(j,R,t)&=(1+R\cos(t v\eta_0Y_{\sigma,j}))/2,\\
 p_\sigma(j,I,t)&=(1+R\sin(t v\eta_0Y_{\sigma,j}))/2 .
 \end{split}
 \label{bwr:bern}
\end{equation}
All these probabilities belong to $[\beta,1-\beta]$ with
$\beta=(1-R)/2>0$. The chosen positive variance prevents
the real quadrature from becoming degenerate. By the
Lipschitz bounds for sine and cosine,
\begin{equation}
 |p_+-p_-|\leq \frac{Rv\eta_0}{2}
 |Y_{+,j}-Y_{-,j}|\leq A_0s,\qquad A_0=Rv\eta_0B/2.
 \label{bwr:lipschitz}
\end{equation}
For Bernoulli parameters $p,q$ strictly between zero and
one, the inequality $\log x\leq x-1$ gives
\[
 \begin{split}
 \operatorname{kl}(p,q)&\leq p(p/q-1)
       +(1-p)((1-p)/(1-q)-1)\\
 &=\frac{(p-q)^2}{q(1-q)} .
 \end{split}
\]
Consequently the conditional binary outcome law in each
cell and for each sign has relative entropy at most
$Ks^2$ in either direction, where
\begin{equation}
 K=\frac{A_0^2}{\beta(1-\beta)}>0 .
 \label{bwr:klconst}
\end{equation}
Constants are independent of $s,\alpha$; they can depend
on $v,V$ and the other frozen quantities. It is essential
that the adversarial states are legal normal states of the
same physical interface, not artificial binary laws.

Consider any randomized policy with a deterministic cap
$N$ on every path. In the full transcript include its
random seed, all action choices, private signs, live
binary outcomes, stop decisions and report (including
randomness in the report). Pad stopped paths with fixed
dummy records through round $N$. Conditional on an
identical history and seed, the action, private-sign and
stopping kernels are common to both worlds, and the echo
records are identical. If the quadrature is chosen after
the private sign, factor the common kernel in that order:
\eqref{bwr:klconst} holds separately for every sign and
action. The same lower argument allows a common known
sign scheduling kernel with no additional observations.
Fresh independent copies per selected window mean that
conditioning on the history does not change the prescribed
law \eqref{bwr:bern}. Every possible live outcome has
positive probability in both worlds. Hence the relative
entropy chain rule gives zero contributions for common
seed, sign, action, stop/report kernels and dummies,
and at most $Ks^2$ per live binary outcome. Thus
\begin{equation}
 \operatorname{KL}(\mathcal T_+\Vert\mathcal T_-)
 \leq K s^2\,\mathbb E_+[\text{number of live trials}]
 \leq NKs^2 .
 \label{bwr:transcript}
\end{equation}
This is the elementary hard-cap version of an adaptive
change of measure (cf.\ \cite{qcsr19-kaufmann}, Lemma~1);
no nonadaptive assumption or independent stopping time
is needed.

If the two error probabilities are each at most $\alpha$,
the terminal event of reporting plus has probability
$p\geq1-\alpha$ in the plus world and $q\leq\alpha$ in the
minus world. Data processing and binary relative entropy
monotonicity for $p>q$ give
\[
 \begin{split}
 NKs^2&\geq \operatorname{kl}(p,q)
       \geq \operatorname{kl}(1-\alpha,\alpha)\\
 &=(1-2\alpha)\log((1-\alpha)/\alpha)
       \geq \tfrac14\log(1/\alpha).
 \end{split}
\]
For the monotonicity use
$\partial_p\operatorname{kl}(p,q)=
\log[p(1-q)/(q(1-p))]$ and
$\partial_q\operatorname{kl}(p,q)=(q-p)/(q(1-q))$
with endpoints by limits. The last inequality uses
$1-2\alpha\geq1/2$ and $1-\alpha\geq\sqrt{\alpha}$
on $0<\alpha\leq1/4$. Since success in all legal worlds
includes these matched worlds, $c_0=1/(4K)$ is a valid
lower constant in \eqref{bwr:order}. Together with the
explicit $6n$ cap of \eqref{bwr:budget}, this proves
Theorem~\ref{bwr:theorem}. \hfill$\square$
All logarithms are natural.

\subsection{Exact fixed-list alias without the variance prior}
\label{bwr:alias}

The calibrated variance bound has a substantive role in
this fixed-frequency problem. Remove it while retaining
the normal regular and fresh per-window state contract.
For each existing pair, let any fixed finite list of
nonzero real receiver frequencies $v_{j,l}$,
$l=1,\ldots,m_j$, be allowed, with the same real and
imaginary bounded effects. We show an exact alias for
these lists even if all their settings can be scheduled
adaptively. Zero frequencies if also included are trivial.

Use the matched comparison worlds and the genuine local
plane \eqref{bwr:partner} for $0<s\leq s_0$.
Begin with a centered Gaussian marginal as in
\eqref{bwr:matched} with any $\nu>0$. In nuisance state
preparation only, set
\[
 d_l=\frac{\pi}{2|v_{j,l}|},\qquad
 D=\sum_{l=1}^{m_j}\varepsilon_l d_l,\quad
 \varepsilon_l=\pm1,\qquad U_D=\exp(-iDP_j).
\]
With equal weights on all sign vectors form the mixture
of the respective shifted vector states, equivalently
$\rho'=2^{-m_j}\sum_{\boldsymbol\varepsilon}
 U_D\rho U_D^*$ in the full representation for the
initial vector density $\rho$. These shifts are genuine
local field Weyl operations. The normalized CCR gives
\[
 U_D^*\exp(iwX_j)U_D=e^{iwD}\exp(iwX_j);
\]
the shift is $+D$ (in the Schr\"odinger representation
$U_D\psi(x)=\psi(x-D)$). Every shifted vector state is
normal and regular, and so is the finite positive mixture.
The shift signs here are part of the nuisance mixture,
not the experimental private source sign. Each prepared
copy is of that same averaged state. Its characteristic
function and moments satisfy
\[
 \chi'_j(w)=e^{-\nu w^2/2}\prod_{l=1}^{m_j}\cos(wd_l),
 \qquad
 \mathbb E X_j=0,\qquad
 \operatorname{Var}(X_j)=\nu+\sum_{l=1}^{m_j}d_l^2 .
\]
The variance identity is the sum of independent centered
shift variances and the centered Gaussian variance.
At each listed nonzero $w=v_{j,l}$ the corresponding
cosine is exactly zero, including negative or repeated
frequencies. The private sign phase \eqref{bwr:weyl}
multiplies zero; consequently each nonzero-frequency
binary mean is zero in both worlds for either
quadrature and sign. Zero frequency has $W_j(0)=I_{\rm op}$,
deterministic $+1$ real outcome and fair imaginary outcome
in both worlds. The echo is likewise identical. Induction
on complete adaptive records therefore gives equality of
the laws for any repetitions of these fixed lists. Every
decision then has worst-case error at least $1/2$.

The mixture's variance is finite but need not satisfy
\eqref{bwr:variance}; it is admissible in the problem
\emph{without} the calibrated bound, not asserted to be
admissible with it. The partners and shifts are not extra
test controls. This alias is not a no-go theorem for
arbitrary new adaptive frequencies approaching zero:
regular characteristic functions are continuous at zero
with value one. Nor does it concern other bounded
instruments.

\subsection{Scope and reproducibility}
\label{bwr:scope}

Direct real and imaginary characteristic-function
readout is an established technique, including the
trapped-ion displacement readout of
\cite{qcsr19-fluhmann-home}; that hardware is not
the physical scalar apparatus here. The test-quotient and
finite-dimensional CCR facts and adaptive change of
measure used above are established methods. The
model-specific addition is their transfer to the actual
three unrescaled physical proper-clock/Fermi responses:
a calibrated variance bound gives mean-independent
visibility, the signed response difference survives the
phase-ratio estimate, and receiver-local normal comparison
states give a sharp hard trial order. The earlier
flat-spacetime energy-capped fresh-vacuum chronology
theorem is a different contract, not improved or extended
to curved chronology by this result.

The actual gained Weyl effect, positive common gain,
comoving preparation with bounded unknown epoch, fixed
positive physical apertures, common prechoice state
within each window, and fresh copies remain trusted
conditions. The theorem gives neither arbitrary
detectors or frequency optimization, energy constraints
or Hadamard-constrained state converse, metric-blind
addressing, general geometry reconstruction, nor an
optimal number of pairs. It does not establish apparatus
feasibility or an optimal leading cost constant.

The original independently audited exact arithmetic program
and the separately authored audit diagnostic accompany this
section unchanged:
\begin{itemize}
 \item \path{checks/check_qcsr19.py}
 \item \path{checks/check_qcsr19_audit.py}
\end{itemize}
 They verify representative contrast
weights, algebraic margins, relative entropy arithmetic,
Weyl multiplication and local shift signs, rational
support margins and private-sign estimator expectation.
The latter also checks shift variance. The analytic
arguments, not finite diagnostics, establish the
continuous quantifiers, the local CCR construction and
the adaptive statistical bounds.

\section{Scope, scientific comparison and conclusion}
The hierarchy in Table~\ref{tab:hierarchy} has a common operational structure. Private intervention establishes influence against a no-communication null. It does not determine the carrier because there is an exact, protocol-universal competing realization with sharply bounded stationary charge stocks. Changing access to a charged reference exposes a complementary resource: local phase asymmetry, with a sharp threshold even for mixed references. Restricting neutral messages to classical information exposes a different resource: initially shared entanglement, whose required amount grows linearly with the exchange budget under trusted output tomography. Neither is a generic equivalence of charge coherence with entanglement. Geometry becomes identifiable only after the model class is restricted to an explicit physical one-excitation hopping Hamiltonian with arbitrary phases and calibrated addressing; interference makes the shortest physical paths insufficient in general, and the sharp mask depth restores their exponent. Importantly, this same depth guarantees influence of a genuinely private local phase, and the rare-event sampling cost characterizes the ideal and calibrated noisy statistical boundaries. Theorems~\ref{thm:geodesicraw} and \ref{thm:geodesic-tagged-depth} decide whether a particular internal label belongs to some shortest path. The exact $d-2$ public-layer threshold is for a richer finite signed combination of tagged contrasts, not one positive raw contrast; below it the same-size alias is all-time and covers adaptive scheduling across runs. Theorem~\ref{thm:geodesic-pair} identifies the strictly finer common-geodesic relation at exact public depth $d-3$ under two separate private calls and the finite tagged double-contrast contract. Neither an optimal raw-contrast mask count, optimized tag/shot count, nor unknown-distance or noisy internal membership theorem is obtained. Its converse does not impose individual geodesic membership of both marks in both worlds.

Theorem~\ref{thm:causal-order} adds a different continuum model: if the finite event order itself is the observed interface, balanced group mismatch defeats arbitrary final-pair deletion of order $\lambda^2$ under an iid density floor, with matching lower bounds for the floor-only class. The preceding hopping interventions do not implement that interface. Theorem~\ref{thm:curvature-sign} separates opposite-curvature metrics with identical chronology and total proper volume. Sampling calibration and globally valid comparison deletion have joint indistinguishability consequences, while suitably accurate calibration allows order-only curvature-sign inference of sharp event order. The weighted reconstruction ambiguity is established prior work; the model-specific finite-resource bounds are distinct. Theorem~\ref{thm:physical-chronology} supplies a separate calibrated free-field acquisition interface in flat spacetime, with sharp worst-case energy-capped Weyl/quadrature trial scaling and a known massless Huygens obstruction. Theorem~\ref{thm:pc-transfer} transfers its raw, possibly intransitive three-symbol pair reports to the unchanged balanced-group test under an iid lower and upper density bound. The public temporal schedule, independently calibrated energy coefficient, known positive mass for a common finite budget, local ideal quadrature and fresh vacuum trials are essential. Neither an arbitrary detector bound, curved chronology acquisition, a physical curvature-sign interface from those flat reports, a reconstruction of arbitrary geometry, nor optimal total pair cost follows; no transitive closure of the reports is assumed. Theorem~\ref{thm:curvature-tail} studies a distinct calibrated response interface for the fixed opposite-curvature conformal pair: two strictly interior timelike response scalars exclude an opposite-sign alias at sharp order $s^2$ despite independent unknown constant masses squared, while either scalar alone admits an exact alias. The conformal weighting at source and readout is metric-sign-sensitive trusted calibration, not independently derived access; revealing that calibration can itself decide the sign. Consequently the theorem is a conditional separation of response sets, not noncircular metric-sign discrimination with unknown calibration. It establishes a deterministic absolute response-precision boundary at fixed $s$, not a shot count, curved chronology acquisition, arbitrary geometry reconstruction, a global energy law in a time-dependent metric, or an apparatus construction. The calibration restriction of that interface remains unchanged. Theorem~\ref{thm:physical-curvature-tail} instead retains the same conformal metric pair with a different physical observation contract. Common externally addressed coordinate densities couple to the unrescaled scalar; the physical endpoint factors cancel the first Volterra-insertion contribution to the translated contrast. The finite-duration response then gives a strictly positive slope $A(\mu)$ on a fixed positive mass-squared interval and the sharp distance $(3/16)a_{\min}A(m)s+O(s^2)$, even when positive gains vary independently between worlds but are constant across the two readings within a world. Each one-reading subexperiment has an exact alias. This removes the sign-sensitive field rescaling from the stated finite-menu discrimination, not the required external coordinate clocks, addresses and density controls. That strictly interior theorem neither supplies proper-time or proper-volume controls in a metric-blind laboratory nor handles a zero lower mass-squared bound at its templates, arbitrary metrics, hardware or trial costs. Theorem~\ref{thm:front-curvature} changes the aperture contract: two fixed finite front-straddling unrescaled density pairs give uniform $\Theta(s)$ composite max-norm separation all the way to zero mass squared, even with independent per-world positive gains common to the two readings. The full physical minimal-coupling tail is analytic and uniformly controlled independently of aperture width; a nonzero aperture is chosen once so the translated direct front dominates. The curvature-response theorems have distinct access contracts or priors. Theorem~\ref{thm:front-curvature} still requires the common external coordinate-density schedule and does not imply a strict-interior zero-mass no-go, an optimum coefficient, proper-clock calibration, trial costs or general metric reconstruction. Theorem~\ref{thm:relational-curvature} replaces that schedule only in the specified relational contract: a trusted comoving pair and time-reflection preparation anchor, one symmetric matched radar echo, and two fixed smooth temporal smearings on spatially pointlike timelike worldlines, scheduled entirely by proper-clock readings. The coordinate separation differs between worlds; the radar data do not. The physical scalar response includes the moving tail step, with its leading factor $1-\mu L^2/2$, and has uniform order-$s$ composite separation for independent mass and gain choices, including zero mass squared. The echo guardrail is essential: richer comoving echo timetables could already disclose the sign, whereas an unrestricted moving mirror in flat spacetime can imitate such an echo-only timetable, not thereby the scalar record. Repeated echoes are excluded. No general trajectory or geometry acquisition, anchor construction, spatially finite aperture in this point-worldline contract, optimized coefficient, hardware or trial-cost theorem is implied. Theorem~\ref{ff:theorem} removes the spatially pointlike idealization only under the additional trusted Fermi displacement-addressing contract. Each source and readout is now a compact spacetime test density obtained by pushing forward the specified positive displacement profile under the exact normal spacelike exponential of the comoving worldline, with its proper central clock. The slices need not be at constant coordinate time. Uniform null transversality and the full physical radial kernel give a smooth resolved direct term and moving step; exact Minkowski translation preserves the common within-world baseline, and uniform real $C^1$ comparison retains the pointline slope over the full mass interval. With a strictly positive spatial radius fixed after the temporal width and before the curvature limit, the real $C^2$ remainder proves order-$s$ composite max-norm separation, even at zero mass squared and with independent per-world positive gains constant across the two readings. The identical matched echo remains the only radar record. Neither this result nor the earlier pointline theorem constructs the trusted preparation or Fermi addressing independently of the geometry. There is no general proper-volume weighting, arbitrary trajectory or metric reconstruction, optimized leading coefficient, detector implementation or trial bound. Theorem~\ref{uef:theorem} removes the trusted time-reflection anchor in that explicit conformal family over a bounded independent epoch prior. A's matched $-L,+L$ proper-time echo has a coordinate midpoint for the reflection, generally different from A's proper-zero epoch, and B's clock is set to zero at that reflection. No coordinate epoch or additional echo is observed. Three fixed translated source/readout pairs with trusted Fermi displacement addressing give an epoch-blind leading direct and moving-step second difference. The smooth tail remainder is uniform over the full epoch and mass-squared priors; a positive physical radius fixed after the temporal width transfers the slope and gives uniform order-$s$ composite separation with independent common gains. The classifier is $\operatorname{sign}(2Y_2-Y_1-Y_3)$. This result does not construct the comoving class, cover unrestricted epochs, establish that two pairs are insufficient, or provide metric-blind Fermi controls, general trajectory reconstruction, additional light-arrival timings, detector dynamics or a trial budget. Theorem~\ref{bwr:theorem} adds a bounded binary readout only for that same three-pair unanchored physical interface. The unknown positive common gain acts inside the receiver Weyl exponent; this does not follow from merely multiplying the earlier reported scalar contrast. One fixed positive frequency and a calibrated variance bound on the gained generator ensure visibility without a mean bound. Fresh independent copies of the same prechoice state within each window allow fair private signs and joint phase-ratio estimation in six predetermined cells. The uniform signed gap gives the upper hard trial order in \eqref{bwr:order}; actual receiver-local CCR planes and normal regular comparison states with matched positive Gaussian marginals give the adaptive hard-cap converse. Removing the variance prior yields an exact alias for fixed finite frequency lists, not for arbitrary new frequency controls. The result does not impose a global quasifree, Hadamard or energy condition and is not a general detector, metric-blind control or curved chronology acquisition theorem. These are complementary constraints rather than an axiomatization. Exact law equality in Theorem~\ref{thm:alias} is stronger in quantifier than a collection of passive-state aliases; it is weaker than unrestricted process equivalence. Theorem~\ref{thm:mode} is a scalar-assay optimum, not a complete-law simulator for a charged input. Theorem~\ref{thm:neg} permits classical messages with a budget on all shared initial entanglement; it is not a no-signalling test. Theorems~\ref{thm:depth} and \ref{thm:private} do not hold against arbitrary hidden neutral exchange circuits outside their Hamiltonian class. Theorem~\ref{thm:trials} uses fresh iid preparations and exact calibrated occupancy; it would not follow from the single-trial null alone.

Detector dark counts, contrast loss, offsets and calibration drift can obscure rare-event scaling. Theorem~\ref{thm:detector} quantifies known independent binary dark counts and contrast loss even when their parameters jointly vary with time; we give no uniform statement under unknown background or arbitrary calibration drift. Theorem~\ref{thm:finite-strength} removes instantaneous public phase layers for the terminal propagation question, with $H$ always on and a physical bounded diagonal potential; joint $v,T$ scaling is matched and a single static random field suffices. This is not the private-bit or internal-mark contrast under finite strength. A separate slew cap, unknown active reservoirs, extra charged modes, simultaneous unexpected access within scheduled gates, bounded propagation latency and gate strengths, untrusted measurements, interactions outside the one-excitation space, and correlated repetitions may change the corresponding feasible resource or model class. The positive claims assume the corresponding access is independently certified. No experimental feasibility, absolute signal speed, empirical device certification, arbitrary charge crossing, hidden causal topology, universal quantum structures, continuum spacetime dynamics or Yang--Mills mass-gap result follows. Net cut flow is not a trajectory or gross traffic. Within the separate stipulated graph interfaces the identifiable targets are the distance exponent, membership of a specified label in some geodesic, and whether two specified labels share a geodesic, not the full graph, an ordered orientation inference or a physical trajectory.

\paragraph{Relation to prior work.}
The underlying ingredients are known: causal/localizable operations and restricted instrument-process relations; fixed-charge encoding, selected symmetry modes and reference-assisted teleportation; deterministic LOCC monotonicity; shortest-path series, dephasing and destructive cages. The specific synthesis provides explicit physical intertwiners and independently checked sharp or order-sharp resource boundaries under separately stated hypotheses. The closest literature was compared in the underlying research and adversarial audit records; the references below reflect those targeted comparisons, not a new exhaustive priority search. In particular the phase sine optimum, generic two-teleport gate, no-message trace identity and cage localization are not claimed as discoveries. The exact graph-control/private-contrast combination is a candidate model-specific contribution; priority has not been exhaustively established. The free-field commutator, coherent-state shift and strong Huygens obstruction are established ingredients \cite{jonsson-huygens,blasco-huygens,jonsson-blackhole}; the candidate model-specific result is the uniform energy-, radius-, mass- and confidence-dependent fixed-template trial law together with its sufficient transfer to the existing robust dimension certificate. For the curved-pair scalar interface, curvature-dependent timelike tails are established physical effects \cite{blasco-huygens,jonsson-blackhole}. The candidate model-specific additions are the sharp two-response separation with explicit metric-dependent calibrated rescaling and, under the distinct common coordinate-density contract on a positive mass-squared interval, the two unrescaled physical responses with common-gain elimination and the sharp finite-duration slope. Relativistic signalling and physical endpoint conformal factors are established ingredients, and richer local source-to-solution inverse problems for semilinear Lorentzian waves concern different data and reconstruction targets \cite{lassas-uhlmann-wang-semilinear}. Neither discovery of curvature tails nor general metric-blind reconstruction or priority against all curved-field inverse problems is claimed. Real and imaginary characteristic-function readout \cite{qcsr19-fluhmann-home}, the Klein--Gordon test quotient and regular finite-dimensional CCR representation theory \cite{qcsr19-fewster-rejzner,qcsr19-derezinski}, and adaptive change of measure \cite{qcsr19-kaufmann} are established tools. The candidate model-specific contribution is their uniform transfer to the calibrated three-pair physical curvature-sign gap, with legal normal-state hard-budget comparison and fixed-menu variance-prior distinction. This is not a claim of novelty of the underlying tools or an exhaustive priority determination. None of the claims is predicated on numerical evidence alone.

\paragraph{Reproducibility.}
The companion source bundle includes this complete TeX source, bibliography, five original exact algebra check programs, two calibrated-detector diagnostics and seven internal-geodesic diagnostics, a finite-strength diagnostic, an explicit rational causal-order diagnostic, two curvature-sign diagnostics, one physical-chronology diagnostic, two calibrated curvature-tail diagnostics, two unrescaled physical curvature-tail diagnostics, one fixed front-straddling curvature diagnostic, one single-radar proper-clock curvature diagnostic, two finite physical Fermi-aperture diagnostics, one unknown-epoch finite Fermi-aperture diagnostic, two bounded-Weyl readout diagnostics and instructions with hashes. The checks use symbolic finite-dimensional identities: fixed-sector swaps and rectangular instrument intertwiners; conserving mixed rectangular reservoir decoding including missing sectors; all two-slot pointer branches, repeated histories and double teleportation with quantum memory; exact real signed cage projector and bandwidth algebra; and exact leading-series/private-chunk coefficients. These verify representative algebra and boundary examples; analytic proofs above establish the stated quantifiers. The five original constituent results and the new calibrated-detector theorem were separately independently audited before synthesis. The two detector diagnostics test joint boundaries and sequential null sign and randomized adaptive transcript identities. The four one-mark internal-geodesic diagnostics use complex amplitude, independent density-matrix Taylor expansion, exact positive-simplex finite difference reconstruction, and physical same-label pendant-cage checks. The raw and tagged theorems were independently audited before inclusion; the finite checks support, not replace, the analytic proofs. The three two-mark diagnostics independently verify the finite rational cross-path identity through route allocations and Boolean path polynomials, and physical matrix powers and density-matrix commutators. The two-mark theorem and its resource converse were independently audited. The finite-strength theorem was independently derived using exact controlled residence-time phases; the additional finite arithmetic diagnostic was executed at the root. The causal-order theorem was independently audited using a separate integer-grid verification of all 105 strict pair signs, independent normalization of the flat comparison fraction, and reconstruction of the all-group deterministic edit and smooth-prior minimax arguments. The additional rational checker was inspected by that auditor and executed by the authoring environment. The curvature-sign main theorem was independently audited by rederiving the geometry and statistical argument and rerunning the exact moment checker. The sharper same-coordinate-law and mixed-deletion addendum was separately derived and checked in integration by exact algebra and moments. The physical-chronology result was independently audited by reconstructing the Weyl energy and law, both distributional retarded kernels including the cone normalization, adaptive divergence and conditional private test, the null-band concentration and the original group transfer. The audit reran the fixed-template arithmetic diagnostic and independently checked the dimension-descent coefficients and all 105 rational box signs. These finite checks do not replace the uniform analytic estimates. The curvature-tail result was independently audited by reconstructing the physical smearing and canonical commutator, the cone and tip normalization of the exact retarded Volterra convolution, the uniform nuisance difference estimates, the legal exact one-reading alias and the sharp paired-response coefficient. Both original symbolic and arithmetic diagnostics were replayed. These finite checks support the algebra; the analytic proof supplies the continuous quantifiers and calibration scope. The unrescaled physical curvature-tail theorem was independently audited by reconstructing the physical density coupling and canonical commutator, exact endpoint factors, causal hull and retarded normalization, complex analytic remainder, complete reflected-chain derivative, positive finite-duration coefficient, all-nuisance lower and legal boundary upper constructions, and individual exact aliases. Both new exact diagnostics were replayed; the independent check reconstructs the convolution coefficients via spatial normalization and also verifies the reversed-chain derivative polynomial and the one-sided mass shifts. The diagnostics check algebra and margins, not the continuous analytic inequalities on their own. The fixed front-straddling curvature theorem was separately independently audited by reconstructing the actual minimal density coupling, causal hulls, transverse cone coarea and translated amplitude, distributional convolution and measure domination across the front, analytic tail bounds through zero mass, fixed-aperture radius, and both composite-set separation bounds. Its exact diagnostic checks the physical operator and curvature identities, support and translation margins, convolution recurrences and spatial normalizations, and safe-radius/max-norm arithmetic. The single-radar proper-clock theorem was separately independently audited by reconstructing the radar calibration, worldline pullback of the actual minimally coupled retarded kernel, translated direct derivative and moving-boundary tail derivative, real fixed-aperture remainder, independent nuisance bounds and repeated-echo scope restriction. Its exact checker verifies representative clock, operator, radial-kernel, cone-trace, translated-slope, echo and two-world identities. These checks supplement, not replace, the continuous proof. The finite Fermi-aperture scalar extension was separately independently audited, including the exact exponential chart and density pushforward, support and null transversality, full radial normalization and physical tail, exact flat translation, mixed-gradient uniform slope transfer, positive fixed radius, real remainder and both independent-nuisance bounds. The original and independently authored exact checkers verify representative geodesic/physical operator, radial, cone, displaced-root, Jacobian, moving-boundary, translated-slope and rational margin identities. These finite diagnostics supplement rather than replace the continuous proof. The unknown-epoch extension was separately independently audited: the arithmetic coordinate reflection midpoint, distinct B origin and actual arrival variation; full-epoch Fermi tube and support margins; physical delta and massive moving step; translated second difference; uniform real $C^1$ and $C^2$ estimates; and independent epoch/mass/gain composite lower and upper bounds were checked. The original exact symbolic diagnostic was independently replayed byte-for-byte and verifies representative algebra, support margins and weight-four constants. It does not replace the analytic continuous proof. The bounded-Weyl extension was separately independently audited: the gained central Weyl relation, unknown-mean visibility, safe joint phase-ratio estimator, six-cell hard count, actual receiver-local test quotient and CCR plane, regular multiplicity construction, matched normal Gaussian marginals, adaptive stopped-transcript divergence and fixed-list variance-free alias were reconstructed. The original embedded arithmetic checker was replayed byte-for-byte; the independent exact program verifies representative Weyl signs, contrast norm, support margins, private-sign expectation and local shift variance. Both exact programs are retained unchanged; the continuous proofs establish the quantifiers. The present revision does not claim an additional independent peer review of the integrated manuscript.

\section*{AI assistance disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}